\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\Lie}{\mathcal{L}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\hG}{\widehat{\mathcal{G}}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\eps}{\varepsilon}
\newcommand{\II}{\mathrm{I\!I}}
\newcommand{\nn}{\mathsf n}
\newcommand{\Mb}{\overline{M}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\hull}{hull}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\len}{length}
\DeclareMathOperator{\dvg}{div}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\adj}{adj}
\newcommand{\Sone}{\mathbb{S}^1}
\newcommand{\T}{\mathcal{T}}
\newcommand{\III}{\mathrm{I\!I\!I}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\xx}{\mathbf{x}}
\DeclareMathOperator{\curl}{curl}
\newcommand{\PSL}{\mathrm{PSL}(2,\C)}
\newcommand{\PSU}{\mathrm{PSU}(1,1)}
\hypersetup{pdftitle={The Weyl problem for unbounded convex sets in hyperbolic space},pdfauthor={Tejasvi Singh Tomar}}
\title[The Weyl problem for unbounded convex sets]{The Weyl problem for unbounded convex sets in hyperbolic space}
\author{Tejasvi Singh Tomar}
\date{}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
Is an unbounded convex set in hyperbolic $3$-space determined by its boundary metric and the way the boundary is attached to the ideal boundary? We study this question of Schlenker for conformal metrics comparable to the Kulkarni--Pinkall metric of an open subset $U$ of the sphere, with curvature at least $-1+\varepsilon$ that is bounded together with all its derivatives. Let $L$ be the complement of $U$, with at least three points. Up to isometries, the realizations that satisfy a quasiconformality condition correspond bijectively to the Beltrami coefficients on $L$. In particular a realization exists, and it is unique if and only if $L$ has zero area. With a canonical way of attaching the boundary, which exists for every closed convex set with interior points, exactly one convex set has the given data. For quasicircles we also prescribe third fundamental forms, and for $K\in(-1,0)$ we show that the gluing maps of surfaces of curvature $K$ spanning normalized quasicircles give bijections onto universal Teichm\"uller space, which answers a question of Bonsante, Danciger, Maloni and Schlenker for these $K$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
Which metrics occur on the boundary of an unbounded convex set in $\HH^3$, and is the convex set determined by its boundary metric and by the way in which the boundary is attached to the ideal boundary? We identify the boundary at infinity of $\HH^3$ with the Riemann sphere $\Sph$. For a convex set $N\subset\HH^3$ let $\partial_\infty N\subset\Sph$ be its ideal boundary and $\partial_0N=\partial N\cup\partial_\infty N$, as a subset of the closed ball. Schlenker~\cite[Def.~1.3]{Sch21} defines boundary data as follows. Let $U\subset\Sph$ be open, and let $h$ be a complete conformal metric on $U$. Then $(U,h)$ is a \emph{boundary data} for $N$ if there is a homeomorphism $\gamma\colon\partial_0N\to\Sph$ that is conformal on the interior of $\partial_\infty N$, maps $\partial N$ onto $U$, and restricts to an isometry from $\partial N$ with its induced metric onto $(U,h)$. Schlenker asks~\cite[Question~1.6]{Sch21} whether for every $U$ and every complete $h$ of curvature $K\ge-1$ there is a unique convex set with the boundary data $(U,h)$. They remark that the answer may be negative in this generality and that further hypotheses may be necessary. They prove the existence if $U$ is a disjoint union of uniform quasidisks, $K\in[-1+\eps,-\eps]$, and $K$ has bounded derivatives~\cite[Thm.~1.7]{Sch21}.

In this paper we study the question for metrics with bounds. The bounds mean that the convex set has bounded geometry and stays near the convex hull of its ideal boundary (Theorem~\ref{thm:char}). Let $L=\Sph\setminus U$.
We prove existence for every $L$ with at least three points. If $L$ has zero area, we prove uniqueness under one additional condition on $\gamma$, which is that a certain homeomorphism of $\Sph$ is quasiconformal. For sets $L$ of positive area we describe all realizations with this condition by their Beltrami coefficients on $L$ (Theorem~\ref{thm:pa}); in this case there are always infinitely many. The results for positive area are stated in Section~\ref{sec:posarea} and proved in Section~\ref{sec:pa}.
Without the condition of quasiconformality the uniqueness fails in general (Theorem~\ref{thm:neg}).
 Thus the possibility that Schlenker mentions does occur. The results for quasicircles are stated in Section~\ref{sec:quasicircles} and proved in Section~\ref{sec:qcirc}.

\subsection{The theorems}
In this paper all convex sets $N\subset\HH^3$ whose boundary is considered are closed, have interior points and have a smooth boundary. In Section~\ref{sec:imcs} and in the remarks where we say so the boundary need not be smooth. Let $\cG\colon\partial N\to\Sph$ be the normal map, which sends $x$ to the end of the exterior normal ray at $x$. Its extension by the identity of $\partial_\infty N$ is a homeomorphism $\hG\colon\partial_0N\to\Sph$ (Lemma~\ref{lem:normal}).

\begin{definition}\label{def:qc}
Let $L\subset\Sph$ be closed, $U=\Sph\setminus L$, and let $h$ be a smooth metric on $U$. A \emph{realization} of $(U,h)$ is a pair $(N,\gamma)$ of a convex set $N\subset\HH^3$ and a homeomorphism $\gamma\colon\partial_0N\to\Sph$ whose restriction to $\partial N$ is an isometry onto $(U,h)$. It is \emph{quasiconformal} if the homeomorphism $\gamma\circ\hG^{-1}$ of $\Sph$ is quasiconformal.
\end{definition}
Here a quasiconformal map may reverse the orientation, which means that its composition with a reflection is quasiconformal in the usual sense. Since the composition of $N$ and $\gamma$ with a reflection of $\HH^3$ changes the orientation behaviour of $\gamma\circ\hG^{-1}$, we can always restrict ourselves to the case that this map preserves the orientation. If $L$ has no interior points, then $\partial_\infty N=\gamma^{-1}(L)$ has no interior points in $\Sph$, and the condition that $\gamma$ is conformal on the interior of $\partial_\infty N$ is empty. Hence $(U,h)$ is a boundary data for $N$ if and only if $h$ is complete and conformal and there is a realization $(N,\gamma)$.

For a round open disc $D\subset\Sph$ let $h_D$ be its hyperbolic metric of curvature $-1$. We compare conformal metrics as length elements. For $z\in U$ let
\begin{equation}\label{eq:tU}
t_U(z)=\inf\{h_D(z):D\text{ a round open disc},\ z\in D\subset U\} .
\end{equation}
This is the metric of Kulkarni and Pinkall~\cite{KP94}, which is also called the projective metric of Thurston. If $L$ is empty or a point, then $t_U=0$. If $L$ consists of two points, $t_U$ is the metric of a flat cylinder.

\begin{definition}\label{def:tame}
Let $L\subset\Sph$ be closed with at least two points and $L\ne\Sph$. A smooth conformal metric $h$ on $U=\Sph\setminus L$ is \emph{tame} if
\begin{equation}\label{eq:tame}
e^{-c_0}t_U\le h\le e^{c_0}t_U,\qquad K_h\ge-1+\eps,\qquad|\nabla^kK_h|\le\kappa_k\quad(k=0,1,2,\dots)
\end{equation}
for some constants $c_0$, $\eps>0$ and $\kappa_k$. The covariant derivatives and the norms are those of $h$. The numbers $c_0,\eps,(\kappa_k)$ are the \emph{data} of $h$.
\end{definition}
Tame metrics are complete (Lemma~\ref{lem:inj}).

\begin{theorem}\label{thm:main}
Let $L\subset\Sph$ be a closed set of zero area with at least three points, let $U=\Sph\setminus L$, and let $h$ be a tame metric on $U$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a quasiconformal realization $(N,\gamma)$ of $(U,h)$. In particular $(U,h)$ is a boundary data for $N$.
\item If $(N,\gamma)$ and $(N',\gamma')$ are quasiconformal realizations of $(U,h)$, there is exactly one isometry $A$ of $\HH^3$ with $A(N)=N'$ and $\gamma'\circ A=\gamma$ on $\partial_0N$.
\end{enumerate}
\end{theorem}

There is no hypothesis on the topology of $U$. The set $U$ may have infinitely many components, of finite or infinite connectivity, and $L$ may have isolated points. The curvature of $h$ may be positive at some points.

\begin{theorem}\label{thm:exist}
Let $L\subsetneq\Sph$ be a closed set with at least three points, and let $h$ be a tame metric on $U=\Sph\setminus L$. Then $(U,h)$ has a quasiconformal realization $(N,\gamma)$. If $L$ has no interior points, $(U,h)$ is a boundary data for $N$.
\end{theorem}

The construction in Section~\ref{sec:exist} gives no information about the Beltrami coefficient of $\gamma\circ\hG^{-1}$ on $\partial_\infty N$. If $L$ has interior points, $\gamma$ can be chosen conformal on the interior of $\partial_\infty N$, as it is required in the definition of boundary data. This is contained in Theorem~\ref{thm:pa}, whose proof needs a more careful choice of the approximating metrics and Theorem~\ref{thm:main}(b).

The hypothesis that $h$ is comparable to $t_U$ has a geometric meaning. We say that a convex set $N$ with the ideal boundary $L$ has \emph{bounded geometry} if the shape operator $B$ of $\partial N$ satisfies
\begin{equation}\label{eq:bg}
b_0\le B\le b_1,\qquad|\nabla^kB|\le\beta_k\quad(k\ge1)
\end{equation}
with positive constants, and that it is of \emph{hull type} if there is a constant $R_1$ such that all points of $N$ have distance at most $R_1$ from the convex hull $\hull(L)$.

\begin{theorem}\label{thm:char}
Let $N$ be a convex set whose ideal boundary has at least two points and is not the whole sphere. Let $p$ be a quasiconformal homeomorphism of $\Sph$ for which $\gamma=p\circ\cG$ is conformal on $\partial N$, and let $U=p(\cG(\partial N))$ and $h=\gamma_*g_{\partial N}$, where $g_{\partial N}$ is the induced metric. Then $h$ is tame if and only if $N$ has bounded geometry and is of hull type. The constants on each side are bounded in terms of those on the other side and of the dilatation of $p$.
\end{theorem}
For $N$ of bounded geometry the map $\cG$ is quasiconformal, and such a $p$ exists by the measurable Riemann mapping theorem. Consequently the convex sets in Theorem~\ref{thm:main} are exactly the convex sets of bounded geometry and hull type with an ideal boundary of zero area and with at least three points; quasiconformal maps preserve sets of zero area.

The condition that $\gamma\circ\hG^{-1}$ is quasiconformal cannot be omitted in Theorem~\ref{thm:main}(b).

\begin{theorem}\label{thm:neg}
Let $E\subset[0,1]$ be the Cantor middle third set, and let
\[
L=(E\times\R)\cup\{\infty\}\subset\C\cup\{\infty\},\qquad U=(\R\setminus E)\times\R .
\]
There is a tame metric $h$ on $U$ with curvature in $[-\frac34,-\frac14]$ and two convex sets $N_1$, $N_2$ such that $(U,h)$ is a boundary data for $N_1$ and for $N_2$, and there is no isometry of $\HH^3$ that maps $N_1$ to $N_2$.
\end{theorem}
The set $L$ has zero area, and the components of $U$ are strips and two half-planes. In Remark~\ref{rem:squares} the strips are divided into squares. This gives an example in which $U$ is a disjoint union of uniform quasidisks, so that the metric satisfies the hypotheses of~\cite[Thm.~1.7]{Sch21}. The uniqueness in~\cite[Question~1.6]{Sch21} therefore fails also for these domains.

For some sets the additional condition is always satisfied. We say that a closed set $L$ is \emph{removable} if every homeomorphism of $\Sph$ that is quasiconformal on $\Sph\setminus L$ is quasiconformal.

\begin{corollary}\label{cor:remov}
Let $L$ be a removable closed set of zero area with at least three points, and let $h$ be a tame metric on $U=\Sph\setminus L$. There is a convex set with the boundary data $(U,h)$, and it is unique up to isometries of $\HH^3$.
\end{corollary}
Quasicircles, boundaries of John domains, and sets of $\sigma$-finite length are removable, see~\cite[Sec.~5]{You15}. A removable set $L\ne\Sph$ has zero area by a theorem of Kaufman and Wu, see~\cite[Prop.~5.7 and its proof]{You15}. The hypothesis on the area is therefore automatic here. The smoothness of the boundary of the convex sets need not be assumed, see Remark~\ref{rem:pog}. We do not claim that removability is necessary for the uniqueness.

The next corollary concerns convex sets with a group action. The group may be infinitely generated, and it may contain torsion, parabolic elements and elements that reverse the orientation.

\begin{corollary}\label{cor:klein}
Let $G$ be a discrete subgroup of $\Isom(\HH^3)$ whose limit set $\Lambda$ has zero area and at least three points, and let $\Omega=\Sph\setminus\Lambda$. Let $h$ be a $G$-invariant tame metric on $\Omega$. Then there are a homeomorphism $w$ of $\Sph$ that is quasiconformal, a representation $\chi\colon G\to\Isom(\HH^3)$ with $\chi(g)=wgw^{-1}$ on $\Sph$, a closed convex set $N$ with $\chi(g)N=N$ for all $g\in G$, and an isometry $X\colon(\Omega,h)\to\partial N$ with
\[
\cG\circ X=w|_\Omega,\qquad X\circ g=\chi(g)\circ X\quad(g\in G) .
\]
The group $\chi(G)$ is discrete, its limit set is $w(\Lambda)=\partial_\infty N$, and $\chi$ is faithful. If $(w',\chi',N',X')$ is another quadruple with these properties, there is an isometry $A$ of $\HH^3$ with $w'=Aw$, $\chi'=A\chi A^{-1}$, $N'=A(N)$ and $X'=AX$.
\end{corollary}
So a metric on $\Omega/G$ that is tame on $\Omega$ is the metric on the boundary of exactly one convex set $N/\chi(G)$ in a quotient $\HH^3/\chi(G)$ that is marked by a quasiconformal deformation of $G$. If $G$ is finitely generated and $\Omega\neq\emptyset$, the limit set has zero area. This was the conjecture of Ahlfors. It follows from the theorem on tameness of Agol~\cite{Ago04} and of Calegari and Gabai~\cite{CG06} by work of Canary~\cite{Can93}, see~\cite[Thm.~0.5]{CG06}. If $G$ has torsion, one passes to a torsion-free subgroup of finite index, which has the same limit set and exists by Selberg's lemma. If $\Omega/G$ is compact, every smooth conformal metric of curvature $>-1$ on $\Omega/G$ is tame on $\Omega$, because $t_\Omega$ is continuous and $G$-invariant. For a torsion-free convex co-compact group the corollary is contained in the theorem of Labourie~\cite{Lab92} and Schlenker~\cite{Sch06}, which is used in our proof.

We apply this to constant curvature. Let $G$ be a non-elementary finitely generated Kleinian group, that is, a finitely generated discrete subgroup of $\Isom^+(\HH^3)$ whose limit set $\Lambda$ is infinite, and let $\Omega=\Sph\setminus\Lambda\ne\emptyset$. The group may be geometrically infinite, and it may contain parabolic elements and torsion. A \emph{quasiconformal deformation} of $G$ is a quasiconformal homeomorphism $w$ of $\Sph$ that preserves the orientation and for which $\chi_w(g)=wgw^{-1}$ belongs to $\Isom^+(\HH^3)$ for all $g\in G$. We say that two homeomorphisms from $\Omega$ to $w(\Omega)$ are \emph{$\chi_w$-isotopic} if they are joined by an isotopy of homeomorphisms $\varphi_s\colon\Omega\to w(\Omega)$ with $\varphi_s\circ g=\chi_w(g)\circ\varphi_s$ for all $g\in G$. Two quasiconformal deformations $w$ and $w'$ are \emph{equivalent} if there is $A\in\Isom^+(\HH^3)$ such that $Aw|_\Omega$ and $w'|_\Omega$ are $\chi_{w'}$-isotopic. Then $\chi_{w'}=A\chi_wA^{-1}$.

Let $\mathcal T(\Omega/G)$ be the set of equivalence classes. The class of $w$ is the Riemann surface $w(\Omega)/\chi_w(G)$ with the marking by $w$. It is known that $\mathcal T(\Omega/G)$ is the Teichm\"uller space of the orbifold $\Omega/G$, which is the product of the Teichm\"uller spaces of its components (see~\cite{Ber70,Mas71,Kra72} and the remarks after Lemma~\ref{lem:ext}). Hence a point of $\mathcal T(\Omega/G)$ is the same as a quasiconformally marked hyperbolic structure on $\Omega/G$.

\begin{corollary}\label{cor:fg}
Let $G$, $\Lambda$ and $\Omega$ be as above, and let $\mathsf k\colon\Omega\to(-1,0)$ be a $G$-invariant locally constant function.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The set $\Lambda$ is uniformly perfect and has zero area. The Riemannian metric that is $|\mathsf k|^{-1}$ times the hyperbolic metric of the components of $\Omega$ is tame.
\item Let $f$ be a quasiconformal deformation of $G$, and let $h_f$ be the Riemannian metric on $f(\Omega)$ that is $|\mathsf k\circ f^{-1}|^{-1}$ times the hyperbolic metric of the components of $f(\Omega)$. There are a quasiconformal deformation $w$ of $G$, a closed convex set $N$ with $\partial_\infty N=w(\Lambda)$ and $\chi_w(g)N=N$ for all $g\in G$, and an isometry $Y\colon(f(\Omega),h_f)\to\partial N$ with $Y\circ f\circ g=\chi_w(g)\circ Y\circ f$ for all $g\in G$, such that $\cG\circ Y\circ f$ and $w|_\Omega$ are $\chi_w$-isotopic.
\item Let $f'$ be equivalent to $f$, and let $(w',N',Y')$ be a triple with the properties in \textup{(b)} for $f'$. Then there is $A\in\Isom^+(\HH^3)$ such that $N'=A(N)$ and such that $Aw|_\Omega$ and $w'|_\Omega$ are $\chi_{w'}$-isotopic. In particular $w$ and $w'$ are equivalent.
\end{enumerate}
\end{corollary}
The function $\mathsf k$ is given by one number in $(-1,0)$ for each of the finitely many components of $\Omega/G$. The boundary of $N/\chi_w(G)$ has the constant curvature $\mathsf k$ on each component, and with its marking it is the hyperbolic structure given by $f$, rescaled by $|\mathsf k|^{-1}$. It follows that for each $\mathsf k$ and each point $\tau$ of $\mathcal T(\Omega/G)$ there is exactly one class of quasiconformal deformations of $G$ with an invariant convex set whose boundary has the curvature $\mathsf k$ and the marked structure $\tau$, and this convex set is unique up to isometries that respect the markings.

Here $\tau$ is the conformal structure of the metric on $\partial N$. It is not the conformal structure at infinity of the deformed group. The latter is the class of $w$, and it belongs to the conclusion. In the parametrization of Bers a point of $\mathcal T(\Omega/G)$ gives the deformation with this structure at infinity. In Corollary~\ref{cor:fg} it gives the deformation with this structure on $\partial N$. This does not assert that every quasiconformal deformation of $G$ has an invariant convex set with a boundary of curvature $\mathsf k$.

If $G$ is torsion-free and geometrically finite without parabolic elements, Corollary~\ref{cor:fg}(b) and~(c) are contained in the theorem of Labourie~\cite{Lab92} and Schlenker~\cite{Sch06}. The conjugacy classes of the representations $\chi_w$ alone are considered in Remark~\ref{rem:conj}.

The next corollary concerns the case that $L$ is a Jordan curve. Schlenker asks~\cite[Question~4.8]{Sch20} whether for a Jordan curve and for the complete metrics of constant curvature $K\in[-1,0)$ on both sides there is a unique convex set with these boundary data. They note that the existence is known for quasicircles by~\cite{BDMS}, and that it is not clear whether this condition on the curve is necessary.

\begin{corollary}\label{cor:jordan}
Let $\mathcal J\subset\Sph$ be a Jordan curve, let $U_+$ and $U_-$ be the components of $U=\Sph\setminus\mathcal J$, and let $K_+,K_-\in(-1,0)$. Let $h$ be the Riemannian metric on $U$ that is $|K_\pm|^{-1}$ times the hyperbolic metric on $U_\pm$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The metric $h$ is tame, and there is a convex set with the boundary data $(U,h)$. It has a quasiconformal realization.
\item If $\mathcal J$ is removable, the convex set with the boundary data $(U,h)$ is unique up to isometries of $\HH^3$.
\item There is a Jordan curve $\mathcal J$ of zero area such that for all $K_+,K_-\in(-1,0)$ there are two convex sets with the boundary data $(U,h)$ that are not congruent.
\end{enumerate}
\end{corollary}
With $K_+=K_-=K$ this answers the question for $K\in(-1,0)$: the existence holds for every Jordan curve, and the uniqueness holds for removable curves, but not for all curves of zero area. The curve in~(c) comes from a theorem of Rodriguez~\cite{Rod26}. Theorem~\ref{thm:neg} does not depend on this theorem.

\subsection{Quasicircles}\label{sec:quasicircles}
Let $\Delta$ be the unit disc, $h_\Delta$ its hyperbolic metric, and $\Sone=\partial\Delta$. Let $C\subset\Sph$ be an oriented Jordan curve, let $\Omega^+$ be the component of $\Sph\setminus C$ to the left of $C$, and let $\Omega^-$ be the other component. We say that a convex set $N$ \emph{spans} $C$ if $\partial_\infty N=C$. The boundary of $N$ then consists of two properly embedded discs $\partial^+N$ and $\partial^-N$, where the exterior normal rays of $\partial^\pm N$ end in $\Omega^\pm$ (Lemma~\ref{lem:sidesq}).

\begin{definition}\label{def:adm}
A metric $h$ on $\Delta$ is \emph{admissible} if $h=e^{2u}h_\Delta$ with a smooth function $u$ such that
\begin{equation}\label{eq:adm}
|\nabla^ku|\le c_k\ \text{ on }\Delta\quad(k=0,1,2,\dots),\qquad K_h\ge-1+\eps
\end{equation}
for some constants $c_k$ and some $\eps>0$. Here $\nabla$ and the norms are those of $h_\Delta$. The numbers $\eps,c_0,c_1,\dots$ are called the \emph{data} of $h$.
\end{definition}
The curvature of an admissible metric is bounded, and it may be positive. The metrics $|K|^{-1}h_\Delta$ with constant curvature $K\in(-1,0)$ are admissible. Here $|K|^{-1}h_\Delta$ is a multiple of the Riemannian metric.

Let $N$ be a convex set that spans $C$, and let $\iota^\pm\colon(\Delta,h^\pm)\to\partial^\pm N$ be isometries with admissible metrics $h^\pm$. They extend to homeomorphisms $\theta^\pm\colon\Sone\to C$ of the boundaries (Lemma~\ref{lem:sidesq}). We always assume that $\theta^+$ and $\theta^-$ preserve the orientations. This can be achieved by composing $\iota^+$ or $\iota^-$ with a reflection of $\Delta$ and replacing $h^+$ or $h^-$ by its pull-back under this reflection, if necessary. The \emph{gluing map} is
\[
\Phi=(\theta^-)^{-1}\circ\theta^+\colon\Sone\to\Sone .
\]
A homeomorphism of $\Sone$ that preserves the orientation is \emph{quasisymmetric} if it has a quasiconformal extension to $\Delta$. The gluing map is quasisymmetric if and only if $C$ is a quasicircle (Lemma~\ref{lem:glue}).

\begin{theorem}\label{thm:quasi}
Let $h^+$ and $h^-$ be admissible metrics on $\Delta$. Let $C$ be an oriented quasicircle, $C'$ an oriented Jordan curve, and let $N$ and $N'$ be convex sets that span $C$ and $C'$, with isometries $\iota^\pm\colon(\Delta,h^\pm)\to\partial^\pm N$ and $\iota'^\pm\colon(\Delta,h^\pm)\to\partial^\pm N'$ and boundary maps $\theta^\pm$ and $\theta'^\pm$. Suppose that
\[
(\theta^-)^{-1}\circ\theta^+=(\theta'^-)^{-1}\circ\theta'^+ .
\]
Then there is an orientation-preserving isometry $A$ of $\HH^3$ with $A(N)=N'$, $A\circ\iota^\pm=\iota'^\pm$ and $A\circ\theta^\pm=\theta'^\pm$. In particular $C'$ is a quasicircle.
\end{theorem}

\begin{remark}\label{rem:pogq}
By Remark~\ref{rem:pog}, applied to each of the two discs, the smoothness of $\partial N$ and $\partial N'$ need not be assumed in Theorem~\ref{thm:quasi}. It is enough that $N$ and $N'$ are closed convex sets with interior points and with the ideal boundaries $C$ and $C'$, and that $\iota^\pm$ and $\iota'^\pm$ are isometries for the intrinsic metrics.
\end{remark}

The isometries $\iota^\pm$ are unique up to composition from the right with elements of the groups $\Isom^+(h^\pm)$ of orientation-preserving isometries. These are subgroups of $\PSU$, because an isometry of $h^\pm$ is a conformal automorphism of $\Delta$. This gives the unmarked version.

\begin{corollary}\label{cor:unmarked}
Let $N$ and $N'$ be as in Theorem~\ref{thm:quasi}, but with gluing maps $\Phi$ and $\Phi'$ that satisfy $\Phi'=g\Phi k$ with $g\in\Isom^+(h^-)$ and $k\in\Isom^+(h^+)$. Then $N'=A(N)$ for an orientation-preserving isometry $A$ of $\HH^3$ that maps $\partial^\pm N$ to $\partial^\pm N'$.
\end{corollary}

\begin{corollary}\label{cor:exist}
Let $h^+$ and $h^-$ be admissible metrics on $\Delta$. Let $\Phi$ be a quasisymmetric homeomorphism of $\Sone$. Then there are an oriented quasicircle $C$, a convex set $N$ that spans $C$ and isometries $\iota^\pm\colon(\Delta,h^\pm)\to\partial^\pm N$ with the gluing map $\Phi$. The triple $(N,\iota^+,\iota^-)$ is unique up to orientation-preserving isometries of $\HH^3$.
\end{corollary}
The existence is a theorem of Chen and Schlenker~\cite[Thm.~1.2(iii) and Prop.~5.13]{CS22}. It concerns smooth complete conformal metrics $h$ with curvature in $[-1+\eps,1/\eps]$ for some $\eps\in(0,1)$ that are bounded, which means that $h\le ch_\Delta$ for a constant $c$, and it contains no hypothesis on derivatives. Every admissible metric satisfies its hypotheses. If the curvatures of $h^+$ and $h^-$ are in $[-1+\eps,-\eps]$ for some $\eps>0$, the existence is also contained in the theorem of Schlenker~\cite[Thm.~1.7]{Sch21}, which concerns complete metrics with such curvatures and with bounded derivatives, see also~\cite[Thm.~4.4]{Sch20}. We prove the existence again, as a special case of Theorem~\ref{thm:exist}. A complete metric on $\Delta$ that is conformal to $h_\Delta$ and has curvature in $[-1+\eps,-\eps]$ is admissible if and only if the derivatives of its curvature of all orders are bounded (Lemma~\ref{lem:regq}). Thus the corollary applies to all these metrics.

We now consider constant curvature. Let $C$ be an oriented Jordan curve. By a theorem of Rosenberg and Spruck there are, for each $K\in(-1,0)$, exactly two properly embedded surfaces of constant curvature $K$ in $\HH^3$ that span $C$, see~\ref{R} in Section~\ref{sec:conv}. We denote them by $S^+_K(C)$ and $S^-_K(C)$, where $S^\pm_K(C)$ is on the side of $\Omega^\pm$. For $K\in(-1,0)$ let $\Delta_K=(\Delta,|K|^{-1}h_\Delta)$. The surface $S^\pm_K(C)$ is isometric to $\Delta_K$.

We fix two numbers $K_+,K_-\in(-1,0)$, which may be different, and put
\[
S^+(C)=S^+_{K_+}(C),\qquad S^-(C)=S^-_{K_-}(C) .
\]
By Lemma~\ref{lem:convex} there is a unique convex set $N(C)$ that spans $C$ with $\partial^\pm N(C)=S^\pm(C)$. So isometries $\iota^\pm\colon\Delta_{K_\pm}\to S^\pm(C)$, boundary maps $\theta^\pm$ and gluing maps $\Phi$ of $C$ are defined for every Jordan curve $C$. The double coset of $\Phi$ in $\PSU\backslash\mathrm{Homeo}(\Sone)/\PSU$ depends only on $C$.

A Jordan curve is \emph{normalized} if it contains $0,1,\infty$ in this order. Let $\mathcal{QC}$ be the set of normalized quasicircles, and let $\T$ be the universal Teichm\"uller space, that is, the set of quasisymmetric homeomorphisms of $\R\cup\{\infty\}$ that fix $0,1,\infty$. For $C\in\mathcal{QC}$ one replaces $\Delta$ by the upper half-plane and requires that $\theta^\pm$ fix $0,1,\infty$. This defines the normalized gluing map $\Phi_{C,K_+,K_-}\in\T$. For $K_+=K_-=K$ it is the map $\Phi_{C,K}$ of~\cite[Sec.~1.3]{BDMS}.

\begin{corollary}\label{cor:const}
Let $K_+,K_-\in(-1,0)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $C$ be an oriented quasicircle and $C'$ an oriented Jordan curve, with isometries $\iota^\pm\colon\Delta_{K_\pm}\to S^\pm(C)$ and $\iota'^\pm\colon\Delta_{K_\pm}\to S^\pm(C')$ and boundary maps $\theta^\pm$ and $\theta'^\pm$. If $(\theta^-)^{-1}\circ\theta^+=(\theta'^-)^{-1}\circ\theta'^+$, there is a M\"obius transformation $A\in\PSL$ with $A(C)=C'$, $A\circ\theta^\pm=\theta'^\pm$ and $A\circ\iota^\pm=\iota'^\pm$. In particular $C'$ is a quasicircle.
\item If the gluing maps of a quasicircle $C$ and of a Jordan curve $C'$ lie in the same double coset, then $C'=A(C)$ for a M\"obius transformation $A$ that preserves the orientations.
\item The map $\mathcal{QC}\to\T$, $C\mapsto\Phi_{C,K_+,K_-}$, is a bijection. For $K_+=K_-$ its surjectivity is~\cite[Thm.~B]{BDMS}.
\item The map from parametrized quasicircles, up to M\"obius transformations, to $\T\times\T$ that is defined as in~\cite[Thm.~10.2]{BDMS}, with $S^\pm(C)$ in the place of $S^\pm_K(C)$, is a bijection. For $K_+=K_-$ its surjectivity is~\cite[Thm.~10.2]{BDMS}.
\end{enumerate}
\end{corollary}
Bonsante, Danciger, Maloni and Schlenker leave open whether $C\mapsto\Phi_{C,K}$ is injective~\cite[Secs.~1.2 and~1.3]{BDMS}. Part~(c) with $K_+=K_-=K$ answers this for $K\in(-1,0)$.

\subsection{Ideal boundaries of positive area}\label{sec:posarea}
Let $L\subsetneq\Sph$ be closed with at least three points, and let $h$ be a tame metric on $U=\Sph\setminus L$. We call two realizations $(N,\gamma)$ and $(N',\gamma')$ of $(U,h)$ \emph{equivalent} if there is an isometry $A$ of $\HH^3$, which may reverse the orientation, with $A(N)=N'$ and $\gamma'\circ A=\gamma$ on $\partial_0N$. For a quasiconformal realization let
\begin{equation}\label{eq:wdef}
w=\hG\circ\gamma^{-1}\colon\Sph\to\Sph .
\end{equation}
Then $w(L)=\partial_\infty N$. For equivalent realizations we have $w'=Aw$, because $\hG'A=A\hG$. Every equivalence class contains realizations for which $w$ preserves the orientation, and two of these differ by an isometry that preserves the orientation. Hence the restriction to $L$ of the Beltrami coefficient $\mu_w$ of such a $w$ depends only on the class. We call it the \emph{coefficient} of the class. It is an element of
\[
\mathcal M(L)=\{\nu\in L^\infty(L):\ \norm\nu_\infty<1\} .
\]
If $L$ has zero area, $\mathcal M(L)$ has exactly one element.

\begin{theorem}\label{thm:pa}
Let $L\subsetneq\Sph$ be a closed set with at least three points, let $U=\Sph\setminus L$, and let $h$ be a tame metric on $U$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map that sends a class of quasiconformal realizations of $(U,h)$ to its coefficient is a bijection onto $\mathcal M(L)$.
\item In particular there is, up to equivalence, exactly one quasiconformal realization $(N,\gamma)$ for which $\gamma\circ\hG^{-1}$ is conformal almost everywhere on $\partial_\infty N$. For this realization $\gamma$ is conformal on the interior of $\partial_\infty N$, and $(U,h)$ is a boundary data for $N$.
\end{enumerate}
\end{theorem}
In~(b) the word conformal is used up to orientation: it refers to the realizations in the class for which $w$ preserves the orientation. If $L$ has zero area, (a) is Theorem~\ref{thm:main}. This theorem is used in the proof of Theorem~\ref{thm:pa}.

\begin{theorem}\label{thm:pac}
Let $L$, $U$ and $h$ be as in Theorem~\textup{\ref{thm:pa}}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The quasiconformal realization of $(U,h)$ is unique up to equivalence if and only if $L$ has zero area. If $L$ has positive area, there are uncountably many convex sets that belong to quasiconformal realizations of $(U,h)$ and of which no two are congruent.
\item Consider the quasiconformal realizations of $(U,h)$ for which $\gamma$ is conformal or anticonformal on the interior of $\partial_\infty N$. They are unique up to equivalence if and only if the frontier of $L$ has zero area. If the frontier has positive area, there are uncountably many convex sets that belong to such realizations and of which no two are congruent.
\end{enumerate}
\end{theorem}
So for every tame metric the uniqueness for Schlenker's boundary data, among quasiconformal realizations, is decided by the area of the frontier of $L$ alone.

Let $G$ be a discrete subgroup of $\Isom(\HH^3)$ with limit set $\Lambda$. We say that $\nu\in\mathcal M(\Lambda)$ is \emph{$G$-invariant} if for almost all $z\in\Lambda$
\begin{equation}\label{eq:nuinv}
\nu(z)=\nu(g(z))\,\frac{\overline{g_z(z)}}{g_z(z)}\quad\text{or}\quad\nu(z)=\overline{\nu(g(z))}\,\frac{g_{\bar z}(z)}{\overline{g_{\bar z}(z)}}
\end{equation}
for all $g\in G$ that preserve or reverse the orientation, respectively. This means that a quasiconformal map with the coefficient $\nu$ on $\Lambda$ and its composition with $g$ from the right have the same coefficient on $\Lambda$, where we compose with a reflection from the left if $g$ reverses the orientation.

\begin{theorem}\label{thm:pad}
Let $G$ be a discrete subgroup of $\Isom(\HH^3)$ whose limit set $\Lambda\neq\Sph$ has at least three points, let $\Omega=\Sph\setminus\Lambda$, and let $h$ be a $G$-invariant tame metric on $\Omega$. For every $G$-invariant $\nu\in\mathcal M(\Lambda)$ there are $w$, $\chi$, $N$ and $X$ with all the properties listed in Corollary~\textup{\ref{cor:klein}} such that $w$ preserves the orientation and $\mu_w=\nu$ almost everywhere on $\Lambda$. The group $\chi(G)$ is discrete with the limit set $w(\Lambda)$, and $\chi$ is faithful. If $(w',\chi',N',X')$ is another such quadruple for the same $\nu$, there is $A\in\Isom^+(\HH^3)$ with $w'=Aw$, $\chi'=A\chi A^{-1}$, $N'=A(N)$ and $X'=AX$. Conversely, for every quadruple as in Corollary~\textup{\ref{cor:klein}} for which $w$ preserves the orientation, $\mu_w|_\Lambda$ is $G$-invariant.
\end{theorem}
Here the marking of $N/\chi(G)$ is the homeomorphism $w$ of $\Sph$, including its values on $\Lambda$. If $G$ is finitely generated, $\Lambda$ has zero area by the results quoted after Corollary~\ref{cor:klein}, and the theorem contains nothing new. By a theorem of Sullivan~\cite[p.~466]{Sul81} an invariant $\nu$ vanishes almost everywhere outside the dissipative part of the action of $G$ on $\Lambda$.

The next corollary extends Corollary~\ref{cor:remov} to sets with interior points.

\begin{corollary}\label{cor:pafront}
Let $L\subsetneq\Sph$ be a closed set with at least three points whose frontier is removable, and let $h$ be a tame metric on $U=\Sph\setminus L$. There is a convex set with the boundary data $(U,h)$. If $N$ and $N'$ are two of them, with homeomorphisms $\gamma$ and $\gamma'$ as in the definition of boundary data, there is an isometry $A$ of $\HH^3$ with $A(N)=N'$ and $\gamma'\circ A=\gamma$.
\end{corollary}

For a quasicircle we obtain a statement on a metric on one side and a conformal structure on the other side.

\begin{corollary}\label{cor:pamixed}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $C_0$ be a quasicircle, let $\Omega_0^+$ and $\Omega_0^-$ be the components of $\Sph\setminus C_0$, and let $h$ be a tame metric on $\Omega_0^-$. There are a convex set $N$ and a homeomorphism $\gamma\colon\partial_0N\to\Sph$ that maps $\partial N$ isometrically onto $(\Omega_0^-,h)$ and the interior of $\partial_\infty N$ conformally or anticonformally onto $\Omega_0^+$. The pair $(N,\gamma)$ is unique up to equivalence.
\item Let $h$ be an admissible metric on $\Delta$, and let $\Phi$ be a quasisymmetric homeomorphism of $\Sone$. There are a convex set $N$ whose ideal boundary is a closed disc bounded by a quasicircle $C$, an isometry $\iota\colon(\Delta,h)\to\partial N$, and a conformal or anticonformal map $a$ from $\Delta$ onto the interior of $\partial_\infty N$ that extend to homeomorphisms from $\overline\Delta$ onto $\partial N\cup C$ and onto $\partial_\infty N$ with $\iota^{-1}\circ a=\Phi$ on $\Sone$. The triple $(N,\iota,a)$ is unique up to isometries of $\HH^3$.
\end{enumerate}
\end{corollary}
The existence is a theorem of Chen and Schlenker~\cite[Thm.~1.2(i)]{CS22}. It concerns complete bounded metrics with curvature in $[-1+\eps,1/\eps]$ and contains no hypothesis on derivatives. If the data are invariant under a quasi-Fuchsian group, they prove also the uniqueness~\cite[Cor.~1.3]{CS22}. The uniqueness in the corollary does not need a group. For disjoint unions of uniform quasidisks the existence of a convex set with the boundary data $(U,h)$ is contained in~\cite[Thm.~1.7]{Sch21} if the curvature is in $[-1+\eps,-\eps]$.

The criterion in Theorem~\ref{thm:pac} has a classical model. If $L$ has positive area, the measurable Riemann mapping theorem gives quasiconformal homeomorphisms of $\Sph$ that are conformal outside $L$ and are not M\"obius transformations, see~\cite[Prop.~4.4 and its proof]{You15}. Bishop~\cite{Bis20} uses this for families of curves of positive area of which no two are related by a M\"obius transformation. For a discrete group the conformal models are parametrized by the invariant measurable conformal structures on the dissipative part of the action on the sphere, by a theorem of Sullivan~\cite[p.~468]{Sul81}. For every set $L$ of positive area there are also homeomorphisms of $\Sph$ that are conformal outside $L$ and not quasiconformal, by a theorem of Kaufman and Wu~\cite{KW96}, see~\cite[Sec.~4]{You15}. Theorems~\ref{thm:pa} and~\ref{thm:pac} concern only quasiconformal realizations.

\subsection{Canonical structures and third fundamental forms}\label{sec:v3intro}
A realization consists of a convex set $N$ and a homeomorphism $\gamma$ from $\partial_0N$ to $\Sph$. In Section~\ref{sec:imcs} we show that there is a canonical choice of $\gamma$ for every closed convex set $N$ with interior points, without a condition on the smoothness of $\partial N$. By Theorem~\ref{thm:imcs} there is a homeomorphism $\gamma_{\rm can}\colon\partial_0N\to\Sph$ that is conformal on $\partial N$ and on the interior of $\partial_\infty N$ and, in the upper half-space with $\infty\in\partial_\infty N$ if $\partial_\infty N$ is not empty, preserves the modulus of path families for the Euclidean metric. It is unique up to M\"obius transformations. Let $L\subsetneq\Sph$ be closed with at least three points, and let $h$ be a tame metric on $U=\Sph\setminus L$. By Corollary~\ref{cor:imcspa} there is, up to isometries, exactly one convex set for which $\gamma_{\rm can}$, composed with a M\"obius or anti-M\"obius transformation, maps the boundary isometrically onto $(U,h)$. It belongs to the class with the coefficient $0$ in Theorem~\ref{thm:pa}.

The second part of the paper concerns third fundamental forms. Let $N$ be a convex set with shape operator $B$ of the boundary for the exterior normal. The third fundamental form of $\partial N$ is $\III=\mathrm I(B\cdot,B\cdot)$, where $\mathrm I$ is the induced metric. We prescribe the third fundamental forms of the two boundary discs of a convex set that spans a quasicircle, in place of the induced metrics. The notation is that of Section~\ref{sec:quasicircles}.

\begin{definition}\label{def:dualadm}
A metric $h$ on $\Delta$ is \emph{dual-admissible} if $h=e^{2u}h_\Delta$ with a smooth function $u$ such that $|\nabla^ku|\le c_k$ on $\Delta$ for $k=0,1,2,\dots$, and $K_h\in[-1/\eps,-\eps]$ for some $\eps\in(0,1)$. The numbers $\eps,c_0,c_1,\dots$ are the \emph{data} of $h$.
\end{definition}

Let $N$ span an oriented Jordan curve $C$, and let $\iota^{*\pm}\colon(\Delta,h^\pm)\to\partial^\pm N$ be isometries for the third fundamental forms, with dual-admissible $h^\pm$. They extend to homeomorphisms with boundary maps $\theta^{*\pm}\colon\Sone\to C$ (Lemma~\ref{lem:dualglue}), which we assume to preserve the orientations. The \emph{gluing map of the third fundamental forms} is $\Phi^*=(\theta^{*-})^{-1}\circ\theta^{*+}$.

\begin{theorem}\label{thm:dual}
Let $h^+$ and $h^-$ be dual-admissible metrics on $\Delta$. Let $C$ be an oriented quasicircle, $C'$ an oriented Jordan curve, and let $N$ and $N'$ be convex sets that span $C$ and $C'$, with $\III$-isometries $\iota^{*\pm}\colon(\Delta,h^\pm)\to\partial^\pm N$ and $\iota'^{*\pm}\colon(\Delta,h^\pm)\to\partial^\pm N'$ whose boundary maps $\theta^{*\pm}$, $\theta'^{*\pm}$ preserve the orientations. If
\[
(\theta^{*-})^{-1}\circ\theta^{*+}=(\theta'^{*-})^{-1}\circ\theta'^{*+},
\]
then $C'$ is a quasicircle, and there is an orientation-preserving isometry $A$ of $\HH^3$ with $A(N)=N'$ and $A\circ\iota^{*\pm}=\iota'^{*\pm}$.
\end{theorem}

\begin{corollary}\label{cor:dualexist}
Let $h^\pm$ be dual-admissible and let $\Phi$ be an orientation-preserving quasisymmetric homeomorphism of $\Sone$. Up to orientation-preserving isometries of $\HH^3$ there is exactly one triple $(N,\iota^{*+},\iota^{*-})$, where $N$ is a convex set that spans a quasicircle and $\iota^{*\pm}\colon(\Delta,h^\pm)\to\partial^\pm N$ are $\III$-isometries whose boundary maps preserve the orientations, with gluing map $\Phi$.
\end{corollary}

The existence is proved in Proposition~\ref{prop:dualexist}, without using~\cite{CS22}.

Let $K_+,K_-\in(-1,0)$ and $K^*_\pm=K_\pm/(1+K_\pm)$. The third fundamental form of $S^\pm(C)=S^\pm_{K_\pm}(C)$ has the constant curvature $K^*_\pm\in(-\infty,0)$, and it is isometric to $\Delta_{K^*_\pm}=(\Delta,|K^*_\pm|^{-1}h_\Delta)$ (Section~\ref{sec:dualconst}). So the gluing map $\Phi^*_{C,K_+,K_-}$ of the third fundamental forms is defined for every Jordan curve $C$.

\begin{corollary}\label{cor:dualconst}
Let $K_+,K_-\in(-1,0)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $C$ be an oriented quasicircle and $C'$ an oriented Jordan curve, with $\III$-isometries $\iota^{*\pm}\colon\Delta_{K^*_\pm}\to S^\pm(C)$ and $\iota'^{*\pm}\colon\Delta_{K^*_\pm}\to S^\pm(C')$ and boundary maps $\theta^{*\pm}$, $\theta'^{*\pm}$. If $(\theta^{*-})^{-1}\circ\theta^{*+}=(\theta'^{*-})^{-1}\circ\theta'^{*+}$, there is a M\"obius transformation $A$ with $A(C)=C'$ and $A\circ\theta^{*\pm}=\theta'^{*\pm}$.
\item The normalized map $\mathcal{QC}\to\T$, $C\mapsto\Phi^*_{C,K_+,K_-}$, is a bijection. For $K_+=K_-$ its surjectivity is~\cite[Thm.~C]{BDMS}.
\end{enumerate}
\end{corollary}

For mixed data, let $\iota^-\colon\Delta_{K_-}\to S^-(C)$ be an isometry for the induced metric and $\iota^{*+}\colon\Delta_{K^*_+}\to S^+(C)$ an isometry for the third fundamental form, with orientation-preserving boundary maps $\theta^-$ and $\theta^{*+}$, and let $\Phi^{\rm mix}_C=(\theta^-)^{-1}\circ\theta^{*+}$.

\begin{theorem}\label{thm:dualmixed}
Let $C$ be an oriented quasicircle and $C'$ an oriented Jordan curve, with maps $\iota^-,\iota^{*+}$ and $\iota'^-,\iota'^{*+}$ as above. If $(\theta^-)^{-1}\circ\theta^{*+}=(\theta'^-)^{-1}\circ\theta'^{*+}$, there is a M\"obius transformation $A$ with $A(C)=C'$, $A\circ\theta^-=\theta'^-$ and $A\circ\theta^{*+}=\theta'^{*+}$. The normalized map $\mathcal{QC}\to\T$, $C\mapsto\Phi^{\rm mix}_C$, is a bijection.
\end{theorem}

\subsection{Plan of the paper}\label{sec:plan}
The first part concerns induced metrics. Section~\ref{sec:conv} contains the conventions and the quoted results, and Section~\ref{sec:geom} the geometry of convex sets of hull type. In Sections~\ref{sec:refl} to~\ref{sec:energy} we prove the uniqueness for sets of zero area: we approximate two convex sets with the same data by convex sets that are invariant under reflection groups, compare these, join their boundary metrics by a path, and estimate the energy of the deformation. The existence is proved in Section~\ref{sec:exist}, and the example without uniqueness is in Section~\ref{sec:neg}. The corollaries are proved in Section~\ref{sec:cor}, the results for quasicircles in Section~\ref{sec:qcirc}, and those for sets of positive area in Section~\ref{sec:pa}. Section~\ref{sec:imcs} treats the canonical structures. In the second part, Section~\ref{sec:dual} contains remarks on the statements, and Section~\ref{sec:dualbounds} bounds for the geometry of $N$ in terms of its third fundamental forms. In Section~\ref{sec:dualapprox} we approximate $N$ by convex sets that are invariant under quasi-Fuchsian surface groups and whose third fundamental forms have negative curvature; so the condition on the lengths of closed geodesics in the realization theorem for third fundamental forms holds automatically. Section~\ref{sec:dualpath} contains the path of third fundamental forms, its realization and the proof of existence. The energy argument is in Section~\ref{sec:dualenergy}, and mixed data are treated in Section~\ref{sec:dualmixed}.

\subsection{Limitations}\label{sec:limits}
The curvature of the induced metrics is at least $-1+\eps$ in all theorems on prescribed data. So the boundaries of convex hulls, which have curvature $-1$, are not treated, nor are metrics whose curvature approaches $-1$. The metrics have to be comparable to the metric of Kulkarni and Pinkall defined in~\eqref{eq:tU}; for example, a metric for which an isolated point of $L$ is a hyperbolic cusp does not satisfy this. The curvature has bounded derivatives of all orders. For quasicircles this leaves open the uniqueness in~\cite[Question~4.2]{Sch20} for metrics whose derivatives are not bounded. In the results on third fundamental forms the uniqueness is among convex sets with smooth boundary, the metrics have bounded derivatives, and their curvature is bounded from above by a negative constant, while~\cite[Question~4.5]{Sch20} allows curvature up to $1-\eps$ together with a condition on the lengths of closed geodesics.

\subsection{Background}
Luo, Luo and Rao~\cite{LLR26} prove that a noncompact closed convex set in $\HH^3$ of dimension at least two whose ideal boundary has zero length is determined, among all such sets, by the path metric of its boundary. They ask for which compact sets $X\subset\Sph$ the metric on the boundary of the convex hull determines $X$~\cite[Problem~1.7]{LLR26}. They express the belief that there are two Cantor sets that are not related by a M\"obius transformation and whose hulls have isometric boundaries. This concerns the curvature $-1$ and the metric alone. Here the curvature is at least $-1+\eps$, and the data contain the way in which $U$ is attached to $L$. Zhao~\cite{Zha26a} proves uniqueness if the ideal boundary is a set of circle type with countably many components, or consists of finitely many round discs and a set of zero length. Zhao~\cite{Zha26b} proves the existence of realizations for which the ideal boundary is of circle type, for planar surfaces that are conformally equivalent to a circle domain. In these results the way in which the surface is attached to its ideal boundary is not prescribed.

Schlenker also asks~\cite[Question~1.9]{Sch20} about the existence and the uniqueness of induced metric conformal structures on $\partial_0N$. The existence holds for every closed convex set with interior points (Theorem~\ref{thm:imcs}). The uniqueness does not hold in general, see Remark~\ref{rem:imcs}.

We turn to quasicircles. A classical theorem of Bers says that the gluing map of the two components of $\Sph\setminus C$, defined by the Riemann maps, gives a bijection from $\mathcal{QC}$ to $\T$~\cite{Bers60}. Bonsante, Danciger, Maloni and Schlenker~\cite{BDMS} study the same question for the boundary of the convex hull of $C$ and for the surfaces $S^\pm_K(C)$. Their result for $K\in(-1,0)$ is quoted in Corollary~\ref{cor:const}(c). They prove the corresponding statement for the convex hull, which is the case $K=-1$, in~\cite[Thm.~A]{BDMS}.

For variable curvature the question is asked in the survey~\cite[Question~4.2]{Sch20}. It prescribes two complete conformal metrics on the disc, with curvature in $[-1+\eps,-\eps]$, and a quasisymmetric gluing map. It asks whether there is a unique convex set with these data whose ideal boundary is a quasicircle. (The gluing map in~\cite{Sch20} goes from the boundary of $\partial^-N$ to that of $\partial^+N$ and reverses the orientation. It corresponds to the map $\Phi^{-1}$ composed with a reflection.) The question contains no hypothesis on derivatives. The existence is known by the theorems quoted after Corollary~\ref{cor:exist}. Bounded derivatives are defined in~\cite[Def.~4.3]{Sch20} by the first condition in~\eqref{eq:adm}. Theorem~\ref{thm:quasi}, Remark~\ref{rem:pogq} and Corollary~\ref{cor:exist} therefore answer the question for metrics with bounded derivatives. It is remarked in~\cite[Sec.~4.1]{Sch20} that the upper bound of the curvature can be larger than $0$. In Theorem~\ref{thm:quasi} there is no such bound besides the one that follows from~\eqref{eq:adm}. Mesbah~\cite{Mes25} notes that no uniqueness result was known in the case of the universal cover, in contrast to the group-invariant case.

For convex sets that are invariant under a quasi-Fuchsian group the statement is a theorem on closed surfaces. Every pair of metrics of curvature $>-1$ is realized on the boundary of a hyperbolic metric on $\Sigma\times[0,1]$, where $\Sigma$ is a closed surface, by a theorem of Labourie~\cite{Lab92}, and this hyperbolic metric is unique by a theorem of Schlenker~\cite{Sch06}. The surfaces of constant curvature in the ends of a quasi-Fuchsian manifold are due to Labourie~\cite{Lab91}. For $K=-1$ this is the question of Thurston on the metric of the boundary of the convex core. Existence is due to Sullivan, Epstein--Marden and Labourie, see~\cite[Sec.~1.2]{BDMS}, and uniqueness was proved by Dular and Schlenker~\cite{DS26}.

For the third fundamental forms of the surfaces $S^\pm_K(C)$ the gluing maps are onto $\T$ by~\cite[Thm.~C]{BDMS}. By Corollary~\ref{cor:dualconst} they are also injective on quasicircles. For general third fundamental forms the question is asked in~\cite[Question~4.5]{Sch20}. Theorem~\ref{thm:dual} and Corollary~\ref{cor:dualexist} answer it for metrics with bounded derivatives and with curvature in $[-1/\eps,-\eps]$, see Remark~\ref{rem:dualscope} for the cases that remain. For the bending laminations of the convex hull~\cite[Question~4.6]{Sch20} the uniqueness is open. In anti-de Sitter space the gluing maps of the convex hull and of the surfaces of constant curvature $K<-1$ that span a quasicircle are onto $\T$ by~\cite[Thms.~D and~E]{BDMS}, and their injectivity is open.

The energy identity in Section~\ref{sec:identity} goes back to~\cite[Prop.~3.1]{TomZ}, and Dular and Schlenker~\cite[Lemma~1.5]{DS26} insert an independent tensor in such an identity. This is what makes weights possible. The example in Theorem~\ref{thm:neg} is based on a classical homeomorphism, a shear along a Cantor function. It shows that $E\times[0,1]$ is not removable; the theorem that a product $E\times[0,1]$ is removable if and only if the compact set $E$ is countable is attributed to Carleson and Gehring, see~\cite[Thm.~5.14]{You15}. Ntalampekos~\cite[Thm.~1.3]{Nta21} proves that for any two Sierpi\'nski carpets $S$ and $S'$ there is a homeomorphism of the sphere that is conformal on the complement of $S$ and maps $S$ to $S'$. Together with an existence theorem this is another source of examples as in Theorem~\ref{thm:neg}.

\subsection{Idea of the proof}
Let $(N,\gamma)$ and $(N',\gamma')$ be quasiconformal realizations of the same data. The map $F=\hG'\circ\gamma'^{-1}\circ\gamma\circ\hG^{-1}$ of $\Sph$ is quasiconformal and maps $L_N=\partial_\infty N$ to $L_{N'}$. We cover $L_N$ by small discs and take the group generated by the reflections in smaller concentric circles. We modify $F$ such that it maps these circles to circles. Then the modified map conjugates the reflection group to another one, and no condition of compatibility appears. We construct convex sets that are invariant under the two groups and agree with $N$ and $N'$ on large balls. The two boundary metrics on the closed surfaces are equal outside a neighbourhood of the walls of the groups. They are joined by a path of metrics of curvature larger than $-1$. The path is realized in handlebodies by a theorem on closed surfaces. The strain of the path is bounded and has its support in pieces of bounded diameter, one for each wall.

The energy of an infinitesimal deformation is multiplied by a weight that decays at infinity. The simplest choice is $\cosh(d_o)^{-\sigma}$ with $\sigma<1$, where $d_o$ is the distance from a point $o$. An estimate with this weight needs that the area of $\partial N$ in balls of radius $r$ grows at most like $e^{\delta r}$ with $\delta<2\sigma$. For sets $L$ of zero area this fails in general. We use a weight that decays like $e^{-d_o}$ outside the support of the strain and like $e^{-\sigma d_o}$ near this support. Outside the support no absorption is necessary, and the slope one is allowed. A geodesic that begins at $o$ meets few pieces of the support, and so the two weights differ by a factor that depends only on the generation of the piece. The pieces of generation $n$ correspond to discs of total area at most $2^{-n}\area(L_\rho)$, where $L_\rho$ is the $\rho$-neighbourhood of $L$. By Astala's theorem the weighted norm of the strain is at most a power of $\area(L_\rho)$. This tends to zero with $\rho$ if and only if $L$ has zero area.

For slope one the values of the deformation field at the ideal boundary are not controlled. We therefore normalize the deformation in a fixed ball and not at three ideal points.

Now let $L$ have positive area, and let the two realizations have the same coefficient. Then the coefficient of $F$ is zero almost everywhere on $L_N$. At almost every point of $L_N$ the map $F$ is close to a similarity at small scales, and $L_N$ is nearly dense there. Near a wall over such a point the two invariant convex sets are almost congruent, and the strain of the path is small. The other walls belong to discs whose total area tends to zero with $\rho$. The weighted sum over these walls tends to zero by the theorem of Astala, and the weighted sum over the first ones is bounded and is multiplied by the square of the small strain. For the existence with a prescribed coefficient we show that the approximating maps are almost conformal near most points of $L$. We blow up at such a point. The limit is a realization over a limit set of zero area, for which the uniqueness is Theorem~\ref{thm:main}(b), and hence the limit map is a M\"obius transformation.

\subsection{Why approximation is not sufficient}
The corresponding theorem for closed surfaces is known, see~\ref{P} in Section~\ref{sec:conv}. It is natural to approximate $L$ by limit sets of convex co-compact groups and to pass to the limit. For the existence this is sufficient, together with uniform estimates, and we do it in Section~\ref{sec:exist}. For the uniqueness it is not sufficient. Let $N$ and $N'$ be two convex sets with the same boundary data. They are limits of convex sets $N_n$ and $N'_n$ that are invariant under such groups. The metrics of $\partial N_n$ and $\partial N'_n$ can be made equal outside a small neighbourhood of the limit sets, but not everywhere. Near the limit sets their difference is bounded, but it does not become small, and the number of places where they differ can tend to infinity. The theorem for closed surfaces says that equal metrics belong to congruent convex sets. It gives no estimate if the metrics are different, and so it gives no relation between the limits $N$ and $N'$. The convergence of the metrics on compact subsets of $U$ cannot be sufficient either, because by Theorem~\ref{thm:neg} the limit is not determined by the boundary data alone. What is needed is a bound, uniform in $n$, for the effect in a fixed ball of a change of the metric near the limit sets. The main part of this paper is the proof of such a bound. It uses the quasiconformality condition, and it tends to zero because $L$ has zero area.

\subsection{Few points}\label{sec:few}
Let $L$ be empty. Then $N$ is compact, and existence and uniqueness are the theorem of Alexandrov and Pogorelov~\cite{Pog73}. Let $L$ have one or two points. Then $L$ has zero length, and a theorem of Luo, Luo and Rao~\cite[Thm.~1.2]{LLR26} says that every isometry between the boundaries of two such convex sets is the restriction of an isometry of $\HH^3$. Thus the uniqueness holds for all metrics. If $L$ is a point, then $t_U=0$ and $\hull(L)=\emptyset$. No metric is tame, and the convex sets, for example horoballs, are not of hull type. If $L$ has two points, tame metrics exist on $U$. We do not treat the existence for two points. In Theorem~\ref{thm:exist} we assume three points, because the groups in the proof are then non-elementary.

\subsection{What the proofs use}\label{sec:uses}
The proofs of the existence and of the uniqueness depend on the author's paper~\cite{TomZ}, which is a preprint. Theorem~4.1 of~\cite{TomZ} on closed surfaces is used without proof, see~\ref{P} in Section~\ref{sec:conv}. Its existence and uniqueness parts are due to Labourie~\cite{Lab92} and Schlenker~\cite{Sch06}. Proposition~3.1 of~\cite{TomZ} is the energy identity without a weight; the weighted identity that we need is proved here (Proposition~\ref{prop:W}).

Four other preprints are used for Sections~\ref{sec:geom} to~\ref{sec:pa}. The compactness theorem of Labourie~\cite{Lab89} is taken in the form given in~\cite{Sch26}, see~\ref{H} in Section~\ref{sec:conv}. The lemmas of Ahlfors and Yau are taken in the form of~\cite[Lemma~3.2]{Sch21}, for Lemmas~\ref{lem:regq} and~\ref{lem:dualdata}. The theorem of Rodriguez~\cite{Rod26} is used only for Corollary~\ref{cor:jordan}(c). The regularity theorem of Pogorelov~\cite{Pog73} is used in Remark~\ref{rem:pog}, for boundaries that need not be simply connected, in the form quoted in~\cite{Zha26b}. Only the statements that the smoothness of the boundary need not be assumed depend on it; they include the uniqueness in Corollary~\ref{cor:imcspa}. The statement on one and two points in Section~\ref{sec:few} is quoted from the preprint~\cite{LLR26} and is not used in the proofs.

The main published theorems in the proofs of the existence and of the uniqueness are the measurable Riemann mapping theorem~\cite{AB60}, the theorem of Douady and Earle on the extension of circle homeomorphisms~\cite{DE86}, the theorem of Astala on the distortion of area~\cite{Ast94}, the local-to-global principle for convexity~\cite{CEG06} (Proposition~\ref{prop:approx}), the theorem of Epstein on isotopies of surfaces~\cite{Eps66} (Section~\ref{sec:path}), and in Proposition~\ref{prop:unif} the extension of quasi-isometries of $\HH^3$ to quasiconformal maps~\cite{DK18} and the theorem of Ahlfors that the limit set of a convex co-compact group has zero area~\cite{Ahl66}.

The corollaries use some further theorems. Corollary~\ref{cor:fg} uses the finiteness theorem of Ahlfors~\cite{Ahl64,Ber67}, the theorem that the limit set has zero area, which is due to~\cite{Ago04,CG06,Can93}, a theorem of Pommerenke~\cite{Pom84}, and the lemma of Rickman~\cite{DH85} (Lemma~\ref{lem:ext}). The remarks after Corollary~\ref{cor:remov} and Corollaries~\ref{cor:jordan}(b) and~\ref{cor:pafront} use facts on removable sets from~\cite{You15}. Corollary~\ref{cor:jordan}(c) uses the theorem of Bishop on flexible curves~\cite{Bis94}. Corollary~\ref{cor:const} uses the theorem of Rosenberg and Spruck~\cite{RS94} in the form of~\cite[Thm.~3.1 and Sec.~1.3]{BDMS}.

The theorems for sets of positive area depend on the same results as Theorem~\ref{thm:main}, and in addition on the differentiability of quasiconformal maps almost everywhere~\cite{LV73}, on the analytic dependence of the solution of the Beltrami equation on the coefficient~\cite{AB60}, and on the theorem of Myers and Steenrod that the isometries of a connected surface form a Lie group. The last two are used only for Theorem~\ref{thm:pac}.

Section~\ref{sec:imcs} uses the uniformization theorem of Rajala~\cite{Raj17} for metric surfaces. Sections~\ref{sec:dual} to~\ref{sec:dualmixed} depend on the theorem of Schlenker on closed surfaces with prescribed third fundamental forms~\cite[Thm.~0.2]{Sch06}, and on the author's preprint~\cite{TomX}, from which we take the smooth dependence on the metric and several identities for infinitesimal deformations. They use the estimates of Caffarelli for the Monge--Amp\`ere equation~\cite{Caf,Caf1,Caf2} and the formulas of Epstein and of Krasnov and Schlenker for envelopes of horospheres~\cite{Eps84,KS08}; \cite{Eps84} is a preprint. We also use the product theorem for $3$-manifolds~\cite[Ch.~10]{Hem76} and several results of~\cite{BDMS} on surfaces of constant curvature that span quasicircles. For mixed data we use the theorem of Chen and Schlenker on closed surfaces~\cite[Thm.~1.6]{CS22}.

The standard tools are the compactness of quasiconformal maps~\cite{LV73}, elliptic regularity~\cite{ADN64,GT01} (Lemmas~\ref{lem:smoothing}, \ref{lem:gauge} and~\ref{lem:local}), and the theorem of Bogovski\u\i~\cite{Gal11} (Lemma~\ref{lem:korn}).

\part*{Part I. Induced metrics}

\section{Conventions and quoted results}\label{sec:conv}

\subsection{Notation}
Let $g$ be the metric of $\HH^3$, $D$ its Levi-Civita connection and $d$ the distance. We write $B(x,r)$ for balls and $d_o=d(o,\cdot)$. For a closed set $K\subset\Sph$ the hull $\hull(K)$ is the convex hull of $K$ in $\HH^3$. For a convex set $N$ the exterior unit normal is $\nn$, and the shape operator is $B\xi=D_\xi\nn$, with eigenvalues $0\le k_1\le k_2$. The second fundamental form is $\II(\xi,\eta)=\langle B\xi,\eta\rangle=-\langle D_\xi\eta,\nn\rangle$. We put $H=\tr B$ and $P=H\id-B=\adj B$; thus the eigenvalues of $P$ are $k_2,k_1$. The curvature of $\partial N$ is $K=\det B-1$. By the Codazzi equation $\dvg B=\nabla H$ and $\dvg P=0$. On $\partial N$ we write $\nabla$ for the Levi-Civita connection and $da$ for the area. Norms of endomorphisms are Hilbert--Schmidt norms. We identify symmetric bilinear forms and self-adjoint endomorphisms.

The Laplace operator $\Delta_h$ of a metric $h$ on a surface is the trace of the Hessian. The curvature of $e^{2v}h$ is
\begin{equation}\label{eq:confcurv}
K_{e^{2v}h}=e^{-2v}(K_h-\Delta_hv) .
\end{equation}

For $x\in\HH^3$ let $c_x$ be the visual metric of $x$ on $\Sph$, that is, the spherical metric in the ball model with centre $x$. We have
\begin{equation}\label{eq:visual}
e^{-d(x,y)}\le c_y/c_x\le e^{d(x,y)} .
\end{equation}
A $c_x$-disc is a disc for the distance of $c_x$. All these discs are round discs. For a round disc $D$ with $\overline D\neq\Sph$ the half-space over $D$ is the open half-space with the ideal boundary $D$. If $D$ is a $c_x$-disc of radius $\theta<\pi/2$, the distance of $x$ from the half-space over $D$ is $-\log\tan(\theta/2)$. Let
\[
\Delta(x,\zeta)=\{\eta\in\Sph:\ c_x\text{-distance of }\eta\text{ and }\zeta<\pi/2\} .
\]
The boundary of the half-space over $\Delta(x,\zeta)$ is the plane through $x$ that is orthogonal to the ray $[x,\zeta)$.

For a surface with a metric let $|T|_{C^2}=\sum_{j\le2}|\nabla^jT|$. The strain of a path $h_t$ of metrics is the endomorphism $s$ with $\partial_th_t=h_t(s\cdot,\cdot)$. We denote by $c$ and $C$ positive constants that may change from line to line. In each section it is said on what they depend. A constant is \emph{uniform} if it depends only on the data that are fixed at the beginning of the section.

Quasiconformal maps preserve the orientation unless we say otherwise. By $q$ with indices we denote maximal dilatations.

\subsection{Quoted results}
The following statements are used.
\begin{enumerate}[label=\textup{(H)}]
\item\label{H} \emph{Labourie}~\cite[Thm.~D]{Lab89}, in the form of~\cite[Thm.~4.11]{Sch26}; see also~\cite[Thm.~3.4]{BDMS}. Let $S$ be a surface and $f_j\colon S\to\HH^3$ immersions such that the metrics $f_j^*g$ converge smoothly on compact sets to a metric on $S$, such that the shape operators satisfy $\det B_j\ge\eps$ with a constant $\eps>0$, and such that $f_j$ converges uniformly on compact sets. Let $x\in S$, and suppose that the integrals of the mean curvature $\tr B_j$ over some neighbourhood of $x$ are bounded. Then a subsequence of $f_j$ converges smoothly on a neighbourhood of $x$. The neighbourhood on which the integrals are bounded may be arbitrarily small, and no completeness is assumed.
\end{enumerate}
\begin{enumerate}[label=\textup{(P)}]
\item\label{P} \emph{Closed surfaces}~\cite[Thm.~4.1]{TomZ}. Let $\Mb$ be a compact connected orientable $3$-manifold with boundary $S\neq\emptyset$ whose interior carries a convex co-compact hyperbolic metric. A \emph{marked domain} is a triple $(E,\varphi,X)$ of an oriented convex co-compact manifold $E=\HH^3/\Gamma$, an orientation-preserving homeomorphism $\varphi\colon\Mb\to\overline E=(\HH^3\cup\Omega(\Gamma))/\Gamma$ and an embedding $X\colon S\to E$ onto the boundary of a compact convex domain, such that $\varphi|_S$ is isotopic to the composition of $X$ with the identification of the boundary of the domain with $\partial\overline E$ by the exterior normal rays. Two of them are equivalent if there is an orientation-preserving isometry $a\colon E\to E'$ with $aX=X'$. The map that sends a smooth strictly convex marked domain to the metric induced by $X$ is a homeomorphism from the set of equivalence classes onto the space of all smooth metrics of curvature larger than $-1$ on $S$. If a path of such metrics is smooth in all variables, the preimages are represented by a path $(E_t,X_t)$ that is smooth in all variables. The boundary $S$ may be compressible.
\end{enumerate}
For the existence and the uniqueness in~\ref{P} see also~\cite{Lab92} and~\cite[Thm.~0.1]{Sch06}.
\begin{enumerate}[label=\textup{(Q\arabic*)}]
\item\label{Q1} \emph{Measurable Riemann mapping theorem}~\cite{AB60},~\cite[Ch.~V]{Ahl06}, and convergence: if $w_j\to w$ uniformly, all $w_j$ are $q$-quasiconformal homeomorphisms onto their images, $w$ is one as well, and the Beltrami coefficients of $w_j$ converge almost everywhere to $\mu$, then $\mu$ is the coefficient of $w$~\cite[Ch.~IV.5]{LV73}.
\item\label{Q2} \emph{Compactness}~\cite[Ch.~II.5]{LV73}. For $d>0$ the $q$-quasiconformal homeomorphisms $w$ of $\Sph$ for which there are three points with mutual distances at least $d$ whose images have mutual distances at least $d$ form a compact set for uniform convergence. Limits of $q$-quasiconformal homeomorphisms in this set are $q$-quasiconformal, and $w\mapsto w^{-1}$ is continuous.
\item\label{Q3} \emph{Extension of Douady and Earle}~\cite{DE86}. Every homeomorphism $\tau$ of the unit circle that preserves the orientation has a conformally natural extension $E(\tau)$ to the closed unit disc. This means that $E(g\tau h)=gE(\tau)h$ for M\"obius transformations $g,h$ that preserve the disc. Moreover $E(\tau)(0)=0$ if and only if $\int_{\Sone}\tau\,|dz|=0$~\cite[(2.1)]{DE86}. The map $E(\tau)$ is a diffeomorphism of the open disc. If $\tau$ has a $q$-quasiconformal extension, $E(\tau)$ is $q'(q)$-quasiconformal. The map $\tau\mapsto E(\tau)$ is continuous from the uniform topology to the topology of $C^\infty$ convergence on compact subsets of the open disc.
\item\label{Q4} \emph{Distortion of area}. Let $\cK$ be a compact set of $q$-quasiconformal homeomorphisms of $\Sph$. There is a constant $c$ with $\area(w(E))\le c\area(E)^{1/q}$ for all $w\in\cK$ and all Borel sets $E$, for the spherical area. This follows from Astala's theorem~\cite[Thm.~1.1]{Ast94}, which says the following. If $f$ is a $q$-quasiconformal homeomorphism of the unit disc onto itself with $f(0)=0$, then $|f(E)|\le c(q)|E|^{1/q}$ for all Borel sets $E$, where $|\cdot|$ is the Euclidean area. The proof of~\ref{Q4} is given in Section~\ref{sec:firstcons}.
\end{enumerate}
We also use that round circles are removable for quasiconformal homeomorphisms, and that homotopic homeomorphisms of closed oriented surfaces of genus at least two are isotopic~\cite{Eps66}. The following theorem is used only for Corollary~\ref{cor:const}.\begin{enumerate}[label=\textup{(R)}]
\item\label{R} \emph{Rosenberg and Spruck}~\cite{RS94}, in the form of~\cite[Thm.~3.1]{BDMS}. For a Jordan curve $C$ and $K\in(-1,0)$ there are exactly two properly embedded surfaces $S_K^\pm(C)$ of curvature $K$ that span $C$. They are discs, they are disjoint, and they bound a closed convex set $N_K(C)$ that contains a neighbourhood of $\hull(C)$. The surface $S^\pm_K(C)$ is contained in the component of $\HH^3\setminus\hull(C)$ on its side~\cite[Sec.~1.3]{BDMS}.
\end{enumerate}

\subsection{First consequences}\label{sec:firstcons}
\begin{proof}[Proof of~\ref{Q4}]
Distances and areas on $\Sph$ are spherical, and $c$ depends on $\cK$ and $q$. Since $\cK$ is compact, its elements are equicontinuous, and there is $\rho>0$ such that every $w\in\cK$ maps the disc $D(z,\rho)$ of radius $\rho$ around $z$ into the disc of radius $\pi/4$ around $w(z)$, for every $z\in\Sph$. Let $\Delta$ be the unit disc, let $p\colon\Delta\to D(z,\rho)$ be a M\"obius transformation with $p(0)=z$, let $u\colon\Delta\to w(D(z,\rho))$ be a Riemann map with $u(0)=w(z)$, and let $f=u^{-1}wp$. This is a $q$-quasiconformal homeomorphism of $\Delta$ with $f(0)=0$, and Astala's theorem applies to it. We extend $f$ to $\Sph$ by reflection. The extensions fix $0$ and $\infty$ and preserve the unit circle, and by~\ref{Q2} they form a compact set. Therefore $f(\{|\zeta|\le1/2\})$ is contained in a disc $\{|\zeta|\le r'\}$ with $r'=r'(q)<1$. In the stereographic coordinate that is $0$ at $w(z)$ the function $u$ is bounded, and by Cauchy's estimate its derivative is bounded on $\{|\zeta|\le r'\}$. Hence $\area(w(E))\le c\area(E)^{1/q}$ for all Borel sets $E\subset p(\{|\zeta|<1/2\})$. Finitely many of these discs cover $\Sph$, and their number does not depend on $w$.
\end{proof}

\begin{lemma}\label{lem:circle}
Let $q\ge1$. The set of all homeomorphisms $\tau$ of $\Sone$ that have a $q$-quasiconformal extension to the unit disc and satisfy $E(\tau)(0)=0$ is compact for uniform convergence.
\end{lemma}
\begin{proof}
Let $\tau_j$ be a sequence in this set. We extend $\tau_j$ to a $q$-quasiconformal homeomorphism of the disc and by reflection to a $q$-quasiconformal homeomorphism of $\Sph$. We write it as $A_jv_j$, where $A_j$ is a M\"obius transformation that preserves the disc and $v_j$ fixes three given points of $\Sone$. By~\ref{Q2} we may assume that $v_j$ converges uniformly to a $q$-quasiconformal homeomorphism $v$, which preserves the disc.

If a subsequence of $A_j$ converges to a M\"obius transformation $A$, the corresponding maps $\tau_j$ converge uniformly to $\tau=Av|_{\Sone}$. This map has a $q$-quasiconformal extension, and $E(\tau)(0)=0$ by~\ref{Q3}. Otherwise there are points $a',b\in\Sone$ such that for a subsequence $A_j\to b$ locally uniformly on $\Sone\setminus\{a'\}$. Then $\tau_j\to b$ on $\Sone\setminus\{v^{-1}(a')\}$, and $\int_{\Sone}\tau_j\,|dz|\to2\pi b\neq0$. But these integrals are zero by~\ref{Q3}, a contradiction.
\end{proof}

\section{Geometry of convex sets of hull type}\label{sec:geom}

In this section $L\subset\Sph$ is closed with at least two points, $L\neq\Sph$ and $U=\Sph\setminus L$.

\subsection{The normal map}
\begin{lemma}\label{lem:normal}
Let $N$ be a convex set with $\partial_\infty N=L$. The normal map $\cG$ is a diffeomorphism from $\partial N$ onto $U$. If $T_x\partial N$ is identified with $T_{\cG(x)}\Sph$ by parallel translation along the normal ray and $\Sph$ carries $c_x$, its differential at $x$ is $\id+B$. Moreover $\Delta(x,\cG(x))\subset U$, and $\hG\colon\partial_0N\to\Sph$ is a homeomorphism.
\end{lemma}
\begin{proof}
Let $x\in\partial N$. The half-space over $\Delta(x,\cG(x))$ is bounded by the tangent plane at $x$ and does not meet $N$. Therefore $\Delta(x,\cG(x))$ does not meet $L$, and in particular $\cG(x)\in U$.

Let $\zeta\in U$. Small horoballs with centre $\zeta$ do not meet $N$, because $\zeta$ has a neighbourhood in the closed ball that does not meet $N$. Since the horoballs with centre $\zeta$ exhaust $\HH^3$, there is a largest open horoball with centre $\zeta$ that does not meet $N$. Its boundary meets $N$. In fact, since $\zeta$ is not in the closure of $N$, the points of $N$ in slightly larger horoballs lie in a compact subset of $\HH^3$, and they accumulate at a point of $N$ on the boundary of the largest horoball. Since horoballs are strictly convex, this boundary meets $N$ in exactly one point $x$. The common tangent plane at $x$ separates $N$ from the horoball, and $\cG(x)=\zeta$. Conversely, if $\cG(x)=\zeta$, the open horoball with centre $\zeta$ whose boundary contains $x$ is contained in the half-space over $\Delta(x,\zeta)$ and does not meet $N$. Thus $x$ is the point constructed before, and $\cG$ is a bijection from $\partial N$ onto $U$.

The Jacobi field along the normal ray with the initial value $\xi$ and the derivative $B\xi$ is $\cosh(r)\xi+\sinh(r)B\xi$, up to parallel translation, and the one that defines $c_x$ is $\sinh(r)\eta$. For $r\to\infty$ we obtain $d\cG(\xi)=\xi+B\xi$. Since $B\ge0$, this is invertible, and $\cG$ is a diffeomorphism.

The map $\hG$ is bijective. Let $x_j\in\partial N$ converge to $\xi\in L$ in the closed ball, and let $o\in N$. Since $o$ is not in the exterior half-space at $x_j$, the normal ray at $x_j$ lies in the closed half-space that does not contain $o$ and is bounded by the plane through $x_j$ orthogonal to $[o,x_j]$. The Euclidean diameter of this half-space tends to zero; hence $\cG(x_j)\to\xi$, and $\hG$ is continuous. A continuous bijection of compact Hausdorff spaces is a homeomorphism.
\end{proof}

\subsection{\texorpdfstring{The metric $t_U$}{The metric t}}
\begin{lemma}\label{lem:tU}
There are universal positive functions $\eta(\cdot)$ and $R(\cdot)$ and a universal constant $\eta_*>0$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\diam_{c_x}(L)\ge\eta$, then $t_U\ge\tan(\eta/4)\,c_x$ on $U$.
\item If $\Delta(x,\zeta)\subset U$, then $t_U(\zeta)\le c_x(\zeta)$, and $t_U\le4c_x$ on the $c_x$-disc of radius $1$ with centre $\zeta$. If moreover $c_x(\zeta)\le C\,t_U(\zeta)$, then $\diam_{c_x}(L)\ge\eta(C)$.
\item For every $\zeta\in U$ there is $x\in\HH^3$ with $\Delta(x,\zeta)\subset U$ and $c_x(\zeta)\le2t_U(\zeta)$. For this $x$ we have $\diam_{c_x}(L)\ge\eta_*$, and $\tan(\eta_*/4)\,c_x\le t_U\le4c_x$ on the $c_x$-disc of radius $1$ with centre $\zeta$.
\item If $\diam_{c_x}(L)\ge\eta$, then $d(x,\hull(L))\le R(\eta)$. If $d(x,\hull(L))\le R$, then $\diam_{c_x}(L)\ge c(R)>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $D\neq\Sph$ be an open $c_x$-disc of radius $a$ with centre $\zeta_0$, and let $w$ be the stereographic coordinate for $c_x$ with $w(\zeta_0)=0$. Then $c_x=2|dw|/(1+|w|^2)$, $D=\{|w|<T\}$ with $T=\tan(a/2)$, and
\begin{equation}\label{eq:hD}
\frac{h_D}{c_x}=\frac{T(1+|w|^2)}{T^2-|w|^2}\ge\frac1T .
\end{equation}

(a) Let $z\in D\subset U$. The complement of $D$ is a $c_x$-disc that contains $L$; hence its radius is at least $\eta/2$, and $T\le\tan((\pi-\eta/2)/2)=\cot(\eta/4)$. By~\eqref{eq:hD} $h_D(z)\ge\tan(\eta/4)c_x(z)$.

(b) For $D=\Delta(x,\zeta)$ we have $T=1$, and~\eqref{eq:hD} is $1$ at $\zeta$ and at most $4$ for $|w|\le\tan(1/2)$. Let $\eta'=\diam_{c_x}(L)$. We may assume $\eta'<\pi/2$. Let $p\in L$, and let $D$ be the complement of the closed $c_x$-disc of radius $\eta'$ around $p$. Then $\zeta\in D\subset U$, since the $c_x$-distance of $\zeta$ and $p$ is at least $\pi/2$. In~\eqref{eq:hD}, with $\zeta_0=-p$ and $T=\cot(\eta'/2)>1$, we have $|w(\zeta)|\le1$. So $t_U(\zeta)\le\frac{2T}{T^2-1}c_x(\zeta)$, and $C^{-1}\le2T/(T^2-1)$ bounds $T$ from above.

(c) Since $L$ has two points, $t_U(\zeta)>0$ by (a), applied with any $x$. Let $D$ be a round disc with $\zeta\in D\subset U$ and $h_D(\zeta)\le2t_U(\zeta)$. There is exactly one point $x$ in the plane over $\partial D$ such that the ray from $x$ orthogonal to this plane into the half-space over $D$ ends in $\zeta$. Then $\Delta(x,\zeta)=D$, and $c_x(\zeta)=h_D(\zeta)$ by~\eqref{eq:hD}. Let $\eta_*=\min(\eta(2),1)$ and use (a) and (b).

(d) Let two points of $L$ have the $c_x$-distance at least $\eta$. The geodesic with these endpoints lies in $\hull(L)$, and its distance $l$ from $x$ satisfies $1/\cosh l\ge\sin(\eta/2)$. If $L$ is contained in a $c_x$-disc of radius $\eta'<\pi/2$, then $\hull(L)$ is contained in the closure of the half-space over it, and $d(x,\hull(L))\ge-\log\tan(\eta'/2)$.
\end{proof}

\begin{lemma}\label{lem:inj}
Let $h$ be a smooth metric on $U$ with $e^{-c_0}t_U\le h\le e^{c_0}t_U$ and $K_h\le\kappa_0$. Then $h$ is complete, and its injectivity radius is at least $i_0=i_0(c_0,\kappa_0)>0$.
\end{lemma}
\begin{proof}
Let $p\in L$. We choose a coordinate with $p=\infty$ and put $L'=L\setminus\{\infty\}\ne\emptyset$ and $\delta(z)=\dist(z,L')$, the Euclidean distance. If $z\in D\subset U$, then $D$ is a Euclidean disc or a half-plane. For a disc with radius $r$ and centre $a$
\[
h_D(z)=\frac{2r|dz|}{(r-|z-a|)(r+|z-a|)}\ge\frac{|dz|}{r-|z-a|}\ge\frac{|dz|}{\delta(z)},
\]
and the same holds for half-planes. Therefore
\begin{equation}\label{eq:qh}
t_U\ge|dz|/\delta .
\end{equation}
Since $\delta$ is $1$-Lipschitz, $|\log\delta|$ is bounded on curves of finite length for $t_U$. It follows that such a curve has finite Euclidean length and stays in a compact subset of $U$. Hence $h$ is complete.

If the injectivity radius at some point is smaller than $\pi/\sqrt{\kappa_0}$ (we may assume $\kappa_0>0$), there is a simple geodesic loop $\beta$ at this point whose length $\ell$ is twice the injectivity radius. Suppose that both components of $\Sph\setminus\beta$ meet $L$. We choose $p=\infty$ in one of them and $p'\in L$ in the other one. By~\eqref{eq:qh} the length of $\beta$ for $t_U$ is at least $\int_\beta|dz|/|z-p'|\ge2\pi$, and $\ell\ge2\pi e^{-c_0}$.

Otherwise one component $E$ of $\Sph\setminus\beta$ is contained in $U$. By the theorem of Gauss and Bonnet $\int_EK_h\,da_h\ge\pi$, since the exterior angle at the only corner is at most $\pi$. Consequently $\area_h(E)\ge\pi/\kappa_0$. We choose $p=\infty$ in the other component. Let $z_0\in\beta$, $\delta_0=\delta(z_0)$ and $\ell'=e^{c_0}\ell$. Suppose that $\ell'\le1/8$. Along $\beta$ we have $|\log(\delta/\delta_0)|\le\ell'$ by~\eqref{eq:qh}, so the Euclidean length of $\beta$ is at most $2\delta_0\ell'$. Hence $E$ is contained in the disc $\{|z-z_0|\le2\delta_0\ell'\}$. On $\{|z-z_0|\le\delta_0/2\}$ we have $t_U\le h_{\{|z-z_0|<\delta_0\}}\le3|dz|/\delta_0$. Thus $\area_h(E)\le e^{2c_0}\cdot9\delta_0^{-2}\cdot4\pi\delta_0^2\ell'^2$, which gives a lower bound of $\ell$.
\end{proof}

\subsection{Quasiconformal maps in frames}\label{sec:frames}
For $x\in\HH^3$ let $A_x$ be an isometry of $\HH^3$ that preserves the orientation with $A_x(o)=x$. It is unique up to rotations around $o$. Let $w$ be a $q$-quasiconformal homeomorphism of $\Sph$, $d>0$ and $x,y\in\HH^3$. We say that $w$ is \emph{$d$-normalized at $(x,y)$} if there are three points with mutual $c_x$-distances at least $d$ whose images under $w$ have mutual $c_y$-distances at least $d$. By~\ref{Q2} the maps $A_y^{-1}wA_x$ belong then to a compact set $\cK(q,d)$ of homeomorphisms of $\Sph$, which we may assume to be invariant under rotations from both sides and to contain the inverse maps. Thus $w$ and $w^{-1}$ have a uniform modulus of continuity with respect to $c_x$ and $c_y$.

\begin{lemma}\label{lem:frames}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $q\ge1$ and $\eta>0$ there is $d>0$ with the following property. Let $w$ be a $q$-quasiconformal homeomorphism of $\Sph$. Suppose that there are a closed set $M$ and a point $z$ with $\diam_{c_x}M\ge\eta$, $\diam_{c_y}w(M)\ge\eta$, and such that the $c_x$-distance of $z$ and $M$ and the $c_y$-distance of $w(z)$ and $w(M)$ are at least $\eta$. Then $w$ is $d$-normalized at $(x,y)$.
\item For every $q$-quasiconformal homeomorphism $w$ of $\Sph$ there is a map $W\colon\HH^3\to\HH^3$ such that $w$ is $1$-normalized at $(x,W(x))$ for every $x$. If $w$ is $d$-normalized at $(x,y)$, then $d(y,W(x))\le C(q,d)$.
\item There is $C=C(q)$ with $C^{-1}d(x,x')-C\le d(W(x),W(x'))\le Cd(x,x')+C$ for all $x,x'$. For $y\in\HH^3$ there is $x$ with $d(W(x),y)\le C$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Suppose that this is false. Then there are sequences $w_j$, $M_j$, $z_j$, and after composition with isometries we may assume $x=y=o$. Write $w_j=A_jv_j$ with $v_j$ $q$-quasiconformal and fixing three given points, and with M\"obius transformations $A_j$. For a subsequence $v_j\to v$ uniformly. If a subsequence of $A_j$ converges, the maps $w_j$ are $d$-normalized for some $d>0$, a contradiction. Hence for a subsequence there are points $a',b$ with $A_j\to b$ locally uniformly on $\Sph\setminus\{a'\}$, and $w_j\to b$ locally uniformly on $\Sph\setminus\{a\}$ with $a=v^{-1}(a')$. We may assume $z_j\to z$. If $z=a$, the sets $M_j$ stay at distance at least $\eta/2$ from $a$ for large $j$, and $\diam w_j(M_j)\to0$, a contradiction. If $z\ne a$, then $w_j(z_j)\to b$. The set $M_j$ contains a point whose distance from $a$ is at least $\eta/2$. Its image tends to $b$, and this contradicts the lower bound of the distance of $w_j(z_j)$ and $w_j(M_j)$.

(b) Let $a_1,a_2,a_3$ be three points on a great circle for $c_x$ with mutual $c_x$-distances $2\pi/3$, and let $W(x)$ be the centre of the ideal triangle with the vertices $w(a_i)$. The points $w(a_i)$ have mutual distances $2\pi/3>1$ for $c_{W(x)}$. If $w$ is $d$-normalized at $(x,y)$, then $A_y^{-1}wA_x$ and $A_{W(x)}^{-1}wA_x$ belong to compact sets, and so does $A_{W(x)}^{-1}A_y$. This bounds $d(y,W(x))$.

(c) If $d(x,x')\le1$, then $c_x$ and $c_{x'}$ are comparable, $w$ is $d$-normalized at $(x',W(x))$ with a universal $d$, and $d(W(x),W(x'))\le C$ by (b). For general $x,x'$ we divide the segment $[x,x']$ into segments of length at most $1$. Let $W'$ be the map that belongs to $w^{-1}$. Since $w^{-1}$ is $1$-normalized at $(W(x),x)$, we have $d(W'W(x),x)\le C$ by (b), and in the same way $d(WW'(y),y)\le C$. The upper estimate for $W'$ gives the rest.
\end{proof}

\subsection{Bounded geometry}
\begin{lemma}\label{lem:bg}
Let $N$ be a convex set. If $\partial N$ satisfies $K\ge-1+\eps$, $|\nabla^kK|\le\kappa_k$ for $k\ge0$, and has injectivity radius at least $i_0$, then~\eqref{eq:bg} holds with constants that depend only on $\eps,(\kappa_k),i_0$.
\end{lemma}
\begin{proof}
Suppose that there are such sets $N_j$ and points $x_j\in\partial N_j$ at which $|\nabla^kB|$ is not bounded, for some $k\ge0$. We may assume $x_j=o$. Let $i_1=\min(i_0,1)/2$. Let $D_j$ be the disc of radius $i_1$ around $x_j$ in $\partial N_j$. Geodesic normal coordinates identify $D_j$ with the Euclidean disc $S=\{|z|<i_1\}$, and the inclusions of $D_j$ become embeddings $f_j\colon S\to\HH^3$ with $f_j(0)=o$. By the bounds of the curvature and of the injectivity radius the metrics $f_j^*g$ converge smoothly on compact subsets of $S$ to a metric, for a subsequence. Since the maps $f_j$ do not increase distances, we may assume that they converge uniformly on compact subsets of $S$. By the Gauss equation $\det B=1+K\ge\eps$ on $D_j$. The disc $D_j$ is contained in $B(o,1)$. The parallel surface of $D_j$ at distance $1$ is contained in the boundary of $N_j^1\cap\overline{B(o,2)}$, where $N_j^1$ is the convex set of points at distance at most $1$ from $N_j$. Since the nearest point projection onto a convex set does not increase distances, the area of the parallel surface, which is $\int_{D_j}(\cosh^21+\sinh1\cosh1\,H+\sinh^21\det B)da$, is at most $4\pi\sinh^22$. This bounds $\int_{D_j}H\,da$. We apply~\ref{H} at the point $0\in S$ with $S$ as the neighbourhood and conclude that a subsequence of $f_j$ converges smoothly near $0$. The limit is an immersion, because the limit metric is non-degenerate. Hence $|\nabla^kB|$ is bounded at $x_j$ for this subsequence, a contradiction. This shows that $|\nabla^kB|\le\beta_k$ and $k_2\le b_1$. From $k_1k_2=1+K\ge\eps$ we get $k_1\ge\eps/b_1$.
\end{proof}

\begin{lemma}\label{lem:width}
Let $N$ be a convex set with $\partial_\infty N=L$ and with~\eqref{eq:bg}. There are positive constants $r_0,r_1,r_2,t_0\le1$ and $\mu_0\ge1$, which depend only on $b_0,b_1,\beta_1$, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $B(y,r_0)\subset N$ for every $y\in\hull(L)$.
\item For $x\in\partial N$ the convex hull of $\partial N\cap B(x,1)$ contains a ball of radius $2r_1$ with centre in $B(x,1)$.
\item If $p,p'\in\partial N$ and $d(p,p')\le r_2$, then $p$ and $p'$ are joined by a curve in $\partial N$ of length at most $\mu_0d(p,p')$.
\item The map $(p,t)\mapsto\exp_p(t\nn)$ is a diffeomorphism from $\partial N\times[-t_0,\infty)$ onto its image, which is the union of $\HH^3\setminus N$ and of a neighbourhood of $\partial N$ in $N$. Let $d_N(\exp_p(t\nn))=t$. The shape operators of the level sets of $d_N$ in $\{d_N\ge0\}$ are at least $\min(b_0,1)$, and the $k$-th derivatives of $d_N$ on $\{-t_0\le d_N\le T\}$ are bounded by constants that depend on $T,k,b_1,\beta_1,\dots,\beta_k$.
\item $\area(\partial N\cap B(y,r))\le4\pi\sinh^2r$ for $y\in\HH^3$ and $r>0$.
\item The injectivity radius of $\partial N$ is at least a constant $i_0'=i_0'(b_0,b_1,\beta_1)>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
By~\eqref{eq:bg} the surface $\partial N$ contains near each of its points $x$ a graph over a disc of a fixed radius in the tangent plane at $x$, with uniform bounds in $C^3$ and with second fundamental form at least $b_0$.

(a) If the claim is false, there are convex sets $N_j$ with ideal boundaries $L_j$, with the same constants, and points $p_j\in\partial N_j$ with $o\in\hull(L_j)$ and $p_j\to o$. In the projective model $o$ is a convex combination of at most four points of $L_j$. We pass to a subsequence for which these points, their coefficients, the sets $L_j$ and the closures of $N_j$ converge. The limit $Q$ of the closures is a compact convex set that contains the limit $L$ of the $L_j$, and $o$ is a convex combination of points of $L$. For a subsequence the graphs at $p_j$ converge in $C^2$ to a surface $Z$ through $o$ whose shape operator is at least $b_0$. Since $N_j$ is contained in one of the two closed half-spaces of every tangent plane of $\partial N_j$, the set $Q$ is contained in one of the closed half-spaces of every tangent plane of $Z$.

We choose Euclidean coordinates $(y,z)\in\R^2\times\R$ of the projective model with centre $o$ such that the tangent plane of $Z$ at $o$ is $\Pi=\{z=0\}$ and $Q\subset\{z\le0\}$. Since the sign of the second fundamental form does not depend on the projective chart, $Z$ is near $o$ the graph $z=-f(y)$ with $f(0)=0$, $df(0)=0$ and a positive definite Hessian of $f$. For small $y$ all $(x,z)\in Q$ satisfy $z\le-f(y)-df_y(x-y)$. Let $(x,0)\in Q$ with $x\neq0$, and take $y=\lambda x$ with a small $\lambda>0$. Then $f(y)>0$ and $df_y(x-y)=(1-\lambda)\lambda^{-1}df_y(y)>0$, which contradicts this inequality. This shows that $Q\cap\Pi=\{o\}$. But $L\subset Q\subset\{z\le0\}$, and $o\in\Pi$ is a convex combination of points of $L$. The points with positive coefficients must be in $\Pi$. They belong to $Q\cap\Pi$ and are different from $o$, a contradiction.

(b) The graphs form a set that is compact in $C^2$ up to isometries, and the convex hull of a graph with positive second fundamental form has interior points.

(c) Let $p\in\partial N$. By~(b) $N$ contains a ball of radius $2r_1$ with centre in $B(p,1)$. In the projective model with centre $p$ the convex set $N$ contains a Euclidean ball of radius $a=a(r_1)>0$ with a centre $y$, and $|y-p|\ge a$, because $p$ is not an interior point of $N$. We take $y$ as the origin of Euclidean coordinates whose $z$-axis has the direction from $y$ to $p$. Let $E_a$ be the disc of radius $a$ around $y$ in the plane $\{z=0\}$. The point $p$ has the height $z\ge a$. The part of the closure of $N$ over $E_a$ lies between two graphs. The upper one is the graph of a concave function $f_1$ with $0\le f_1\le2$, and $f_1$ is therefore Lipschitz on the disc $E_{a/2}$ with the constant $4/a$. Since the lower graph is over $E_{a/2}$ contained in $\{z<0\}$, all points of $\partial N$ whose Euclidean distance from $p$ is less than $a/2$ belong to the graph of $f_1$ over $E_{a/2}$. Let $p'\in\partial N$ have the Euclidean distance $\ell<a/2$ from $p$. The part of the graph over the segment between the projections of $p$ and $p'$ to $E_{a/2}$ is a curve of Euclidean length at most $(1+4/a)\ell$ that joins $p$ to $p'$. If $(1+4/a)\ell\le1/2$, this curve is contained in the ball of radius $1/2$ around $p$; hence it does not meet the sphere at infinity, and it belongs to $\partial N$. In this ball the hyperbolic and the Euclidean distances are comparable. This proves~(c).

(d) The differential of the map is $\cosh t+\sinh t\,B$ on $T\partial N$, up to parallel translation, and the identity in the direction $t$. It is invertible for $t\ge0$, and for $-t_0\le t\le0$ if $\tanh t_0\le1/(2b_1)$. We show that the map is injective. Let $\exp_p(t\nn)=\exp_{p'}(t'\nn)$. If $t,t'\ge0$, the points $p$ and $p'$ are both the nearest point of $N$, so they are equal, and $t=t'$. If $t<0$ and $t'\ge0$, the image has distance at most $t_0$ from $p\in N$, and so $t'\le t_0$. Hence in all remaining cases $|t|,|t'|\le t_0$ and $d(p,p')\le2t_0$. If $2t_0\le r_2$, then $p$ and $p'$ have distance at most $2\mu_0t_0$ in $\partial N$ by~(c). By the bounds of $B$ and $\nabla B$ and the inverse function theorem there is a constant $\varrho>0$ such that the map is injective on the product of each disc of radius $\varrho$ in $\partial N$ and $[-\varrho,\varrho]$. We choose $t_0$ with $2\mu_0t_0<\varrho$ and $t_0<\varrho$.

Every point of $\HH^3\setminus N$ is $\exp_p(t\nn)$ with its nearest point $p$ and $t>0$. The image of $\partial N\times[-t_0,0)$ does not meet $\partial N$ by injectivity. Since the image of each component is connected and contains interior points of $N$, it is contained in the interior of $N$. The shape operator of the level set $\{d_N=t\}$ is $S_t=(\sinh t+\cosh t\,B)(\cosh t+\sinh t\,B)^{-1}$. For an eigenvalue $k$ of $B$ and $t\ge0$ the number $(\tanh t+k)/(1+k\tanh t)$ lies between $k$ and $1$. The Hessian of $d_N$ is $S_t$ on the level sets and zero in the normal direction, and the bounds of its derivatives follow from this formula.

(e) The set $\partial N\cap B(y,r)$ is contained in the boundary of the convex set $N\cap\overline{B(y,r)}$. The nearest point projection maps the sphere $\partial B(y,r)$ onto this boundary and does not increase distances. The sphere has the area $4\pi\sinh^2r$.

(f) The curvature of $\partial N$ is at most $b_1^2$. By the proof of~(c) the points of $\partial N$ at distance less than a constant from $p\in\partial N$ belong to the graph of a Lipschitz function over a convex plane disc, in the projective model with centre $p$. Consequently a simple geodesic loop at $p$ of small length $\ell$ bounds a disc in this graph whose area is at most $c\,\ell^2$. By the theorem of Gauss and Bonnet the area is at least $\pi/b_1^2$. So $\ell$ is bounded from below, and the claim follows as in the proof of Lemma~\ref{lem:inj}.
\end{proof}

\subsection{Conformal coordinates}
\begin{lemma}\label{lem:chart}
Let $S$ be a surface with a smooth metric $h$ with $|K_h|\le\kappa_0$, and let $i>0$. Let $x\in S$ be a point such that the exponential map at $x$ is defined and injective on the disc of radius $i$. For every $r'>0$ that is smaller than a constant that depends only on $\kappa_0$ and $i$ there is a conformal embedding $\psi$ of $\{|\zeta|<1\}$ into $S$ with $\psi(0)=x$, whose image is contained in the disc of radius $r'$ around $x$, and with $\psi^*h=e^{2u}|d\zeta|^2$, $|u|\le c(\kappa_0,r')$.
\end{lemma}
\begin{proof}
Let $E'$ be the geodesic disc of radius $r'$ around $x$, and let $r$ be the distance from $x$. We may assume $\kappa_0>0$. For small $r'$ the function $r^2$ is smooth on $E'$, and $\Delta_hr\ge0$ for $0<r\le r'$ by the comparison theorem for the Hessian. Therefore $\Delta_h r^2=2+2r\Delta_hr\ge2$. Let $a$ be the solution of $\Delta_ha=-K_h$ in $E'$ with $a=0$ on $\partial E'$. The functions $\frac{\kappa_0}2(r'^2-r^2)\pm a$ are zero on $\partial E'$, and their Laplacian is at most $-\kappa_0\mp K_h\le0$. By the maximum principle they are not negative, and $|a|\le\frac{\kappa_0}2r'^2$.

By~\eqref{eq:confcurv} the metric $e^{-2a}h$ is flat. Since $E'$ is simply connected, there is a local isometry from $(E',e^{-2a}h)$ to $\R^2$. The distance from $x$ to $\partial E'$ for the flat metric is at least $\rho_1:=e^{-\sup|a|}r'$. So the exponential map of the flat metric at $x$ is defined on the open disc of radius $\rho_1$, and it is injective there, because its composition with the local isometry is injective. We compose it with the multiplication by $\rho_1$ and obtain a conformal embedding $\psi$ of the unit disc with $\psi^*h=\rho_1^2e^{2a\circ\psi}|d\zeta|^2$.
\end{proof}

\begin{lemma}\label{lem:conf}
Let $r>0$, and let $h=e^{2u}|dw|^2$ be a smooth metric on the disc $\{|w|<r\}$ in $\C$ with $|u|\le c_0$ such that the $k$-th covariant derivatives of $K_h$ with respect to $h$ are bounded by $\kappa_k$, for all $k\ge0$. Then the partial derivatives of $u$ of each order $k\ge1$ are bounded on $\{|w|\le r/2\}$ by constants that depend only on $r,c_0,\kappa_0,\dots,\kappa_k$.
\end{lemma}
\begin{proof}
By~\eqref{eq:confcurv} $\Delta u=-K_he^{2u}$ with the Euclidean Laplace operator. The right side is bounded, so $u$ is bounded in $C^{1,a}$ on a smaller disc, for $0<a<1$. Suppose that $u$ is bounded in $C^{k,a}$ with $k\ge1$. Then the Christoffel symbols of $h$ are bounded in $C^{k-1,a}$, the partial derivatives of $K_h$ up to the order $k$ are bounded, and the right side is bounded in $C^{k-1,a}$. By the Schauder estimates $u$ is bounded in $C^{k+1,a}$ on a smaller disc.
\end{proof}

\subsection{Transfer between convex sets}
\begin{lemma}\label{lem:bilip}
Let $N$ satisfy~\eqref{eq:bg}. There are constants $a_0\in(0,1)$ and $C_0$, depending only on $b_1$, such that for all $x\in\partial N$ and $x_1,x_2\in\partial N$ with $d_{\partial N}(x,x_i)\le a_0$
\[
C_0^{-1}d_{\partial N}(x_1,x_2)\le\dist_{c_x}(\cG(x_1),\cG(x_2))\le C_0d_{\partial N}(x_1,x_2) ,
\]
where $d_{\partial N}$ is the distance on the component of $\partial N$. Moreover $\cG$ maps the disc of radius $a_0$ around $x$ in $\partial N$ onto a set that contains the $c_x$-disc of radius $a_0/C_0$ with centre $\cG(x)$.
\end{lemma}
\begin{proof}
Let $y\in\partial N$ with $d(x,y)\le1$. By Lemma~\ref{lem:normal} and~\eqref{eq:visual} $e^{-1}|\xi|\le c_x(d\cG(\xi))\le e(1+b_1)|\xi|$ for $\xi\in T_y\partial N$. The second inequality gives the upper bound. Let $\theta=\dist_{c_x}(\cG(x_1),\cG(x_2))$. For small $a_0$ the points $\cG(x_1),\cG(x_2)$ belong to $\Delta(x,\cG(x))\subset U$, and so does the shortest curve for $c_x$ that joins them. We lift it with $\cG^{-1}$, beginning at $x_1$. As long as the lift stays in $B(x,1)$, its length is at most $e\theta$. If $a_0$ is small, it stays there, and $d_{\partial N}(x_1,x_2)\le e\theta$. The last statement follows in the same way.
\end{proof}

\begin{lemma}\label{lem:transfer}
Let $N$ and $N'$ be convex sets with~\eqref{eq:bg}, with ideal boundaries $L$ and $L'$, and let $N$ be of hull type with the constant $R_1$. Let $J\colon\partial N\to\partial N'$ be a homeomorphism with
\[
\mu_1^{-1}d_{\partial N}(x_1,x_2)\le d_{\partial N'}(J(x_1),J(x_2))\le\mu_1d_{\partial N}(x_1,x_2)
\]
for all $x_1,x_2$ in the same component, and let $F$ be a $q$-quasiconformal homeomorphism of $\Sph$ with $F\cG=\cG'J$ on $\partial N$. There are $d>0$ and $R_1'$, which depend only on $q,\mu_1,R_1$ and the constants in~\eqref{eq:bg}, such that $F$ is $d$-normalized at $(x,J(x))$ for all $x\in\partial N$ and $N'$ is of hull type with the constant $R'_1$.
\end{lemma}
\begin{proof}
Let $x\in\partial N$ and $x'=J(x)$, and let $a\le a_0/\mu_1$ be a small constant. By Lemma~\ref{lem:bilip} there are $x_1,x_2\in\partial N$ such that $x,x_1,x_2$ have mutual distances between $a/C$ and $a$. By Lemma~\ref{lem:bilip} the points $\cG(x),\cG(x_1),\cG(x_2)$ have mutual $c_x$-distances at least $a/C'$. Their images under $F$ are the images of $x',J(x_1),J(x_2)$ under $\cG'$, and they have mutual $c_{x'}$-distances at least $a/C''$. This shows that $F$ is $d$-normalized at $(x,x')$. By Lemma~\ref{lem:tU}(d) $\diam_{c_x}(L)\ge c(R_1)$. By the uniform continuity of $F^{-1}$ the $c_{x'}$-diameter of $L'=F(L)$ is bounded from below, and by Lemma~\ref{lem:tU}(d) $d(x',\hull(L'))\le R_1'$. The function $d(\cdot,\hull(L'))$ is convex. A geodesic through an interior point $y$ of $N'$ meets $N'$ in a segment, a ray or a line, whose ends are points of $\partial N'$ or points $\xi\in L'$. The function tends to zero along a ray that ends in $\xi$, because $\hull(L')$ contains rays that end in $\xi$; here we use that $L'$ has two points. Consequently the function is at most $R_1'$ at $y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:char}]
Let $L_N=\partial_\infty N$ and $L=p(L_N)$. We may assume that $p$ preserves the orientation. Constants depend on the dilatation $q$ of $p$ and on the constants of the side that is assumed.

\emph{Let $h$ be tame.} By Lemmas~\ref{lem:inj} and~\ref{lem:bg} $N$ has bounded geometry. Let $y_0\in\partial N$, $z=\gamma(y_0)\in U$, and let $x$ be the point of Lemma~\ref{lem:tU}(c) for $z$. On the $c_x$-disc $D_1$ of radius $1$ with centre $z$ the metrics $h$ and $c_x$ are comparable. Let $a$ be small and $z_1,z_2\in D_1$ such that $z,z_1,z_2$ have mutual $c_x$-distances between $a/2$ and $a$. For small $a$ their mutual distances in $(U,h)$ are between $a/C$ and $Ca$, since a curve that leaves $D_1$ is longer. The points $\gamma^{-1}(z),\gamma^{-1}(z_i)$ have the same mutual distances in $\partial N$. By Lemma~\ref{lem:bilip} the images of $z,z_1,z_2$ under $p^{-1}=\cG\gamma^{-1}$ have mutual $c_{y_0}$-distances at least $a/C'$. Hence $p^{-1}$ is $d$-normalized at $(x,y_0)$. Since $\diam_{c_x}(L)\ge\eta_*$, the $c_{y_0}$-diameter of $L_N$ is bounded from below, and $d(y_0,\hull(L_N))$ is bounded by Lemma~\ref{lem:tU}(d). As in the proof of Lemma~\ref{lem:transfer} it follows that $N$ is of hull type.

\emph{Let $N$ have bounded geometry and be of hull type.} Then $K=\det B-1\ge-1+b_0^2$, and the derivatives of $K$ are bounded. Let $y_0\in\partial N$ and $z=\gamma(y_0)=p(\cG(y_0))$. By Lemma~\ref{lem:frames}(b) there is $x=W(y_0)$ such that $p$ is $1$-normalized at $(y_0,x)$. The $c_{y_0}$-diameter of $L_N$ is bounded from below by Lemma~\ref{lem:tU}(d), and the $c_{y_0}$-distance of $\cG(y_0)$ and $L_N$ is at least $\pi/2$. Therefore the $c_x$-diameter of $L$ is at least $c^{-1}$, and the $c_x$-disc of radius $c^{-1}$ around $z$ is contained in $U$. By Lemma~\ref{lem:tU}(a) and~\eqref{eq:hD}, applied to this disc, $c^{-1}c_x(z)\le t_U(z)\le c\,c_x(z)$.

By Lemma~\ref{lem:width}(f), the bounds of $K$ and Lemma~\ref{lem:chart} there is a conformal embedding $\psi$ of the unit disc $\{|\zeta|<1\}$ into $\partial N$ with $\psi(0)=y_0$ and $\psi^*g_{\partial N}=e^{2u}|d\zeta|^2$ with $|u|\le c$. We choose $\psi$ such that its image has diameter at most $a_0$. By Lemma~\ref{lem:bilip} the maps $A_{y_0}^{-1}\cG\psi$ are uniformly bi-Lipschitz onto their images. So the maps $A_x^{-1}\gamma\psi=(A_x^{-1}pA_{y_0})(A_{y_0}^{-1}\cG\psi)$ belong to a set of homeomorphisms onto their images that is compact for uniform convergence on compact subsets, and they are conformal. By the theorem of Hurwitz limits are injective and conformal; hence the derivative of $\gamma\psi$ at $0$, measured with $c_x$, is bounded from above and from below. Since $\gamma$ is an isometry from $\partial N$ to $(U,h)$, $c^{-1}c_x(z)\le h(z)\le c\,c_x(z)$, and $h$ is tame.
\end{proof}

\section{Reflection groups and invariant convex sets}\label{sec:refl}

In this section $L\subsetneq\Sph$ is closed with at least three points. We fix a point $o\in\HH^3$. Distances, discs $D(\xi,r)$ and areas on $\Sph$ are those of $c_o$. The antipode of $\xi$ is $-\xi$.

\subsection{Disc systems}\label{sec:discs}
Let $D_i=D(\xi_i,r_i)$, $i=1,\dots,m$, be closed discs with $m\ge3$ and $r_i<1/10$. Let $z_i\colon\Sph\setminus\{-\xi_i\}\to\C$ be the stereographic coordinate with $z_i(\xi_i)=0$ and $D_i=\{|z_i|\le1\}$, and let $(z_i,t_i)$ be the corresponding coordinates of $\HH^3$ in the upper half-space model. Let $H_i$ be the open half-space over $D_i$, $P_i$ its boundary plane, $x_i\in P_i$ the point with $z_i=0$, $t_i=1$, and let $j_i$ be the reflection in $P_i$. We put
\[
\ell_i=\tfrac12\log(|z_i|^2+t_i^2),\qquad\ell=\min_i\ell_i,\qquad E=\HH^3\setminus\bigcup_iH_i=\{\ell\ge0\} .
\]
The function $\ell_i$ is the coordinate of the orthogonal projection to the geodesic from $\xi_i$ to $-\xi_i$; hence $\ell_i$ and $\ell$ are $1$-Lipschitz. We have $P_i=\{\ell_i=0\}$, and $\{\ell_i<l\}$ is the half-space over $\{|z_i|<e^l\}$. Since $\tan$ is convex on $[0,\pi/2)$,
\begin{equation}\label{eq:discs}
\begin{aligned}
D(\xi_i,ar_i)&\subset\{|z_i|\le1.1\,a\}&&\text{if }a\ge1,\ ar_i\le\tfrac12,\\
\{|z_i|\le a\}&\subset D(\xi_i,ar_i)&&\text{if }a\ge1,\ ar_i<\pi .
\end{aligned}
\end{equation}

\begin{definition}\label{def:system}
Let $A_0\ge1$, $\Theta\colon[1,\infty)\to[1,\infty)$ and $A_1\ge A_0$. The family $(D_i)$ is a \emph{disc system} for $L$ with the constants $(A_0,\Theta)$ and the fineness $A_1$ if
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item\label{D1} the discs $D(\xi_i,8r_i)$ are pairwise disjoint;
\item\label{D2} $L\subset\bigcup_iD(\xi_i,A_0r_i)$, and each $D(\xi_i,A_0r_i)$ meets $L$;
\item\label{D3} if $1\le a\le A_1$ and $D(\xi_i,ar_i)\cap D_j\neq\emptyset$, then $r_i\le\Theta(a)r_j$;
\item\label{D4} $A_1r_i\le1/10$ for all $i$.
\end{enumerate}
\end{definition}

Let $\Gamma^*$ be the group generated by $j_1,\dots,j_m$, and let $\Gamma$ be its subgroup of index two that preserves the orientation. By~\ref{D1} the closed discs $D_i$ are disjoint. By Poincar\'e's theorem $\Gamma^*$ is discrete, it is the free product of the groups $\{1,j_i\}$, and $E$ is a fundamental domain. The images of the $P_i$ under $\Gamma^*$ are called \emph{walls}. The group $\Gamma$ is free of rank $m-1\ge2$ and convex co-compact. The compactification of $E$ is a closed ball, and $(\HH^3\cup\Omega)/\Gamma$ is obtained from two copies of this ball that are glued along the $m$ discs $\overline P_i$; it is therefore a handlebody of genus $m-1$. Let $\Lambda$ be the limit set and $\Omega=\Sph\setminus\Lambda$.

\begin{lemma}\label{lem:walls}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Two different walls have distance at least $\log8$.
\item $\Lambda\subset\bigcup_iD_i$, and $\Lambda\cap D_i$ is not empty and contained in $\{|z_i|\le1/8\}$ for each $i$.
\item There is a universal $C$ such that for a disc system for $L$ with the constants $(A_0,\Theta)$ and $\ell(y)\ge l\ge0$ the sets $L$ and $\Lambda$ have $c_y$-Hausdorff distance at most $CA_0e^{-l}$.
\item Let $l,R\ge0$. There are $C$ and $a$, which depend on $l,R,\Theta$, such that for a disc system with a fineness at least $a$ the following holds. If $y\in E$, $\ell(y)\le l$ and $d(y,\hull(\Lambda))\le R$, then $d(y,x_j)\le C$ for some $j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $i\neq j$. By~\ref{D1} and since $\{|z_i|<8\}\subset D(\xi_i,8r_i)$, the half-space $H_j$ does not meet $\{\ell_i<\log8\}$, and the distance of $P_i$ and $P_j$ is at least $\log8$. A curve that joins two different walls contains a curve that joins two different walls of the same chamber $\gamma E$, $\gamma\in\Gamma^*$.

(b) The first statement is clear. We have $D_k\subset\{|z_i|\ge8\}$ for $k\ne i$, and $j_i(z_i)=1/\bar z_i$. Since $\Lambda\cap D_i=j_i(\Lambda\setminus D_i)$ is contained in $\bigcup_{k\neq i}j_i(D_k)$, the claim follows.

(c) Let $y=(z,t)$ in the coordinates $(z_i,t_i)$, with $|z|^2+t^2\ge e^{2l}$. We may assume $e^l\ge8A_0$. For $|z'|\le2A_0$ we have $|z'-z|^2+t^2\ge\frac14(|z|^2+t^2)$, and $c_y=2t|dz'|/(|z'-z|^2+t^2)\le8e^{-l}|dz'|$. Hence the $c_y$-diameter of $D(\xi_i,A_0r_i)$ is at most $32A_0e^{-l}$. Both $L$ and $\Lambda$ are contained in the union of these discs, by~\ref{D2} and~(b), and they meet each of them.

(d) For $y\ne o$ let $\zeta(y)$ be the end of the ray from $o$ through $y$ and $\tau(y)=e^{-d_o(y)}$. The half-space over $D(\xi,r)$, $r<\pi/2$, has distance $-\log\tan(r/2)$ from $o$, and its image under $\zeta$ is $D(\xi,r)$. Therefore the following holds with universal constants for $r\le1/5$. (i) If $y$ is in the closure of this half-space, then $\dist(\zeta(y),\xi)\le r$ and $\tau(y)\le r$. (ii) If $y$ is not in it and $\delta=\dist(\zeta(y),\xi)<r$, then $y$ is not in the half-space over $D(\zeta(y),r-\delta)$, and $\tau(y)\ge(r-\delta)/2$. (iii) If $d(y,\hull(\Lambda))\le R$, there is $\lambda_0\in\Lambda$ with $\dist(\zeta(y),\lambda_0)\le C_R\tau(y)$; otherwise $\hull(\Lambda)$ does not meet the half-space over $D(\zeta(y),C_R\tau(y))$, whose complement has distance at least $\log(C_R/2)$ from $y$.

Let $y$ be as in the lemma, $\zeta=\zeta(y)$, $\tau=\tau(y)$, and let $i$ be an index with $\ell_i(y)\le l$. By (i) and~\eqref{eq:discs} $\dist(\zeta,\xi_i)\le e^lr_i$ and $\tau\le e^lr_i$. Let $\lambda_0$ be as in (iii) and $\lambda_0\in D_j$. Then $D_j$ meets $D(\xi_i,ar_i)$ with $a=(1+C_R)e^l$, and $r_i\le\Theta(a)r_j$ by~\ref{D3}. Thus $\tau\le Cr_j$ and $\dist(\zeta,\xi_j)\le Cr_j$. By (b) $\theta=\dist(\lambda_0,\xi_j)$ satisfies $\tan(\theta/2)\le\frac18\tan(r_j/2)\le\frac{1.1}{16}\,r_j$, because $|z_j|=\tan(\theta/2)/\tan(r_j/2)$ and $r_j<1/10$. Hence $\dist(\lambda_0,\xi_j)\le r_j/4$, and it follows that $\dist(\zeta,\xi_j)\le r_j/4+C_R\tau$. Since $y\notin H_j$, (ii) gives $2\tau\ge\frac34r_j-C_R\tau$, and therefore $\tau\ge C^{-1}r_j$. As $\zeta(x_j)=\xi_j$ and $\tau(x_j)=\tan(r_j/2)$, the distance $d(y,x_j)$ is bounded.
\end{proof}

\begin{lemma}\label{lem:hullcont}
For $R\ge0$ there is a function $\omega_R$ with $\omega_R(\theta)\to0$ for $\theta\to0$ such that $|d(y,\hull(K))-d(y,\hull(K'))|\le\omega_R(\theta)$ for all $y\in\HH^3$ and all closed sets $K,K'\subset\Sph$ with $d(y,\hull(K))\le R$ and $c_y$-Hausdorff distance at most $\theta$.
\end{lemma}
\begin{proof}
We may assume $y=o$. The closed sets $K$ with $d(o,\hull(K))\le R$ have diameter at least $c(R)>0$. The set of closed sets of diameter at least $c(R)/2$ is compact, and $K\mapsto d(o,\hull(K))$ is continuous on it.
\end{proof}

\subsection{A smooth function of the distance from the hull}
\begin{lemma}\label{lem:hullfct}
Let $r_0\in(0,1]$, $b_0>0$, $R\ge2$ and $b_*=\min(b_0,\tanh(r_0/4))$. There is a smooth function $k\ge0$ on $[0,\infty)$ with support in $[0,1/4)$, constant near $0$, that depends only on $r_0,b_0,R$ and has the following property. Let $\Lambda\subset\Sph$ be a closed set with at least two points, $d_\Lambda=d(\cdot,\hull(\Lambda))$ and
\[
F_\Lambda(x)=\int_{\HH^3}k(d(x,y))\bigl(e^{d_\Lambda(y)}-e^R\bigr)\,dv(y) .
\]
The function $F_\Lambda$ is smooth and invariant under all isometries of $\HH^3$ that preserve $\Lambda$, its derivatives of each order on $\{d_\Lambda\le R+2\}$ are bounded by constants that depend only on the order and on $r_0,b_0,R$, and
\begin{equation}\label{eq:FL}
\begin{aligned}
\Hess F_\Lambda&\ge\tfrac{b_*}2g,\quad\langle\nabla F_\Lambda,\nabla d_\Lambda\rangle\ge\tfrac12&&\text{on }\{r_0/2\le d_\Lambda\le R+1\},\\
F_\Lambda&<0\text{ on }\{d_\Lambda\le R-\tfrac12\},\quad F_\Lambda>0&&\text{on }\{d_\Lambda\ge R+\tfrac12\} .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
In this proof $c$ depends on $r_0,b_0,R$. The set $\hull(\Lambda)$ is closed, convex and not empty.

\emph{Step 1: the distance.} Outside $\hull(\Lambda)$ the function $d_\Lambda$ is of class $C^1$ with $|\nabla d_\Lambda|=1$. Let $p\notin\hull(\Lambda)$, and let $m$ be the nearest point of $\hull(\Lambda)$. The plane through $m$ orthogonal to $[m,p]$ bounds a closed half-space that contains $\hull(\Lambda)$. Hence $d_\Lambda$ is at least the distance from this half-space and at most $d(\cdot,m)$, with equality at $p$. The Hessians of these two functions at $p$ are $\tanh d_\Lambda(p)$ and $\coth d_\Lambda(p)$ on the orthogonal complement of the gradient. It follows that $\nabla d_\Lambda$ is locally Lipschitz outside $\hull(\Lambda)$, and at almost every point
\[
\tanh d_\Lambda\le\Hess d_\Lambda\le\coth d_\Lambda\ \text{ on }(\nabla d_\Lambda)^\perp,\qquad\Hess d_\Lambda(\nabla d_\Lambda,\cdot)=0 .
\]
Let $\phi=e^{d_\Lambda}-e^R$. On $\{d_\Lambda\ge r_0/4\}$ this function is of class $C^{1,1}$ with $\Hess\phi\ge b_*g$ almost everywhere.

\emph{Step 2: smoothing.} For $0<\kappa'<r_0/16$ let $k_{\kappa'}\ge0$ be a smooth function on $[0,\infty)$ with support in $[0,\kappa']$ that is constant near $0$ and satisfies $\int k_{\kappa'}(d(x,y))\,dv(y)=1$. Let $F(x)=\int k_{\kappa'}(d(x,y))\phi(y)\,dv(y)$. This function is smooth and has the stated invariance, and its derivatives on $\{d_\Lambda\le R+2\}$ are bounded by constants that depend on their order, on $\kappa'$ and on $R$. Since $d_\Lambda$ is $1$-Lipschitz and $\kappa'<1/2$, the second line of~\eqref{eq:FL} holds for $F$. We show that the first line holds if $\kappa'$ is small, depending on $r_0,b_0,R$.

Let $x(s)$ be a geodesic with unit speed and $r_0/2\le d_\Lambda(x(0))\le R+1$, and let $T_s$ be the transvections along it, so that $T_sx(0)=x(s)$. Since they preserve the volume,
\[
F(x(s))=\int k_{\kappa'}(d(x(0),y))\,\phi(T_sy)\,dv(y) .
\]
Let $d(y,x(0))\le\kappa'$. The curve $s\mapsto T_sy$ has constant speed between $1$ and $\cosh\kappa'$, and its acceleration has the norm at most $\sinh\kappa'\cosh\kappa'$. For small $|s|$ it is contained in $\{r_0/4\le d_\Lambda\le R+2\}$, where $|\nabla\phi|\le e^{R+2}$. For almost every $y$ the function $\phi$ has at $T_sy$, for almost every $s$, second derivatives with the bound above, by Fubini's theorem and since $T_s$ preserves sets of measure zero. Thus $s\mapsto\phi(T_sy)$ has a Lipschitz continuous derivative, whose derivative is almost everywhere at least $b_*-c\kappa'$. We integrate over $y$ and obtain $\frac{d^2}{ds^2}F(x(s))\ge b_*-c\kappa'$ at $s=0$. Since $\nabla\phi$ is Lipschitz on $\{r_0/4\le d_\Lambda\le R+2\}$ with a constant $c$, we have $|\nabla F-\nabla\phi|\le c\kappa'$ on $\{r_0/2\le d_\Lambda\le R+1\}$, and $\langle\nabla\phi,\nabla d_\Lambda\rangle=e^{d_\Lambda}\ge1$. So the first line of~\eqref{eq:FL} holds for small $\kappa'$. We fix such a $\kappa'$ and put $k=k_{\kappa'}$ and $F_\Lambda=F$.
\end{proof}

\subsection{Invariant convex sets}
\begin{proposition}\label{prop:approx}
Let $N$ be a convex set with $\partial_\infty N=L$, with~\eqref{eq:bg}, and of hull type with the constant $R_1$. There are constants $l_0$, $a_1$, $b_0',b_1',\beta_k'$ that depend only on $b_0,b_1,(\beta_k),R_1,A_0,\Theta$ such that for every disc system for $L$ with the constants $(A_0,\Theta)$ and a fineness at least $a_1$ there is a $\Gamma^*$-invariant convex set $N^\sharp$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\partial_\infty N^\sharp=\Lambda$, $N^\sharp/\Gamma$ is compact, \eqref{eq:bg} holds for $N^\sharp$ with the constants $b_0',b_1',\beta_k'$, and $N^\sharp$ is of hull type with the constant $R_1+3$.
\item $N^\sharp$ and $N$ have the same intersection with $\{\ell\ge l_0\}$.
\item For each $l\ge0$ there are $C(l)$ and $a(l)$, depending on the same quantities and on $l$, such that all points $y\in N^\sharp\cap E$ with $\ell(y)\le l$ are contained in $\bigcup_jB(x_j,C(l))$ if the fineness is at least $a(l)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Part (c) follows from (a) and Lemma~\ref{lem:walls}(d). In this proof $c$ depends on the quantities named in the proposition. Let $r_0,t_0,d_N$ be as in Lemma~\ref{lem:width}, with $d_N=-t_0$ where it is not defined. Let $R=R_1+2$, $d_L=d(\cdot,\hull(L))$ and $d_\Lambda=d(\cdot,\hull(\Lambda))$.

\emph{Step 1: closeness of the hulls.} By Lemma~\ref{lem:walls}(c), Lemma~\ref{lem:hullcont} and~\eqref{eq:visual} there is $l_1\ge2$ such that at all points $y$ with $\ell(y)\ge l_1-1$ the following holds. If $d_L(y)\le R_1$, then $d_\Lambda(y)\le R_1+1$; so
\begin{equation}\label{eq:incl}
N\cap\{\ell\ge l_1-1\}\subset\{d_\Lambda\le R-1\} .
\end{equation}
If $m\in\hull(\Lambda)$ and $d(m,y)\le R+3$, then $d_L(m)\le r_0/8$, and by Lemma~\ref{lem:width}(a)
\begin{equation}\label{eq:half}
B(m,r_0/2)\subset N .
\end{equation}

\emph{Step 2: the functions.} Let $F_N=e^{d_N}-1$. It is negative in the interior of $N$, zero on $\partial N$ and positive outside $N$, it is smooth near $\HH^3\setminus\operatorname{int}N$, its derivatives are bounded on $\{0\le d_N\le R+3\}$, and $\Hess F_N\ge\min(b_0,1)g$ on $\{d_N\ge0\}$, since $\Hess F_N=e^{d_N}(\Hess d_N+dd_N\otimes dd_N)$. Let $F_\Lambda$ be the function of Lemma~\ref{lem:hullfct} for the numbers $r_0,b_0,R$ and for the limit set $\Lambda$. Then $F_\Lambda$ is smooth and $\Gamma^*$-invariant, its derivatives on $\{d_\Lambda\le R+2\}$ are bounded, and~\eqref{eq:FL} holds with $b_*=\min(b_0,\tanh(r_0/4))$.

\emph{Step 3: the cut-off.} Let $\ell_s=\int k_1(d(\cdot,y))\ell(y)dv(y)$ with a fixed smooth kernel $k_1\ge0$ of radius $1$ and integral $1$. Then $|\ell_s-\ell|\le1$, and the derivatives of $\ell_s$ of each order $k\ge1$ are bounded by universal constants, because $\ell$ is $1$-Lipschitz and the kernel is fixed: near a point $x$ one can replace $\ell$ by $\ell-\ell(x)$, which is bounded by $2$ on $B(x,2)$. Let $\chi\colon\R\to[0,1]$ be smooth, $0$ on $(-\infty,0]$ and $1$ on $[1,\infty)$. For $w\ge1$ let $\lambda=\chi((\ell_s-l_1)/w)$. Then
\begin{equation}\label{eq:lambda}
|d\lambda|+|\Hess\lambda|\le c/w,\qquad\lambda=0\text{ on }\{\ell\le l_1-1\},\qquad\lambda=1\text{ on }\{\ell\ge l_1+w+1\} .
\end{equation}
The derivatives of $\lambda$ of each order are bounded as well.
Let $\Phi=\lambda F_N+(1-\lambda)F_\Lambda$ on $E$. Since $\Phi=F_\Lambda$ near $\partial E$, the function $\Phi$ extends to a $\Gamma^*$-invariant continuous function on $\HH^3$, which is equal to $F_\Lambda$ near the walls.

\emph{Step 4: zeros of $\Phi$.} We claim that for a sufficiently large $w$, depending on the same quantities as $c$, the function $\Phi$ is negative on $\{d_\Lambda<r_0/2\}$ and positive on $\{d_\Lambda>R+\frac12\}$, that it is smooth near each of its zeros $p$, and that at $p$
\begin{equation}\label{eq:Phizero}
\Hess\Phi\ge\tfrac{b_*}4g,\qquad\langle\nabla\Phi,\nabla d_\Lambda\rangle\ge c^{-1} .
\end{equation}
It is sufficient to consider points of $E$. Where $\lambda=0$ in a neighbourhood this is~\eqref{eq:FL}. Consider points in the closure of $\{\lambda>0\}\cap E$. There $\ell\ge l_1-1$, and~\eqref{eq:incl} and~\eqref{eq:half} apply. If $d_\Lambda<r_0/2$, the point is an interior point of $N$, so $F_N<0$, $F_\Lambda<0$ and $\Phi<0$. If $d_\Lambda>R+\frac12$, it is not in $N$, so $F_N>0$, $F_\Lambda>0$ and $\Phi>0$. In the interior of $N$ both functions are negative, by~\eqref{eq:incl} and~\eqref{eq:FL}. Consequently a zero $p$ of $\Phi$ in this closure satisfies $r_0/2\le d_\Lambda(p)\le R+\frac12$ and is not an interior point of $N$. Thus $d_N(p)\ge0$, and $F_N$ and $\Phi$ are smooth near $p$. Let $m$ be the point of $\hull(\Lambda)$ nearest to $p$. By~\eqref{eq:half} $m\in N$, and $d_N(p)\le R+1$. Therefore $F_N$, $F_\Lambda$ and their derivatives are bounded at $p$, and
\[
\begin{aligned}
\Hess\Phi&=\lambda\Hess F_N+(1-\lambda)\Hess F_\Lambda+d\lambda\otimes d(F_N-F_\Lambda)+d(F_N-F_\Lambda)\otimes d\lambda\\
&\quad+(F_N-F_\Lambda)\Hess\lambda\ge\bigl(\tfrac{b_*}2-\tfrac cw\bigr)g .
\end{aligned}
\]
Let $\nu=\nabla d_\Lambda(p)$ and $\nu_N=\nabla d_N(p)$. The plane $\Pi$ through $p$ orthogonal to $\nu_N$ supports the convex set $\{d_N\le d_N(p)\}$, which contains $B(m,r_0/2)$. The segment $[p,m]$ has the initial direction $-\nu$ and the length $d_\Lambda(p)\le R+1$. Hence $\sinh(r_0/2)\le\sinh d(m,\Pi)=\sinh(d_\Lambda(p))\langle\nu,\nu_N\rangle$, and $\langle\nu,\nu_N\rangle\ge c^{-1}$. With~\eqref{eq:FL} and~\eqref{eq:lambda} $\langle\nabla\Phi,\nu\rangle\ge c^{-1}-c/w$. We fix $w$ such that~\eqref{eq:Phizero} holds. Let $l_0=l_1+w+1$.

\emph{Step 5: the convex set.} Let $N^\sharp=\{\Phi\le0\}$. Every point outside $\hull(\Lambda)$ lies on exactly one ray that begins at the nearest point of $\hull(\Lambda)$ and has the direction $\nabla d_\Lambda$, and $d_\Lambda$ is the length parameter. On each ray $\Phi$ is negative for $d_\Lambda<r_0/2$, positive for $d_\Lambda>R+\frac12$, and its derivative is positive at every zero. This shows that $N^\sharp$ is the union of $\hull(\Lambda)$ and of initial segments of these rays. It is closed, connected, $\Gamma^*$-invariant, and $\{d_\Lambda\le r_0/4\}\subset N^\sharp\subset\{d_\Lambda\le R+\frac12\}$. Consequently $\partial_\infty N^\sharp=\Lambda$, and $N^\sharp/\Gamma$ is compact. The boundary $\{\Phi=0\}$ is smooth with the shape operator $\Hess\Phi|_{T\partial N^\sharp}/|\nabla\Phi|$. By~\eqref{eq:Phizero} and the bounds of the derivatives~\eqref{eq:bg} holds with constants $c$. By the local-to-global principle for convexity~\cite[Cor.~I.1.3.7 and Prop.~I.1.4.2]{CEG06} $N^\sharp$ is convex. On $\{\ell\ge l_0\}$ we have $\Phi=F_N$, and this proves (b).
\end{proof}

\begin{lemma}\label{lem:N0}
There is a convex set $N_0$ with $\partial_\infty N_0=L$ that satisfies~\eqref{eq:bg} and is of hull type, with universal constants.
\end{lemma}
\begin{proof}
Let $F_L$ be the function of Lemma~\ref{lem:hullfct} for the set $L$ in the place of $\Lambda$, with $R=2$, $r_0=\frac12$ and $b_0=1$. By~\eqref{eq:FL} and Step~5 the set $\{F_L\le0\}$ has these properties.
\end{proof}

\subsection{Disc systems and quasiconformal maps}\label{sec:modF}
Let $\rho\in(0,1/100)$ and let $\{\xi_1,\dots,\xi_m\}$ be a maximal subset of $L$ with mutual distances at least $4\rho$. For small $\rho$ we have $m\ge3$. For $\kappa\in(0,1/72]$ let
\begin{equation}\label{eq:Di}
D_i=D(\xi_i,r),\qquad\tan(r/2)=\kappa\tan(\rho/2) .
\end{equation}
The discs $D(\xi_i,\rho)$ are disjoint, $D(\xi_i,8r)\subset D(\xi_i,\rho)$, and the discs $D(\xi_i,4\rho)$ cover $L$. All radii are equal, and $\frac12\kappa\rho\le r\le\kappa\rho$. Thus $(D_i)$ is a disc system for $L$ with $A_0=8/\kappa$ and $\Theta=1$, and its fineness is $1/(10r)$, which tends to infinity for $\rho\to0$.

\begin{lemma}\label{lem:modF}
For $q\ge1$ there are $\kappa\in(0,1/72]$, $q_1$, $A_0'$, functions $\Theta'$ and $\widehat A$ on $[1,\infty)$ with the following property. Let $F$ be a $q$-quasiconformal homeomorphism of $\Sph$ and $L'=F(L)$. For each $a\ge A'_0$ there is $\rho_0=\rho_0(F,a)>0$ such that for all $\rho\le\rho_0$, with the discs~\eqref{eq:Di}, there is a $q_1$-quasiconformal homeomorphism $F_1$ of $\Sph$ with
\begin{enumerate}[label=\textup{(\alph*)}]
\item $F_1=F$ outside $\bigcup_iD(\xi_i,\rho)$;
\item $D'_i=F_1(D_i)$ is a round disc for each $i$, $D'_i=D(\xi'_i,r'_i)$, and $(D'_i)$ is a disc system for $L'$ with the constants $(A'_0,\Theta')$ and the fineness $a$;
\item $D(\xi'_i,a'r'_i)\subset F(D(\xi_i,\widehat A(a')\rho))$ for $1\le a'\le a$.
\end{enumerate}
\end{lemma}
\begin{proof}
In this proof $c$ depends only on $q$.

\emph{Step 1: the modification.} Let $\Delta=\{|z|<1\}$, and let $\phi$ be the M\"obius transformation from $\Delta$ to the interior of $D(\xi_i,\rho)$ with $\phi(0)=\xi_i$ that is a multiple of the inverse of $z_i$; then $\phi(\{|z|\le\kappa\})=D_i$. Let $\psi$ be a Riemann map from $\Delta$ onto the Jordan domain $G_i=F(\operatorname{int}D(\xi_i,\rho))$, and let $\tau$ be the homeomorphism $\psi^{-1}F\phi$ of the unit circle. It has a $q$-quasiconformal extension to $\Delta$. Let $e=E(\tau)$. By the conformal naturality of $E$ we may choose $\psi$ such that $e(0)=0$. The homeomorphisms $\tau$ with a $q$-quasiconformal extension and $E(\tau)(0)=0$ form a compact set by Lemma~\ref{lem:circle}. By~\ref{Q3} the maps $e$ belong to a compact set of diffeomorphisms of $\Delta$ for $C^\infty$ convergence on compact subsets. There is a M\"obius transformation $A$ of $\Sph$ such that $\chi=A\psi$ is holomorphic in $\Delta$ with values in $\C$, $\chi(0)=0$ and $\chi'(0)=1$, since $G_i\ne\Sph$. Since the set of these univalent functions is compact, $f_0=\chi\circ e$ belongs to a compact set of smooth embeddings on $\{|z|\le1/2\}$. Let $T=df_0(0)$. Then $|T|,|T^{-1}|\le c$ and
\[
|f_0(z)-Tz|\le c|z|^2,\qquad|df_0(z)-T|\le c|z|\qquad(|z|\le1/2).
\]
We change $f_0$ in two steps. Let $\beta\colon\R\to[0,1]$ be smooth with $\beta=0$ on $(-\infty,1/2]$ and $\beta=1$ on $[1,\infty)$. For $a_1<1/2$ let $f_1(z)=Tz+\beta(|z|/a_1)(f_0(z)-Tz)$ for $|z|\le a_1$ and $f_1=f_0$ for $|z|\ge a_1$. Then $|df_1-T|\le ca_1$ for $|z|\le a_1$. For a small $a_1$, depending on $q$, the map $f_1$ is a local diffeomorphism that is equal to $f_0$ near $|z|=a_1$ and outside, hence a diffeomorphism onto the image of $f_0$. It is linear for $|z|\le a_1/2$. Let $T=QY$ with a rotation $Q$ and a positive definite $Y$. The orientation is preserved. For a small $\eps_1>0$ there is a smooth function $\tau_1$ on $(0,\infty)$ with values in $[0,1]$ that is $0$ for $s\ge a_1/2$ and $1$ for $s\le a_2:=\frac14a_1e^{-2/\eps_1}$, with $|s\tau_1'(s)|\le\eps_1$. Let
\[
f_2(z)=Q\bigl((1-\tau_1(|z|))Y+\tau_1(|z|)\id\bigr)z\quad(|z|\le a_1/2),\qquad f_2=f_1\quad(|z|\ge a_1/2).
\]
The differential of the map in the bracket is $(1-\tau_1)Y+\tau_1\id+|z|\tau_1'(\id-Y)\bigl(\tfrac z{|z|}\bigr)\otimes\tfrac z{|z|}$. It is invertible if $\eps_1$ is small, depending on $q$. As before $f_2$ is a diffeomorphism onto the same image. It is $c$-quasiconformal, and $f_2(z)=Qz$ for $|z|\le a_2$. We choose $\kappa\le\min(a_2,1/72)$, depending only on $q$. Every smaller positive number can be taken as well; then $A'_0,\Theta',\widehat A$ depend also on $\kappa$. Let $F_1=A^{-1}f_2\phi^{-1}$ on $D(\xi_i,\rho)$ for each $i$, and $F_1=F$ elsewhere. On $\partial D(\xi_i,\rho)$ both definitions agree, because $A^{-1}\chi e=\psi\tau=F\phi$ there. Since circles are removable, $F_1$ is a $q_1$-quasiconformal homeomorphism with $q_1=q_1(q)$, and $D'_i=A^{-1}(\{|w|\le\kappa\})$ is a round disc.

\emph{Step 2: \ref{D1}.} The maximum of the diameters of $F(D(\xi_i,\rho))$ tends to zero for $\rho\to0$. Hence the radii $r'_i$ tend to zero, and for small $\rho$ we have $-\xi'_i\notin G_i$. By the theorem of Koebe $\{|w|<1/4\}\subset\chi(\Delta)$; therefore the round disc $K_i=A^{-1}(\{|w|<1/4\})$ is contained in $G_i$, and the planes over $\partial K_i$ and $\partial D'_i$ have the distance $\log\frac1{4\kappa}$. In the coordinate $z'_i$ that belongs to $D'_i$ the disc $K_i$ is a disc in $\C$ that contains $\{|z'_i|\le1\}$. Let $a_3$ be the distance of $0$ from $\partial K_i$. Then $K_i$ is contained in a half-plane whose boundary has the distance $a_3$ from $0$. The distance of the plane over the boundary of this half-plane from the plane over the unit circle is $\operatorname{arcosh}a_3$. It follows that $a_3\ge\cosh\log\frac1{4\kappa}\ge\frac1{8\kappa}\ge9$. By~\eqref{eq:discs} $D(\xi'_i,8r'_i)\subset K_i\subset G_i$, and the sets $G_i$ are disjoint.

\emph{Step 3: compactness.} Let $f=f_{(i)}$ be the map $F_1$ in the coordinates $z_i$ and $z'_i$. It is a $q_1$-quasiconformal homeomorphism of $\C\cup\{\infty\}$ that maps the unit disc onto itself. The maps $F$ and $F_1$ agree outside the discs $D(\xi_k,\rho)$ and map each of these discs onto the same set. Thus the distance of $F_1(-\xi_i)$ and $F(-\xi_i)$ is at most $\max_k\diam F(D(\xi_k,\rho))$, and the distance of $F_1^{-1}(-\xi'_i)$ and $F^{-1}(-\xi'_i)$ is at most $2\rho$. Both bounds tend to zero for $\rho\to0$. Moreover $\xi'_i$ and $F(\xi_i)$ belong to $G_i$, whose diameter tends to zero, and $F^{-1}(\xi'_i)$ belongs to $D(\xi_i,\rho)$. Consequently $F_1(-\xi_i)$ and $F_1^{-1}(-\xi'_i)$ have distances from $\xi'_i$ and from $\xi_i$ that are bounded from below for small $\rho$, by a constant that depends on $F$. Since $r_i$ and $r'_i$ tend to zero, the points $f(\infty)$ and $f^{-1}(\infty)$ tend to $\infty$ for $\rho\to0$, uniformly in $i$. By Lemma~\ref{lem:frames}(a), applied with the closed unit disc as $M$ and with $\infty$ as the point, the maps $f$ belong for small $\rho$ to a compact set $\cK$ that depends only on $q$. We conclude that for every $a'\ge1$ there is $a''=a''(q,a')$ such that for $\rho\le\rho_0(F,a')$
\begin{equation}\label{eq:ff}
f(\{|z|\le a'\})\subset\{|z'|\le a''\},\qquad f^{-1}(\{|z'|\le a'\})\subset\{|z|\le a''\} .
\end{equation}
In fact, otherwise there is a sequence in $\cK$ that converges to a homeomorphism $f_\infty$ with $f_\infty(\infty)=\infty$ and $f_\infty(z)=\infty$ for some finite $z$, or the same for the inverse.

\emph{Step 4: the other properties.} The set $L'$ is covered by the sets $F(D(\xi_i,4\rho))$. Such a set is contained in $F_1(D(\xi_i,6\rho))$, because $F$ and $F_1$ agree outside the discs $D(\xi_k,\rho)$ and map each of these discs onto the same set. Since $6\rho\le12r/\kappa$,~\eqref{eq:ff} and~\eqref{eq:discs} show that $F(D(\xi_i,4\rho))\subset D(\xi'_i,A'_0r'_i)$ with a constant $A'_0=A'_0(q)$. This disc contains the point $F(\xi_i)$ of $L'$. This is~\ref{D2}. In the same way $D(\xi'_i,a'r'_i)\subset F_1(D(\xi_i,a''r))\subset F(D(\xi_i,(a''+2)\rho))$, which is~(c). Suppose that $D(\xi'_i,a'r'_i)$ meets $D'_j$. Then $D_j$ meets $\{|z_i|\le a''\}$ by~\eqref{eq:ff}. The disc $D_j$ has the radius $r$ of $D_i$, so in the coordinate $z_i$ it contains a disc of radius $1/2$ and is contained in $\{|z_i|\le a''+3\}$. Its image under $f\in\cK$ is $D'_j$ in the coordinate $z'_i$, and its diameter is bounded from below. So $r'_i\le\Theta'(a')r'_j$, which is~\ref{D3}. For small $\rho$ also~\ref{D4} holds with $A_1=a$.
\end{proof}

Let $F$ and $F_1$ be as in the lemma, and let $\Gamma'^*$ be the group generated by the reflections $j'_i$ that belong to the discs $D'_i$, with limit set $\Lambda'$, the subgroup $\Gamma'$ and the fundamental domain $E'$. Let $\gamma\mapsto\gamma'$ be the isomorphism $\Gamma^*\to\Gamma'^*$ with $j_i\mapsto j_i'$.

\begin{lemma}\label{lem:Fhat}
There is a $q_1$-quasiconformal homeomorphism $\widehat F$ of $\Sph$ with $\widehat F=F_1$ on $\Sph\setminus\bigcup_iD_i$, $\widehat F\gamma=\gamma'\widehat F$ for $\gamma\in\Gamma^*$, and $\widehat F(\Lambda)=\Lambda'$. It is the boundary map of a $\Gamma^*$-equivariant homeomorphism $\HH^3\cup\Sph\to\HH^3\cup\Sph$ that preserves the orientation and maps $E$ to $E'$.
\end{lemma}
\begin{proof}
Let $E_\infty=\Sph\setminus\bigcup_i\operatorname{int}D_i$. For $n\ge0$ let $F^{(n)}=\gamma'F_1\gamma^{-1}$ on $\gamma(E_\infty)$ for all words $\gamma$ in the $j_i$ of length at most $n$, and on the discs $\gamma(D_i)$ with reduced words $\gamma j_i$ of length $n+1$. On the circles the definitions agree, because $j_i$ is the identity on $\partial D_i$ and $F_1$ maps $\partial D_i$ to $\partial D'_i$, where $j'_i$ is the identity. Thus $F^{(n)}$ is a homeomorphism, and it is $q_1$-quasiconformal, since finitely many circles are removable. The maps $F^{(n)}$ and $F^{(n+1)}$ differ only in the discs $\gamma(D_i)$ with reduced words $\gamma j_i$ of length $n+1$, and the diameters of these discs and of their images tend to zero uniformly for $n\to\infty$. Therefore $F^{(n)}$ converges uniformly to a map $\widehat F$. All $F^{(n)}$ agree on $E_\infty$, and by~\ref{Q2} $\widehat F$ is a $q_1$-quasiconformal homeomorphism. It is equivariant, and it maps $\Lambda$ to $\Lambda'$.

The closure of $E$ in the closed ball is a closed ball whose boundary sphere consists of $E_\infty$ and of the closed discs $\overline P_i$. We extend $F_1|_{\partial D_i}$ to a homeomorphism $\overline P_i\to\overline{P'_i}$, and the homeomorphism of the boundary spheres that we obtain to a homeomorphism from $\overline E$ to $\overline{E'}$, by coning. By reflections this gives an equivariant homeomorphism from $\HH^3\cup\Omega$ to $\HH^3\cup\Omega'$. The diameters of the sets $\gamma(\overline E)$ and of their images tend to zero as the length of $\gamma$ tends to infinity. So together with $\widehat F$ on $\Lambda$ it is a homeomorphism of the closed ball.
\end{proof}

\section{Comparison of two convex sets with the same data}\label{sec:compare}

\subsection{Setting}\label{sec:setting}
In Sections~\ref{sec:compare} to~\ref{sec:energy} we prove Theorem~\ref{thm:main}(b). Let $(N,\gamma)$ and $(N',\gamma')$ be quasiconformal realizations of the same data, as in the theorem. Let
\[
I=\gamma'^{-1}\circ\gamma\colon\partial N\to\partial N',\qquad F=\hG'\circ\gamma'^{-1}\circ\gamma\circ\hG^{-1}\colon\Sph\to\Sph .
\]
Then $I$ is an isometry, $F$ is quasiconformal, and $F\cG=\cG'I$ on $\partial N$. After a reflection of $N'$ we may assume that $F$ preserves the orientation. In these sections $L$ and $L'$ denote the ideal boundaries of $N$ and $N'$. Thus $F(L)=L'$, and $L$ and $L'$ have zero area, because quasiconformal maps preserve sets of zero area. By Theorem~\ref{thm:char} $N$ and $N'$ have bounded geometry and are of hull type; the maps $\gamma\circ\cG^{-1}$ and $\gamma'\circ\cG'^{-1}$ are the restrictions of quasiconformal homeomorphisms, and $\gamma$ and $\gamma'$ are conformal, or anticonformal, because $h$ is conformal and they are isometries. If $\gamma$ is anticonformal, we apply Theorem~\ref{thm:char} to $r\circ\gamma$ and the tame metric $r_*h$ on $r(U)$, where $r$ is a reflection of $\Sph$, and similarly for $\gamma'$. The maps $\gamma,\gamma',I,F$ themselves are not changed.

We fix a point $x_0\in\partial N$. By Lemma~\ref{lem:width}(b) there are $r_1>0$ and a point $o\in B(x_0,1)$ such that $B(o,2r_1)$ is contained in the convex hull of $\partial N\cap B(x_0,1)$. We take this point $o$ as the base point in Section~\ref{sec:refl}. Uniform constants depend on $N$, $N'$ and $F$, but not on the scale $\rho$, the time $t$ and the points considered. The scale $\rho$ is always supposed to be small, that is, smaller than a number that depends on $N,N',F$ and the constants that have been chosen.

Let $q$ be the dilatation of $F$, and let $\kappa,q_1,F_1$ and the discs $D_i,D'_i$ be as in Section~\ref{sec:modF}, for a large fineness. By Proposition~\ref{prop:approx} we obtain convex sets $N^\sharp$ and $N'^\sharp$ that are invariant under $\Gamma^*$ and $\Gamma'^*$, with uniform constants in~\eqref{eq:bg} and uniform hull type. The functions $\ell$ and $\ell'$ belong to the discs $D_i$ and $D'_i$. We denote the constants $l_0$ for both sets by the same letter. The normal maps are $\cG^\sharp$ and $\cG'^\sharp$. Let
\[
J=(\cG'^\sharp)^{-1}\circ\widehat F\circ\cG^\sharp\colon\partial N^\sharp\to\partial N'^\sharp,\qquad S=\partial N^\sharp/\Gamma,\quad S'=\partial N'^\sharp/\Gamma' .
\]
The map $J$ satisfies $J\gamma=\gamma'J$ for $\gamma\in\Gamma^*$. The set $N^\sharp/\Gamma$ is a handlebody of genus $m-1\ge2$, because the exterior normal rays identify the complement of its interior in $(\HH^3\cup\Omega)/\Gamma$ with $S\times[0,1]$. Hence $S$ and $S'$ are closed connected surfaces of genus $m-1$.

\begin{lemma}\label{lem:J}
There are uniform constants $d>0$, $l_2\ge l_0+2$, $i_1>0$ and a uniform function $\omega$ with $\omega(\theta)\to0$ for $\theta\to0$ such that the following holds for small $\rho$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\widehat F$ is $d$-normalized at $(x,J(x))$ for all $x\in\partial N^\sharp$. If $x_1,x_2\in\partial N^\sharp$ have distance $\theta\le1$ in $\partial N^\sharp$, the distance of $J(x_1)$ and $J(x_2)$ in $\partial N'^\sharp$ is at most $\omega(\theta)$. The same is true for $J^{-1}$. The map $J$ is quasiconformal with a uniform dilatation.
\item If $x\in\partial N^\sharp$ and $\ell(x)\ge l_2$, then $x\in\partial N$ and $J(x)=I(x)$. Moreover $J$ is a smooth isometry on $\{x\in\partial N^\sharp:\ell(x)>l_2\}$ and on its images under $\Gamma^*$.
\item The injectivity radii of $S$ and $S'$ are at least $i_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $x\in\partial N^\sharp$, $x'=J(x)$, $M=\Lambda$ and $z=\cG^\sharp(x)$. By Lemma~\ref{lem:tU}(d) the $c_x$-diameter of $\Lambda$ and the $c_{x'}$-diameter of $\Lambda'=\widehat F(\Lambda)$ are bounded from below, since $N^\sharp$ and $N'^\sharp$ are of hull type. By Lemma~\ref{lem:normal} the $c_x$-distance of $z$ and $\Lambda$ and the $c_{x'}$-distance of $\widehat F(z)=\cG'^\sharp(x')$ and $\Lambda'$ are at least $\pi/2$. Therefore Lemma~\ref{lem:frames}(a) gives the first statement. The second one follows with Lemma~\ref{lem:bilip}. The dilatation of the normal maps is at most $1+b_1$.

(b) Let $x\in\partial N^\sharp$ with $\ell(x)\ge l_2$, where $l_2\geq l_0+2$ is still to be chosen. By Proposition~\ref{prop:approx}(b) the sets $N$ and $N^\sharp$ agree in $B(x,1)$, $x\in\partial N$, and $\cG^\sharp(x)=\cG(x)$. As in the proof of Lemma~\ref{lem:walls}(c), for each fixed $a$ the $c_x$-diameters of the discs $D(\xi_i,a\rho)$ are at most $C_ae^{-l_2}$. The $c_x$-distance of $\cG(x)$ and $\xi_i\in L$ is at least $\pi/2$. Hence for large $l_2$ the point $\cG(x)$ is outside the discs $D(\xi_i,\rho)$, and $\widehat F(\cG(x))=F_1(\cG(x))=F(\cG(x))=\cG'(I(x))$. Let $x'=I(x)$. By Lemma~\ref{lem:transfer} $F$ is $d$-normalized at $(x,x')$ with a uniform $d$. By Lemma~\ref{lem:modF}(c) $D(\xi'_i,e^{l_0+1}r'_i)$ is contained in $F(D(\xi_i,a\rho))$ with a uniform $a$, and therefore its $c_{x'}$-diameter is as small as we want if $l_2$ is large. If $\ell'_i(x')<l_0+1$ for some $i$, then $x'$ is in the half-space over $\{|z'_i|<e^{l_0+1}\}\subset D(\xi'_i,e^{l_0+1}r'_i)$, and the $c_{x'}$-diameter of this disc is at least $\pi/2$. It follows that $\ell'(x')\ge l_0+1$ for large $l_2$. Then $N'$ and $N'^\sharp$ agree near $x'$, $\cG'^\sharp(x')=\cG'(x')=\widehat F(\cG^\sharp(x))$, and $J(x)=x'=I(x)$. The last statement follows, since $I$ is a smooth isometry and $J$ is equivariant.

(c) By Lemma~\ref{lem:width}(f) the injectivity radius of $\partial N^\sharp$ is bounded from below. Let $\gamma\in\Gamma\setminus\{1\}$ and $x\in\partial N^\sharp$. The word length of $\gamma$ is even, and so at least $2$. Let $\gamma_1E$ be a chamber that contains $x$. Then $\gamma x\in\gamma\gamma_1E$, and $\gamma_1^{-1}\gamma\gamma_1$ is again an element of $\Gamma\setminus\{1\}$. So the chambers of $x$ and $\gamma x$ are separated by at least two walls, and $d(x,\gamma x)\ge\log8$ by Lemma~\ref{lem:walls}(a).
\end{proof}

Let
\begin{equation}\label{eq:Y0}
Y_0=\Gamma^*\bigl(\partial N^\sharp\cap E\cap\{\ell\le l_2\}\bigr)\subset\partial N^\sharp .
\end{equation}
By Lemma~\ref{lem:J}(b) $J$ is a smooth isometry on the open set $\partial N^\sharp\setminus Y_0$. By Proposition~\ref{prop:approx}(c)
\begin{equation}\label{eq:pieces}
Y_0\subset\bigcup_{\gamma\in\Gamma^*}\bigcup_iB(\gamma x_i,c) .
\end{equation}

\subsection{Smoothing with uniform bounds}\label{sec:smoothing}
A closed surface $S$ has \emph{geometry bounded by $(c_k)$ and $i_1$} if $|\nabla^kK|\le c_k$ for all $k\ge0$ and the injectivity radius is at least $i_1$. In geodesic coordinates on discs of a fixed radius the metric and its derivatives of each order are then bounded, and the metric is comparable to the Euclidean one. By bounds for the derivatives of a map between two such surfaces we mean bounds in these coordinates.

\begin{lemma}\label{lem:smoothing}
Let $S$ and $S'$ be closed oriented surfaces with geometry bounded by $(c_k)$ and $i_1$, let $J\colon S\to S'$ be a $q$-quasiconformal homeomorphism such that $J$ and $J^{-1}$ have the modulus of continuity $\omega$ at distances at most $1$, and let $Y_0\subset S$ be a closed set such that $J$ is a smooth isometry on $S\setminus Y_0$. For every $\theta>0$ there are constants $B_l$, $l\ge1$, that depend only on $(c_k),i_1,q,\omega,\theta$, and a diffeomorphism $\Psi\colon S\to S'$ with
\[
d(\Psi(x),J(x))\le\theta\ (x\in S),\qquad\Psi(x)=J(x)\ \text{ if }\dist(x,Y_0)\ge1 ,
\]
such that the derivatives of order $l$ of $\Psi$ and $\Psi^{-1}$ are bounded by $B_l$.
\end{lemma}
\begin{proof}
In this proof constants depend on the quantities named in the lemma. We may assume that $\theta$ is small.

\emph{Step 1: a covering.} Let $a\le\min(i_1,1)/100$ be so small that $\omega(20a)\le i_1/100$. Let $(y_j)$ be a maximal set of points of $\{\dist(\cdot,Y_0)\le1\}$ with mutual distances at least $a$. By comparison of areas the number of points $y_{j'}$ with $d(y_j,y_{j'})\le20a$ is bounded by a constant $n_0$. It follows that the points can be coloured with $n_0$ colours $1,\dots,n_0$ such that different points of the same colour have distance larger than $20a$. For $k=0,\dots,n_0$ let
\[
T_k=\Bigl\{\dist(\cdot,Y_0)\ge\tfrac12+\tfrac k{2n_0}\Bigr\}\cup\bigcup_{\mathrm{colour}(j)\le k}\overline B\bigl(y_j,(2-\tfrac k{n_0})a\bigr) ,
\]
with closed discs $\overline B$ in $S$. Then $T_{n_0}=S$. Let $\mu=a/(100n_0)$. We denote by $T^\nu$ the open $\nu$-neighbourhood of $T$. The definition of $T_k$ gives
\begin{equation}\label{eq:shrink}
T_{k+1}^{10\mu}\subset T_k\cup\bigcup_{\mathrm{colour}(j)=k+1}B(y_j,\tfrac52a) .
\end{equation}
We construct homeomorphisms $J=\Psi_0,\Psi_1,\dots,\Psi_{n_0}=\Psi$ from $S$ to $S'$ with the following properties, where the constants depend also on $k$: $\Psi_k$ is $q_k$-quasiconformal; $d(\Psi_k,J)\le k\theta/n_0$; $\Psi_k$ is smooth on $T_k^{4\mu}$, and its derivatives and those of the inverse map are bounded there; $\Psi_k=J$ on $\{\dist(\cdot,Y_0)\ge1\}$. For $k=0$ this holds, because $J$ is an isometry on $T_0^{4\mu}$. If $\theta$ is small, the maps $\Psi_k$ and $\Psi_k^{-1}$ have uniform moduli of continuity at small distances, since quasiconformal maps in coordinate discs that are close to $J$ and $J^{-1}$ form a compact set.

\emph{Step 2: the local problem.} Let $\Psi_k$ be given, and let $y=y_j$ have the colour $k+1$. In geodesic coordinates $x$ at $y$ and at $\Psi_k(y)$ the map $\Psi_k$ is an embedding $\varphi$ of $\{|x|<6a\}$ into $\R^2$ with $\varphi(0)=0$. In these coordinates the metrics are close to the Euclidean one if $a$ is small, and we change $a$ such that distances differ at most by the factor $1.1$. Let $T$ be the set $T_k\cap\{|x|\le5.5a\}$ in coordinates. The pairs $(\varphi,T)$ belong to a set $\mathcal C$ of pairs with the following properties: $T$ is a closed subset of $\{|x|\le5.5a\}$, $\varphi$ is a quasiconformal embedding with $\varphi(0)=0$ and with a fixed bound of the dilatation, $\varphi$ and $\varphi^{-1}$ have a fixed modulus of continuity, and on $T^{3\mu}\cap\{|x|<6a\}$ the map $\varphi$ is a smooth embedding, where the derivatives of each order of $\varphi$ and of the inverse map have fixed bounds. The set $\mathcal C$ is sequentially compact in the following sense. Every sequence $(\varphi_n,T_n)$ in $\mathcal C$ has a subsequence for which $T_n\to T$ in the Hausdorff sense, $\varphi_n\to\varphi$ uniformly on $\{|x|\le5.8a\}$, $(\varphi,T)\in\mathcal C$, and $\varphi_n\to\varphi$ smoothly on compact subsets of $T^{3\mu}\cap\{|x|<6a\}$. In fact, the maps $\varphi_n$ are equicontinuous, so a subsequence converges uniformly on $\{|x|<6a\}$. The limit is injective by the modulus of continuity of the inverse maps, and it is quasiconformal with the same bound of the dilatation. A compact subset of $T^{3\mu}\cap\{|x|<6a\}$ is contained in $T_n^{3\mu}$ for large $n$. There the derivatives of $\varphi_n$ of each order are bounded; therefore the convergence is smooth on this set, and the bounds for $\varphi_n$ and for the inverse maps hold also for the limit.

The set $T$ may be empty. We say that $T_n\to\emptyset$ if $T_n$ is empty for large $n$, and we define the Hausdorff distance of the empty set and a non-empty set to be $1$. Then $\mathcal C$ is compact for the topology that is defined by the pseudometric $\sup_{|x|\le5.8a}|\varphi-\varphi'|$ plus the Hausdorff distance of $T$ and $T'$.

\emph{Step 3: smooth Beltrami coefficients.} Let $(\varphi_0,T_0)\in\mathcal C$, let $\mu_{\varphi_0}$ be the Beltrami coefficient of $\varphi_0$, and let $\alpha\colon\R^2\to[0,1]$ be a smooth function that is $1$ on $T_0^{\mu}$ and has its support in $T_0^{2\mu}$. If $T_0$ is empty, we take $\alpha=0$. For $0<\eps<a$ let $m_\eps$ be a mollification of $\mu_{\varphi_0}$ at the scale $\eps$, defined on $\{|x|<4a\}$. Then $\sup|m_\eps|\le\sup|\mu_{\varphi_0}|$, and $m_\eps\to\mu_{\varphi_0}$ almost everywhere for $\eps\to0$. For $(\varphi,T)\in\mathcal C$ such that the Hausdorff distance of $T$ and $T_0$ is less than $\mu/4$ let
\[
m_\varphi=\alpha\mu_\varphi+(1-\alpha)m_\eps\ \text{ on }\{|x|<4a\},\qquad m_\varphi=\mu_\varphi\ \text{ on }\{4a\le|x|<6a\} .
\]
Since $\operatorname{supp}\alpha\subset T^{2.5\mu}$, the function $m_\varphi$ is smooth on $\{|x|<4a\}$, with bounds of the derivatives that depend on $(\varphi_0,T_0,\eps)$. Let $\theta_\varphi$ be the quasiconformal homeomorphism of $\C$ with $\theta_\varphi(z)-z\to0$ for $z\to\infty$ such that $\theta_\varphi\circ\varphi$ has the Beltrami coefficient $m_\varphi$ on $\{|x|<4a\}$ and such that $\theta_\varphi$ is conformal outside $\varphi(\{|x|<4a\})$. It exists and is unique by~\ref{Q1}. Let $Q_0=\{|x|\le4a\}\setminus T_0^\mu$. At points of $\{|x|<4a\}\setminus Q_0$ we have $m_\varphi=\mu_\varphi$. Consequently $\theta_\varphi$ is conformal outside $\varphi(Q_0)$; here we use that the set $\varphi(\{|x|=4a\})$ is removable, as a quasiconformal image of a circle.

We claim that for each $\nu>0$ there are for $(\varphi_0,T_0)$ a number $\eps$ and a neighbourhood $\mathcal V$ of $(\varphi_0,T_0)$ in $\mathcal C$ such that $\sup|\theta_\varphi-\id|\le\nu$ for all $(\varphi,T)\in\mathcal V$. For $\varphi=\varphi_0$ and $\eps\to0$ we have $m_{\varphi_0}\to\mu_{\varphi_0}$ almost everywhere. Thus the coefficient of $\theta_{\varphi_0}$ tends to zero almost everywhere, and $\theta_{\varphi_0}\to\id$ uniformly. We choose $\eps$ with $\sup|\theta_{\varphi_0}-\id|<\nu/2$. Now let $\eps$ be fixed and $(\varphi_n,T_n)\to(\varphi_0,T_0)$. Then $\mu_{\varphi_n}\to\mu_{\varphi_0}$ uniformly on $\operatorname{supp}\alpha\cap\{|x|\le4a\}$, and $m_{\varphi_n}\to m_{\varphi_0}$ uniformly on $\{|x|<4a\}$. The homeomorphisms $\theta_{\varphi_n}$ have uniformly bounded dilatation and are conformal outside a fixed disc. Therefore for a subsequence they converge uniformly to a quasiconformal homeomorphism $\theta_\infty$ with $\theta_\infty(z)-z\to0$ for $z\to\infty$, which is conformal outside $\varphi_0(\{|x|\le4a\})$. By~\ref{Q1} $\theta_\infty\varphi_0=\lim\theta_{\varphi_n}\varphi_n$ has the coefficient $m_{\varphi_0}$ on $\{|x|<4a\}$. Hence $\theta_\infty=\theta_{\varphi_0}$, and the claim follows. By the compactness of $\mathcal C$ finitely many triples $(\varphi_0,T_0,\eps)$ are sufficient for all $(\varphi,T)\in\mathcal C$. We use for each $(\varphi,T)$ one of them.

\emph{Step 4: interpolation in the target.} The set $\varphi(Q_0)$ has at least a distance $\delta>0$ from $\varphi(T_0^{\mu/2}\cap\{|x|\leq 5.8a\})$ and from $\C\setminus\varphi(\{|x|<5a\})$, where $\delta$ is a constant: for the points of these two sets in $\varphi(\{|x|\le5.8a\})$ by the modulus of continuity of $\varphi^{-1}$, and for points outside $\varphi(\{|x|\le5.8a\})$ because the segment from such a point to a point of $\varphi(Q_0)$ meets $\varphi(\{|x|=5.8a\})$. Let $\beta\colon\C\to[0,1]$ be a smooth function that is $1$ on the $\delta/3$-neighbourhood of $\varphi(Q_0)$ and $0$ outside the $2\delta/3$-neighbourhood, with derivatives bounded by constants, and let
\[
\widehat\theta(z)=z+\beta(z)(\theta_\varphi(z)-z) .
\]
Outside the $\delta/3$-neighbourhood of $\varphi(Q_0)$ the function $\theta_\varphi-\id$ is holomorphic, and by Cauchy's estimates its derivatives of order $l$ at points at distance at least $\delta/3$ from $\varphi(Q_0)$ are bounded by $C_l\nu$. Thus for a small constant $\nu$ the map $\widehat\theta$ is there a local diffeomorphism that is $C^1$-close to the identity. In the $\delta/3$-neighbourhood of $\varphi(Q_0)$ it is $\theta_\varphi$; therefore $\widehat\theta$ is a local homeomorphism of $\C$ that is the identity outside a compact set. It is a covering, hence a homeomorphism, and it is quasiconformal with a bound of the dilatation. It is the identity on $\varphi(T_0^{\mu/2}\cap\{|x|\le5.8a\})$ and outside $\varphi(\{|x|<5a\})$.

Let $\Psi_{k+1}=\widehat\theta\circ\Psi_k$ in these coordinates on the discs $\{|x|<5a\}$ around all points $y_j$ of colour $k+1$, and $\Psi_{k+1}=\Psi_k$ elsewhere. The discs are disjoint. This is a homeomorphism, and $d(\Psi_{k+1},\Psi_k)\le2\nu\le\theta/n_0$ if $\nu$ is small.

\emph{Step 5: estimates for the Beltrami equation.} Let $\Upsilon=\theta_\varphi\circ\varphi$ and $m=m_\varphi$ on $\{|x|<4a\}$. We show that on $\{|x|\le3a\}$ the derivatives of $\Upsilon$ of each order are bounded by constants and that the Jacobian of $\Upsilon$ is bounded from below by a positive constant.

On $\operatorname{supp}\alpha$ the derivatives of $\varphi$ and of the inverse map are bounded; hence $|\varphi_z|$ is bounded from below there, and the derivatives of $\mu_\varphi$ are bounded. The derivatives of $m_\eps$ are bounded, because $\eps$ is one of finitely many numbers. Consequently the derivatives of $m$ of each order are bounded on $\{|x|<4a\}$, and $|m|\le m_0$ with a constant $m_0<1$. Let $m=m_1+im_2$, and let $u$ be the real or the imaginary part of $\Upsilon$. The equation $\Upsilon_{\bar z}=m\Upsilon_z$ implies that $u$ is a weak solution in $W^{1,2}_{\mathrm{loc}}$ of
\[
\operatorname{div}(\mathcal A\nabla u)=0,\qquad\mathcal A=\frac1{1-|m|^2}\begin{pmatrix}|1-m|^2&-2m_2\\-2m_2&|1+m|^2\end{pmatrix}.
\]
The matrix $\mathcal A$ has the eigenvalues $\frac{1-|m|}{1+|m|}$ and $\frac{1+|m|}{1-|m|}$. Therefore the equation is uniformly elliptic, and the derivatives of its coefficients are bounded. The function $u$ is bounded, since $|\theta_\varphi-\id|\le\nu$. The inequality of Caccioppoli bounds the norm of $u$ in $W^{1,2}(\{|x|<3.8a\})$. By the interior regularity theory~\cite[Thms.~8.8 and~8.10]{GT01} the norms of $u$ in $W^{k,2}(\{|x|<3.5a\})$ are bounded for all $k$, and by the theorem of Sobolev all derivatives of $u$ are bounded on $\{|x|\le3.5a\}$.

Suppose that there is no positive lower bound for the Jacobian on $\{|x|\le3a\}$. Then there are pairs $(\varphi_n,T_n)\in\mathcal C$ that use the same triple $(\varphi_0,T_0,\eps)$, and points $x_n$ with $|x_n|\le3a$, for which the Jacobian of $\Upsilon_n=\theta_{\varphi_n}\varphi_n$ at $x_n$ tends to zero. For a subsequence $x_n\to x$, and by the bounds of the derivatives $\Upsilon_n\to\Upsilon$ and $m_{\varphi_n}\to m$ smoothly on $\{|x|\le3.5a\}$. Thus $\Upsilon_{\bar z}=m\Upsilon_z$, and the Jacobian of $\Upsilon$ vanishes at $x$. By the compactness of $\mathcal C$ and the argument in Step~3 we may assume that $\varphi_n$ converges to an injective map and $\theta_{\varphi_n}$ to a homeomorphism. This shows that $\Upsilon$ is injective. By the theorem on isothermal coordinates there is a smooth diffeomorphism $b$ from a neighbourhood of $x$ onto an open subset of $\C$ with the Beltrami coefficient $m$. Then $\Upsilon\circ b^{-1}$ is holomorphic and injective, so its derivative has no zeros. Hence the Jacobian of $\Upsilon$ at $x$ is not zero, a contradiction.

\emph{Step 6: smoothness.} Consider a point with $|x|\le3a$. If $\varphi(x)$ is in the $\delta/3$-neighbourhood of $\varphi(Q_0)$, then $\widehat\theta\varphi=\theta_\varphi\varphi$ near $x$. By Step~5 this map is smooth with bounds near $x$, and so is its inverse. If $\varphi(x)$ is not in this neighbourhood, then $x\in T_0^\mu\subset T^{1.5\mu}$, and $\varphi$ and $\widehat\theta$ are smooth with bounds near $x$ and $\varphi(x)$. So $\Psi_{k+1}$ is smooth with bounds on $\{|x|\le3a\}$. On $T^{\mu/4}\subset T_0^{\mu/2}$ we have $\Psi_{k+1}=\Psi_k$. By~\eqref{eq:shrink} the $4\mu$-neighbourhood of $T_{k+1}$ is contained in the union of $T_k$ and the discs $\{|x|\le3a\}$ around the points of colour $k+1$; it follows that $\Psi_{k+1}$ is smooth with bounds there. On $\{\dist(\cdot,Y_0)\ge1\}\subset T_k$ nothing has changed. For $k+1=n_0$ we obtain $\Psi$.
\end{proof}

\subsection{The path of metrics}\label{sec:path}
We apply Lemma~\ref{lem:smoothing} to $J\colon S\to S'$ and to the image of $Y_0$ in $S$, with $\theta=i_1/4$. By Lemma~\ref{lem:J} the constants are uniform; thus $\Psi$ is homotopic to $J$ along shortest geodesics, and hence isotopic to $J$. Let $g_0$ be the metric of $S$ and $g_3=\Psi^*g_{S'}$. These metrics and their curvatures are bounded with all derivatives in terms of each other, with uniform constants, and $g_3=g_0$ outside $Y_1=\{\dist(\cdot,Y_0)\le1\}$, because $\Psi=J$ is an isometry there. The curvatures of $g_0$ and $g_3$ are at least $-1+\eps'$ with a uniform $\eps'\in(0,1)$.

\begin{proposition}\label{prop:path}
There is a path $h_t$, $t\in[0,3]$, of metrics on $S$, smooth in all variables, with $h_0=g_0$ and $h_3=g_3$ such that with uniform constants
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K_{h_t}\ge-1+\frac{\eps'}2$, $|\nabla^kK_{h_t}|\le c_k$, $c^{-1}h_0\le h_t\le c\,h_0$, and the injectivity radius of $h_t$ is at least $i_2>0$;
\item the strain $s_t$ satisfies $|s_t|_{C^2}\le c_s$ and vanishes outside $Y=\{\dist(\cdot,Y_0)\le c_Y\}$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $\rho_*\ge1$ there is a smooth function $\eta\colon S\to[0,1]$ that is $1$ on $Y_1$ and $0$ at distance at least $\rho_*+1$ from $Y_1$, such that its derivatives of each order $k\ge1$ are bounded by $C_k/\rho_*$; one smooths a function of the distance from $Y_1$ at a fixed scale. For $\lambda\in[0,1]$ let $g^\lambda=(1-\lambda)g_0+\lambda g_3$. These metrics are comparable to $g_0$, their derivatives are bounded, and $|K_{g^\lambda}|\le C_1$ with a uniform $C_1\ge1$. Let $S_0=\frac12\log(2C_1)$, and let $\vartheta\colon\R\to[0,1]$ be smooth, non-decreasing, $0$ on $(-\infty,\frac14]$ and $1$ on $[\frac34,\infty)$. Let
\[
h_t=e^{2S_0(\vartheta(t)-\vartheta(t-2))\eta}\,g^{\vartheta(t-1)} .
\]
We estimate the curvature. Let $\tau=S_0(\vartheta(t)-\vartheta(t-2))\in[0,S_0]$. Then
\[
K_{h_t}=e^{-2\tau\eta}\bigl(K_{g^\lambda}-\tau\Delta_{g^\lambda}\eta\bigr),\qquad\lambda=\vartheta(t-1) .
\]
We have $|\tau\Delta_{g^\lambda}\eta|\le C/\rho_*$, and we fix $\rho_*$ such that this is at most $\eps'/2$. At points where $g^\lambda=g_0$, and for $\lambda\in\{0,1\}$ at all points, the bracket is at least $-1+\eps'/2$, and so is $K_{h_t}$, because $0<e^{-2\tau\eta}\le1$. The remaining points are in $Y_1$, with $t\in[1,2]$ and $\tau=S_0$. There $\eta=1$ is the maximum of $\eta$, so $\Delta_{g^\lambda}\eta\le0$, and $K_{h_t}\ge-e^{-2S_0}C_1=-\frac12$. The bounds of the derivatives and the comparison with $h_0$ are clear. Let $\beta$ be a simple geodesic loop for $h_t$ of small length. Its length for $h_0$ is small, and so it bounds a disc in $S$ whose area for $h_0$, and hence for $h_t$, is at most $c\len(\beta)^2$. By the theorem of Gauss and Bonnet this area is bounded from below. Therefore the length is bounded from below, and (a) follows.

(b) The strain is $2\partial_t\tau\,\eta\id+\vartheta'(t-1)e^{2\tau\eta}h_t^{-1}(g_3-g_0)$, and $c_Y=\rho_*+2$.
\end{proof}

\subsection{Realization}\label{sec:realize}
Let $\Mb=N^\sharp/\Gamma$. This is a compact handlebody of genus at least two whose interior carries a convex co-compact hyperbolic metric, and $\partial\Mb=S$. By~\ref{P} there is a path of marked domains $(E_t,X_t)$, smooth in all variables, that induces the metrics $h_t$. We describe it on coverings. The covering of $S$ with the group $\Gamma$ is $\partial N^\sharp$. The holonomy of $E_t$ is a representation $\chi_t\colon\Gamma\to\Isom^+(\HH^3)$, faithful with a convex co-compact image, and $X_t$ lifts to an embedding $X_t\colon\partial N^\sharp\to\HH^3$ with
\begin{equation}\label{eq:equiv}
X_t\circ\gamma=\chi_t(\gamma)\circ X_t\quad(\gamma\in\Gamma),\qquad X_t^*g=h_t .
\end{equation}
Its image is the boundary of a $\chi_t(\Gamma)$-invariant convex set $N_t$ with $N_t/\chi_t(\Gamma)$ compact. The pair $(\chi_t,X_t)$ is determined by $h_t$ up to composition with an element of $\Isom^+(\HH^3)$. For given $\chi_t$ the lift $X_t$ is unique, because two lifts differ by an element of $\chi_t(\Gamma)$ that commutes with $\chi_t(\Gamma)$, and this group is not elementary.

One can choose the pairs smoothly near each $t_0\in[0,3]$. In fact, that the path $(E_t,X_t)$ is smooth in all variables means the following, see~\cite[Sec.~2.2]{TomZ}. For $t$ near $t_0$ the manifolds $E_t$ are given by representations $\chi_t$ for which all $\chi_t(\gamma)$ are smooth in $t$. There are smooth maps $\mathcal D_t$ to $\HH^3$ on a $\chi_{t_0}(\Gamma)$-invariant neighbourhood of $N_{t_0}$, smooth in $(t,p)$, with $\mathcal D_{t_0}=\id$ and
\begin{equation}\label{eq:Dequiv}
\mathcal D_t\,\chi_{t_0}(\gamma)=\chi_t(\gamma)\,\mathcal D_t\qquad(\gamma\in\Gamma) .
\end{equation}
The embeddings $X_t$ are smooth in $(t,x)$ as maps to the fixed manifold $\HH^3/\chi_{t_0}(\Gamma)$ with the metric induced by $\mathcal D_t$. The lifts are the compositions of $\mathcal D_t$ with the lifts to $\HH^3$ of these embeddings, and are therefore smooth in $(t,x)$.

Such maps can be constructed as follows. Let $\omega\ge0$ be a smooth function with compact support in $\HH^3$ whose translates by $\chi_{t_0}(\Gamma)$ add up to $1$ on an invariant neighbourhood of $N_{t_0}$ with compact quotient. In the hyperboloid model let $\mathcal D_t(p)$ be the point on the ray generated by the timelike vector
\begin{equation}\label{eq:Dchi}
\sum_{\gamma\in\Gamma}\omega(\chi_{t_0}(\gamma)^{-1}p)\,\chi_t(\gamma)\chi_{t_0}(\gamma)^{-1}p .
\end{equation}
Then $\mathcal D_{t_0}=\id$, and~\eqref{eq:Dequiv} holds. If $\chi_t(\gamma)$ is smooth in $t$ for all $\gamma$, then $\mathcal D_t(p)$ is smooth in $(t,p)$.

On an overlap of two intervals two choices differ by isometries that depend on $t$, and after composition of one of them with a constant isometry they agree at a given time. Hence there is a path $(\widehat\chi_t,\widehat X_t)$ on $[0,3]$ that is continuous and piecewise smooth in $t$, with respect to smooth convergence on compact sets.

\begin{lemma}\label{lem:ends}
We can choose $\widehat X_0$ as the inclusion of $\partial N^\sharp$. There is an isometry $A\in\Isom^+(\HH^3)$ with $\widehat X_3=A\circ\widetilde\Psi$, where $\widetilde\Psi\colon\partial N^\sharp\to\partial N'^\sharp$ is the lift of $\Psi$ that has distance at most $i_1/4$ from $J$.
\end{lemma}
\begin{proof}
The inclusion defines a marked domain that induces $h_0$. By the injectivity in~\ref{P} we can take it for $t=0$. By Lemma~\ref{lem:Fhat} $\widehat F$ is the boundary map of an equivariant homeomorphism of $\HH^3\cup\Sph$. It induces an orientation-preserving homeomorphism from $(\HH^3\cup\Omega)/\Gamma$ to $(\HH^3\cup\Omega')/\Gamma'$, which on the boundary is $\widehat F$. The exterior normal rays identify $S$ with $\Omega/\Gamma$ by $\cG^\sharp$ and $S'$ with $\Omega'/\Gamma'$ by $\cG'^\sharp$. Under these identifications the boundary map is $J$; hence the manifold $\HH^3/\Gamma'$ with this homeomorphism as marking and with the map $J$, or the isotopic map $\Psi$, is a marked domain for $\Mb$, up to the smoothness of the map. Note that this is a statement up to isotopy and not only up to homotopy in $\Mb$. The domain with the map $\Psi$ induces $h_3$. By the injectivity in~\ref{P} there is an orientation-preserving isometry that maps it to $(E_3,X_3)$. We lift it to $\HH^3$, and the claim follows, since two lifts of $\Psi$ differ by an element of $\Gamma'$.
\end{proof}

\section{Geometry along the path}\label{sec:geompath}

We keep the setting of Section~\ref{sec:compare}. For $t\in[0,3]$ let $X_t$ be a lift as in~\eqref{eq:equiv}, let $N_t$ be the convex set with the boundary $X_t(\partial N^\sharp)$, $\Lambda_t=\partial_\infty N_t$ the limit set of $\chi_t(\Gamma)$, and $\cG_t$ the normal map of $N_t$.

\subsection{Uniform geometry}
\begin{proposition}\label{prop:unif}
For all small $\rho$ and all $t\in[0,3]$ the following holds with uniform constants.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $N_t$ satisfies~\eqref{eq:bg} and Lemma~\ref{lem:width}.
\item There is a $q_*$-quasiconformal homeomorphism $w_t$ of $\Sph$ with $w_t\circ\cG^\sharp=\cG_t\circ X_t$ on $\partial N^\sharp$, $w_t(\Lambda)=\Lambda_t$ and $w_t\gamma=\chi_t(\gamma)w_t$ for $\gamma\in\Gamma$.
\item $N_t$ is of hull type, and $w_t$ is $d$-normalized at $(x,X_t(x))$ for all $x\in\partial N^\sharp$, with a uniform $d>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) follows from Proposition~\ref{prop:path}(a), Lemma~\ref{lem:bg} and Lemma~\ref{lem:width}, since the injectivity radius of a covering is not smaller.

(b) We define a map $\Phi$ outside the interior of $N^\sharp$ by $\Phi(\exp_x(s\nn))=\exp_{X_t(x)}(s\nn_t)$, $x\in\partial N^\sharp$, $s\ge0$. It is a $\Gamma$-equivariant homeomorphism onto the complement of the interior of $N_t$. On the level sets of $s$ the metrics are $|(\cosh s+\sinh s\,B)\xi|$ and the corresponding ones for $N_t$. Thus $\Phi$ is bi-Lipschitz for the path metrics. Since $\HH^3$ is contractible and $\Gamma$ acts freely on $N^\sharp$ with compact quotient, $\Phi$ has a continuous equivariant extension $\HH^3\to\HH^3$. It is Lipschitz at large scale. In the same way we extend the inverse of $\Phi$ outside $N_t$ to an equivariant map $\Phi'$. Then $\Phi'\Phi$ is equivariant and equal to the identity outside $N^\sharp$, so it has bounded distance from the identity, and the same holds for $\Phi\Phi'$. Hence $\Phi$ is a quasi-isometry of $\HH^3$, with constants that may depend on $\rho$ and $t$. Therefore it extends to a quasiconformal homeomorphism $w_t$ of $\Sph$, see~\cite[Thms.~11.108 and~22.36]{DK18}. It is equivariant and maps limit set to limit set. Since $\Phi$ maps the normal ray at $x$ to the normal ray at $X_t(x)$, $w_t\cG^\sharp=\cG_tX_t$. On $\Omega$ the dilatation of $w_t=\cG_tX_t(\cG^\sharp)^{-1}$ is bounded by a uniform constant $q_*$, by Lemma~\ref{lem:normal}, (a) and $c^{-1}h_0\le h_t\le ch_0$. The orientation is preserved, as the markings preserve it. The limit set $\Lambda$ of the convex co-compact group $\Gamma$ has zero area by a theorem of Ahlfors~\cite{Ahl66}; it follows also from Lemma~\ref{lem:gen}(b) below. Consequently $w_t$ is $q_*$-quasiconformal.

(c) The map $X_t\colon(\partial N^\sharp,h_0)\to\partial N_t$ is bi-Lipschitz with a uniform constant, and the set $N^\sharp$ is of hull type by Proposition~\ref{prop:approx}(a). Hence Lemma~\ref{lem:transfer} applies.
\end{proof}

\subsection{Walls and generations}
Let $\rho$ be small. Since $\ell_i(o)=-\log\tan(r/2)$ is large, $o$ is in the interior of $E$. For a wall $Q=\gamma P_i$ let $x_Q=\gamma x_i$. This does not depend on the choice of $\gamma$, because $j_i(x_i)=x_i$. We call $x_Q$ the \emph{centre} of $Q$. Let $D_Q$ be the closed round disc bounded by $\partial_\infty Q$ that belongs to the side of $Q$ that does not contain $o$. The \emph{generation} $n(Q)\ge0$ is the number of walls that separate $o$ from $Q$. Thus the walls of generation $n$ are the planes $\gamma P_i$ for reduced words $\gamma j_i$ of length $n+1$, and $D_Q=\gamma(D_i)$. Let $\cX$ be the set of all centres. Two centres have distance at least $\log8$ by Lemma~\ref{lem:walls}(a), so
\begin{equation}\label{eq:packing}
\#(\cX\cap B(y,R))\le C(R)\qquad(y\in\HH^3) .
\end{equation}
Let $L_\rho$ be the $\rho$-neighbourhood of $L$ in $\Sph$, and $\mathcal D_n$ the union of the discs $D_Q$ with $n(Q)=n$.

\begin{lemma}\label{lem:gen}
We can choose $\kappa$ in Lemma~\ref{lem:modF}, depending only on $q$, such that for all small $\rho$ the following holds with uniform constants.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The discs $D_Q$ of generation $n$ are disjoint, and $D_Q$ is the closed $c_{x_Q}$-disc of radius $\pi/2$ around a point.
\item $\area(\mathcal D_n)\le2^{-n}\area(L_\rho)$.
\item $d_o(x_Q)\le(2n(Q)+1)\bigl(\log\frac1\rho+C\bigr)$.
\item For $R\ge0$ and each wall $Q$ the number of centres whose distance from the segment $[o,x_Q]$ is at most $R$ is at most $C(R)(n(Q)+1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is clear, since $x_Q\in Q$.

(b) Let $\lambda=\tan(r/2)$. In the coordinate $z_j$ the area element of $c_o$ is $4\lambda^2(1+\lambda^2|z_j|^2)^{-2}dA$, and $|z_j|=\lambda^{-1}\tan(\theta/2)$, where $\theta$ is the distance from $\xi_j$. Hence for $k\ne j$ the Euclidean area of $j_j(D_k)$ in this coordinate is
\[
\int_{D_k}|z_j|^{-4}\,dA=\int_{D_k}\frac{\lambda^2}{4\sin^4(\theta/2)}\,d\sigma\le C\lambda^2\int_{D_k}\theta^{-4}d\sigma\le C\kappa^2\lambda^2\int_{D(\xi_k,\rho)}\theta^{-4}d\sigma ,
\]
where $d\sigma$ is the area element of $c_o$; the last step holds because $\theta\ge3\rho$ on $D(\xi_k,\rho)$ and $r\le\kappa\rho$. The discs $D(\xi_k,\rho)$, $k\ne j$, are disjoint and contained in $\{\theta\ge3\rho\}$. Therefore the sum over $k\ne j$ is at most $C\kappa^2\lambda^2\rho^{-2}\le C\kappa^4$. In $D_j$, which has the Euclidean area $\pi$ in the coordinate $z_j$, the areas for $c_o$ are proportional to the Euclidean areas up to a factor close to $1$. Let $D_Q=\gamma(D_j)$ with a reduced word $\gamma j_j$, $\gamma\ne1$. The map $\gamma$ is a M\"obius or anti-M\"obius map on $\{|z_j|<1/\kappa\}=\operatorname{int}D(\xi_j,\rho)$, which is disjoint from the other discs $D_k$, and its image is contained in one of the discs $D_k$. Thus in a Euclidean coordinate near this disc its pole has a distance at least $1/\kappa$ from $z_j=0$, and $|\gamma'|$ varies on $D_j$ by at most a factor $(1+\kappa)^2/(1-\kappa)^2$. Hence $\gamma$ changes ratios of areas in $D_j$ by at most a universal factor. The part of $\mathcal D_{n+1}$ in $D_Q$ is $\gamma(\bigcup_{k\ne j}j_j(D_k))$. It follows that $\area(\mathcal D_{n+1})\le C\kappa^4\area(\mathcal D_n)$ with a universal constant $C$, and we choose $\kappa$ such that $C\kappa^4\le\frac12$. Finally $\mathcal D_0=\bigcup D_i\subset\bigcup D(\xi_i,\rho)\subset L_\rho$.

(c) We have $d_o(x_i)=-\log\tan(r/2)\le\log\frac1\rho+C$, and $d(o,j_i(o))=2d_o(x_i)$. For $\gamma=j_{i_1}\cdots j_{i_n}$ we get $d(o,\gamma x_i)\le\sum_kd(o,j_{i_k}(o))+d(o,x_i)$.

(d) In this proof $C$ depends on $R$. We use the functions $\zeta$ and $\tau$ from the proof of Lemma~\ref{lem:walls}(d); thus $\zeta(x_j)=\xi_j$ and $\tau(x_j)=\tan(r/2)$ for all $j$. If $d(x_j,v)\le R$, then $C^{-1}r\le\tau(v)\le Cr$ and $\dist(\zeta(v),\xi_j)\le Cr$. If $\dist(\xi_j,\xi_k)\le Cr$, then $d(x_j,x_k)\le C$.

\emph{Claim 1.} If $d(x_j,P_a)\le R$, then $d(x_j,x_a)\le C$. Let $v\in P_a$ with $d(x_j,v)\le R$. Then $\zeta(v)\in D_a$, so $\dist(\xi_j,\xi_a)\le Cr$.

\emph{Claim 2.} Let $[u,v]\subset E$ be a segment with $u\in P_a$ and $v\in P_b$, or with $u=o$ and $v\in P_b$. If $d(x_j,[u,v])\le R$, then $d(x_j,x_a)\le C$ or $d(x_j,x_b)\le C$; for $u=o$ the second alternative holds. Since geodesic triangles are thin, a point of $[u,v]$ at distance at most $R$ from $x_j$ has a bounded distance from a point $y'$ of $[o,u]$ or $[o,v]$, say of $[o,v]$. Then $\zeta(y')=\zeta(v)\in D_b$, and $d(x_j,y')\le R+C$ implies $\dist(\xi_j,\xi_b)\le Cr$.

Let $c=[o,x_Q]$ and $n=n(Q)$. This segment crosses the walls $Q_1,\dots,Q_n$ that separate $o$ from $Q$, and it ends in $Q_{n+1}=Q$. Consequently its intersection with a chamber $\gamma E$ that it meets is a segment that joins two of the walls $Q_k$, or $o$ and $Q_1$. We show that every centre at distance at most $R$ from $c$ has distance at most $C$ from one of the centres $x_{Q_1},\dots,x_{Q_{n+1}}$. Together with~\eqref{eq:packing} this proves (d). Let $p=x_{Q'}$ be a centre with $d(p,c)\le R$. If $Q'$ is a wall of a chamber $\gamma E$ that is met by $c$, we apply $\gamma^{-1}$ and Claim 2. Otherwise let $q\in c$ with $d(p,q)\le R$, and let $E_1$ be the chamber on the side of $Q'$ on which $c$ lies and with the wall $Q'$. Since $c$ does not meet $E_1$, there is a wall $Q''\ne Q'$ of $E_1$ that separates $E_1$ from $c$. The segment $[p,q]$ meets $Q''$, so $d(p,Q'')\le R$, and $d(p,x_{Q''})\le C$ by Claim~1, applied in $E_1$. We continue with $Q''$ in the place of $Q'$. The number of walls that separate $Q'$ from $q$ is at most $R/\log8+1$, and in each step the corresponding number decreases. So after a bounded number of steps we find a centre $p'$ with $d(p,p')\le C$ and $d(p',c)\le C$ whose wall belongs to a chamber that is met by $c$.
\end{proof}

By~\eqref{eq:pieces} and Proposition~\ref{prop:path} the support of the strain, lifted to $\partial N^\sharp$, is contained in the $\Gamma$-invariant set $Y=\{x\in\partial N^\sharp:\dist(x,Y_0)\le c_Y\}$, and with a uniform constant
\begin{equation}\label{eq:Ypieces}
Y\subset\bigcup_{Q}B(x_Q,C) .
\end{equation}

\subsection{Centred domains}\label{sec:centred}
Let $V_0=\partial N\cap B(x_0,1)$. For small $\rho$ this is also $\partial N^\sharp\cap B(x_0,1)$. We fix a uniform $\delta_1\in(0,1)$ such that for every map $X\colon V_0\to\HH^3$ with $\sup d(X(x),x)\le\delta_1$ the convex hull of $X(V_0)$ contains $B(o,\frac32r_1)$. We say that $X_t$ is \emph{centred} if
\begin{equation}\label{eq:centred}
\sup_{x\in V_0}d(X_t(x),x)\le\delta_1 .
\end{equation}
Then $B(o,\frac32r_1)\subset N_t$. Let $W_t\colon\HH^3\to\HH^3$ be a map that belongs to $w_t$ as in Lemma~\ref{lem:frames}(b).

\begin{lemma}\label{lem:centred}
If $X_t$ is centred, the following holds with uniform constants.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $w_t$ is $d$-normalized at $(o,o)$ with a uniform $d$, $d(W_t(o),o)\le C$, and $d(W_t(x),X_t(x))\le C$ for $x\in\partial N^\sharp$.
\item $C^{-1}d_o(x)-C\le d_o(X_t(x))\le C\,d_o(x)+C$ for $x\in\partial N^\sharp$.
\item $X_t(Y)\subset\bigcup_QB(W_t(x_Q),C)$, and $w_t(D_Q)$ contains a $c_{W_t(x_Q)}$-disc of radius $C^{-1}$.
\item For $R\ge0$ and each wall $Q$ the number of centres $p\in\cX$ for which $W_t(p)$ has distance at most $R$ from $[o,W_t(x_Q)]$ is at most $C(R)(n(Q)+1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Proposition~\ref{prop:unif}(c) $w_t$ is $d$-normalized at $(x_0,X_t(x_0))$, and both points have distance at most $2$ from $o$. The rest follows from Lemma~\ref{lem:frames}(b) and Proposition~\ref{prop:unif}(c). (b) follows from (a) and Lemma~\ref{lem:frames}(c). (c) follows from~\eqref{eq:Ypieces}, (a), Lemma~\ref{lem:frames}(c), and from Lemma~\ref{lem:gen}(a), since $w_t$ is $1$-normalized at $(x_Q,W_t(x_Q))$. (d) Since the image of $[o,x_Q]$ under $W_t$ is a quasi-geodesic, each point of $[o,W_t(x_Q)]$ has bounded distance from $W_t(u)$ for some $u\in[o,x_Q]$. If $W_t(p)$ has distance at most $R$ from $[o,W_t(x_Q)]$, then $p$ has distance at most $C(R)$ from $[o,x_Q]$, and Lemma~\ref{lem:gen}(d) applies.
\end{proof}

\subsection{The weight}
\begin{proposition}\label{prop:weight}
There are uniform constants $\sigma\in[\frac12,1)$ and $C$ such that for all small $\rho$ and all $t$ for which $X_t$ is centred there is a smooth function $\varphi>0$ on $\HH^3$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|d\varphi|\le\varphi\leq 1$ and $\varphi^2-|d\varphi|^2\ge\cosh(d_o+1)^{-4}$ on $\HH^3$.
\item $|d\varphi|\le\sigma\varphi$ on the $4$-neighbourhood of $X_t(Y)$ in $\HH^3$.
\item $\int_{N_t}\varphi^2dv+\int_{\partial N_t}\varphi^2da<\infty$.
\item $\int_{X_t(Y)}\varphi^2da\le C\,\area(L_\rho)^{1/q_*}$.
\end{enumerate}
\end{proposition}
\begin{proof}
All constants $C$ in this proof are uniform and do not depend on $\sigma\in[\frac12,1)$, unless we say otherwise.

\emph{Step 1: definition.} Let $Z$ be the closed $5$-neighbourhood of $X_t(Y)$, and let $a=\sigma$ on $Z$ and $a=1$ on $\HH^3\setminus Z$. For $x\in\HH^3$ let $\psi_0(x)$ be the infimum of $\int_ca\,ds$ over all rectifiable curves $c$ from $o$ to $x$. Then
\begin{equation}\label{eq:psi0}
\tfrac12d_o\le\sigma d_o\le\psi_0\le d_o ,
\end{equation}
$\psi_0$ is $1$-Lipschitz, and its Lipschitz constant on convex subsets of $Z$ is at most $\sigma$. Let $\nu=\nu(\rho)\in(0,1)$ be defined by $\nu^2=(1-\sigma)/\log\frac1\rho$, let $k_\nu\ge0$ be a smooth kernel with support in $[0,\nu]$, constant near $0$, with $\int k_\nu(d(x,y))dv(y)=1$, and let
\[
\psi(x)=\frac1{\cosh\nu}\int k_\nu(d(x,y))\,\psi_0(y)\,dv(y),\qquad\varphi=\frac1{\cosh\psi} .
\]
Let $x(s)$ be a geodesic with unit speed, and let $T_s$ be the transvections along it. Then $\int k_\nu(d(x(s),y))\psi_0(y)dv(y)=\int k_\nu(d(x(0),y))\psi_0(T_sy)dv(y)$, and for $d(y,x(0))\le\nu$ the speed of $s\mapsto T_sy$ is at most $\cosh\nu$. Therefore $|d\psi|\le1$, and $|d\psi|\le\sigma$ on the $4$-neighbourhood of $X_t(Y)$. Moreover $0\le\psi\le d_o+1$. Since $d\varphi=-\varphi\tanh\psi\,d\psi$,
\[
\varphi^2-|d\varphi|^2\ge\varphi^2(1-\tanh^2\psi)=\varphi^4 .
\]
This proves (a) and (b).

\emph{Step 2: a lower bound.} We show that for every wall $Q$ with $n=n(Q)$ and $x=W_t(x_Q)$
\begin{equation}\label{eq:psilow}
\psi_0(x)\ge d_o(x)-C(1-\sigma)(n+1)-1 .
\end{equation}
Let $c$ be a curve from $o$ to $x$, parametrized by arc length, with $\int_ca\,ds\le\psi_0(x)+1$. For each subarc $c'$ of $c$ with the endpoints $u,v$ we have $\int_{c'}a\,ds\le d(u,v)+1$, because $c'$ can be replaced by the segment $[u,v]$. Therefore $\len(c')\le2d(u,v)+2$, and $c$ is a quasi-geodesic with constants that do not depend on $\sigma$. Hence $c$ is contained in the $C$-neighbourhood of $[o,x]$. By Lemma~\ref{lem:centred}(c) $Z$ is contained in the union of the balls $B(W_t(p),C)$, $p\in\cX$. If $c$ meets such a ball, $W_t(p)$ has a bounded distance from $[o,x]$. By Lemma~\ref{lem:centred}(d) the number of these $p$ is at most $C(n+1)$. The length of the part of $c$ in one ball is at most the length of the subarc between the first and the last point in the closed ball, which is at most $C$. It follows that the length of $c\cap Z$ is at most $C(n+1)$, and
\[
\psi_0(x)+1\ge\int_ca\,ds=\len(c)-(1-\sigma)\len(c\cap Z)\ge d_o(x)-(1-\sigma)C(n+1) .
\]

By Lemma~\ref{lem:frames}(c), Lemma~\ref{lem:centred}(a) and Lemma~\ref{lem:gen}(c) $d_o(x)\le C(n+1)\log\frac1\rho$. Moreover $\psi\ge(\psi_0-1)/\cosh\nu\ge\psi_0-1-\nu^2d_o$. With~\eqref{eq:psilow} and the choice of $\nu$ we obtain
\begin{equation}\label{eq:psilow2}
\psi(x)\ge d_o(x)-C(1-\sigma)(n+1)-2,\qquad\varphi(x)^2\le4e^{-2\psi(x)}\le C\,e^{-2d_o(x)}e^{C(1-\sigma)(n+1)} .
\end{equation}

\emph{Step 3: summation.} Let $Q$ and $x$ be as before. By Lemma~\ref{lem:centred}(c) and~\eqref{eq:visual} the area of $w_t(D_Q)$ for $c_o$ is at least $C^{-1}e^{-2d_o(x)}$. The discs $D_Q$ of generation $n$ are disjoint. By Lemma~\ref{lem:centred}(a),~\ref{Q4} and Lemma~\ref{lem:gen}(b)
\begin{equation}\label{eq:sumgen}
\sum_{n(Q)=n}e^{-2d_o(W_t(x_Q))}\le C\area(w_t(\mathcal D_n))\le C\area(\mathcal D_n)^{1/q_*}\le C\,2^{-n/q_*}\area(L_\rho)^{1/q_*} .
\end{equation}
Let $C_*$ be the constant in the last exponent in~\eqref{eq:psilow2}. We fix $\sigma\in[\frac12,1)$ with $C_*(1-\sigma)\le\frac{\log2}{2q_*}$. This is a uniform constant. Then
\begin{equation}\label{eq:sumall}
\sum_Q\varphi(W_t(x_Q))^2\le C\sum_{n\ge0}e^{C_*(1-\sigma)(n+1)}2^{-n/q_*}\area(L_\rho)^{1/q_*}\le C\area(L_\rho)^{1/q_*} .
\end{equation}
The area of $\partial N_t$ in a ball of radius $C$ is bounded by Lemma~\ref{lem:width}(e), and $\varphi$ is comparable to its value at the centre in such a ball by~(a). With Lemma~\ref{lem:centred}(c) this proves (d).

\emph{Step 4: integrability.} In this step $C'$ denotes constants that may depend on $\rho$ and $t$. There is a compact set $Q_t\subset N_t$ with $N_t=\bigcup_{\gamma\in\Gamma}\chi_t(\gamma)Q_t$. Let $\gamma\in\Gamma\setminus\{1\}$, written as a reduced word $\gamma=\gamma_1j_i$ with $\gamma_1\in\Gamma^*$, and let $Q=\gamma_1P_i$. Then $d(\gamma o,x_Q)=d(o,x_i)\le C'$. Since $w_t\gamma=\chi_t(\gamma)w_t$, $w_t$ is $d$-normalized at $(\gamma o,\chi_t(\gamma)o)$ as well, and $d(W_t(\gamma o),\chi_t(\gamma)o)\le C$. Thus all points of $\chi_t(\gamma)Q_t$ have distance at most $C'$ from $W_t(x_Q)$, and $\varphi^2\le C'\varphi(W_t(x_Q))^2$ there. At most $C'$ elements $\gamma$ belong to one wall $Q$. Since the volume of $\chi_t(\gamma)Q_t$ and the area of its intersection with $\partial N_t$ do not depend on $\gamma$, (c) follows from~\eqref{eq:sumall}.
\end{proof}

\section{The energy identity and local estimates}\label{sec:identity}

We keep the setting of Sections~\ref{sec:compare} and~\ref{sec:geompath}. This section contains what is needed for the energy estimate: a normalization of the deformation field, a weighted energy identity, Korn's inequality on convex sets, and a local bound for the variation of the shape operator.

\subsection{Setting and gauge}\label{sec:gauge}
We fix $\rho$ and a time $t$ at which the path $(\chi_t,X_t)$ is differentiable. Let $Z_t=\partial_tX_t\circ X_t^{-1}$, a vector field along $\partial N_t$, and let $s=s_t$ be the strain, transported to $\partial N_t$. Let $\dot B$ be the derivative of the shape operators of $X_t$ as endomorphism fields on $\partial N^\sharp$, transported to $\partial N_t$. A vector field $V$ is called automorphic if $V-\chi_t(\gamma)_*V$ is the Killing field $\partial_t\chi_t(\gamma)\chi_t(\gamma)^{-1}$ for all $\gamma\in\Gamma$. The field $Z_t$ is automorphic, as one sees by differentiating~\eqref{eq:equiv}. The difference of two automorphic fields is invariant under $\chi_t(\Gamma)$. The tensors $s$ and $\dot B$ are invariant. Let $\dot K$ be the derivative of the curvatures of the metrics $h_{t'}$ with respect to $t'$ at $t'=t$ and at fixed points of $\partial N^\sharp$, transported to $\partial N_t$. We omit $t$ if it is fixed. We write $\Delta V$ for the trace of the second covariant derivative of a vector field or tensor. By $H^1$ fields on $N_t/\chi_t(\Gamma)$ we mean invariant fields on $N_t$ that are in $H^1$ on compact sets.

\begin{lemma}\label{lem:gauge}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is an automorphic vector field $Y$ on $N_t$, smooth up to the boundary, whose tangential part on $\partial N_t$ is that of $Z$.
\item Let $Y$ be as in~\textup{(a)}. There is exactly one $\chi_t(\Gamma)$-invariant $H^1$ field $U$ on $N_t$ that is normal on $\partial N_t$ and satisfies
\begin{multline}\label{eq:weakU}
\int_{N_t/\chi_t(\Gamma)}\bigl(\langle DU,DW\rangle+2\langle U,W\rangle\bigr)dv+\int_{\partial N_t/\chi_t(\Gamma)}H\langle U,\nn\rangle\langle W,\nn\rangle\,da\\
=\int_{N_t/\chi_t(\Gamma)}\langle\Delta Y-2Y,W\rangle\,dv-\int_{\partial N_t/\chi_t(\Gamma)}\dvg Y\,\langle W,\nn\rangle\,da
\end{multline}
for all invariant fields $W$ in $H^1$ that are normal on $\partial N_t$. It is smooth up to the boundary.
\item The field $V=Y+U$ is automorphic and smooth up to the boundary, its tangential part on $\partial N_t$ is that of $Z$, the tensor $g'=\Lie_Vg$ is traceless and divergence-free, and $\Delta V=2V$. It is the only field with these properties. In particular it does not depend on the choice of $Y$.
\end{enumerate}
\end{lemma}
\begin{proof}
We follow the proof of~\cite[Prop.~3.1]{TomZ}.

(a) The derivative at $t'=t$ of the maps in~\eqref{eq:Dchi}, formed with $\chi_{t'}$ and $\chi_t$ in the place of $\chi_t$ and $\chi_{t_0}$, is by~\eqref{eq:Dequiv} a smooth automorphic field $Y_0$ on a neighbourhood of $N_t$. The tangential part of $Z-Y_0$ on $\partial N_t$ is invariant. It has a smooth invariant extension to $N_t$, because $N_t/\chi_t(\Gamma)$ is compact. We add it to $Y_0$ and obtain $Y$.

(b) The function $\Delta Y-2Y$ and the function $\dvg Y$ are invariant, because Killing fields $\mathfrak k$ satisfy $\Delta\mathfrak k=2\mathfrak k$ and $\dvg\mathfrak k=0$. The left side of~\eqref{eq:weakU} is coercive on the Hilbert space of the invariant $H^1$ fields that are normal on the boundary, because $H>0$. By the theorem of Lax and Milgram there is a unique solution. If $U=u\nn$ on $\partial N_t$, then $\dvg U=\langle D_\nn U,\nn\rangle+Hu$ there. Therefore~\eqref{eq:weakU} is the weak form of
\begin{equation}\label{eq:strongU}
-\Delta U+2U=\Delta Y-2Y\ \text{ in }N_t,\qquad U^\top=0,\quad\dvg U=-\dvg Y\ \text{ on }\partial N_t .
\end{equation}
The boundary conditions are Dirichlet conditions for the tangential part and a Robin condition for the normal part. The principal part of the system is the scalar Laplacian in each component, and these boundary conditions satisfy the complementing condition of~\cite{ADN64}. Hence $U$ is smooth up to the boundary by the regularity theory for elliptic boundary value problems~\cite{ADN64}.

(c) By~\eqref{eq:strongU} $\Delta V=2V$ and $\dvg V=0$ on $\partial N_t$. For a vector field $V$ we have, since the Ricci tensor of $\HH^3$ is $-2g$,
\begin{equation}\label{eq:Bianchi}
\dvg(\Lie_Vg)-\tfrac12d\tr(\Lie_Vg)=\Delta V-2V,\qquad\tr(\Lie_Vg)=2\dvg V ,
\end{equation}
and $\dvg(\Delta V)=\Delta(\dvg V)-2\dvg V$. Consequently the invariant function $u=\dvg V$ satisfies $\Delta u=4u$ in $N_t$ and $u=0$ on $\partial N_t$. By the maximum principle on $N_t/\chi_t(\Gamma)$ it is zero; hence $\tr g'=0$, and~\eqref{eq:Bianchi} gives $\dvg g'=0$.

For the uniqueness let $V_1$ be the difference of two such fields. It is invariant under $\chi_t(\Gamma)$, its tangential part on the boundary is zero, $\dvg V_1=0$ and $\Delta V_1=2V_1$. With $u=\langle V_1,\nn\rangle$ integration by parts on $N_t/\chi_t(\Gamma)$ gives $\int(|DV_1|^2+2|V_1|^2)dv+\int Hu^2da=0$, and this implies $V_1=0$.
\end{proof}
We denote this field by $V_t$. If $\mathfrak k$ is a Killing field, the field that belongs to $Z+\mathfrak k$ is $V+\mathfrak k$.

\subsection{The weighted identity}\label{sec:W}
For $1$-forms $\eta$ on $N_t$ with values in $T\HH^3$, and in particular for symmetric tensors, let
\[
(d^D\eta)(X,Y)=(D_X\eta)Y-(D_Y\eta)X,\qquad |d^D\eta|^2=\sum_{i<k}|(d^D\eta)(e_i,e_k)|^2 .
\]
All $2$-forms with values in $T\HH^3$ are normed by the sum over $i<k$. Let $V-Z=f\nn$ on $\partial N_t$, let $T=(g'(\nn))^\top$ be the tangential part of $g'(\nn)$ on $\partial N_t$, and let
\[
w=T-2\nabla f,\qquad\Xi=d^Dg',\qquad\beta=\dvg s-\nabla\tr s .
\]
Let $s_0$ be the traceless part of $s$. The tensors $g',\Xi,f,w,s,\beta,\dot B$ and their derivatives are invariant under $\chi_t(\Gamma)$ and therefore bounded on $N_t$ and $\partial N_t$, by constants that depend on $(\rho,t)$.

\begin{proposition}\label{prop:W}
Let $\varphi$ be a positive smooth function on $\HH^3$ with $|d\varphi|\le\varphi$ and $\int_{N_t}\varphi^2dv+\int_{\partial N_t}\varphi^2da<\infty$. Then
\begin{equation}\label{eq:W}
\begin{aligned}
&\int_{N_t}\varphi^2\bigl(|\Xi|^2+|g'|^2\bigr)dv+\int_{\partial N_t}\varphi^2\bigl(4Hf^2+\langle Pw,w\rangle\bigr)da\\
&\quad=-2\int_{N_t}\varphi\,\langle\Xi,d\varphi\wedge g'\rangle\,dv+4\int_{\partial N_t}\varphi f\langle\nabla\varphi,Pw\rangle\,da\\
&\qquad+\int_{\partial N_t}\varphi^2\bigl(2\tr(s\dot B)+\tr(s^2B)-2\langle\dvg s_0,w\rangle\bigr)da
+\int_{\partial N_t}\varphi\bigl(4f\langle\nabla\varphi,\beta\rangle-2\langle s\nabla\varphi,w\rangle\bigr)da .
\end{aligned}
\end{equation}
Here $(d\varphi\wedge g')(X,Y)=d\varphi(X)g'(Y)-d\varphi(Y)g'(X)$, and $\nabla\varphi$ is the gradient of $\varphi|_{\partial N_t}$.
\end{proposition}

For the compact quotient in the place of $N_t$ and $\varphi=1$ this is the identity of~\cite[Prop.~3.1]{TomZ}, and we follow the proof given there. For compact $N$ the identity with an arbitrary symmetric tensor $\eta$ and an arbitrary function $\psi$ in the place of $\varphi^2g'$ and $\varphi^2f$ is~\cite[Lemma~3.3]{DS26}, with a boundary term that contains the factor $\eta^\top_\top-2\psi B$, where $\eta^\top_\top$ is the tangential part of $\eta$ on $\partial N$. If this factor vanishes, it is~\cite[Lemma~1.5]{DS26}. For the pair $(\varphi^2g',\varphi^2f)$ the factor is $\varphi^2s$ by~\eqref{eq:gT} below. Thus~\eqref{eq:W} follows from~\cite[Lemma~1.5]{DS26} for compact $N$ and $s=0$, and it is contained in the proof of~\cite[Lemma~4.4]{DS26} for compact $N$, $\varphi=1$ and traceless divergence-free $s$.

\begin{proof}
\emph{Step 1: the equation for $g'$.} The tensor $g'$ is a traceless and divergence-free variation of $g$ through metrics with $\mathrm{Ric}=-2g$. The linearization of this equation for a traceless and divergence-free tensor $\eta$ is $-\Delta\eta-6\eta=-4\eta$, so $\Delta g'=-2g'$. For such a tensor $\eta$ on $\HH^3$
\[
\bigl((d^D)^*d^D\eta\bigr)(Y)=-\Delta\eta(Y)+\sum_i(D^2_{e_i,Y}\eta)e_i ,
\]
and since $\dvg\eta=0$ the sum is equal to $\sum_i\bigl(R(e_i,Y)\eta e_i-\eta R(e_i,Y)e_i\bigr)$. For curvature $-1$ we have $R(X,Y)X'=\langle X,X'\rangle Y-\langle Y,X'\rangle X$, and with $\tr\eta=0$ the sum is $-\eta Y-2\eta Y$. Hence $(d^D)^*d^D\eta=-\Delta\eta-3\eta$, and
\begin{equation}\label{eq:harm}
(d^D)^*\Xi=-g' .
\end{equation}

\emph{Step 2: boundary values.} The tangential part of $\Lie_Vg$ on $\partial N_t$ depends only on the restriction $Z+f\nn$ of $V$ to $\partial N_t$. The contribution of $Z$ is the variation $s$ of the induced metric, and that of $f\nn$ is $2fB$. We denote the tangential part of $g'$ by $g'_\top$. With $\tr g'=0$
\begin{equation}\label{eq:gT}
g'_\top=s+2fB,\qquad g'(\nn,\nn)=-\tr s-2fH .
\end{equation}
Let $\xi$ be tangential. From $D_\xi\nn=B\xi$ we get
\[
(D_\xi g')(\nn,\nn)=\langle\nabla(g'(\nn,\nn))-2BT,\xi\rangle .
\]
In an orthonormal frame $(e_1,e_2)$ of $T\partial N_t$ with $\nabla e_i=0$ at the point considered, $D_{e_i}e_i=-\II(e_i,e_i)\nn$ and $g'(e_i)=g'_\top e_i+\langle T,e_i\rangle\nn$. Hence the tangential part of $\dvg g'=0$ is
\[
0=((D_\nn g')\nn)^\top+\dvg g'_\top+HT+BT .
\]
With $\langle\Xi(\nn,\xi),\nn\rangle=(D_\nn g')(\xi,\nn)-(D_\xi g')(\nn,\nn)$ it follows that $\langle\Xi(\nn,\xi),\nn\rangle=-\langle\dvg g'_\top+\nabla(g'(\nn,\nn))+PT,\xi\rangle$. The Codazzi equation $\dvg B=\nabla H$ gives $\dvg(2fB)-\nabla(2fH)=-2P\nabla f$. Therefore
\begin{equation}\label{eq:Xinu}
\langle\Xi(\nn,\xi),\nn\rangle=-\langle Pw+\beta,\xi\rangle .
\end{equation}
Let $\Xi_\nn$ be the endomorphism of $T\partial N_t$ that is the tangential part of $\xi\mapsto\Xi(\nn,\xi)$. The $(\nn,\nn)$-component of~\eqref{eq:harm} is $-\sum_i\langle(D_{e_i}\Xi)(e_i,\nn),\nn\rangle=\tr s+2fH$. By~\eqref{eq:Xinu} $\langle\Xi(e_i,\nn),\nn\rangle=\langle Pw+\beta,e_i\rangle$. We differentiate this in the direction $e_i$ and sum over $i$. We have $\Xi(\nn,\nn)=0$, and $\sum_i\langle\Xi(e_i,Be_i),\nn\rangle=0$ because $B$ is symmetric and $\Xi$ alternating. The remaining term is $\sum_i\langle\Xi(e_i,\nn),Be_i\rangle=-\tr(\Xi_\nn B)$. Consequently
\begin{equation}\label{eq:traceB}
\tr(\Xi_\nn B)+\dvg(Pw+\beta)+2Hf+\tr s=0 .
\end{equation}

\emph{Step 3: the shape operator.} Let $B'$ be the variation of the shape operator of the fixed surface $\partial N_t$ when the metric varies by $g'$. It is the variation under the displacement $V=Z+f\nn$ in the fixed metric $g$, and therefore
\begin{equation}\label{eq:Bprime}
B'=\dot B-\Hess f+f(\id-B^2) .
\end{equation}
The variation of the unit normal is $-T-\frac12g'(\nn,\nn)\nn$. With the formula for the variation of the Levi-Civita connection the variation of $\II$ is
\[
\tfrac12\bigl((D_\nn g')(\xi,\eta)-(D_\xi g')(\nn,\eta)-(D_\eta g')(\nn,\xi)\bigr)+\tfrac12g'(\nn,\nn)\II(\xi,\eta) .
\]
Moreover
\[
(D_\xi g')(\nn,\eta)=\langle\nabla_\xi T,\eta\rangle+g'(\nn,\nn)\II(\xi,\eta)-\langle g'_\top B\xi,\eta\rangle ,
\]
and $B'$ is the variation of $\II$ minus $g'_\top B$. This gives
\begin{align*}
2B'&=(D_\nn g')_\top-\nabla T-(\nabla T)^*-g'(\nn,\nn)B+Bg'_\top-g'_\top B,\\
\Xi_\nn&=(D_\nn g')_\top-\nabla T-g'(\nn,\nn)B+g'_\top B ,
\end{align*}
and so $\Xi_\nn=2B'+(\nabla T)^*-Bg'_\top+2g'_\top B$. We multiply by $s$, insert~\eqref{eq:gT} and~\eqref{eq:Bprime}, and take the trace. The terms with $f\tr(sB^2)$ have the coefficients $-2$, $-2$ and $4$ and cancel. The result is
\begin{equation}\label{eq:sXi}
\tr(s\,\Xi_\nn)=2\tr(s\dot B)+\tr(s^2B)+2f\tr s+\langle s,\nabla w\rangle .
\end{equation}

\emph{Step 4: compactly supported weights.} Let $\varphi$ be a smooth function with compact support in $\HH^3$. Its support may meet $\partial N_t$. We have $d^D(\varphi^2g')=\varphi^2\Xi+2\varphi\,d\varphi\wedge g'$. Integration by parts with~\eqref{eq:harm} gives
\[
\int_{N_t}\langle\Xi,d^D(\varphi^2g')\rangle\,dv=-\int_{N_t}\varphi^2|g'|^2dv+\int_{\partial N_t}\varphi^2\sum_i\langle\Xi(\nn,e_i),g'(e_i)\rangle\,da .
\]
Let $\mathsf y=Pw+\beta$. By~\eqref{eq:Xinu} the last sum is $\tr(\Xi_\nn g'_\top)-\langle\mathsf y,T\rangle$, and we obtain
\begin{equation}\label{eq:pair}
\int_{N_t}\varphi^2(|\Xi|^2+|g'|^2)dv+2\int_{N_t}\varphi\langle\Xi,d\varphi\wedge g'\rangle dv=\int_{\partial N_t}\varphi^2\bigl(\tr(\Xi_\nn g'_\top)-\langle\mathsf y,T\rangle\bigr)da .
\end{equation}
By~\eqref{eq:gT} and~\eqref{eq:traceB}
\[
\tr(\Xi_\nn g'_\top)=\tr(s\,\Xi_\nn)-2f\dvg\mathsf y-4Hf^2-2f\tr s .
\]
Moreover $-2\int\varphi^2f\dvg\mathsf y\,da=\int\bigl(2\varphi^2\langle\nabla f,\mathsf y\rangle+4\varphi f\langle\nabla\varphi,\mathsf y\rangle\bigr)da$. So the right side of~\eqref{eq:pair} is
\[
\int_{\partial N_t}\varphi^2\bigl(\tr(s\,\Xi_\nn)-4Hf^2-2f\tr s-\langle\mathsf y,w\rangle\bigr)da+4\int_{\partial N_t}\varphi f\langle\nabla\varphi,\mathsf y\rangle\,da .
\]
We insert~\eqref{eq:sXi}. The terms with $f\tr s$ cancel. Finally
\[
\int_{\partial N_t}\varphi^2\langle s,\nabla w\rangle\,da=-\int_{\partial N_t}\varphi^2\langle\dvg s,w\rangle\,da-2\int_{\partial N_t}\varphi\langle s\nabla\varphi,w\rangle\,da ,
\]
and in dimension two $\beta+\dvg s=2\dvg s-\nabla\tr s=2\dvg s_0$. This is~\eqref{eq:W} for compactly supported $\varphi$.

\emph{Step 5: the general case.} Let $\varphi$ be as in the proposition, and let $\eta_r=\eta(d_o-r)$ with a smooth function $\eta\colon\R\to[0,1]$ that is $1$ on $(-\infty,0]$ and $0$ on $[1,\infty)$. For $r\ge1$ the functions $\varphi\eta_r$ are smooth with compact support, and $|d(\varphi\eta_r)|\le c\varphi$. We apply Step~4 to $\varphi\eta_r$. All integrands are bounded by $c_{\rho,t}\varphi^2$, which is integrable, and they converge pointwise to those for $\varphi$. We let $r\to\infty$.
\end{proof}

\subsection{Korn's inequality on convex sets}\label{sec:korn}
\begin{lemma}\label{lem:korn}
Let $0<r_1'\le1\le r_3$. There is a constant $c=c(r_1',r_3)$ such that the following holds for all open convex sets $\Omega\subset\HH^3$ with $B(y,r_1')\subset\Omega\subset B(y,r_3)$ for some $y$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\norm u_{L^2(\partial\Omega)}\le c\,\norm u_{H^1(\Omega)}$ for all $u\in H^1(\Omega)$.
\item For every vector field $V\in H^1(\Omega)$ there is a Killing field $\mathfrak k$ of $\HH^3$ with $\norm{V-\mathfrak k}_{H^1(\Omega)}\le c\,\norm{\Lie_Vg}_{L^2(\Omega)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
In this proof $c$ depends on $(r_1',r_3)$. We use the projective model with centre $y$. There $\Omega$ is a convex subset of a fixed ball $B_e(0,\tanh r_3)$, and it contains the Euclidean ball $B_e(0,r_4)$ with $r_4=\tanh r_1'$. On $B_e(0,\tanh r_3)$ the hyperbolic and the Euclidean metric are comparable. The boundary of $\Omega$ is $\{\varrho(u)u:u\in\Sph\}$ with a function $\varrho$ whose Lipschitz constant is bounded in terms of $r_4$. The map $x\mapsto\varrho(x/|x|)x$ from the unit ball to $\Omega$ is bi-Lipschitz with a constant that depends only on $r_4$. Consequently the trace inequality, the Poincar\'e inequality and the Sobolev inequality $\norm u_{L^6}\le c\norm u_{H^1}$ hold on $\Omega$ with constants $c$. This proves~(a).

(b) \emph{Euclidean inequality.} Let $V=(V_1,V_2,V_3)$ be a field on $\Omega$ and $e_{ij}=\frac12(\partial_iV_j+\partial_jV_i)$. The domain $\Omega$ is star-shaped with respect to every point of $B_e(0,r_4)$. By a theorem of Bogovski\u\i, see~\cite[Sec.~III.3]{Gal11}, for every $p\in L^2(\Omega)$ with mean value zero there is $u\in H^1_0(\Omega)^3$ with $\dvg u=p$ and $\norm{\nabla u}_{L^2}\le c\norm p_{L^2}$. If $p=p_1-\bar p_1$, where $\bar p_1$ is the mean value of a function $p_1\in L^2(\Omega)$, then $\norm p^2=\int p\dvg u=-\langle\nabla p_1,u\rangle$. Therefore $\norm{p_1-\bar p_1}_{L^2}\le c\norm{\nabla p_1}_{H^{-1}}$. We apply this to $p_1=\partial_jV_i$. Since
\[
\partial_k\partial_jV_i=\partial_ke_{ij}+\partial_je_{ik}-\partial_ie_{jk} ,
\]
we get $\norm{\partial_jV_i-\overline{\partial_jV_i}}_{L^2}\le c\norm e_{L^2}$. The symmetric part of the matrix of the mean values is bounded by $c\norm e_{L^2}$ as well. Thus there is a skew matrix $S$ with $\norm{\partial_jV_i-S_{ij}}_{L^2}\le c\norm e_{L^2}$, and by the Poincar\'e inequality there is a field $a(x)=a_0+Sx$ with $\norm{V-a}_{H^1}\le c\norm e_{L^2}$. Since $\Omega$ contains a ball of radius $r_4$, $\norm a_{H^1}\le c\norm a_{L^2}$. Hence $\norm V_{H^1}\le c(\norm e_{L^2}+\norm V_{L^2})$.

\emph{Hyperbolic metric.} Let $V$ be a field on $\Omega$ and $V_j$ the components of the $1$-form $g(V,\cdot)$. Then $\frac12(\Lie_Vg)_{ij}=\frac12(\partial_iV_j+\partial_jV_i)-\Gamma_{ij}^kV_k$ with bounded Christoffel symbols. It follows that
\begin{equation}\label{eq:korn1}
\norm V_{H^1(\Omega)}\le c\bigl(\norm{\Lie_Vg}_{L^2(\Omega)}+\norm V_{L^2(\Omega)}\bigr) .
\end{equation}

\emph{Removal of the last term.} It is sufficient to prove $\norm V_{L^2(\Omega)}\le c\norm{\Lie_Vg}_{L^2(\Omega)}$ for fields that are orthogonal in $L^2(\Omega)$ to all Killing fields; then we subtract from a given $V$ its projection $\mathfrak k$ and use~\eqref{eq:korn1}. Suppose that this is false. Then there are domains $\Omega_j$ with $y_j=o$ and fields $V_j$ on $\Omega_j$ that are orthogonal to the Killing fields, with $\norm{V_j}_{L^2}=1$ and $\norm{\Lie_{V_j}g}_{L^2}\to0$. By~\eqref{eq:korn1} $\norm{V_j}_{H^1(\Omega_j)}\le c$. By Blaschke's theorem we may assume that the closures of $\Omega_j$ converge to the closure of a convex open set $\Omega$. A subsequence of $V_j$ converges to a field $V$ on $\Omega$, weakly in $H^1$ and strongly in $L^2$ on every compact subset of $\Omega$. Then $\Lie_Vg=0$, and $V$ is a Killing field. By the Sobolev inequality
\[
\int_{\Omega_j\setminus Q}|V_j|^2dv\le\vol(\Omega_j\setminus Q)^{2/3}\norm{V_j}_{L^6(\Omega_j)}^2\le c\vol(\Omega_j\setminus Q)^{2/3}
\]
for compact $Q\subset\Omega$, and this is small if $Q$ is large and $j$ is large. So $\norm V_{L^2(\Omega)}=1$, and $V$ is orthogonal in $L^2(\Omega)$ to all Killing fields, in particular to itself, a contradiction.
\end{proof}

\subsection{The linearized Gauss equation}\label{sec:gauss}
\begin{lemma}\label{lem:gauss}
Let $Z'=\xi+u\nn$ be a vector field along $\partial N_t$ with tangential $\xi$ such that $Z'-Z$ is the restriction of a Killing field of $\HH^3$. Let $h$ be the metric of $\partial N_t$. Then
\begin{align}
s&=\Lie_\xi h+2uB,\qquad\dot B=\Lie_\xi B-\Hess u+u(\id-B^2),\label{eq:sB}\\
\dot K&=\tfrac12\bigl(\dvg\dvg s-\Delta_h\tr s\bigr)-\tfrac12K\tr s,\label{eq:Kdot}\\
\dvg(P\nabla u)&=-KHu+\langle\nabla K,\xi\rangle-\dot K,\label{eq:u}\\
\Delta\xi+K\xi&=\dvg\zeta-\tfrac12\nabla\tr\zeta,\qquad\zeta=\Lie_\xi h=s-2uB.\label{eq:xieq}
\end{align}
In~\eqref{eq:sB} and~\eqref{eq:xieq} $\Lie_\xi h$ is regarded as an endomorphism, and in~\eqref{eq:xieq} $\Delta$ is the trace of the second covariant derivative on $\partial N_t$.
\end{lemma}
\begin{proof}
The formulas~\eqref{eq:sB} are those for the variation of the first fundamental form and of the shape operator under the displacements $\xi$ and $u\nn$. A Killing field does not change the metric and the shape operator.

The variation of the scalar curvature $2K$ of a metric in the direction of the symmetric tensor $s$ is $\dvg\dvg s-\Delta\tr s-\langle\mathrm{Ric},s\rangle$, and $\mathrm{Ric}=Kh$ in dimension two. This is~\eqref{eq:Kdot}.

By the Gauss equation the determinants of the shape operators are $1$ plus the curvatures of the metrics, at each point of the parameter surface. Since the derivative of the determinant is $\tr(\adj(B)\dot B)$, we obtain $\tr(P\dot B)=\dot K$. We compute the left side with~\eqref{eq:sB}. First, $\tr(P\Lie_\xi B)=\xi(\det B)=\langle\nabla K,\xi\rangle$. Second, $\tr(P\Hess u)=\dvg(P\nabla u)$, since $\dvg P=0$. Third, $PB=(\det B)\id$ gives
\[
\tr\bigl(P(\id-B^2)\bigr)=H-H\det B=-KH .
\]
The sum is $\dot K=\langle\nabla K,\xi\rangle-\dvg(P\nabla u)-KHu$, which is~\eqref{eq:u}.

In dimension two $\dvg(\Lie_\xi h)=\Delta\xi+\nabla\dvg\xi+K\xi$ and $\tr\Lie_\xi h=2\dvg\xi$. This is~\eqref{eq:xieq}.
\end{proof}
The term $\dot K$ in~\eqref{eq:u} contains two derivatives of $s$. This is the reason why the strain is estimated in $C^2$.

\subsection{A local bound for the variation of the shape operator}\label{sec:localbound}
\begin{lemma}\label{lem:local}
There is a uniform constant $c_1$ such that for all $x\in\partial N_t$, with $\Omega_x$ the interior of $N_t\cap B(x,3)$,
\begin{equation}\label{eq:local}
\norm{\dot B}_{L^2(\partial N_t\cap B(x,1))}\le c_1\bigl(\norm{g'}_{L^2(\Omega_x)}+\norm f_{L^2(\partial N_t\cap B(x,3))}+\norm{|s|_{C^2}}_{L^2(\partial N_t\cap B(x,3))}\bigr) .
\end{equation}
\end{lemma}
\begin{proof}
Let $e(x)$ denote the sum of the three norms on the right side. The constants $c$ in this proof are uniform.

\emph{Step 1.} Let $r_1$ be the constant of Lemma~\ref{lem:width}. By Lemma~\ref{lem:width}(b) and the convexity of $N_t$ the set $\Omega_x$ contains a ball $B(y,r_1)$ with $d(x,y)<1$, and it is contained in $B(y,4)$. By Lemma~\ref{lem:korn}, applied to $\Omega_x$, there is a Killing field $\mathfrak k$ with $\norm{V-\mathfrak k}_{H^1(\Omega_x)}\le c\norm{g'}_{L^2(\Omega_x)}$, and
\[
\norm{V-\mathfrak k}_{L^2(\partial N_t\cap B(x,3))}\le\norm{V-\mathfrak k}_{L^2(\partial\Omega_x)}\le c\norm{g'}_{L^2(\Omega_x)} .
\]
Let $Z'=Z-\mathfrak k=(V-\mathfrak k)-f\nn$ on $\partial N_t$. Then $\norm{Z'}_{L^2(\partial N_t\cap B(x,3))}\le c\,e(x)$. We write $Z'=\xi+u\nn$ with tangential $\xi$. Lemma~\ref{lem:gauss} applies to $Z'$.

\emph{Step 2: coordinate discs.} For $y\in\partial N_t$ and $r>0$ let $E(y,r)$ be the geodesic disc of radius $r$ around $y$ in the component of $\partial N_t$ that contains $y$. By Lemma~\ref{lem:width}(f) and the bounds of the curvature and its derivatives there is a uniform number $\varrho\in(0,1/2)$ such that for all $y\in\partial N_t$ the metric $h$ of $\partial N_t$ is comparable to the Euclidean one and has bounded derivatives in geodesic coordinates on $E(y,\varrho)$, with uniform constants. We have $E(y,\varrho)\subset B(y,1/2)$. By~\eqref{eq:bg} the components of $B$ and $P$ and their derivatives are bounded in these coordinates as well, and $K=\det B-1$ is bounded with its derivatives.

\emph{Step 3: the normal part.} Equation~\eqref{eq:u} is uniformly elliptic, since $b_0\le P\le b_1$. Its coefficients $P$ are Lipschitz with a uniform constant, and $KH$ and $\nabla K$ are bounded. The interior $H^2$ estimate, see~\cite[Thm.~8.8]{GT01}, together with the bound of $\nabla u$ that one gets by multiplying~\eqref{eq:u} by $u$ and the square of a cut-off function, holds without a condition on the sign of $K$. Since $|\dot K|\le c|s|_{C^2}$ by~\eqref{eq:Kdot}, we obtain
\begin{equation}\label{eq:H2}
\norm u_{H^2(E(y,\varrho/2))}\le c\,\bigl(\norm u_{L^2(E(y,\varrho))}+\norm\xi_{L^2(E(y,\varrho))}+\norm{|s|_{C^2}}_{L^2(E(y,\varrho))}\bigr) .
\end{equation}

\emph{Step 4: the tangential part.} Let $\eta$ be a cut-off function that is $1$ on $E(y,\varrho/2)$ and $0$ outside $E(y,\varrho)$ with $|\nabla\eta|\le c$. We multiply~\eqref{eq:xieq} by $-\eta^2\xi$ and integrate by parts:
\[
\int\eta^2|\nabla\xi|^2+2\int\eta\,\langle\nabla_{\nabla\eta}\xi,\xi\rangle-\int K\eta^2|\xi|^2=\int\bigl\langle\zeta-\tfrac12(\tr\zeta)\id,\nabla(\eta^2\xi)\bigr\rangle .
\]
Since $|K|\le c$, the third term is bounded by $c\int\eta^2|\xi|^2$. It follows that
\begin{equation}\label{eq:xi}
\norm{\nabla\xi}_{L^2(E(y,\varrho/2))}\le c\bigl(\norm\xi_{L^2(E(y,\varrho))}+\norm\zeta_{L^2(E(y,\varrho))}\bigr)\le c\bigl(\norm{Z'}_{L^2(E(y,\varrho))}+\norm s_{L^2(E(y,\varrho))}\bigr) .
\end{equation}
Since $\Lie_\xi B=\nabla_\xi B-(\nabla\xi)B+B\nabla\xi$, we have $|\dot B|\le c(|\xi|+|\nabla\xi|+|\Hess u|+|u|)$ by~\eqref{eq:sB}. With~\eqref{eq:H2} and~\eqref{eq:xi}
\[
\norm{\dot B}_{L^2(E(y,\varrho/2))}\le c\bigl(\norm{Z'}_{L^2(E(y,\varrho))}+\norm{|s|_{C^2}}_{L^2(E(y,\varrho))}\bigr) .
\]

\emph{Step 5.} Let $y_1,\dots,y_l$ be a maximal set of points in $\partial N_t\cap B(x,1)$ such that any two of them that are in the same component of $\partial N_t$ have distance at least $\varrho/2$ in this component. The sets $E(y_i,\varrho/4)$ are disjoint and contained in $B(x,2)$. Each has area at least $c^{-1}$, and the sum of the areas is at most $4\pi\sinh^22$ by Lemma~\ref{lem:width}(e). Hence $l\le c$, also if infinitely many components meet the ball. The discs $E(y_i,\varrho/2)$ cover $\partial N_t\cap B(x,1)$, and $E(y_i,\varrho)\subset\partial N_t\cap B(x,3/2)$. We sum the estimates of Step~4 over $i$ and use Step~1.
\end{proof}

\section{The energy estimate and the proof of uniqueness}\label{sec:energy}

We keep the setting of Sections~\ref{sec:compare} to~\ref{sec:identity}. Let
\[
\eps_\rho=\area(L_\rho)^{1/q_*} .
\]
Since $L$ is closed and has zero area, $\eps_\rho\to0$ for $\rho\to0$. This is the only place in the proof of Theorem~\ref{thm:main}(b) where the area of $L$ enters quantitatively. Elsewhere in this proof we only use that $L$ has no interior points.

\subsection{The estimate}

\begin{proposition}\label{prop:energy}
Let $\rho$ be small, let $X_t$ be centred, and let $\varphi$ be the function of Proposition~\ref{prop:weight}. With a uniform constant $C$
\[
\int_{N_t}(\varphi^2-|d\varphi|^2)|g'|^2dv+\int_{\partial N_t}\varphi^2f^2da\le C\,\eps_\rho .
\]
\end{proposition}
\begin{proof}
Let $Y_t=X_t(Y)$. The strain $s$ vanishes outside $Y_t$, and $|s|_{C^2}\le c_s$. On $Y_t$ we put $\lambda=(1-\sigma^2)/2$, and on $\partial N_t\setminus Y_t$ we put $\lambda=0$. We estimate the terms on the right side of~\eqref{eq:W} at each point.

(1) We have $|d\varphi\wedge g'|\le|d\varphi||g'|$, so $-2\varphi\langle\Xi,d\varphi\wedge g'\rangle\le\varphi^2|\Xi|^2+|d\varphi|^2|g'|^2$.

(2) Since the largest eigenvalue of $P$ is $k_2$, we have
\[
4\varphi f\langle\nabla\varphi,Pw\rangle\le(1-\lambda)\varphi^2\langle Pw,w\rangle+\frac{4k_2}{1-\lambda}|\nabla\varphi|^2f^2 .
\]
Outside $Y_t$ we have $|\nabla\varphi|\le\varphi$ and $\lambda=0$, and on $Y_t$ we have $|\nabla\varphi|\le\sigma\varphi$ and $\sigma^2/(1-\lambda)=2\sigma^2/(1+\sigma^2)<1$. In both cases the last term is at most $4k_2\varphi^2f^2$, and $4H-4k_2=4k_1\ge4b_0$.

(3) The other terms vanish outside $Y_t$. On $Y_t$ we have for $\varpi\in(0,1)$
\begin{align*}
2\tr(s\dot B)+\tr(s^2B)&\le\varpi|\dot B|^2+(\varpi^{-1}+b_1)|s|^2,\\
2\varphi^2|\langle\operatorname{div}s_0,w\rangle|+2\varphi|\langle s\nabla\varphi,w\rangle|&\le\lambda\varphi^2\langle Pw,w\rangle+\frac{2}{\lambda b_0}\varphi^2(|\operatorname{div}s_0|^2+|s|^2),\\
4\varphi|f\langle\nabla\varphi,\beta\rangle|&\le b_0\varphi^2f^2+4b_0^{-1}\varphi^2|\beta|^2 .
\end{align*}
We insert this in~\eqref{eq:W}. The terms with $|\Xi|^2$ and $\langle Pw,w\rangle$ cancel, and we obtain
\begin{equation}\label{eq:pre}
\int_{N_t}(\varphi^2-|d\varphi|^2)|g'|^2dv+3b_0\int_{\partial N_t}\varphi^2f^2da\le\varpi\int_{Y_t}\varphi^2|\dot B|^2da+C\varpi^{-1}\int_{Y_t}\varphi^2|s|_{C^2}^2da .
\end{equation}

\emph{Absorption.} Let $(y_j)$ be a maximal set of points of $Y_t$ with mutual distances at least $1$ in $\HH^3$. The balls $B(y_j,1)$ cover $Y_t$, every point is contained in at most $C$ balls $B(y_j,3)$, and on each of them $\varphi$ is comparable to $\varphi(y_j)$ by Proposition~\ref{prop:weight}(a). The balls $B(y_j,3)$ are contained in the $4$-neighbourhood of $Y_t$, where $\varphi^2\le(1-\sigma^2)^{-1}(\varphi^2-|d\varphi|^2)$ by Proposition~\ref{prop:weight}(b). With~\eqref{eq:local}
\[
\int_{Y_t}\varphi^2|\dot B|^2da\le C\Bigl(\int_{N_t}(\varphi^2-|d\varphi|^2)|g'|^2dv+\int_{\partial N_t}\varphi^2f^2da+\int_{Y_t}\varphi^2|s|^2_{C^2}da\Bigr) .
\]
All integrals are finite by Proposition~\ref{prop:weight}(c), because $g'$, $f$ and $\dot B$ are invariant and hence bounded for fixed $(\rho,t)$. We choose a small uniform $\varpi$ and absorb the first two terms in the left side of~\eqref{eq:pre}. The claim follows from $|s|_{C^2}\le c_s$ and Proposition~\ref{prop:weight}(d).
\end{proof}

\subsection{Normalization in a ball}\label{sec:norm}
For a vector field $V$ on a set that contains $B(o,r_1)$ let $\pi(V)$ be the orthogonal projection of $V|_{B(o,r_1)}$ to the space of Killing fields in $L^2(B(o,r_1))$. Let $(\widehat\chi_t,\widehat X_t)$ be the piecewise smooth path of Section~\ref{sec:realize}, with $\widehat X_0$ the inclusion, with the convex sets $\widehat N_t$ and the fields $\widehat V_t$. We look for a path $A_t$ in $\Isom^+(\HH^3)$ with $A_0=\id$ such that the path $X_t=A_t\widehat X_t$, $\chi_t=A_t\widehat\chi_tA_t^{-1}$, satisfies
\begin{equation}\label{eq:normal}
\pi(V_t)=0 .
\end{equation}
Since $V_t=\dot A_tA_t^{-1}+(A_t)_*\widehat V_t$, where $\dot A_tA_t^{-1}$ is regarded as a Killing field, this is the equation
\begin{equation}\label{eq:ode}
\dot A_t=-\pi\bigl((A_t)_*\widehat V_t\bigr)A_t .
\end{equation}
The right side is defined for the pairs $(t,A)$ for which the closure of $B(o,r_1)$ is contained in the interior of $A\widehat N_t$.

\begin{lemma}\label{lem:contV}
Let $I\subset[0,3]$ be a closed interval on which the path $(\widehat\chi_t,\widehat X_t)$ is smooth, let $t'\in I$, and let $K$ be a compact subset of the interior of $\widehat N_{t'}$. For $t\in I$ close to $t'$ the set $K$ is contained in the interior of $\widehat N_t$, and for $t\to t'$ in $I$ the fields $\widehat V_t$ converge to $\widehat V_{t'}$ on $K$, uniformly with all derivatives.
\end{lemma}
\begin{proof}
We omit the hats. Let $N=N_{t'}$ and $G'=\chi_{t'}(\Gamma)$, and let $t\in I$ be close to $t'$.

\emph{Step 1: a fixed manifold.} Let $\mathcal D_t$ be the maps defined by~\eqref{eq:Dchi} with $t'$ in the place of $t_0$. They are defined on a $G'$-invariant neighbourhood of $N$, they are smooth in $(t,p)$, and $\mathcal D_{t'}=\id$, $\mathcal D_t\chi_{t'}(\gamma)=\chi_t(\gamma)\mathcal D_t$ for $\gamma\in\Gamma$. Let $t_0$ be the constant of Lemma~\ref{lem:width}(d) for $N$. For $p=\exp_x(-s\nn)$ with $x\in\partial N$ and $0\le s\le t_0$ let $\mathcal E_t(p)=\exp_y(-s\nn_t)$, where $y=X_tX_{t'}^{-1}(x)$ and $\nn_t$ is the exterior normal of $N_t$ at $y$. The maps $\mathcal E_t$ have the same properties near $\partial N$. Let $b\colon N\to[0,1]$ be a smooth $G'$-invariant function that is $1$ for $s\le t_0/3$ and $0$ for $s\ge2t_0/3$ and outside the collar. In the hyperboloid model let $\Theta_t(p)$ be the point on the ray generated by the timelike vector $b(p)\mathcal E_t(p)+(1-b(p))\mathcal D_t(p)$. Then $\Theta_t\chi_{t'}(\gamma)=\chi_t(\gamma)\Theta_t$, $\Theta_{t'}=\id$, and $\Theta_t(p)$ is smooth in $(t,p)$. Near $\partial N$ we have $\Theta_t=\mathcal E_t$; thus $\Theta_tX_{t'}=X_t$, and $d\Theta_t$ maps the exterior normal of $N$ to that of $N_t$.

Since the metrics $\Theta_t^*g$ are $G'$-invariant and $N/G'$ is compact, they converge to $g$ for $t\to t'$, uniformly on $N$ with all derivatives. For $t$ close to $t'$ the map $\Theta_t$ is a local diffeomorphism, up to the boundary. The function $d(\Theta_t(p),N_t)$ is $G'$-invariant and therefore has a maximum on $N$. If the maximum is positive, it is attained at an interior point of $N$, because $\Theta_t(\partial N)=\partial N_t$. This is impossible, because $\Theta_t$ is open there and the distance from $N_t$ has no local maximum outside $N_t$. Hence $\Theta_t(N)\subset N_t$, and interior points are mapped to interior points. The induced map $N/G'\to N_t/\chi_t(\Gamma)$ is a local homeomorphism of compact connected manifolds with boundary, hence a covering. A boundary point has only one preimage, because $X_t$ induces an embedding of $S$ into the quotient. Therefore the induced map is a diffeomorphism, and $\Theta_t\colon N\to N_t$ is a diffeomorphism as well. For $t\to t'$ the maps $\Theta_t$ converge to the identity smoothly on compact sets. It follows that $K$ is contained in the interior of $N_t$ for $t$ close to $t'$, and that $\Theta_t^{-1}\to\id$ smoothly on $K$.

\emph{Step 2: the boundary value problem.} The field $Y_t=\partial_t\Theta_t\circ\Theta_t^{-1}$ on $N_t$ is automorphic, as one sees by differentiating $\Theta_t\chi_{t'}(\gamma)=\chi_t(\gamma)\Theta_t$, and $Y_t=Z_t$ on $\partial N_t$. By Lemma~\ref{lem:gauge} $V_t=Y_t+U_t$, where $U_t$ is the $\chi_t(\Gamma)$-invariant field that is normal on $\partial N_t$ and satisfies~\eqref{eq:weakU} with $Y=Y_t$ for all invariant fields $W$ in $H^1$ that are normal on $\partial N_t$. We transport this problem to $N/G'$ by $\Theta_t$. Let $U_t^*=(d\Theta_t)^{-1}(U_t\circ\Theta_t)$, and let $\mathcal H$ be the Hilbert space of the $H^1$ fields on $N/G'$ that are normal on the boundary. Since $d\Theta_t$ maps normal vectors to normal vectors, $U_t^*\in\mathcal H$, and $\mathcal H$ does not depend on $t$. The problem has the form $a_t(U_t^*,W)=\lambda_t(W)$ for all $W\in\mathcal H$. The coefficients of the bilinear form $a_t$ and of the linear form $\lambda_t$ are formed from $\Theta_t^*g$, from the mean curvature of $\partial N_t$ and from $(d\Theta_t)^{-1}\partial_t\Theta_t$. They are smooth in $(t,p)$ on the compact manifold $N/G'$; therefore we have for $t\to t'$
\[
|a_t(W_1,W_2)-a_{t'}(W_1,W_2)|\le o(1)\norm{W_1}_{\mathcal H}\norm{W_2}_{\mathcal H},\qquad\norm{\lambda_t-\lambda_{t'}}_{\mathcal H^*}\to0 .
\]
Since $H>0$, there is $c>0$ with $a_t(W,W)\ge c\norm W_{\mathcal H}^2$ for all $t$ close to $t'$. From
\[
a_t(U_t^*-U_{t'}^*,W)=(\lambda_t-\lambda_{t'})(W)-(a_t-a_{t'})(U_{t'}^*,W)
\]
with $W=U_t^*-U_{t'}^*$ we get $\norm{U_t^*-U_{t'}^*}_{\mathcal H}\to0$.

\emph{Step 3: convergence in the interior.} Let $K'$ be a compact neighbourhood of $K$ in the interior of $N$. By Step~1 we have $K'\subset N_t$ for $t$ close to $t'$, $Y_t\to Y_{t'}$ uniformly on $K'$, and $U_t=d\Theta_t(U_t^*)\circ\Theta_t^{-1}\to U_{t'}$ in $L^2(K')$. Thus $V_t\to V_{t'}$ in $L^2(K')$. The field $V_t-V_{t'}$ satisfies the linear elliptic system $\Delta V=2V$ in the interior of $K'$, which does not depend on $t$. By the interior estimates it converges to zero on $K$, uniformly with all derivatives.
\end{proof}
The interval $[0,3]$ is a union of finitely many intervals $I$ as in Lemma~\ref{lem:contV}. By the lemma the right side of~\eqref{eq:ode} is defined on an open subset of $I\times\Isom^+(\HH^3)$. It is continuous in $(t,A)$ there, and so are its derivatives of each order with respect to $A$, because they contain only derivatives of $\widehat V_t$ on compact subsets of the interior of $\widehat N_t$. Therefore~\eqref{eq:ode} has a unique solution on a maximal interval, and this solution is continuous and piecewise $C^1$.

\begin{proposition}\label{prop:displace}
For all small $\rho$ the solution $A_t$ exists on $[0,3]$, $X_t$ is centred for all $t\in[0,3]$, and for each $R\ge2$ there is a constant $C(R)$, which does not depend on $\rho$ and $t$, such that
\[
\sup\{d(X_t(x),x):x\in\partial N^\sharp\cap B(o,R)\}\le C(R)\,\eps_\rho^{1/4} .
\]
\end{proposition}
\begin{proof}
Let $T\in(0,3]$ be such that the solution exists on $[0,T)$ and $X_t$ is centred for $t\in[0,T)$. We show the estimate for $t<T$.

Let $R'\ge2$, and let $\Omega$ be the interior of $N_t\cap B(o,R')$. This is a convex set with $B(o,r_1)\subset\Omega\subset B(o,R')$. By Korn's inequality and the trace inequality in Lemma~\ref{lem:korn} there is a Killing field $\mathfrak k$ with
\[
\norm{V_t-\mathfrak k}_{L^2(\Omega)}+\norm{V_t-\mathfrak k}_{L^2(\partial N_t\cap B(o,R'))}\le C(R')\norm{g'}_{L^2(\Omega)}\le C(R')\sqrt{\eps_\rho} .
\]
Here we used Proposition~\ref{prop:energy} and the lower bound in Proposition~\ref{prop:weight}(a). Since $\pi(V_t)=0$, we have $\mathfrak k=\pi(\mathfrak k-V_t)$ on $B(o,r_1)$, and the norm of $\mathfrak k$ in $L^2(B(o,r_1))$ is at most $C(R')\sqrt{\eps_\rho}$. On the finite-dimensional space of Killing fields this norm controls the supremum on $B(o,R')$. Therefore the norm of $V_t$ in $L^2(\partial N_t\cap B(o,R'))$ is at most $C(R')\sqrt{\eps_\rho}$. The same holds for $f$ by Proposition~\ref{prop:energy}, since $\varphi^2\geq\varphi^2-|d\varphi|^2$, and for $Z_t=V_t-f\nn$.

Let $R\ge2$ be given. By Lemma~\ref{lem:centred}(b) there is $R'=R'(R)$ with $X_t(\partial N^\sharp\cap B(o,R+1))\subset B(o,R')$ for all $t<T$. We regard $X_t$ as a map to the unit ball of $\R^3$, with the Euclidean norm $|\cdot|_e$. Then $\partial_tX_t=Z_t\circ X_t$, and the area elements of $h_t$ and $h_0$ are comparable. It follows that
\[
\norm{X_t-X_0}_{L^2(\partial N^\sharp\cap B(o,R+1))}\le\int_0^t\norm{Z_{t'}\circ X_{t'}}_{L^2(\partial N^\sharp\cap B(o,R+1))}dt'\le C(R)\sqrt{\eps_\rho} .
\]
The function $e=|X_t-X_0|_e$ is Lipschitz on $\partial N^\sharp$ with a uniform constant, because $h_t\le c\,h_0$. The disc in $\partial N^\sharp$ around $x$ with radius $c^{-1}\min(e(x),1)$ has area at least $c^{-1}\min(e(x),1)^2$, and $e\ge\frac12e(x)$ there. Hence $e(x)^4\le C(R)\eps_\rho$ for $x\in\partial N^\sharp\cap B(o,R)$ and small $\rho$. In $B(o,R')$ the Euclidean and the hyperbolic distances are comparable. This proves the estimate for $t<T$.

For small $\rho$ it gives $\sup_{V_0}d(X_t(x),x)\le\delta_1/2$ for $t<T$, since $V_0\subset B(o,2)$. The points $\widehat X_t(x)$, $x\in V_0$, $t\in[0,3]$, are in a compact set, and so $A_t$, $t<T$, is contained in a compact set. Since moreover $B(o,\frac32r_1)\subset N_t$, the solution $A_t$ stays in a compact subset of the domain of~\eqref{eq:ode}, it can be extended beyond $T$ if $T<3$, and by continuity $X_t$ is centred in a neighbourhood of $T$. For small $t$ the condition is satisfied, because $X_0$ is the inclusion. How small $\rho$ has to be does not depend on $T$. So the largest $T$ is $3$, and the claim holds on $[0,3]$ by continuity.
\end{proof}

\subsection{Conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Let $\rho_n\to0$ be a sequence for which the previous results hold. By Lemma~\ref{lem:ends} there are $A_n\in\Isom^+(\HH^3)$ with $X_{3}=A_n\circ\widetilde\Psi$ for $\rho=\rho_n$, where $X_3$ is normalized as in Proposition~\ref{prop:displace}. Let $R\ge2$. On $B(o,R)$ the function $\ell$ is at least $\log\cot(r/2)-R$, and $r\to0$. Hence for large $n$ we have $\ell\geq l_2+C$ on $B(o,R)$ for each fixed $C$, $\partial N^\sharp\cap B(o,R)=\partial N\cap B(o,R)$, and these points have distance at least $1$ from $Y_0$. By Lemma~\ref{lem:smoothing} and Lemma~\ref{lem:J}(b) $\widetilde\Psi=J=I$ on $\partial N\cap B(o,R)$. Proposition~\ref{prop:displace} gives
\begin{equation}\label{eq:final}
\sup\{d(A_n(I(x)),x):x\in\partial N\cap B(o,R)\}\le C(R)\,\eps_{\rho_n}^{1/4}\to0 .
\end{equation}
Thus $A_n(I(x_0))$ is bounded, and a subsequence of $A_n$ converges to an isometry $A_\infty$. By~\eqref{eq:final} $A_\infty\circ I=\id$ on $\partial N$. Let $A=A_\infty^{-1}$. Then $A=I$ on $\partial N$ and $A(\partial N)=\partial N'$. The convex sets $A(N)$ and $N'$ have the same boundary $\partial N'$. The interior of each of them is a component of $\HH^3\setminus\partial N'$, and near a point of $\partial N'$ it lies on the side determined by the sign of the second fundamental form, which is not zero. It follows that $A(N)=N'$.

We have $\gamma'\circ A=\gamma'\circ I=\gamma$ on $\partial N$. The set $\partial N=\gamma^{-1}(U)$ is dense in $\partial_0N$, because the complement of $U$ has no interior points. Therefore $\gamma'A=\gamma$ on $\partial_0N$. If we composed $N'$ with a reflection at the beginning, we compose $A$ with it. If $A_1$ is another isometry with these properties, $A_1=A$ on $\partial N$. An isometry of $\HH^3$ that is the identity on $\partial N$ is the identity or a reflection in a plane that contains $\partial N$. The second case is impossible, since $\partial N$ is strictly convex; hence $A_1=A$.
\end{proof}

\section{Existence}\label{sec:exist}

In this section we prove Theorem~\ref{thm:exist}. We do not use Theorem~\ref{thm:main}(b), and no property of the area of $L$ is used. From~\ref{P} we use only that every metric of curvature larger than $-1$ is realized.

Let $L\subsetneq\Sph$ be closed with at least three points, and let $h$ be a tame metric on $U=\Sph\setminus L$ with $K_h\ge-1+\eps$, $\eps<1$. Uniform constants depend only on the data of $h$ and on $L$.

\subsection{Metrics on an approximating surface}\label{sec:approxmetric}
Let $N_0$ be the convex set of Lemma~\ref{lem:N0}, let $\cG_0\colon\partial N_0\to U$ be its normal map, and let $g_{\partial N_0}$ be the metric of $\partial N_0$. Let
\[
\widetilde h=\cG_0^*h .
\]
\begin{lemma}\label{lem:htilde}
The metric $\widetilde h$ on $\partial N_0$ is comparable to $g_{\partial N_0}$, and its covariant derivatives with respect to $g_{\partial N_0}$ are bounded, with uniform constants.
\end{lemma}
\begin{proof}
Let $x\in\partial N_0$ and $\zeta=\cG_0(x)$. By Lemma~\ref{lem:tU}(d) $\diam_{c_x}(L)\ge c^{-1}$, and by Lemma~\ref{lem:tU}(a),(b) $c^{-1}c_x\le t_U\le4c_x$ on the $c_x$-disc of radius $1$ with centre $\zeta$. In a stereographic coordinate $w$ for $c_x$ with $w(\zeta)=0$ we have $h=e^{2u}|dw|^2$ there, with $|u|\le c$ and $\Delta u=-K_he^{2u}$. The derivatives of $K_h$ with respect to $h$ are bounded. By Lemma~\ref{lem:conf} all derivatives of $u$ are bounded on a smaller disc. By~\eqref{eq:bg} the surface $\partial N_0$ is near $x$ a graph with bounded derivatives, and the map $\cG_0$ from a disc of a fixed radius around $x$ in $\partial N_0$ to this disc has bounded derivatives in terms of $c_x$. By Lemma~\ref{lem:bilip} it is bi-Lipschitz. This proves the claim.
\end{proof}

We fix $x_0\in\partial N_0$, a point $o\in B(x_0,1)$ and $r_1>0$ as in Section~\ref{sec:setting}. Let $\rho$ be small, let $D_i$ be the discs~\eqref{eq:Di} for $L$, where $\kappa\in(0,1/72]$ is a fixed universal constant, and let $\Gamma^*$, $\Gamma$, $\Lambda$ be as in Section~\ref{sec:discs}. Let $N_0^\sharp$ be the convex set of Proposition~\ref{prop:approx} for $N_0$, with the metric $g_{\partial N_0^\sharp}$ of $\partial N_0^\sharp$ and with the normal map $\cG_0^\sharp$. Let
\[
Y_2=\Gamma^*(\partial N^\sharp_0\cap E\cap\{\ell\le l_0\})\subset\partial N_0^\sharp .
\]
On $\partial N_0^\sharp\cap E\setminus Y_2$ the surfaces $\partial N_0^\sharp$ and $\partial N_0$ agree. There $\widetilde h$ is defined, and we extend it to $\partial N_0^\sharp\setminus Y_2$ by $\Gamma^*$. Let $\eta_1,\eta_2$ be smooth $\Gamma^*$-invariant functions on $\partial N_0^\sharp$ with values in $[0,1]$ such that $\eta_1=1$ on $\{\dist(\cdot,Y_2)\le1\}$ and $\eta_1=0$ on $\{\dist(\cdot,Y_2)\ge2\}$, with bounded derivatives, and $\eta_2=1$ on $\{\dist(\cdot,Y_2)\le2\}$ and $\eta_2=0$ on $\{\dist(\cdot,Y_2)\ge\rho_*+3\}$, with derivatives of each order $k\ge1$ bounded by $C_k/\rho_*$. Let
\[
h_\rho=e^{2S_0\eta_2}\bigl(\eta_1g_{\partial N_0^\sharp}+(1-\eta_1)\widetilde h\bigr) .
\]
As in the proof of Proposition~\ref{prop:path} we can choose uniform constants $S_0$ and $\rho_*$ such that $K_{h_\rho}\ge-1+\frac12\min(\eps,1)$. In fact, on $\{\eta_1>0\}$ we have $\eta_2=1$, and the curvature is at least $-e^{-2S_0}C_1\ge-\frac12$; on the complement the metric in the bracket is $\widetilde h$, which has curvature at least $-1+\eps$. The metric $h_\rho$ is $\Gamma^*$-invariant, comparable to $g_{\partial N_0^\sharp}$, and has bounded derivatives and a lower bound for the injectivity radius, by the argument in the proof of Proposition~\ref{prop:path}(a). All constants are uniform. For fixed $R$ and small $\rho$ we have
\begin{equation}\label{eq:hrho}
\partial N_0^\sharp\cap B(o,R)=\partial N_0\cap B(o,R),\qquad h_\rho=\widetilde h\ \text{ on this set},
\end{equation}
because $\ell$ is large on $B(o,R+\rho_*+4)$.

\subsection{Closed surfaces and uniform geometry}
The set $\Mb=N_0^\sharp/\Gamma$ is a handlebody of genus $m-1\ge2$. By~\ref{P} there is a marked domain that induces $h_\rho$ on $\partial\Mb$. As in Section~\ref{sec:realize} it is given by a representation $\chi_\rho$ of $\Gamma$ and an equivariant embedding $X_\rho\colon\partial N_0^\sharp\to\HH^3$ with $X_\rho^*g=h_\rho$ onto the boundary of a $\chi_\rho(\Gamma)$-invariant convex set $N_\rho$ with $N_\rho/\chi_\rho(\Gamma)$ compact. Let $\cG_\rho$ be the normal map of $N_\rho$ and $\Lambda_\rho=\partial_\infty N_\rho$. After composition with an isometry we may assume $X_\rho(x_0)=x_0$.

The proof of Proposition~\ref{prop:unif} applies with $N_0^\sharp$, $h_\rho$, $X_\rho$ in the place of $N^\sharp$, $h_t$, $X_t$, because it uses only the bounds of the metric and the theorem of Ahlfors~\cite{Ahl66}, which holds for every $\kappa$. Therefore with uniform constants $N_\rho$ satisfies~\eqref{eq:bg} and is of hull type with a constant $R_1$, and there is a $q_*$-quasiconformal homeomorphism $w_\rho$ of $\Sph$ with
\begin{equation}\label{eq:wrho}
w_\rho\circ\cG_0^\sharp=\cG_\rho\circ X_\rho\ \text{ on }\partial N_0^\sharp,\qquad w_\rho(\Lambda)=\Lambda_\rho ,
\end{equation}
which is $d$-normalized at $(x,X_\rho(x))$ for all $x\in\partial N_0^\sharp$, in particular at $(x_0,x_0)$. By Lemma~\ref{lem:frames}, as in Lemma~\ref{lem:centred}(b),
\begin{equation}\label{eq:proper}
C^{-1}d_o(x)-C\le d_o(X_\rho(x))\le Cd_o(x)+C\qquad(x\in\partial N_0^\sharp) .
\end{equation}

\subsection{The limit}
\begin{proof}[Proof of Theorem~\ref{thm:exist}]
By~\ref{Q2} there is a sequence $\rho_n\to0$ such that $w_{\rho_n}$ converges uniformly to a quasiconformal homeomorphism $w$ of $\Sph$. By~\eqref{eq:proper} and~\eqref{eq:hrho} the maps $X_{\rho_n}$ are bounded on compact subsets of $\partial N_0$. Since the metrics $h_{\rho_n}$ and the shape operators of $\partial N_{\rho_n}$ are bounded with all derivatives, we may assume that $X_{\rho_n}$ converges smoothly on compact subsets to an isometric immersion $X\colon(\partial N_0,\widetilde h)\to\HH^3$. We may also assume that the closures of $N_{\rho_n}$ in the closed ball converge in the Hausdorff sense, in the projective model, to a compact convex set, and we denote by $N$ its intersection with $\HH^3$. We write $n$ in the place of $\rho_n$.

\emph{Step 1: the ideal boundary.} The limit set $\Lambda$ of $\Gamma$ depends on $n$. By Lemma~\ref{lem:walls}(b) and~\ref{D2} its Hausdorff distance from $L$ is at most $8\rho_n$. Therefore $\Lambda_n=w_n(\Lambda)$ converges to $L_\infty:=w(L)$, and $\hull(\Lambda_n)\to\hull(L_\infty)$. It follows that $\hull(L_\infty)\subset N$, and that all points of $N$ have distance at most $R_1$ from $\hull(L_\infty)$. Hence $\partial_\infty N=L_\infty$. By Lemma~\ref{lem:width}(a) $N$ contains a ball around a point of $\hull(L_\infty)$; thus $N$ is a closed convex set with interior points.

\emph{Step 2: the boundary.} Let $y$ be an interior point of $N$. Then a ball of a fixed radius around $y$ is contained in $N_n$ for large $n$. It follows that the points of $\partial N$ are exactly the limits in $\HH^3$ of sequences $y_n\in\partial N_n$. Thus $X(\partial N_0)\subset\partial N$. Let $y\in\partial N$ be the limit of $y_n=X_n(x_n)$. By~\eqref{eq:proper} the points $x_n$ are bounded, and by~\eqref{eq:hrho} a subsequence converges to a point $x\in\partial N_0$. Consequently $y=X(x)$, and $X(\partial N_0)=\partial N$. By~\eqref{eq:proper} $X$ is proper. Suppose that $X(x)=X(x')$. Then $d(X_n(x),X_n(x'))\to0$. By Lemma~\ref{lem:width}(c) for $N_n$ the distance of $x$ and $x'$ for the metric $h_{\rho_n}$ tends to zero. These metrics are complete and comparable to $g_{\partial N_0^\sharp}$, so by~\eqref{eq:hrho} $x=x'$. Hence $X$ is an injective and proper immersion, an embedding onto the closed surface $\partial N$. Therefore $\partial N$ is smooth, and $X\colon(\partial N_0,\widetilde h)\to\partial N$ is an isometry.

\emph{Step 3: the map $\gamma$.} Let $\cG$ be the normal map of $N$. Since the exterior normals of $N_n$ at $X_n(x)$ converge to that of $N$ at $X(x)$, \eqref{eq:wrho} gives $w\circ\cG_0=\cG\circ X$ on $\partial N_0$. Let
\[
\gamma=w^{-1}\circ\hG\colon\partial_0N\to\Sph .
\]
This is a homeomorphism. On $\partial N$ we have $\gamma=\cG_0\circ X^{-1}$. Since $X$ is an isometry from $(\partial N_0,\cG_0^*h)$ to $\partial N$ and $\cG_0$ is an isometry from $(\partial N_0,\cG_0^*h)$ to $(U,h)$, $\gamma$ restricts to an isometry from $\partial N$ onto $(U,h)$. The map $\gamma\circ\hG^{-1}=w^{-1}$ is quasiconformal. So $(N,\gamma)$ is a quasiconformal realization of $(U,h)$. If $L$ has no interior points, then $\partial_\infty N=w(L)$ has no interior points, the first condition in the definition of boundary data is empty, and $(U,h)$ is a boundary data for $N$; the metric $h$ is complete by Lemma~\ref{lem:inj}.
\end{proof}
Theorem~\ref{thm:main}(a) follows, since a set of zero area has no interior points.

\section{Two convex sets with the same boundary data}\label{sec:neg}

\begin{proof}[Proof of Theorem~\ref{thm:neg}]
\emph{Step 1: the shear.} Let $\mathsf c\colon\R\to[0,1]$ be the Cantor function of $E$, with $\mathsf c=0$ on $(-\infty,0]$ and $\mathsf c=1$ on $[1,\infty)$. It is continuous and constant on each component of $\R\setminus E$. Let
\[
\mathsf S(x+iy)=x+i(y+\mathsf c(x)),\qquad\mathsf S(\infty)=\infty .
\]
Since $|\mathsf S(z)-z|\le1$, this is a homeomorphism of $\Sph$, with the inverse $x+iy\mapsto x+i(y-\mathsf c(x))$. It maps $L$ to $L$ and each component of $U$ to itself, where it is a translation. On $H_-=\{x<0\}$ it is the identity, and on $H_+=\{x>1\}$ it is $z\mapsto z+i$. By the theorem of Fubini $L$ has zero area.

\emph{Step 2: the metric.} Let $h_U$ be the hyperbolic metric of the components of $U$, and let $h_*=\sqrt2\,h_U$ as a length element; then $h_*$ has the curvature $-\frac12$. Since a round disc in $U$ is contained in one component, we have $t_U\ge h_U$. Let $z\in U$ and $\delta=\dist(z,L\setminus\{\infty\})$. Let $V$ be the component of $U$ that contains $z$. The segment from $z$ to a nearest point of $L\setminus\{\infty\}$ lies in $V$ except for its endpoint; hence this point lies on $\partial V$, and $\dist(z,\partial V\setminus\{\infty\})=\delta$. Then $t_U(z)\le2|dz|/\delta$, and $h_U(z)\ge|dz|/(2\delta)$ by the theorem of Koebe, since the components of $U$ are simply connected. Thus $h_U\le t_U\le4h_U$. Let $q_-=-1\in H_-$ and $q_+=2\in H_+$. Let $u$ be a smooth function on $U$ that vanishes outside $H_-\cup H_+$, that is a function of the $h_*$-distance from $q_-$ on $H_-$, with the support $\{d_{h_*}(\cdot,q_-)\le1\}$, and a function of the $h_*$-distance from $q_+$ on $H_+$, with the support $\{d_{h_*}(\cdot,q_+)\le2\}$. We choose $u$ so small that $h=e^{2u}h_*$ has curvature in $[-\frac34,-\frac14]$. Then $h$ is tame.

Let $T_\pm$ be the closure of $\{z\in H_\pm:K_h(z)\ne-\frac12\}$. This set is invariant under the rotations of $h_*$ around $q_\pm$, and it is contained in the closed $h_*$-disc around $q_\pm$ of radius $R_\pm$, with $R_-=1$ and $R_+=2$. It is not contained in a smaller concentric disc. In fact, otherwise $K_h=-\frac12$ on an annulus $\{R'<d_{h_*}(\cdot,q_\pm)\}$ with $R'<R_\pm$. There $u$ is a radial solution of $\Delta_{h_*}u=\frac12(e^{2u}-1)$ that vanishes for large distances. By the uniqueness for ordinary differential equations $u=0$ on this annulus, a contradiction. Therefore the closed disc of radius $R_\pm$ around $q_\pm$ is the unique smallest closed $h_*$-disc that contains $T_\pm$.

\emph{Step 3: the convex sets.} The metric $\mathsf S_*h$ is smooth on $U$. Since $\mathsf S$ is on each component a translation that preserves this component, $\mathsf S_*t_U=t_U$, and $\mathsf S_*h$ is tame. By Theorem~\ref{thm:exist} there are quasiconformal realizations $(N_1,\gamma_1)$ of $(U,h)$ and $(N_2,\gamma_2)$ of $(U,\mathsf S_*h)$. The homeomorphism $\mathsf S^{-1}\circ\gamma_2\colon\partial_0N_2\to\Sph$ maps $\partial N_2$ isometrically onto $(U,h)$. The sets $\partial_\infty N_1$ and $\partial_\infty N_2$ have no interior points, since they are homeomorphic to $L$ by homeomorphisms $\gamma_i\circ\hG_i^{-1}$ of $\Sph$. Hence $(U,h)$ is a boundary data for $N_1$ and for $N_2$.

\emph{Step 4: the sets are not congruent.} Suppose that there is an isometry $A$ of $\HH^3$ with $A(N_1)=N_2$. It may reverse the orientation. Let
\[
\Theta=\mathsf S^{-1}\circ\gamma_2\circ A\circ\gamma_1^{-1},\qquad M=\mathsf S\circ\Theta=\gamma_2\circ A\circ\gamma_1^{-1} .
\]
These are homeomorphisms of $\Sph$ that map $U$ onto $U$, and $\Theta$ is an isometry of $(U,h)$. Let $\hG_i$ be the extended normal map of $N_i$. Then $\hG_2\circ A=A\circ\hG_1$ on $\partial_0N_1$, where $A$ also denotes the M\"obius or anti-M\"obius map on $\Sph$. It follows that
\[
M=(\gamma_2\hG_2^{-1})\circ A\circ(\gamma_1\hG_1^{-1})^{-1} ,
\]
and $M$ is quasiconformal, up to the orientation. On each component of $U$ the map $\Theta$ is conformal or anticonformal, since it is an isometry of a conformal metric, and so is $M$. As $L$ has zero area, $M$ or the composition of $M$ with a reflection is $1$-quasiconformal. Thus $M$ is a M\"obius or an anti-M\"obius map, and $M(U)=U$.

The components of $U$ that are round discs are $H_-$ and $H_+$; the other components are strips, which are not round discs. Consequently $M$ permutes $H_-$ and $H_+$. Since $\mathsf S$ preserves each component of $U$, $\Theta=\mathsf S^{-1}M$ permutes the components of $U$ in the same way as $M$; in particular it maps $H_-\cup H_+$ onto itself. Suppose that $\Theta(H_-)=H_+$. The map $\Theta|_{H_-}$ is conformal or anticonformal, so it is an isometry for $h_*$ and for $h$. It maps $T_-$ to $T_+$, but the smallest discs that contain these sets have different radii, a contradiction. This shows that $\Theta(H_\pm)=H_\pm$, and by the uniqueness of the smallest discs $\Theta(q_\pm)=q_\pm$. Therefore
\[
M(q_-)=\mathsf S(q_-)=q_-=-1,\qquad M(q_+)=\mathsf S(q_+)=q_++i=2+i .
\]
The closures of $H_-$ and $H_+$ in $\Sph$ meet only in $\infty$; hence $M(\infty)=\infty$, and $M(z)=\alpha z+\beta$ or $M(z)=\alpha\bar z+\beta$. Since $M$ preserves $H_-$ and $H_+$, it preserves the lines $\{x=0\}$ and $\{x=1\}$, and it follows that $M(z)=z+ib$ or $M(z)=\bar z+ib$ with $b\in\R$. From $M(-1)=-1$ we get $b=0$, and then $M(2)=2$. This contradicts $M(2)=2+i$.
\end{proof}

\begin{remark}\label{rem:squares}
Let $(a_j,b_j)$ be the bounded components of $\R\setminus E$, and let $L_1$ be the union of $L$ and of all segments $[a_j,b_j]\times\{k(b_j-a_j)\}$, $k\in\Z$. This is a closed set of zero area, because the segments accumulate only at $L$. The components of $U_1=\Sph\setminus L_1$ are $H_-$, $H_+$ and open squares, and therefore $U_1$ is a disjoint union of uniform quasidisks. Let $h_1$ be the metric on $U_1$ that is defined as $h$ above, with the hyperbolic metric of the components of $U_1$ and with the same function $u$ on $H_-\cup H_+$. Let $U_2=\mathsf S(U_1)$. The map $\mathsf S$ is a translation on each component of $U_1$, so $\mathsf S_*h_1$ is a tame metric on $U_2$. Theorem~\ref{thm:exist} gives quasiconformal realizations $(N_1,\gamma_1)$ of $(U_1,h_1)$ and $(N_2,\gamma_2)$ of $(U_2,\mathsf S_*h_1)$. As in Step~3 $(U_1,h_1)$ is a boundary data for both sets. If $A(N_1)=N_2$, then the map $M=\gamma_2A\gamma_1^{-1}$ is a M\"obius or anti-M\"obius map with $M(U_1)=U_2$. The components of $U_1$ and of $U_2$ that are round discs are $H_-$ and $H_+$, and the end of Step~4 applies without change to $\Theta=\mathsf S^{-1}M$ on $H_-\cup H_+$. Consequently $N_1$ and $N_2$ are not congruent. The metric $h_1$ satisfies the hypotheses of~\cite[Thm.~1.7]{Sch21}.
\end{remark}

In both examples the realization $(N_2,\mathsf S^{-1}\gamma_2)$ of $(U,h)$ is not quasiconformal, by Theorem~\ref{thm:main}(b).

\section{Proofs of the corollaries}\label{sec:cor}

\begin{proof}[Proof of Corollary~\ref{cor:remov}]
The existence is Theorem~\ref{thm:main}(a). Let $N$ be a convex set with the boundary data $(U,h)$ and the homeomorphism $\gamma$. By Lemmas~\ref{lem:inj} and~\ref{lem:bg} $N$ satisfies~\eqref{eq:bg}, since the boundary is isometric to $(U,h)$. Hence $\hG\circ\gamma^{-1}$ is a homeomorphism of $\Sph$ that is on $U$ the composition of a conformal or anticonformal map with a map of dilatation at most $1+b_1$. It preserves or reverses the orientation on all of $\Sph$. Since $L$ is removable, it is quasiconformal, and $(N,\gamma)$ is a quasiconformal realization. The uniqueness is Theorem~\ref{thm:main}(b).
\end{proof}

\begin{remark}\label{rem:pog}
Let $L\subsetneq\Sph$ be closed with at least three points, and let $h$ be a tame metric on $U=\Sph\setminus L$. The smoothness of $\partial N$ need not be assumed in Definition~\ref{def:qc}, Theorem~\ref{thm:main}(b) and Corollary~\ref{cor:remov}. Let $N\subset\HH^3$ be a closed convex set, and let $\gamma\colon\partial_0N\to\Sph$ be a homeomorphism that maps each component of $\partial N$ with its intrinsic metric isometrically onto a component of $(U,h)$, with $\gamma(\partial N)=U$. Then $N$ has interior points. Otherwise $\partial_0N$ would be a subset of a closed disc, and no such subset is homeomorphic to $\Sph$. In the projective model $\partial N$ is an open subset of the boundary of a compact convex set with interior points. Therefore $\partial N$ is a topological surface, and its components $\Sigma_i$ are open in $\partial N$. There may be infinitely many of them, and the component $\gamma(\Sigma_i)$ of $U$ may have any connectivity.

We show that $\Sigma_i$ is the boundary of a closed convex set. The nearest point projection from $\{d(\cdot,N)=1\}$ to $\partial N$ is continuous, surjective and proper, hence closed. Its fibres are connected, because the exterior normal vectors at a point of $\partial N$ form a convex cone that contains no line. Hence the preimage of $\Sigma_i$ is connected, open and closed, and it is a component of $\{d(\cdot,N)=1\}$. The nearest point projection and the distance from $N$ identify $\HH^3\setminus N$ with $\{d(\cdot,N)=1\}\times(0,\infty)$. So exactly one component $O_i$ of $\HH^3\setminus N$ is projected to $\Sigma_i$, and $\partial O_i=\Sigma_i$. The set $C_i=\HH^3\setminus O_i$ is convex. Otherwise there is a segment with endpoints in $C_i$ that meets $O_i$. A component of its intersection with $O_i$ is an open segment with endpoints in $\partial O_i\subset N$, and it is therefore contained in $N$, a contradiction.

Thus $C_i$ is a closed convex set with interior points and with the connected boundary $\Sigma_i$. This surface is complete by Lemma~\ref{lem:inj}, and it is homeomorphic to a domain in $\Sph$. By Pogorelov's regularity theorem~\cite[Ch.~V, Sec.~8, Thm.~1]{Pog73} the boundary of such a set is smooth and strictly convex wherever its intrinsic metric is a smooth Riemannian metric of curvature larger than $-1$. The theorem is quoted in~\cite[pp.~2--3]{Zha26b} for closed convex sets whose boundary is homeomorphic to a domain in $\Sph$, without a condition on the connectivity. Therefore every $\Sigma_i$ is smooth, and $\partial N$ is smooth. By the theorem of Myers and Steenrod $\gamma|_{\partial N}$ is a smooth isometry. Hence $(N,\gamma)$ is a realization of $(U,h)$.

The argument applies also to Theorem~\ref{thm:quasi}. Let $N\subset\HH^3$ be a closed convex set with interior points whose ideal boundary is a Jordan curve $C$. In the projective model the closure of $N$ is a compact convex set with the boundary $\partial N\cup C$. It follows that $\partial N$ has exactly two components, and both are discs. Suppose that these components with their intrinsic metrics are isometric to $(\Delta,h^+)$ and $(\Delta,h^-)$ with admissible metrics $h^\pm$. These metrics are complete, and their curvature is larger than $-1$. As above each component is the boundary of a closed convex set with interior points, and it is smooth by Pogorelov's theorem; thus $\partial N$ is smooth. The isometries are smooth by the theorem of Myers and Steenrod, and by Lemma~\ref{lem:sidesq} they have boundary maps.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:klein}]
\emph{Existence.} Let $(N,\gamma)$ be a quasiconformal realization of $(\Omega,h)$, and let $w=\hG\circ\gamma^{-1}$, $X=\gamma^{-1}|_\Omega$. Then $\cG X=w$ on $\Omega$. Let $g\in G$. Since $g$ maps $\Omega$ to $\Omega$ and is an isometry of $h$, the pair $(N,g\circ\gamma)$ is again a quasiconformal realization of $(\Omega,h)$. By Theorem~\ref{thm:main}(b) there is a unique isometry $\chi(g)$ of $\HH^3$ with $\chi(g)N=N$ and $\gamma\circ\chi(g)=g\circ\gamma$. By uniqueness $\chi$ is a homomorphism. From $\hG\chi(g)=\chi(g)\hG$ we get $\chi(g)=wgw^{-1}$ on $\Sph$, and $X g=\chi(g)X$ on $\Omega$. If $\chi(g)=1$, then $g=\id$ on $\Sph$ and $g=1$. The group $\chi(G)$ is discrete, because a sequence $\chi(g_n)\to1$ satisfies $g_n=w^{-1}\chi(g_n)w\to\id$ uniformly on $\Sph$. The limit set is $w(\Lambda)$, because it is the smallest non-empty closed invariant subset of $\Sph$ for a non-elementary group.

\emph{Uniqueness.} Let $(w',\chi',N',X')$ be another quadruple. Then $\partial N'=X'(\Omega)$ and $\cG'(\partial N')=w'(\Omega)$, so $\partial_\infty N'=w'(\Lambda)$. Let $\gamma'=w'^{-1}\circ\hG'$. This is a homeomorphism from $\partial_0N'$ to $\Sph$, on $\partial N'$ it is $X'^{-1}$, and $\gamma'\hG'^{-1}=w'^{-1}$ is quasiconformal. Therefore $(N',\gamma')$ is a quasiconformal realization of $(\Omega,h)$, and there is $A$ with $A(N)=N'$ and $\gamma'A=\gamma$. Hence $X'=AX$, $w'=\hG'\gamma'^{-1}=\hG'A\gamma^{-1}=A\hG\gamma^{-1}=Aw$, and $\chi'(g)=w'gw'^{-1}=A\chi(g)A^{-1}$.
\end{proof}

We now consider uniformly perfect sets. A closed set $L\subset\Sph$ with at least two points is \emph{uniformly perfect} if there is a constant $M$ such that every ring domain in $\Sph\setminus L$ that separates two points of $L$ has modulus at most $M$, see~\cite{BP78,Pom79}. The modulus of $\{a<|\zeta|<b\}$ is $\frac1{2\pi}\log\frac ba$. For example, connected closed sets with at least two points are uniformly perfect.

\begin{lemma}\label{lem:up}
Let $L\subsetneq\Sph$ be uniformly perfect with the constant $M$, let $U=\Sph\setminus L$, and let $h_U$ be the hyperbolic metric of the components of $U$, as a length element. There is a constant $C=C(M)$ with
\begin{equation}\label{eq:up}
h_U\le t_U\le C\,h_U .
\end{equation}
If $\eps>0$ and $\mathsf k\colon U\to[-1+\eps,-\eps]$ is locally constant, the metric $|\mathsf k|^{-1/2}h_U$ is tame.
\end{lemma}
\begin{proof}
For one domain in $\C$ the comparison~\eqref{eq:up} follows from the theorem of Beardon and Pommerenke~\cite{BP78}. They prove that the product of the density of the hyperbolic metric and of the distance from the boundary is bounded from below if and only if the boundary is uniformly perfect. We give a short argument, because $U$ may have infinitely many components and $C$ has to be the same for all of them.

The complement of two points contains ring domains of arbitrarily large modulus that separate these points. Hence $L$ has at least three points, and the components of $U$ are hyperbolic. A round disc in $U$ is contained in one component of $U$, and by the lemma of Schwarz $h_U\le t_U$.

Let $z\in U$. We choose a coordinate with $\infty\in L$, and we may assume that $0$ is a point of $L\setminus\{\infty\}$ nearest to $z$ and that $|z|=1$. The disc of radius $1$ around $z$ is contained in $U$, so $t_U(z)\le2|dz|$. Let $R=e^{\pi(M+1)}$. The modulus of $\{R^{-1}<|\zeta|<R\}$ is $M+1$, and this ring domain separates $0$ and $\infty$. Therefore it contains a point $b\in L$. Let $\lambda(\zeta)|d\zeta|$ be the hyperbolic metric of $\C\setminus\{0,1\}$. The component of $U$ that contains $z$ is a subset of $\C\setminus\{0,b\}$. By the lemma of Schwarz
\[
h_U(z)\ge|b|^{-1}\lambda(z/b)\,|dz|\ge R^{-1}\lambda(z/b)\,|dz| .
\]
We have $R^{-1}<|z/b|<R$ and $z\ne b$. The function $\lambda$ is positive and continuous on $\{R^{-1}\le|\zeta|\le R\}\setminus\{1\}$, and it tends to infinity at $1$. So it has a positive lower bound there that depends only on $R$. This proves~\eqref{eq:up}.

The metric $|\mathsf k|^{-1/2}h_U$ is smooth, conformal and comparable to $h_U$, and hence to $t_U$. Its curvature is $\mathsf k\ge-1+\eps$, which is constant on each component of $U$. Thus the derivatives of the curvature are zero, and the metric is tame.
\end{proof}

\begin{lemma}\label{lem:ext}
Let $G$ be a non-elementary finitely generated Kleinian group with $\Omega\ne\emptyset$, let $w$ be a quasiconformal deformation of $G$, and let $\varphi\colon\Omega\to w(\Omega)$ be a quasiconformal homeomorphism that is $\chi_w$-isotopic to $w|_\Omega$. Then the map that is $\varphi$ on $\Omega$ and $w$ on $\Lambda$ is a quasiconformal homeomorphism of $\Sph$.
\end{lemma}
\begin{proof}
Let $\omega=w^{-1}\circ\varphi$. This is a quasiconformal homeomorphism of $\Omega$, with a dilatation $q$, that is joined with the identity by an isotopy $\omega_s$ of homeomorphisms of $\Omega$ that commute with $G$. In particular $\omega$ preserves the components of $\Omega$. We show that $\omega$ moves the points by a bounded distance for the hyperbolic metric $h_\Omega$ of the components.

Let $V$ be a component of $\Omega$, $\Delta\to V$ the universal covering by the unit disc, and $\mathcal F$ the group of all lifts to $\Delta$ of the elements of the stabilizer of $V$ in $G$. By Ahlfors's finiteness theorem~\cite{Ahl64,Ber67} the quotient $\Delta/\mathcal F=V/\mathrm{Stab}_G(V)$ has finite hyperbolic area. Hence $\mathcal F$ is a Fuchsian group for which the fixed points of hyperbolic elements are dense in the unit circle. We lift the isotopy to $\Delta$, beginning with the identity, and obtain at the end a lift $\widetilde\omega$ of $\omega$. The lifted isotopy commutes with $\mathcal F$, because this holds at the beginning. Therefore $\widetilde\omega$ is a $q$-quasiconformal homeomorphism of $\Delta$ that commutes with $\mathcal F$. Its extension to the unit circle fixes the attracting fixed points of the hyperbolic elements of $\mathcal F$, and hence it is the identity on the circle. The $q$-quasiconformal homeomorphisms of $\Delta$ with this property form a compact set that is invariant under conjugation with automorphisms of $\Delta$. It follows that the hyperbolic distance of $\zeta$ and $\widetilde\omega(\zeta)$ is at most a constant $C(q)$ for all $\zeta\in\Delta$.

Hence each $z\in\Omega$ is joined with $\omega(z)$ by a curve whose length for $h_\Omega$ is at most $C(q)$. The set $\Lambda$ is uniformly perfect by a theorem of Pommerenke~\cite{Pom84}. We choose a coordinate with $\infty\in\Lambda$, and let $\delta$ be the Euclidean distance from $\Lambda\setminus\{\infty\}$. By~\eqref{eq:up} and~\eqref{eq:qh} $h_\Omega\ge C^{-1}|dz|/\delta$. Since $\delta$ is $1$-Lipschitz, $|\log\delta|$ varies along the curve by a bounded amount, and $|z-\omega(z)|\le C\delta(z)$. So $\omega(z)\to p$ if $z\in\Omega$ tends to a finite point $p$ of $\Lambda$. With another coordinate the same holds for $p=\infty$. Thus $\omega$, extended by the identity on $\Lambda$, is a continuous bijection of $\Sph$, and hence a homeomorphism. It is quasiconformal on $\Sph\setminus\Lambda$ and equal to the quasiconformal map $\id$ on $\Lambda$. We now choose a coordinate with $\infty\in\Omega$ and apply a lemma of Rickman, see~\cite[Lemma~2]{DH85}, to a neighbourhood of the compact set $\Lambda$ in $\C$ that $\omega$ maps into $\C$. Consequently $\omega$ is quasiconformal on $\Sph$, and the composition with $w$ is the map in the lemma.
\end{proof}
For torsion-free groups Lemma~\ref{lem:ext} follows from an extension theorem of Maskit~\cite{Mas71}, which is quoted in~\cite[Sec.~7.2]{CM04}. The steps of the proof above, bounded displacement and extension by the identity, are also in~\cite[Prop.~2.3 and Cor.~2.4]{EM88} for one domain. We have given the proof because we allow torsion.

The lemma shows that $\mathcal T(\Omega/G)$ is the Teichm\"uller space of the orbifold $\Omega/G$. In fact, every quasiconformal homeomorphism from $\Omega/G$ onto another orbifold with a conformal structure is given, up to a conformal map, by a $G$-invariant Beltrami coefficient on $\Omega$. We extend the coefficient by zero to $\Lambda$ and obtain a quasiconformal deformation of $G$. Let $w$ and $w'$ be quasiconformal deformations, and let $c\colon w(\Omega)\to w'(\Omega)$ be a conformal homeomorphism such that $cw|_\Omega$ and $w'|_\Omega$ are $\chi_{w'}$-isotopic. By the lemma, applied to $w'$ and $\varphi=cw|_\Omega$, the map $c$ extends to a quasiconformal homeomorphism of $\Sph$. Since it is conformal outside $w(\Lambda)$, which has zero area, it is a M\"obius transformation, and $w$ and $w'$ are equivalent in the sense of Section~\ref{sec:intro}.

\begin{proof}[Proof of Corollary~\ref{cor:fg}]
(a) The limit set is uniformly perfect by a theorem of Pommerenke~\cite{Pom84}. It has zero area by~\cite[Thm.~0.5]{CG06}, see the remarks after Corollary~\ref{cor:klein}. By Ahlfors's finiteness theorem~\cite{Ahl64,Ber67} $\Omega/G$ has finitely many components. Hence $\mathsf k$ has finitely many values, and Lemma~\ref{lem:up} applies.

(b) The group $G_f=\chi_f(G)$ is a non-elementary finitely generated Kleinian group with the limit set $f(\Lambda)$. The metric $h_f$ is $G_f$-invariant, and it is tame by~(a), applied to $G_f$ and $\mathsf k\circ f^{-1}$. Let $(\widehat w,\widehat\chi,N,X)$ be the quadruple of Corollary~\ref{cor:klein} for $G_f$ and $h_f$. After composition with a reflection we may assume that $\widehat w$ preserves the orientation. Let $w=\widehat wf$ and $Y=X$. Then $\chi_w(g)=\widehat\chi(\chi_f(g))$ for $g\in G$, so $w$ is a quasiconformal deformation of $G$, $\chi_w(g)N=N$, $\partial_\infty N=\widehat w(f(\Lambda))=w(\Lambda)$ and $Yfg=X\chi_f(g)f=\chi_w(g)Yf$. Moreover $\cG Yf=\widehat wf=w$ on $\Omega$.

(c) Let first $f'=f$. It is sufficient to compare an arbitrary triple $(w',N',Y')$ for $f$ with the triple $(w,N,Y)$ that was constructed in~(b); two arbitrary triples are then related by the composition of one of the isometries with the inverse of the other one. Let $\varphi=\cG'Y'f$ on $\Omega$, where $\cG'$ is the normal map of $N'$. The surface $\partial N'$ is isometric to $(f(\Omega),h_f)$, and $h_f$ is tame. By Lemmas~\ref{lem:inj} and~\ref{lem:bg} $N'$ satisfies~\eqref{eq:bg}, so $\cG'$ is quasiconformal. The isometry $Y'$ is conformal or anticonformal on each component. Since $\varphi$ is isotopic to $w'|_\Omega$, it preserves the orientation. Thus $\varphi$ is a quasiconformal homeomorphism from $\Omega$ to $w'(\Omega)$, and it is $\chi_{w'}$-isotopic to $w'|_\Omega$. By Lemma~\ref{lem:ext} the map $w_1$ that is $\varphi$ on $\Omega$ and $w'$ on $\Lambda$ is a quasiconformal homeomorphism of $\Sph$, and $w_1g=\chi_{w'}(g)w_1$ for $g\in G$. Let $\widehat w'=w_1f^{-1}$ and $\widehat\chi'(\chi_f(g))=\chi_{w'}(g)$. Then $\cG'Y'=\widehat w'$ on $f(\Omega)$, and $(\widehat w',\widehat\chi',N',Y')$ is a quadruple as in Corollary~\ref{cor:klein} for $G_f$ and $h_f$. Consequently there is an isometry $A$ with $\widehat w'=A\widehat w$ and $N'=A(N)$. As $\widehat w$ and $\widehat w'$ preserve the orientation, so does $A$. We get $w_1=Aw$, and $Aw|_\Omega=\varphi$ is $\chi_{w'}$-isotopic to $w'|_\Omega$.

Now let $f'$ be equivalent to $f$, and let $A_0\in\Isom^+(\HH^3)$ be such that $A_0f|_\Omega$ and $f'|_\Omega$ are $\chi_{f'}$-isotopic. Then $A_0$ is an isometry from $(f(\Omega),h_f)$ to $(f'(\Omega),h_{f'})$, because an isotopy preserves the components. Let $Y''=Y'A_0$. Since $A_0fg=\chi_{f'}(g)A_0f$, we have $Y''fg=\chi_{w'}(g)Y''f$. The composition of the isotopy from $A_0f$ to $f'$ with $\cG'Y'$ shows that $\cG'Y''f$ and $\cG'Y'f'$ are $\chi_{w'}$-isotopic. So $(w',N',Y'')$ has the properties in~(b) for $f$, and the claim follows from the first case.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:jordan}]
(a) We choose a coordinate with $\infty\in\mathcal J$. The components of $U$ are simply connected. As in Step~2 of the proof of Theorem~\ref{thm:neg} the theorem of Koebe gives $h_U\le t_U\le4h_U$, where $h_U$ is the hyperbolic metric of the components. Since the curvature of $h$ is $K_\pm>-1$ on $U_\pm$ and its derivatives are zero, $h$ is tame. The curve $\mathcal J$ has no interior points, and Theorem~\ref{thm:exist} applies.

(b) A removable curve has zero area, see~\cite[Prop.~5.7 and its proof]{You15}, and this is Corollary~\ref{cor:remov}.

(c) Bishop calls a Jordan curve $\mathcal J_0$ flexible if its images under homeomorphisms of $\Sph$ that are conformal outside $\mathcal J_0$ are dense in the set of all Jordan curves, in a certain sense. They prove that such curves exist~\cite[Thm.~2]{Bis94}. Let $\mathcal J_0$ be a flexible curve. By the theorem of Rodriguez~\cite[Thm.~1.1 and Cor.~1.4]{Rod26} there are homeomorphisms $\phi_1$ and $\phi_2$ of $\Sph$ that are conformal outside $\mathcal J_0$ and for which $\mathcal J_1=\phi_1(\mathcal J_0)$ has the Hausdorff dimension $1$ and $\mathcal J_2=\phi_2(\mathcal J_0)$ has the Hausdorff dimension $\frac32$. So $\mathcal J_1$ and $\mathcal J_2$ have zero area. The homeomorphism $\mathsf S=\phi_2\phi_1^{-1}$ of $\Sph$ maps $\mathcal J_1$ to $\mathcal J_2$ and is conformal on $U=\Sph\setminus\mathcal J_1$; in other words, the two curves have the same conformal welding.

Let $K_\pm$ and the metric $h$ on $U$ be as in the corollary, for $\mathcal J=\mathcal J_1$. Since $\mathsf S$ is conformal on $U$, it maps the hyperbolic metrics of the components of $U$ to those of the components of $\mathsf S(U)=\Sph\setminus\mathcal J_2$. Therefore $\mathsf S_*h$ is a metric as in the corollary for the curve $\mathcal J_2$, and it is tame by~(a). By~(a) there are quasiconformal realizations $(N_1,\gamma_1)$ of $(U,h)$ and $(N_2,\gamma_2)$ of $(\mathsf S(U),\mathsf S_*h)$. The homeomorphism $\mathsf S^{-1}\circ\gamma_2$ maps $\partial N_2$ isometrically onto $(U,h)$, and $\partial_\infty N_1$ and $\partial_\infty N_2$ are Jordan curves. Therefore $(U,h)$ is a boundary data for $N_1$ and for $N_2$.

Suppose that there is an isometry $A$ of $\HH^3$ with $A(N_1)=N_2$. Let $\hG_i$ be the extended normal map of $N_i$. Then $\hG_2A=A\hG_1$ on $\partial_0N_1$, and
\[
M=\gamma_2\circ A\circ\gamma_1^{-1}=(\gamma_2\hG_2^{-1})\circ A\circ(\gamma_1\hG_1^{-1})^{-1}
\]
is a homeomorphism of $\Sph$ that is quasiconformal, up to the orientation. It maps $\mathcal J_1=\gamma_1(\partial_\infty N_1)$ to $\mathcal J_2=\gamma_2(\partial_\infty N_2)$. On $U$ it is an isometry from $(U,h)$ to $(\mathsf S(U),\mathsf S_*h)$. Both metrics are conformal, so $M$ is conformal or anticonformal on each component of $U$. As $\mathcal J_1$ has zero area, $M$ or the composition of $M$ with a reflection is $1$-quasiconformal. Consequently $M$ is a M\"obius or an anti-M\"obius map. Such a map is bi-Lipschitz for the spherical metric and preserves the Hausdorff dimension. This is a contradiction, because $\mathcal J_1$ and $\mathcal J_2$ have different dimensions. Hence $N_1$ and $N_2$ are not congruent.
\end{proof}

\begin{remark}\label{rem:conj}
In the situation of Corollary~\ref{cor:fg} one can also consider the conjugacy classes of the representations $\chi_w$ alone. The map $[w]\mapsto[\chi_w]$ is surjective onto this set by definition. Two points of $\mathcal T(\Omega/G)$ have the same image if and only if they are of the form $[w]$ and $[w\omega]$, where $\omega$ is a quasiconformal deformation that commutes with $G$. Hence the set of the conjugacy classes is the quotient of $\mathcal T(\Omega/G)$ by the group of the classes of these $\omega$. This group is trivial if all components of $\Omega$ are simply connected~\cite{Ber70,Mas71,Kra72}, and then $[w]$ is determined by $[\chi_w]$. In general, let $\mathsf k$ be constant. If the triple $(w,N,Y)$ has the properties in Corollary~\ref{cor:fg}(b) for $f$, then $(w\omega,N,Y)$ has them for $f\omega$. So $[\chi_w]$ and the convex set depend only on the image in the quotient of the point $\tau$ of $\mathcal T(\Omega/G)$ that is given by $f$.
\end{remark}

\begin{remark}\label{rem:imcs}
A homeomorphism $\gamma\colon\partial_0N\to\Sph$ that is conformal on $\partial N$ and on the interior of $\partial_\infty N$ is called an induced metric conformal structure in~\cite[Def.~1.8]{Sch20}. Schlenker asks~\cite[Question~1.9]{Sch20} whether such a structure always exists and whether it is unique up to M\"obius transformations. After~\cite[Lemma~1.11]{Sch20} they remark that it is unique if $\gamma(\partial_\infty N)$ is conformally rigid, which means that every homeomorphism of $\Sph$ that is conformal outside this set is a M\"obius transformation, and that quasicircles have this property. We use removability in Corollary~\ref{cor:remov} in the same way. The assumption of conformal rigidity in the remark after~\cite[Lemma~1.11]{Sch20} cannot be omitted. In the proofs of Theorem~\ref{thm:neg} and Corollary~\ref{cor:jordan}(c) there are a convex set $N_2$ and two such structures $\gamma_2$ and $\mathsf S^{-1}\circ\gamma_2$ on $\partial_0N_2$, where $\mathsf S$ is not a M\"obius transformation. This shows that the uniqueness in~\cite[Question~1.9]{Sch20} does not hold in general without a condition of this kind.

If $N$ has bounded geometry and the frontier of $\partial_\infty N$ has positive area, there are infinitely many such structures on $\partial_0N$, of which no two are related by a M\"obius transformation. By the measurable Riemann mapping theorem there is for each $\nu\in L^\infty(\partial_\infty N)$ with $\norm\nu_\infty<1$ that vanishes on the interior of $\partial_\infty N$ a quasiconformal homeomorphism $p$ of $\Sph$ with the coefficient $\nu$ on $\partial_\infty N$ for which $p\circ\cG$ is conformal on $\partial N$. Then $p\circ\hG$ is such a structure, and different $\nu$ give structures that are not related by a M\"obius transformation.
Theorem~\ref{thm:imcs} shows that a structure of this kind always exists, and that one of them is canonical.
\end{remark}

\section{Quasicircles}\label{sec:qcirc}

In this section we prove the statements of Section~\ref{sec:quasicircles}. We use the notation introduced there.

\subsection{Conventions}\label{sec:qconv}
An orientation-preserving homeomorphism of $\Sone$ is \emph{$q$-quasisymmetric} if it has a $q$-quasiconformal extension to $\Delta$. A \emph{$q$-quasicircle} is the image of $\Sone$ under a $q$-quasiconformal homeomorphism of $\Sph$. Dilatations multiply under composition and are invariant under M\"obius transformations. Let $j(z)=1/\bar z$ be the reflection in $\Sone$.

Let $C$ be a $q$-quasicircle, $\Omega$ a component of $\Sph\setminus C$ and $R\colon\Delta\to\Omega$ a conformal map. Then $R$ extends to a $q^2$-quasiconformal homeomorphism of $\Sph$. In fact, let $C=F(\Sone)$ with $F$ $q$-quasiconformal and $F(\Delta)=\Omega$. The extension is $F\circ j\circ F^{-1}\circ R\circ j$ on $\Sph\setminus\Delta$. Quasicircles have zero area. They are removable: if a homeomorphism $f$ of $\Sph$ is quasiconformal outside $C=F(\Sone)$, then $f\circ F$ is quasiconformal outside $\Sone$, and hence quasiconformal.

\begin{lemma}\label{lem:regq}
A complete metric $h$ on $\Delta$ that is conformal to $h_\Delta$ and has curvature in $[-1+\eps,-\eps]$ is admissible if and only if the derivatives of $K_h$ of all orders with respect to $h$ are bounded.
\end{lemma}
\begin{proof}
If $h$ is admissible, the derivatives of $K_h$ are bounded by~\eqref{eq:confcurv}. Let conversely these derivatives be bounded, and let $h=e^{2u}h_\Delta$. By the lemma of Schwarz and Ahlfors and its extension by Yau $0\le u\le-\frac12\log\eps$, see~\cite[Lemma~3.2]{Sch21}. We move a given point to $0$ by an element of $\PSU$ and apply Lemma~\ref{lem:conf} on the disc $\{|z|<1/2\}$. It follows that all derivatives of $u$ are bounded.
\end{proof}

\subsection{Boundary maps and gluing maps}
\begin{lemma}\label{lem:sidesq}
Let $C$ be an oriented Jordan curve, and let $N$ be a convex set that spans $C$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The boundary of $N$ has exactly two components $\partial^\pm N=\cG^{-1}(\Omega^\pm)$. They are properly embedded discs, and they are complete.
\item Suppose that $\partial^+N$ and $\partial^-N$ are isometric to $(\Delta,h^+)$ and $(\Delta,h^-)$ with admissible metrics $h^\pm$. There is a constant $\alpha\ge1$ that depends only on the data of $h^+$ and $h^-$ with the following property. Let $\iota^\pm\colon(\Delta,h^\pm)\to\partial^\pm N$ be isometries. Then $\iota^\pm$ extends to a homeomorphism from $\overline\Delta$ onto $\partial^\pm N\cup C$. Let $\theta^\pm\colon\Sone\to C$ be its restriction. It preserves the orientation if and only if $\cG\iota^+$ preserves the orientation, for the sign $+$, or $\cG\iota^-$ reverses it, for the sign $-$. Suppose that this is the case, and let $R^+\colon\Delta\to\Omega^+$ be conformal and $R^-\colon\Delta\to\Omega^-$ anticonformal. Then $(\theta^\pm)^{-1}R^\pm$ is $\alpha$-quasisymmetric on $\Sone$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:normal} $\cG$ is a diffeomorphism from $\partial N$ onto $\Sph\setminus C=\Omega^+\cup\Omega^-$. The set $\partial N$ is closed in $\HH^3$.

(b) We apply Lemma~\ref{lem:inj} to the open set $\Delta\subset\Sph$. By the lemma of Schwarz $t_\Delta=h_\Delta$. The metric $h^\pm=e^{2u}h_\Delta$ has bounded curvature by~\eqref{eq:confcurv}, and $u$ is bounded. So $h^\pm$ is complete, and its injectivity radius is bounded from below. By~\eqref{eq:confcurv} the derivatives of its curvature are bounded. All these bounds depend only on the data. By Lemma~\ref{lem:bg}~\eqref{eq:bg} holds on $\partial N$ with constants that depend only on the data. Let $\alpha=1+b_1$. The dilatation of $\id+B$ is $(1+k_2)/(1+k_1)\le\alpha$.

We consider the sign $+$. By the theorem of Carath\'eodory a conformal map $R^+\colon\Delta\to\Omega^+$ extends to a homeomorphism from $\overline\Delta$ onto $\overline{\Omega^+}$. Suppose first that $\cG\iota^+$ preserves the orientation. The isometry $\iota^+$ is conformal or anticonformal. By Lemma~\ref{lem:normal}
\[
J=(\cG\iota^+)^{-1}\circ R^+\colon\Delta\to\Delta
\]
is an $\alpha$-quasiconformal homeomorphism. Therefore it extends to a homeomorphism of $\overline\Delta$, and $\cG\iota^+=R^+J^{-1}$ extends to a homeomorphism from $\overline\Delta$ onto $\overline{\Omega^+}$. The homeomorphism $\hG$ of Lemma~\ref{lem:normal} maps $\partial^+N\cup C$ onto $\overline{\Omega^+}$ and is the identity on $C$. Thus $\iota^+=\hG^{-1}R^+J^{-1}$ extends to a homeomorphism from $\overline\Delta$ onto $\partial^+N\cup C$, and $\theta^+=R^+J^{-1}$ on $\Sone$. Hence $(\theta^+)^{-1}R^+=J$ on $\Sone$, which is $\alpha$-quasisymmetric. Since $\Delta$ is to the left of $\Sone$ and $\Omega^+$ to the left of $C$, the boundary map of a homeomorphism from $\overline\Delta$ to $\overline{\Omega^+}$ preserves the orientation if and only if the homeomorphism does. If $\cG\iota^+$ reverses the orientation, we compose $\iota^+$ with $z\mapsto\bar z$ and replace $h^+$ by its pull-back, which has the same data. This changes the orientation behaviour of $\cG\iota^+$ and of $\theta^+$ at the same time and gives the other case. For the sign $-$ the proof is the same, with anticonformal $R^-$, because $\Omega^-$ is to the right of $C$.
\end{proof}

\begin{lemma}\label{lem:glue}
Let $N$ be a convex set that spans an oriented Jordan curve $C$, with isometries $\iota^\pm\colon(\Delta,h^\pm)\to\partial^\pm N$, admissible metrics $h^\pm$ and the gluing map $\Phi=(\theta^-)^{-1}\theta^+$. Let $\alpha$ be the constant of Lemma~\ref{lem:sidesq}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $C$ is a $q$-quasicircle, then $\Phi$ is $\alpha^2q^2$-quasisymmetric.
\item If $\Phi$ is $q$-quasisymmetric, then $C$ is an $\alpha^2q$-quasicircle.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $R^+\colon\Delta\to\Omega^+$ be conformal and $R^-\colon\Delta\to\Omega^-$ anticonformal, and let $\phi=(R^-)^{-1}R^+\colon\Sone\to\Sone$. Then
\begin{equation}\label{eq:factor}
\Phi=\bigl((\theta^-)^{-1}R^-\bigr)\circ\phi\circ\bigl((\theta^+)^{-1}R^+\bigr)^{-1} .
\end{equation}
By Lemma~\ref{lem:sidesq} the first and the last factor are $\alpha$-quasisymmetric.

(a) Let $C=F(\Sone)$ with a $q$-quasiconformal homeomorphism $F$ of $\Sph$. After composition with $z\mapsto1/z$ we may assume that $F(\Delta)=\Omega^+$. The maps $(R^+)^{-1}F$ and $(R^-)^{-1}Fj$ are $q$-quasiconformal homeomorphisms of $\Delta$. Their boundary maps are $(R^+)^{-1}F$ and $(R^-)^{-1}F$. Hence $\phi=\bigl((R^-)^{-1}F\bigr)\circ\bigl((R^+)^{-1}F\bigr)^{-1}$ is $q^2$-quasisymmetric, and~\eqref{eq:factor} gives the claim.

(b) By~\eqref{eq:factor} $\phi$ is $\alpha^2q$-quasisymmetric. Let $G$ be an $\alpha^2q$-quasiconformal extension of $\phi$ to $\Delta$. Let $F=R^+$ on $\overline\Delta$ and $F=R^-Gj$ on $\Sph\setminus\Delta$. On $\Sone$ the two definitions agree, since $R^-\phi=R^+$. So $F$ is a homeomorphism of $\Sph$. It preserves the orientation and is $\alpha^2q$-quasiconformal outside $\Sone$. Since a circle is removable for quasiconformal homeomorphisms, $F$ is $\alpha^2q$-quasiconformal, and $C=F(\Sone)$.
\end{proof}

\begin{lemma}\label{lem:weld}
Let $h^+$ and $h^-$ be admissible metrics on $\Delta$, and let $\Phi$ be a quasisymmetric homeomorphism of $\Sone$. There are an oriented quasicircle $C_0$ with the complementary components $\Omega_0^\pm$, a conformal map $R^+\colon\Delta\to\Omega_0^+$ and an anticonformal map $R^-\colon\Delta\to\Omega_0^-$, whose extensions to $\overline\Delta$ satisfy $(R^-)^{-1}R^+=\Phi$ on $\Sone$ and preserve the orientations of $\Sone$ and $C_0$. The metric $h$ on $U=\Sph\setminus C_0$ that is the image of $h^+$ under $R^+$ and of $h^-$ under $R^-$ is tame.
\end{lemma}
\begin{proof}
Let $Q$ be a quasiconformal extension of $\Phi$ to $\Delta$. By~\ref{Q1} there is a quasiconformal homeomorphism $w$ of $\Sph$ that is conformal on $\Delta$ and has on $\Sph\setminus\Delta$ the Beltrami coefficient of $jQj$. Let $C_0=w(\Sone)$, oriented by $w$, let $R^+=w|_\Delta$ and $R^-=w\circ j\circ Q^{-1}$ on $\Delta$. Then $R^+\colon\Delta\to\Omega_0^+$ is conformal, and $R^-=w\circ(jQj)^{-1}\circ j\colon\Delta\to\Omega_0^-$ is anticonformal. On $\Sone$ we have $R^-=w\Phi^{-1}$, so $(R^-)^{-1}R^+=\Phi$.

For $z\in U$ we choose a coordinate with $\infty\in C_0$. As in Step~2 of the proof of Theorem~\ref{thm:neg} it follows that $h_U\le t_U\le4h_U$, where $h_U$ is the hyperbolic metric of the components. Therefore $h$ is comparable to $t_U$. By~\eqref{eq:confcurv} $K_h$ and its derivatives with respect to $h$ are bounded. Hence $h$ is tame.
\end{proof}

\subsection{Uniqueness and existence}
\begin{proof}[Proof of Theorem~\ref{thm:quasi}]
Let $\Phi=(\theta^-)^{-1}\theta^+=(\theta'^-)^{-1}\theta'^+$ be the common gluing map. It is quasisymmetric by Lemma~\ref{lem:glue}(a). Let $C_0$, $R^\pm$, $U$ and $h$ be as in Lemma~\ref{lem:weld}. The set $C_0$ has zero area. Let $\gamma=R^\pm(\iota^\pm)^{-1}$ on $\partial^\pm N\cup C$. The two definitions agree on $C$, since $R^+(\theta^+)^{-1}=R^-\Phi(\theta^+)^{-1}=R^-(\theta^-)^{-1}$. So $\gamma$ is a homeomorphism from $\partial_0N$ to $\Sph$, and $(N,\gamma)$ is a realization of $(U,h)$. In the same way we define $\gamma'$ with $N'$ and $\iota'^\pm$. As $C_0$ is removable, both realizations are quasiconformal, by the proof of Corollary~\ref{cor:remov}. By Theorem~\ref{thm:main}(b) there is an isometry $A$ with $A(N)=N'$ and $\gamma'A=\gamma$, that is, $A\iota^\pm=\iota'^\pm$ and $A\theta^\pm=\theta'^\pm$. In particular $C'=A(C)$ is a quasicircle. The isometry preserves the orientation, because it maps $\partial^+N$ to $\partial^+N'$ and $\theta'^+=A\theta^+$, where $\theta^+$ and $\theta'^+$ preserve the orientations of the unit circle, $C$ and $C'$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:unmarked}]
We replace $\iota'^+$ by $\iota'^+k^{-1}$ and $\iota'^-$ by $\iota'^-g$. The new gluing map of $N'$ is $g^{-1}\Phi'k^{-1}=\Phi$, and Theorem~\ref{thm:quasi} applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:exist}]
\emph{Existence.} Let $C_0$, $R^\pm$, $U$ and $h$ be as in Lemma~\ref{lem:weld}. By Theorem~\ref{thm:exist} there is a quasiconformal realization $(N,\gamma)$ of $(U,h)$. After a reflection of $\HH^3$ we may assume that $\gamma\hG^{-1}$ preserves the orientation. Since $\hG$ is the identity on $\partial_\infty N$, $C=\partial_\infty N$ is the image of $C_0$ under the quasiconformal homeomorphism $\hG\gamma^{-1}$ of $\Sph$. Therefore $C$ is a quasicircle, and we orient it by this map. The map $\hG\gamma^{-1}$ maps $\Omega_0^\pm$ to $\Omega^\pm$, and so $\gamma^{-1}(\Omega_0^\pm)=\partial^\pm N$. The maps $\iota^\pm=\gamma^{-1}R^\pm$ are isometries from $(\Delta,h^\pm)$ onto $\partial^\pm N$. Their boundary maps are $\theta^\pm=\gamma^{-1}R^\pm|_{\Sone}$, they preserve the orientations, and the gluing map is $(\theta^-)^{-1}\theta^+=(R^-)^{-1}R^+=\Phi$.

\emph{Uniqueness.} Let $N$ and $N'$ be two convex sets with these properties for the same $h^\pm$ and $\Phi$. By Lemma~\ref{lem:glue}(b) the curves that they span are quasicircles, and the claim is Theorem~\ref{thm:quasi}.
\end{proof}

\subsection{Constant curvature}
\begin{lemma}\label{lem:convex}
Let $C$ be an oriented Jordan curve and $K_+,K_-\in(-1,0)$. There is exactly one convex set $N$ that spans $C$ for which $\partial^\pm N$ has the constant curvature $K_\pm$. It satisfies $\partial^+N=S^+_{K_+}(C)$ and $\partial^-N=S^-_{K_-}(C)$.
\end{lemma}
\begin{proof}
Let $\mathcal U^\pm$ be the component of $\HH^3\setminus\hull(C)$ on the side of $\Omega^\pm$. These two open sets are disjoint. Let $K\in(-1,0)$. The nearest point projection shows that $\HH^3\setminus N_K(C)$ is homeomorphic to $\partial N_K(C)\times(0,\infty)$. Hence it has exactly two components $O_K^+$ and $O_K^-$, and $\partial O_K^\pm=S_K^\pm(C)$. The set $O_K^\pm$ is connected, it does not meet $\hull(C)$, and it contains points near $S_K^\pm(C)$. Since $S_K^\pm(C)\subset\mathcal U^\pm$ by~\ref{R}, it follows that
\begin{equation}\label{eq:sides}
O_K^\pm\cup S_K^\pm(C)\subset\mathcal U^\pm .
\end{equation}

We show that $\HH^3\setminus O_K^+$ is convex. Let $x,y$ be points of this set, and suppose that the segment $[x,y]$ meets $O_K^+$. Let $I$ be a component of $[x,y]\cap O_K^+$. It is an open segment, and its endpoints are in $\partial O_K^+=S_K^+(C)\subset N_K(C)$. Since $N_K(C)$ is convex, $I\subset N_K(C)$. This is a contradiction, because $N_K(C)$ and $O_K^+$ are disjoint. In the same way $\HH^3\setminus O_K^-$ is convex.

\emph{Existence.} Let $N=(\HH^3\setminus O_{K_+}^+)\cap(\HH^3\setminus O_{K_-}^-)$. This is a closed convex set. By~\eqref{eq:sides} the closures of $O^+_{K_+}$ and $O^-_{K_-}$ in $\HH^3$ are disjoint. Consequently $\partial N$ is the disjoint union of $S^+_{K_+}(C)$ and $S^-_{K_-}(C)$. The set $N$ contains $N_{K_+}(C)\cap N_{K_-}(C)$, and so a neighbourhood of $\hull(C)$. Let $x\in N$. If $x\notin\mathcal U^-$, then $x\notin O^-_{K_+}$ by~\eqref{eq:sides}, and $x\in N_{K_+}(C)$. If $x\in\mathcal U^-$, then $x\notin O^+_{K_-}$, and $x\in N_{K_-}(C)$. So $N\subset N_{K_+}(C)\cup N_{K_-}(C)$, and the ideal boundary of $N$ is $C$. An exterior normal ray that begins in $S^\pm_{K_\pm}(C)$ does not meet $\hull(C)\subset N$ and begins in $\mathcal U^\pm$. Therefore it ends in $\Omega^\pm$, and $\partial^\pm N=S^\pm_{K_\pm}(C)$.

\emph{Uniqueness.} Let $N$ be as in the lemma. We have $\hull(C)\subset N$. Let $p\in\partial^+N$. The open half-space bounded by the tangent plane at $p$ that contains the exterior normal ray does not meet $N$, and so it does not meet $\hull(C)$. Since it is connected and the ray ends in $\Omega^+$, it is contained in $\mathcal U^+$, and $p\notin\mathcal U^-$. The surfaces $\partial^\pm N$ are complete and simply connected by Lemma~\ref{lem:sidesq}(a), and they have the constant curvature $K_\pm$; hence they are isometric to $\Delta_{K_\pm}$. By Lemma~\ref{lem:sidesq}(b) $\partial^+N\cup C$ is homeomorphic to a closed disc with the boundary $C$. Thus $\partial^+N$ is a properly embedded surface that spans $C$, and by~\ref{R} it is one of the surfaces $S^\pm_{K_+}(C)$. Since $S^-_{K_+}(C)\subset\mathcal U^-$, we get $\partial^+N=S^+_{K_+}(C)$. In the same way $\partial^-N=S^-_{K_-}(C)$. The closure of $N$ in the closed ball of the projective model is the convex hull of $\partial N\cup C$, and therefore $N$ is determined by $\partial N$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:const}]
(a) This is Theorem~\ref{thm:quasi} for $h^\pm=|K_\pm|^{-1}h_\Delta$, $N(C)$ and $N(C')$.

(b) This is Corollary~\ref{cor:unmarked}, since $\Isom^+(h^\pm)=\PSU$.

(c) If $\Phi_{C,K_+,K_-}=\Phi_{C',K_+,K_-}$, then (a) gives $A$ with $A\theta^+=\theta'^+$. Here (a) is applied in the upper half-plane, which is conjugate to $\Delta$ by a M\"obius transformation. Both maps fix $0,1,\infty$, and so does $A$. Hence $A=\id$ and $C=C'$. Let $\Phi\in\T$. The metrics $|K_\pm|^{-1}h_\Delta$ are admissible, and Corollary~\ref{cor:exist} gives a quasicircle $C$ and a convex set $N$ that spans $C$, whose boundary components have the curvatures $K_+$ and $K_-$ and whose gluing map is $\Phi$. By Lemma~\ref{lem:convex} $\partial^\pm N=S^\pm(C)$. Since $\Phi$ fixes $0,1,\infty$, the maps $\theta^+$ and $\theta^-$ agree at these points, and after a M\"obius transformation both fix $0,1,\infty$. So $\Phi=\Phi_{C,K_+,K_-}$.

(d) The map sends an embedding $f$ of the circle with image $C$, oriented by $f$, to the classes of $u^\pm=(\theta^\pm)^{-1}f$ modulo composition with $\PSU$ from the left. Here $f$ is the restriction of a quasiconformal homeomorphism of $\Sph$. Let $R^\pm\colon\Delta\to\Omega^\pm$ be as in Lemma~\ref{lem:sidesq}. In $u^\pm=\bigl((\theta^\pm)^{-1}R^\pm\bigr)\circ\bigl((R^\pm)^{-1}f\bigr)$ the first factor is quasisymmetric by Lemma~\ref{lem:sidesq}, and the second one because $f$ is a parametrized quasicircle. Therefore $u^\pm$ is quasisymmetric.

\emph{Injectivity.} Suppose that $f$ and $f'$ define the same element of $\T\times\T$, and let $C'$ be the image of $f'$. We choose $\iota'^\pm$ such that $u'^\pm=u^\pm$. Then the gluing maps are $u^-(u^+)^{-1}=u'^-(u'^+)^{-1}$. With $A$ from (a), $Af=A\theta^+u^+=\theta'^+u'^+=f'$.

\emph{Surjectivity.} Let $(v^+,v^-)\in\T\times\T$. By (c) there is $C\in\mathcal{QC}$ with $\Phi_{C,K_+,K_-}=v^-(v^+)^{-1}$. Let $\theta^\pm$ be its boundary maps that fix $0,1,\infty$, and let $f=\theta^+v^+$. Then $(\theta^+)^{-1}f=v^+$ and $(\theta^-)^{-1}f=\Phi_{C,K_+,K_-}v^+=v^-$. It remains to show that $f$ is a parametrized quasicircle. By Lemma~\ref{lem:sidesq} the map $(R^+)^{-1}f=\bigl((\theta^+)^{-1}R^+\bigr)^{-1}v^+$ is quasisymmetric, so it extends to a quasiconformal homeomorphism of $\Sph$. By Section~\ref{sec:qconv} $R^+$ extends to such a homeomorphism as well, and so does $f$.
\end{proof}

\section{Ideal boundaries of positive area}\label{sec:pa}

In this section we prove the statements of Section~\ref{sec:posarea}. The uniqueness for equal coefficients is Proposition~\ref{prop:pauniq}; its proof occupies Sections~\ref{sec:pagood} to~\ref{sec:paenergy} and follows Sections~\ref{sec:compare} to~\ref{sec:energy}, with the changes that are necessary if $L$ has positive area. The existence of a realization with coefficient zero is proved in Section~\ref{sec:paexist}. The theorems and corollaries follow in Section~\ref{sec:paproofs}.

\begin{proposition}\label{prop:pauniq}
Let $L\subsetneq\Sph$ be closed with at least three points, and let $h$ be a tame metric on $U=\Sph\setminus L$. Let $(N,\gamma)$ and $(N',\gamma')$ be quasiconformal realizations of $(U,h)$ for which $w=\hG\gamma^{-1}$ and $w'=\hG'\gamma'^{-1}$ preserve the orientation and $\mu_w=\mu_{w'}$ almost everywhere on $L$. Then there is exactly one isometry $A$ of $\HH^3$ with $A(N)=N'$ and $\gamma'\circ A=\gamma$ on $\partial_0N$, and $w'=Aw$.
\end{proposition}

\subsection{Good and bad walls}\label{sec:pagood}
Until the end of Section~\ref{sec:paenergy} let $(N,\gamma)$ and $(N',\gamma')$ be as in Proposition~\ref{prop:pauniq}. We use the setting and the notation of Section~\ref{sec:setting}. In particular $L$ and $L'$ denote from now on the ideal boundaries of $N$ and $N'$, that is, the images under $w$ and $w'$ of the set $L$ in the proposition. We have $F=w'w^{-1}$, and $F(L)=L'$. Quasiconformal maps preserve sets of zero area, and $\mu_w=\mu_{w'}$ almost everywhere on $\Sph\setminus U$; therefore
\begin{equation}\label{eq:muF}
\mu_F=0\quad\text{almost everywhere on }L .
\end{equation}
The statements of Sections~\ref{sec:compare} to~\ref{sec:energy} before the proof of Theorem~\ref{thm:main}(b) do not use that $L$ has zero area, except Proposition~\ref{prop:displace}, whose proof needs $\eps_\rho\to0$. We may therefore use the others here, and Proposition~\ref{prop:paenergy}(c) replaces Proposition~\ref{prop:displace}.

We choose common constants for $N$ and $N'$: the smaller ones of the numbers $b_0,r_0,t_0$, the larger ones of the numbers $b_1,\beta_k,R_1$ and of the constants of the disc systems, and the same $l_1$ and $w$ in the proof of Proposition~\ref{prop:approx}. Then the functions $F_\Lambda$ and $F_{\Lambda'}$ in this proof are formed with the same kernel $k$ and the same number $R$. Let $\kappa$ be a number that is allowed in Lemmas~\ref{lem:modF} and~\ref{lem:gen}. We may take it smaller, depending only on $q$; this is used in Lemma~\ref{lem:pasum}.

Uniform constants are defined as in Section~\ref{sec:setting}. They depend on $N$, $N'$ and $F$, but not on $\rho$, $t$ and the points considered, and in addition not on the numbers $A$ and $\eta$ that are introduced below.

\begin{definition}\label{def:good}
Let $A\ge1$. An index $i\in\{1,\dots,m\}$ is \emph{$A$-good} (for the scale $\rho$) if
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item\label{G1} $L$ meets every disc of radius $\rho/A$ with centre in $D(\xi_i,A\rho)$;
\item\label{G2} there is a M\"obius transformation $S$ that preserves the orientation such that the $c_{x_i}$-distance of $S^{-1}F(z)$ and $z$ is at most $1/A$ for all $z\in\Sph$.
\end{enumerate}
Otherwise $i$ is \emph{$A$-bad}. A wall $Q=\gamma P_i$, $\gamma\in\Gamma^*$, is $A$-good or $A$-bad if $i$ has this property. The index $i$ is determined by $Q$, because $E$ is a fundamental domain; we call it the \emph{last letter} of $Q$.
\end{definition}
If $i$ is $A$-good, it is $A'$-good for $1\le A'\le A$. Whether $i$ is $A$-good depends on $N$, $F$, $\rho$, $\kappa$ and the set of the points $\xi_i$, but not on the choices in the construction of $F_1$. Let $b_A(\rho)$ be the total area of the discs $D(\xi_i,\rho)$ for all $A$-bad $i$.

\begin{lemma}\label{lem:padens}
For each $A\ge1$ we have $b_A(\rho)\to0$ for $\rho\to0$. Consequently there is a function $A(\rho)$ with $A(\rho)\to\infty$ and $b_{A(\rho)}(\rho)\to0$ for $\rho\to0$.
\end{lemma}
\begin{proof}
For $\xi\in\Sph$ let $Z_\xi$ be a stereographic coordinate for $c_o$ with $Z_\xi(\xi)=0$ and $Z_\xi(-\xi)=\infty$. At almost every point $\xi$ of $\Sph$ the map $F$ is differentiable with a derivative of positive determinant. By~\eqref{eq:muF} the derivative at almost every $\xi\in L$ is in the coordinates $Z_\xi$ and $Z_{F(\xi)}$ the multiplication by a complex number $a(\xi)\neq0$. Moreover almost every point of $L$ is a density point of $L$. For such $\xi$ let $S_\xi$ be the M\"obius transformation that is the multiplication by $a(\xi)$ in these coordinates.

Let $\delta>0$. By the theorem of Egorov and the regularity of the area there are a compact set $L_\delta\subset L$ with $\area(L\setminus L_\delta)<\delta$ and a function $\omega$ with $\omega(s)\to0$ for $s\to0$ such that for all $\xi\in L_\delta$ and all small $s>0$
\begin{equation}\label{eq:egorov}
|Z_\xi(S_\xi^{-1}F(z))-Z_\xi(z)|\le\omega(s)s\ \text{ if }|Z_\xi(z)|\le s,\qquad\area(D(\xi,s)\setminus L)\le\omega(s)s^2 .
\end{equation}
We show that for small $\rho$ each index $i$ for which $D(\xi_i,\rho)$ contains a point $\xi$ of $L_\delta$ is $A$-good.

A disc of radius $\rho/A$ with centre in $D(\xi_i,A\rho)$ is contained in $D(\xi,(A+2)\rho)$. If it does not meet $L$, its area is at most $\omega((A+2)\rho)(A+2)^2\rho^2$ by~\eqref{eq:egorov}. This is not possible for small $\rho$, and~\ref{G1} follows.

Suppose that~\ref{G2} fails for a sequence $\rho_n\to0$, for indices $i_n$ and points $\xi_n\in L_\delta\cap D(\xi_{i_n},\rho_n)$. Let $\zeta=Z_{\xi_n}/\rho_n$, and let $c^{(n)}=2|d\zeta|/(1+|\zeta|^2)$. This is the visual metric of a point whose distance from $x_{i_n}$ is bounded, because the distance of $\xi_n$ and $\xi_{i_n}$ is at most $\rho_n$ and $r/\rho_n$ is between $\kappa/2$ and $\kappa$. Hence $c^{(n)}$ and $c_{x_{i_n}}$ are comparable, with a uniform constant. Let $f_n$ be the map $S_{\xi_n}^{-1}F$ in the coordinate $\zeta$. By~\eqref{eq:egorov} $f_n\to\id$ uniformly on compact subsets of $\C$. The maps $f_n$ are $q$-quasiconformal homeomorphisms of $\C\cup\{\infty\}$, and for large $n$ the images of $0,1,-1$ have mutual distances bounded from below. By~\ref{Q2} every subsequence has a subsequence that converges uniformly to a homeomorphism of $\C\cup\{\infty\}$. This is the identity on $\C$, and hence everywhere. So $f_n\to\id$ uniformly for $c^{(n)}$ and for $c_{x_{i_n}}$, a contradiction.

For small $\rho$ the discs $D(\xi_i,\rho)$ with $A$-bad $i$ are therefore disjoint from $L_\delta$. They are disjoint from each other and contained in the closed $\rho$-neighbourhood of $L$, whose area tends to $\area(L)$. It follows that $\limsup_{\rho\to0}b_A(\rho)\le\area(L)-\area(L_\delta)\le\delta$ for every $\delta>0$. For the second statement choose a decreasing sequence $\rho_n\to0$ with $b_n(\rho)\le1/n$ for $\rho\le\rho_n$, and let $A(\rho)=n$ for $\rho_{n+1}<\rho\le\rho_n$.
\end{proof}

\begin{lemma}\label{lem:paneigh}
For every $C\ge0$ there is a uniform $C'\ge1$ with the following property. If $i$ is $A$-good with $A\ge C'$ and $d(x_i,x_j)\le C$, then $j$ is $A/C'$-good, and in~\textup{\ref{G2}} one can take the same $S$ for $j$ as for $i$.
\end{lemma}
\begin{proof}
Since $x_i$ and $x_j$ have the same distance from $o$ and lie on the rays from $o$ to $\xi_i$ and $\xi_j$, there is a uniform $C_2$ with $\dist(\xi_i,\xi_j)\le C_2\rho$. Let $C'=\max(1+C_2,e^C)$ and $A'=A/C'$. Then $A'+C_2\le A$, because $A-A/C'\ge C'-1\geq C_2$. Hence $D(\xi_j,A'\rho)\subset D(\xi_i,A\rho)$, and a disc of radius $\rho/A'$ contains the disc of radius $\rho/A$ with the same centre. This gives~\ref{G1} for $j$, and~\ref{G2} follows from $c_{x_j}\le e^Cc_{x_i}$.
\end{proof}

\subsection{The modified map near good walls}\label{sec:pamod}
In Step~1 of the proof of Lemma~\ref{lem:modF} a M\"obius transformation $A$ is chosen such that $\chi=A\psi$ is holomorphic in $\Delta$ with values in $\C$, $\chi(0)=0$ and $\chi'(0)=1$. There may be many such $A$, and the proof is valid for each of them.

\begin{lemma}\label{lem:panorm}
There is a uniform $A_{\mathrm g}\ge1$ such that for every $A_{\mathrm g}$-good index $i$ there is a choice of $A$ in Step~\textup{1} of the proof of Lemma~\textup{\ref{lem:modF}} for which in addition $\chi''(0)=0$. This $A$ is unique for given $\psi$.
\end{lemma}
\begin{proof}
A M\"obius transformation is determined by its derivatives of order at most two at a point, so $A$ is unique. Let $i$ be $A_n$-good for the scale $\rho_n$, where $A_n\to\infty$, and let $S$ be as in~\ref{G2}. The map $\phi$ from $\Delta$ to the interior of $D(\xi_i,\rho_n)$ extends to $\Sph$. Let $f_n=\phi^{-1}S^{-1}F\phi$. In the coordinate $z$ of $\phi$ the metric $2|dz|/(1+|z|^2)$ is the visual metric of a point at distance $\log\frac1\kappa$ from $x_i$. By~\ref{G2} $f_n\to\id$ uniformly on $\Sph$. Let $\Phi_n=(S\phi)^{-1}\psi$. Then $\tau=\psi^{-1}F\phi=\Phi_n^{-1}f_n$ on $\Sone$. We denote this homeomorphism by $\tau_n$. By Lemma~\ref{lem:circle} we may assume that $\tau_n$ converges uniformly to a homeomorphism $\tau_\infty$ with $E(\tau_\infty)(0)=0$, after passing to a subsequence. On $\Sone$ we have $\Phi_n=f_n\tau_n^{-1}\to\tau_\infty^{-1}$ uniformly. For large $n$ the function $\Phi_n$ is holomorphic on $\Delta$, continuous on $\overline\Delta$ and bounded, because it maps $\Delta$ onto $f_n(\Delta)$. By the maximum principle $\Phi_n$ converges uniformly on $\overline\Delta$ to a function $\Phi_\infty$ that is holomorphic in $\Delta$ and equal to $\tau_\infty^{-1}$ on $\Sone$. By the argument principle $\Phi_\infty$ is a M\"obius transformation that preserves $\Delta$. Since $E(\tau_\infty)=\Phi_\infty^{-1}$ fixes $0$, it is a rotation $z\mapsto az$ with $|a|=1$.

Let $\Phi_n(z)=\beta_0+\beta_1z+\beta_2z^2+\cdots$. Then $\beta_0\to0$, $\beta_1\to a$ and $\beta_2\to0$. Let
\[
u=\frac{\zeta-\beta_0}{\beta_1},\qquad B_n(\zeta)=\frac{u}{1+(\beta_2/\beta_1)u} .
\]
The M\"obius transformations $B_n$ converge to $\zeta\mapsto a^{-1}\zeta$ uniformly on $\Sph$, and for large $n$ they have no pole on $\Phi_n(\overline\Delta)$. The function $\chi=B_n\Phi_n$ is holomorphic in $\Delta$ with values in $\C$, and $\chi(z)=z+O(z^3)$ at $0$. Hence $A=B_n(S\phi)^{-1}$ is a choice with $\chi''(0)=0$. If the lemma were false, there would be a sequence of $A_n$-good indices with $A_n\to\infty$ for which no such choice exists, and this is a contradiction.
\end{proof}
From now on $F_1$ is constructed with $\chi''(0)=0$ for all $A_{\mathrm g}$-good indices, and as before for the others. All conclusions of Lemma~\ref{lem:modF} hold with the same constants, and so do the results of Sections~\ref{sec:compare} to~\ref{sec:energy}.

The next lemma describes the situation near a good wall. We consider sequences $\rho_n\to0$ and $A_n\to\infty$ and an $A_n$-good index $i_n$ for the scale $\rho_n$, with the map $S_n$ of~\ref{G2}. We write $x=x_{i_n}$ and $S=S_n$, and we omit the index $n$ also at the other objects. Let $o(1)$ denote quantities that tend to zero for $n\to\infty$. In the lemma and its proof distances, diameters and discs on $\Sph$ are those of $c_x$, and $C,C',\dots$ do not depend on $n$.

\begin{lemma}\label{lem:paframe}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every point of $\Sph$ has distance $o(1)$ from $L$ and from $S^{-1}L'$.
\item $\sup\dist(S^{-1}F_1,\id)=o(1)$.
\item For every $C$ there is $C'$ such that the following holds for large $n$. Let $\gamma=j_{i_1}\cdots j_{i_k}\in\Gamma^*$ be a reduced word such that $\gamma E$ or $S^{-1}\gamma'E'$ meets $B(x,C)$. Then $k\le C'$, $d(x,x_{i_a})\le C'$ for $1\le a\le k$, the points $\gamma^{\pm1}x$ and $S^{-1}\gamma'^{\pm1}Sx$ have distance at most $C'$ from $x$, and $\sup\dist(S^{-1}\gamma'S,\gamma)\le\delta_n$ with $\delta_n=o(1)$ that depends only on $C$ and $n$.
\item $\sup\dist(S^{-1}\widehat F,\id)=o(1)$. In particular the Hausdorff distance of $\Lambda$ and $S^{-1}\Lambda'$ is $o(1)$.
\item Let $C\ge1$. For large $n$ the ball $B(x,C)$ is contained in the interiors of $N$ and of $S^{-1}N'$, and $\gamma^{-1}p\in\operatorname{int}N$ for all $\gamma\in\Gamma^*$ and $p\in\gamma E\cap B(x,C)$. For large $n$ we have moreover
\[
\begin{aligned}
N^\sharp\cap B(x,C)&=\{F_\Lambda\le0\}\cap B(x,C),\\
S^{-1}N'^\sharp\cap B(x,C)&=\{F_{S^{-1}\Lambda'}\le0\}\cap B(x,C),
\end{aligned}
\]
the same holds for the boundaries and the zero sets, and $F_{S^{-1}\Lambda'}-F_\Lambda$ tends to zero on $B(x,C)$ uniformly with all derivatives.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By~\eqref{eq:visual} $c_x\le C\rho^{-1}c_o$. With~\ref{G1} every point of $D(\xi_i,A_n\rho)$, $i=i_n$, has distance at most $C/A_n$ from $L$. The complement of $D(\xi_i,A_n\rho)$ is empty or has diameter at most $C/A_n$, since it is contained in $\{|z_i|\ge C^{-1}A_n\}$. This proves the claim for $L$. By~\ref{G2} it holds for $S^{-1}L'=S^{-1}F(L)$.

(b) The maps $F$ and $F_1$ agree outside the discs $D(\xi_j,\rho)$, and there the claim is~\ref{G2}. The disc $D(\xi_j,\rho)=\{|z_j|\le1/\kappa\}$ has diameter at most $\delta(C)$ with $\delta(C)\to0$ for $C\to\infty$ if $d(x,x_j)\ge C$. The maps $S^{-1}F_1$ and $S^{-1}F$ map this disc onto the same set, which is by~\ref{G2} contained in the $o(1)$-neighbourhood of the disc. Hence $\dist(S^{-1}F_1(z),z)\le\delta(C)+o(1)$ for $z$ in such a disc.

It remains to consider the discs with $d(x,x_j)\le C$ for a fixed $C$. By Lemma~\ref{lem:paneigh} $j$ is $A_n/C'$-good with the same $S$. We use the notation of the proofs of Lemmas~\ref{lem:modF} and~\ref{lem:panorm} for the index $j$. For a subsequence $\Phi_n\to az$, $B_n\to a^{-1}\zeta$ and $\chi=B_n\Phi_n\to z$ uniformly on $\overline\Delta$. Further $\tau_n\to a^{-1}z$ on $\Sone$. The homeomorphisms $e=E(\tau_n)$ converge to $E(a^{-1}z)=a^{-1}z$, smoothly on compact subsets of $\Delta$ by~\ref{Q3}, and uniformly on $\overline\Delta$, because their extensions by reflection belong to a compact set by~\ref{Q2}. Therefore $f_0=\chi e$ converges to the rotation $a^{-1}z$, uniformly on $\Delta$ and smoothly on $\{|z|\le1/2\}$. It follows that $T$ and $Q$ converge to this rotation and $Y$ to the identity, and $f_1$ and $f_2$ converge to $a^{-1}z$ uniformly on $\Delta$. On $D(\xi_j,\rho)$ we have $F_1=S\phi B_n^{-1}f_2\phi^{-1}$, and consequently $\phi^{-1}S^{-1}F_1\phi=B_n^{-1}f_2\to\id$ uniformly on $\Delta$. As every subsequence has such a subsequence, and as the visual metrics that belong to $\phi$ and to $x$ are comparable, (b) follows.

(c) \emph{Step 1.} We show that for each $C$ there is $C_1=C_1(C)$ such that for large $n$ each of the inequalities $d(x,P_j)\le C$ and $d(x,S^{-1}P_j')\le C$ implies $d(x,x_j)\le C_1$. For $P_j$ this is Claim~1 in the proof of Lemma~\ref{lem:gen}(d). If a round disc $D$ is small, the distance of $x$ from the plane over $\partial D$ is large, and conversely the disc $D_j$ is small if $d(x,P_j)$ is large, since $x\in E$. By (b) the disc $S^{-1}D'_j=S^{-1}F_1(D_j)$ is contained in the $o(1)$-neighbourhood of $D_j$. If $C_1$ is large and $d(x,x_j)>C_1$, then $d(x,P_j)$ is large, the disc $S^{-1}D'_j$ is small, and $d(x,S^{-1}P'_j)>C$.

\emph{Step 2.} If $d(x,x_j)\le C$, the radius of $D_j$ is bounded from below, and $S^{-1}D'_j$ is a round disc whose Hausdorff distance from $D_j$ is $o(1)$ by~(b). Therefore $\sup\dist(S^{-1}j'_jS,j_j)=o(1)$, and $d(S^{-1}j_j'Sy,j_jy)=o(1)$ uniformly on bounded sets of points $y$ around $x$.

\emph{Step 3.} Let $\gamma=j_{i_1}\cdots j_{i_k}$ be as in~(c), $\gamma_a=j_{i_1}\cdots j_{i_a}$, and let $p$ be a point of $\gamma E\cap B(x,C)$ or of $S^{-1}\gamma'E'\cap B(x,C)$. In the first case the walls $\gamma_{a-1}P_{i_a}$, $1\le a\le k$, separate $p$ from $E$, or contain $p$, and $x\in E$. Hence they meet $[x,p]$, and their distance from $x$ is at most $C$. In the second case we consider the walls $S^{-1}\gamma'_{a-1}P'_{i_a}$. By Step~2, applied to $j=i_n$, the distance of $x$ from $S^{-1}E'$ is $o(1)$. A wall that separates $p$ from $S^{-1}E'$ meets $[x,p]$ or a segment of length $o(1)$ from $x$ to $S^{-1}E'$, and so its distance from $x$ is at most $C+1$. By Lemma~\ref{lem:walls}(a), applied to both groups, $k$ is bounded. We show by induction that $d(\gamma_a^{-1}x,x)\le K_a$ with constants $K_a$ and $K_0=0$. From $d(\gamma_{a-1}^{-1}x,P_{i_a})\le C+1$ and $d(\gamma_{a-1}^{-1}x,x)\le K_{a-1}$ we get $d(x,P_{i_a})\le C+1+K_{a-1}$. By Step~1 $d(x,x_{i_a})$ is bounded, and
\[
d(\gamma_a^{-1}x,x)=d(j_{i_a}\gamma_{a-1}^{-1}x,x)\le d(\gamma_{a-1}^{-1}x,x)+2d(x,P_{i_a})
\]
is bounded as well. The same argument applies to $S^{-1}\Gamma'^*S$. The bounds for the letters give the bounds for $\gamma^{\pm1}x$ and $S^{-1}\gamma'^{\pm1}Sx$. The word $\gamma$ is a product of at most $C'$ reflections $j_j$ with $d(x,x_j)\le C'$, which are in a compact set, and the last statement follows from Step~2.

(d) Every disc $D_Q$ of generation $k$ is the ideal boundary of a half-space whose distance from $x$ is at least $k\log8$, by Lemma~\ref{lem:walls}(a). Its diameter is at most $C8^{-k}$. Let $\eps>0$. If $D_Q$ has diameter at least $\eps$ and $Q=\gamma P_j$ with a reduced word $\gamma j_j$, then $Q$ meets a ball $B(x,C(\eps))$, and so do the adjacent chambers $\gamma E$ and $\gamma j_jE$. By~(c) $\gamma$ is a word of bounded length in letters $i_a$ for which $d(x,x_{i_a})$ is bounded, and $\sup\dist(S^{-1}\gamma'S,\gamma)=o(1)$ uniformly for these words.

Let $z\in\Sph$. Suppose first that $z$ is contained in a disc $D_Q$ of diameter less than $\eps$. We take such a disc of minimal generation $k$, with $Q=\gamma P_j$, $\gamma=j_{i_1}\cdots j_{i_k}$. If $k\ge1$, the disc of generation $k-1$ that contains $D_Q$ has diameter at least $\eps$, and it belongs to the wall $j_{i_1}\cdots j_{i_{k-1}}P_{i_k}$. The preceding remark shows that $\gamma$ is a word as in~(c) with a constant that depends on $\eps$. By Lemma~\ref{lem:Fhat} $\widehat F(D_Q)=\gamma'\widehat F(D_j)=\gamma'F_1(D_j)$, and
\[
S^{-1}\widehat F(D_Q)=(S^{-1}\gamma'S)(S^{-1}F_1(D_j))
\]
is contained in the $o(1)$-neighbourhood of $\gamma(D_j)=D_Q$ by~(b) and~(c), uniformly in $z$. Hence $\dist(S^{-1}\widehat F(z),z)\le\eps+o(1)$. Suppose now that all discs $D_Q$ that contain $z$ have diameter at least $\eps$. Then their generations are bounded, and $z\notin\Lambda$, because a point of $\Lambda$ is contained in discs of every generation. It follows that $z\in\gamma(\Sph\setminus\bigcup_j\operatorname{int}D_j)$ with a word $\gamma$ as in~(c), again with a constant that depends on $\eps$, and
\[
S^{-1}\widehat F(z)=(S^{-1}\gamma'S)(S^{-1}F_1)(\gamma^{-1}z),\qquad\dist(S^{-1}\widehat F(z),z)=o(1)
\]
uniformly in $z$. Since $\eps$ is arbitrary, the first claim follows, and the second one is a consequence, because $\widehat F(\Lambda)=\Lambda'$.

(e) Let $C$ be given. Suppose that for infinitely many $n$ there is $y=y_n\in\partial N$ with $d(x,y)\le C$. By Lemma~\ref{lem:normal} $\Delta(y,\cG(y))$ does not meet $L$, and it contains a disc for $c_x$ whose radius is bounded from below. This contradicts (a). Thus $\partial N\cap B(x,C)=\emptyset$ for large $n$. By (a) $\hull(L)$ meets $B(x,1)$, and therefore $B(x,C)$ is contained in the interior of $N$. In the same way it is contained in the interior of $S^{-1}N'$.

Let $\gamma\in\Gamma^*$ and $p\in\gamma E\cap B(x,C)$. By~(c) $d(\gamma^{-1}p,x)\le d(p,x)+d(x,\gamma x)\le C+C'$, and the statement before, for $C+C'+1$ in the place of $C$, shows that $\gamma^{-1}p\in\operatorname{int}N$ for large $n$. In the same way we get $\gamma'^{-1}Sp\in\operatorname{int}N'$ for $p\in S^{-1}\gamma'E'\cap B(x,C)$.

Let $\Phi$ and $\lambda$ be the functions in the proof of Proposition~\ref{prop:approx}; then $N^\sharp=\{\Phi\le0\}$, $\partial N^\sharp=\{\Phi=0\}$, and $\Phi$ and $F_\Lambda$ are $\Gamma^*$-invariant. We consider a point $p'\in E\cap\operatorname{int}N$. If $\lambda=0$ near $p'$, then $\Phi=F_\Lambda$ near $p'$. Otherwise $p'$ is in the closure of $\{\lambda>0\}$, and both $F_N$ and $F_\Lambda$ are negative at $p'$, by Step~4 of that proof. Hence $\Phi(p')<0$ and $F_\Lambda(p')<0$. Consequently $\Phi$ and $F_\Lambda$ have the same sign at $p'$, and if one of them vanishes at $p'$, they agree near $p'$ in $E$. With $p'=\gamma^{-1}p$ we obtain the statements for $N^\sharp$. Those for $N'^\sharp$ follow in the same way, because $F_{\Lambda'}\circ S=F_{S^{-1}\Lambda'}$ by the invariance under isometries of the integral that defines this function.

By Lemma~\ref{lem:walls}(b) $\Lambda$ contains a point in $\{|z_i|\le1/8\}$ and points in $\{|z_i|\ge8\}$, $i=i_n$. Therefore its diameter is bounded from below, and $d(x,\hull(\Lambda))\le C$ by Lemma~\ref{lem:tU}(d). By~(d) and Lemma~\ref{lem:hullcont} $d(\cdot,\hull(S^{-1}\Lambda'))-d(\cdot,\hull(\Lambda))$ tends to zero uniformly on $B(x,C+1)$. In the integral in Lemma~\ref{lem:hullfct} the derivatives fall on the kernel $k$, which is the same for both functions. This proves the last claim.
\end{proof}

\begin{proposition}\label{prop:paiso}
There are uniform constants $c'_l$, $l\ge1$, with the following property. For all $C\ge1$ and $\eta'>0$ there are $A_*\ge1$ and $\rho_0>0$ such that the following holds for $\rho\le\rho_0$ and every $A_*$-good wall $Q$. There is a smooth map $\phi_Q\colon\partial N^\sharp\cap B(x_Q,C)\to\partial N'^\sharp$ with
\[
d_{\partial N'^\sharp}(\phi_Q(y),J(y))\le\eta',\qquad|\phi_Q^*g_{\partial N'^\sharp}-g_{\partial N^\sharp}|_{C^5}\le\eta' ,
\]
whose derivatives of order $l$ are bounded by $c'_l$.
\end{proposition}
\begin{proof}
Let first $Q=P_i$, and suppose that the statement is false for these walls. Then there are $\rho_n\to0$, $A_n\to\infty$ and $A_n$-good indices $i_n$ for which there is no such map, where the numbers $c_l'$ will be fixed in the proof. We use Lemma~\ref{lem:paframe} and its notation, with $C+2$ in the place of $C$, and put $F_2=F_{S^{-1}\Lambda'}$.

Let $y\in\partial N^\sharp\cap B(x,C)$. By~\eqref{eq:FL} $r_0/2\le d_\Lambda(y)\le R+\frac12$, and $|\nabla F_\Lambda|\ge\frac12$ at $y$. The exterior normal at $y$ is $\nn=\nabla F_\Lambda/|\nabla F_\Lambda|$. The function $s\mapsto F_\Lambda(\exp_y(s\nn))$ vanishes at $s=0$, its derivative there is at least $\frac12$, and its second derivative is bounded. Hence there is a uniform $s_0\in(0,1)$ such that for large $n$ the function $s\mapsto F_2(\exp_y(s\nn))$ has exactly one zero $s(y)$ in $[-s_0,s_0]$ and a derivative of at least $\frac18$ there. By the implicit function theorem $s$ is smooth. Its derivatives of each order are bounded by uniform constants, because this holds for $F_2$ and $\partial N^\sharp$, and they tend to zero for $n\to\infty$, uniformly in $y$, because $F_2-F_\Lambda\to0$ with all derivatives. Let $\phi^0(y)=\exp_y(s(y)\nn)$. By Lemma~\ref{lem:paframe}(e) this point is on $S^{-1}\partial N'^\sharp$. Let $\phi=S\circ\phi^0$, a map to $\partial N'^\sharp$. Its derivatives of order $l$ are bounded by uniform constants that do not depend on $C$, and we take these constants as $c'_l$. Moreover $\phi^*g-g\to0$ in $C^5$.

Let $\cG_2$ be the normal map of $S^{-1}N'^\sharp$. Then $S^{-1}J=\cG_2^{-1}\circ S^{-1}\widehat F\circ\cG^\sharp$. The point $\phi^0(y)$ and the exterior normal of $S^{-1}N'^\sharp$ at this point are close to $y$ and $\nn$. Therefore the $c_x$-distance of $\cG_2(\phi^0(y))$ and $\cG^\sharp(y)$ is $o(1)$, and by Lemma~\ref{lem:paframe}(d) also the distance of $\cG_2(\phi^0(y))$ and $S^{-1}\widehat F(\cG^\sharp(y))=\cG_2(S^{-1}J(y))$. By Lemma~\ref{lem:bilip}, applied to $S^{-1}N'^\sharp$ and the point $\phi^0(y)$, the distance of $\phi^0(y)$ and $S^{-1}J(y)$ in $S^{-1}\partial N'^\sharp$ is $o(1)$, uniformly in $y$. For large $n$ the map $\phi$ has the required properties, a contradiction.

If $Q=\gamma P_i$, let $\phi_Q=\gamma'\phi_{P_i}\gamma^{-1}$. Since $J\gamma=\gamma'J$, it has the same properties.
\end{proof}

\subsection{Smoothing near good walls}\label{sec:pasmooth}
The following lemma is an addition to Lemma~\ref{lem:smoothing}. Note that the bounds $B_l$ are independent of $\eta$.

\begin{lemma}\label{lem:pasmooth}
Let $S,S',J,Y_0,q,\omega,\theta$ and $(c_k),i_1$ be as in Lemma~\textup{\ref{lem:smoothing}}, and let $(c'_l)$ be a sequence of numbers. There are constants $R_0$ and $B_l$, $l\ge1$, that depend only on $(c_k),i_1,q,\omega,\theta,(c'_l)$, and for each $\eta>0$ there is $\eta'>0$ that depends on the same quantities and on $\eta$, with the following property. Let $\mathsf G\subset S$ be a closed set. Suppose that for each $x\in S$ with $\dist(x,\mathsf G)\le R_0$ there is a smooth map $\phi_x$ from the disc of radius $i_1/10$ around $x$ to $S'$ whose derivatives of order $l$ are bounded by $c'_l$, with
\begin{equation}\label{eq:phix}
d(\phi_x,J)\le\eta',\qquad|\phi_x^*g_{S'}-g_S|_{C^5}\le\eta' .
\end{equation}
Then there is a diffeomorphism $\Psi$ with the properties in Lemma~\textup{\ref{lem:smoothing}} and with these constants $B_l$ such that $|\Psi^*g_{S'}-g_S|_{C^4}\le\eta$ on $\mathsf G$.
\end{lemma}
\begin{proof}
Constants in this proof depend on the quantities named first in the lemma, but not on $\eta$ and $\eta'$. We follow the proof of Lemma~\ref{lem:smoothing} with its notation and change the choice of the coefficient in Step~3 near $\mathsf G$.

\emph{The local maps.} We suppose that the number $a$ in Step~1 is also small in comparison with the constant $c'_2$. For small $\eta'$ the maps $\phi_x$ are then embeddings on discs of radius $6a$, because their differentials are close to linear isometries and vary little on such a disc. They preserve the orientation, because $J$ does and $\phi_x$ is close to $J$. The derivatives of the inverse maps are bounded by constants. Let $R_0=12an_0+2a$, and for $k=0,\dots,n_0$ let
\[
\mathsf G_k=\{x\in S:\dist(x,\mathsf G)\le12a(n_0-k)+a\},\qquad\delta_k=\sup_{\mathsf G_k}d(\Psi_k,J) .
\]
Then $\delta_0=0$. We call a point $y_j$ of colour $k+1$ \emph{special} if $B(y_j,6a)\subset\mathsf G_k$.

\emph{The change in Step 3.} If $y_j$ is not special, the construction is not changed. Let $y=y_j$ be special, and let $\varphi$ be the map $\Psi_k$ in the coordinates of Step~2, with the set $T$. Let $\varphi_*$ be the map $\phi_y$ in the same coordinates, on $\{|x|<6a\}$. Then $|\varphi-\varphi_*|\le2(\delta_k+\eta')$. We choose the function $\alpha$ as in Step~3 for one of finitely many sets $T_0$ whose Hausdorff distance from $T$ is less than $\mu/4$; this is possible, because the closed subsets of $\{|x|\le5.5a\}$ form a compact set. Let
\begin{equation}\label{eq:mstar}
m_\varphi=\alpha\mu_\varphi+(1-\alpha)\mu_{\varphi_*}\ \text{ on }\{|x|<4a\},\qquad m_\varphi=\mu_\varphi\ \text{ on }\{4a\le|x|<6a\},
\end{equation}
and let $\theta_\varphi$ be defined by $m_\varphi$ as before. The function $m_\varphi$ is smooth on $\{|x|<4a\}$, and its derivatives are bounded by constants. In fact, $\operatorname{supp}\alpha\subset T^{2.5\mu}$, where the derivatives of $\varphi$ and of its inverse are bounded, and the derivatives of $\mu_{\varphi_*}$ are bounded by the bounds for $\varphi_*$ and its inverse. The number $\sup|m_\varphi|$ is bounded by a constant less than $1$. As before $\theta_\varphi$ is conformal outside $\varphi(Q_0)$, because $m_\varphi=\mu_\varphi$ where $\alpha=1$.

\emph{Claim.} For every $\nu>0$ there is $\delta_*(\nu)>0$, which depends only on $\nu$ and on constants, such that $\sup|\theta_\varphi-\id|\le\nu$ if $\sup|\varphi-\varphi_*|\le\delta_*(\nu)$. Otherwise there is a sequence $(\varphi_n,T_n,\varphi_{*n})$ with the same $\alpha$, with $\sup|\varphi_n-\varphi_{*n}|\to0$ and $\sup|\theta_{\varphi_n}-\id|>\nu$. For a subsequence $(\varphi_n,T_n)\to(\varphi_0,T_\infty)$ in $\mathcal C$, and $\varphi_{*n}\to\varphi_0$ smoothly on $\{|x|\le5.8a\}$, by the bounds of the derivatives. In particular $\varphi_0$ is a smooth embedding there, and $\mu_{\varphi_{*n}}\to\mu_{\varphi_0}$ uniformly on $\{|x|\le4a\}$. Since $\operatorname{supp}\alpha\cap\{|x|\le4a\}$ is a compact subset of $T_\infty^{3\mu}$, we have $\varphi_n\to\varphi_0$ smoothly on it, and $\mu_{\varphi_n}\to\mu_{\varphi_0}$ uniformly on it. Therefore $m_{\varphi_n}\to\mu_{\varphi_0}$ uniformly on $\{|x|<4a\}$. The maps $\theta_{\varphi_n}$ have a bounded dilatation and are conformal outside a fixed disc. For a subsequence they converge uniformly to a quasiconformal homeomorphism $\theta_\infty$ of $\C$ with $\theta_\infty(z)-z\to0$ for $z\to\infty$ that is conformal outside $\varphi_0(\{|x|\le4a\})$. By~\ref{Q1} $\theta_\infty\varphi_0$ has the coefficient $\mu_{\varphi_0}$ on $\{|x|<4a\}$. So $\theta_\infty$ is conformal on $\varphi_0(\{|x|<4a\})$. The set $\varphi_0(\{|x|=4a\})$ is removable, and it follows that $\theta_\infty$ is conformal on $\C$ and hence the identity. This is a contradiction.

\emph{Steps 4 to 6.} Let $\nu$ be the constant that is needed in Step~4. We suppose that $2(\delta_k+\eta')\le\delta_*(\nu)$. Then Step~4 applies to special and to other points $y_j$. In Step~5 only the bounds of the derivatives of $m_\varphi$, the bound $|m_\varphi|\le m_0<1$ and the compactness of $\mathcal C$ and of the maps $\theta_\varphi$ are used. These hold for~\eqref{eq:mstar} as well; in the proof of the lower bound for the Jacobian one takes a sequence with the same $\alpha$, for which the coefficients converge smoothly on $\{|x|\le3.5a\}$. Step~6 is not changed. We obtain $\Psi_{k+1}$ with the same properties as before. The bounds of the derivatives are the larger ones of the two bounds for special and other points. They are constants and do not depend on $\eta$ and $\eta'$.

\emph{Closeness to $J$.} Let $z\in\mathsf G_{k+1}$. If $\Psi_{k+1}(z)\ne\Psi_k(z)$, then $z$ is contained in the disc of radius $5.5a$ around a point $y_j$ of colour $k+1$. Every point of $B(y_j,6a)$ has distance less than $12a$ from $z$, so $y_j$ is special. Therefore
\[
\delta_{k+1}\le\delta_k+2\sup|\theta_\varphi-\id| ,
\]
where the supremum is over the special points of colour $k+1$. By the claim, applied to arbitrary $\nu$, $\delta_{k+1}$ is as small as we want if $\delta_k$ and $\eta'$ are small, and by induction $\delta_{n_0}\to0$ for $\eta'\to0$, with a rate that depends only on constants. In particular the assumption on $\delta_k$ in the preceding paragraph is satisfied for small $\eta'$.

\emph{Conclusion.} Let $\Psi=\Psi_{n_0}$ and $x\in\mathsf G$. On the disc of radius $a$ around $x$, which is contained in $\mathsf G_{n_0}$, the distance of $\Psi$ and $\phi_x$ is at most $\delta_{n_0}+\eta'$, and the derivatives of both maps are bounded by constants. By interpolation $\Psi-\phi_x$ tends to zero in $C^5$ on the disc of radius $a/2$ in coordinates for $\eta'\to0$. Together with~\eqref{eq:phix} this gives $|\Psi^*g_{S'}-g_S|_{C^4}\le\eta$ at $x$ if $\eta'$ is small.
\end{proof}

\subsection{The path of metrics}\label{sec:papath}
We apply these results in the situation of Section~\ref{sec:path}. By~\eqref{eq:pieces} there is a uniform $C_1$ such that $Y_1=\{\dist(\cdot,Y_0)\le1\}$ is contained in the union of the balls $B(x_Q,C_1)$ for all walls $Q$. Let $\theta=i_1/4$. We fix the constants in the following order.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The numbers $\kappa$, $q_1$, $A_{\mathrm g}$, the constants of the disc systems, those of Proposition~\ref{prop:approx} and Lemma~\ref{lem:J}, the number $C_1$, the sequence $(c'_l)$ of Proposition~\ref{prop:paiso}, and $R_0$ in Lemma~\ref{lem:pasmooth} are uniform.
\item The bounds $B_l$ of Lemma~\ref{lem:pasmooth} are uniform. They give the numbers $\eps'$ and $S_0$ and the length $\rho_*$ in the proof of Proposition~\ref{prop:papath}.
\item The bounds of the path give $q_*$ in Proposition~\ref{prop:unif} and then $\sigma$ in Proposition~\ref{prop:weight}.
\item Only now we choose $\eta>0$. It determines $\eta'$ by Lemma~\ref{lem:pasmooth}, and $\eta'$ determines a number $A(\eta)$, which is the number $A_*$ of Proposition~\ref{prop:paiso} for this $\eta'$ and $C=C_1+R_0+1$.
\item Finally $\rho$ is small, depending on $\eta$ and on all other constants.
\end{enumerate}

We call a wall \emph{$\eta$-good} if it is $A(\eta)$-good, and \emph{$\eta$-bad} otherwise. We put
\begin{equation}\label{eq:epsre}
b(\rho,\eta)=b_{A(\eta)}(\rho),\qquad\eps(\rho,\eta)=\eta^2+b(\rho,\eta)^{1/q_*} .
\end{equation}
By Lemma~\ref{lem:padens} $b(\rho,\eta)\to0$ for fixed $\eta$ and $\rho\to0$.

Let $\mathsf G\subset S$ be the image of the union of the sets $\partial N^\sharp\cap\overline{B(x_Q,C_1)}$ for all $\eta$-good walls $Q$. It is closed, because there are finitely many such walls modulo $\Gamma$. If $\dist(x,\mathsf G)\le R_0$, the disc of radius $i_1/10$ around $x$ in $S$ has a lift to $\partial N^\sharp$ that is contained in $B(x_Q,C_1+R_0+1)$ for an $\eta$-good wall $Q$. By Proposition~\ref{prop:paiso} the map $\phi_Q$ induces a map $\phi_x$ as in Lemma~\ref{lem:pasmooth}. Let $\Psi$ be the diffeomorphism of this lemma for $J\colon S\to S'$ and the image of $Y_0$, and let $g_3=\Psi^*g_{S'}$. As in Section~\ref{sec:path} $\Psi$ is isotopic to $J$, the metrics $g_0$ and $g_3$ and their curvatures are bounded with all derivatives in terms of each other, $g_3=g_0$ outside $Y_1$, and the curvatures are at least $-1+\eps'$. These bounds do not depend on $\eta$. In addition we have
\begin{equation}\label{eq:g3good}
|g_3-g_0|_{C^4}\le\eta\quad\text{on }\mathsf G .
\end{equation}

\begin{proposition}\label{prop:papath}
There are uniform constants $\eta_0>0$, $C_2$, $C_3$, $c_s$, $c_k$, $c$ and $i_2>0$ such that for $0<\eta\le\eta_0$ and all small $\rho$ there is a path $h_t$, $t\in[0,3]$, of metrics on $S$, smooth in all variables, with $h_0=g_0$ and $h_3=g_3$ and with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K_{h_t}\ge-1+\frac{\eps'}4$, $|\nabla^kK_{h_t}|\le c_k$, $c^{-1}h_0\le h_t\le c\,h_0$, and the injectivity radius of $h_t$ is at least $i_2$.
\item The strain $s_t$ satisfies $|s_t|_{C^2}\le c_s$, and its lift to $\partial N^\sharp$ vanishes outside
\[
Y=\partial N^\sharp\cap\bigcup_Q\overline{B(x_Q,C_2)} .
\]
\item $|s_t|_{C^2}\le C_3\eta$ outside $Y^b=\partial N^\sharp\cap\bigcup_{Q\ \eta\textup{-bad}}\overline{B(x_Q,C_2)}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $Z^b\subset S$ be the image of the union of the sets $\partial N^\sharp\cap\overline{B(x_Q,C_1)}$ for all $\eta$-bad walls $Q$. Then $Y_1\subset\mathsf G\cup Z^b$. For $\rho_*\ge1$ let $\zeta\colon S\to[0,1]$ be a smooth function that is $1$ on $Z^b$ and $0$ at distance at least $\rho_*+1$ from $Z^b$, with derivatives of each order $k\ge1$ bounded by $C_k/\rho_*$. If there are no bad walls, $\zeta=0$. Let $g^\lambda=(1-\lambda)g_0+\lambda g_3$, $|K_{g^\lambda}|\le C_4$ with $C_4\ge1$, $S_0=\frac12\log(2C_4)$, let $\vartheta$ be as in the proof of Proposition~\ref{prop:path}, and let
\[
h_t=e^{2S_0(\vartheta(t)-\vartheta(t-2))\zeta}\,g^{\vartheta(t-1)} .
\]
This is the path of Proposition~\ref{prop:path}, but the conformal factor is now different from $1$ only near bad walls. With $\tau=S_0(\vartheta(t)-\vartheta(t-2))\in[0,S_0]$ and $\lambda=\vartheta(t-1)$ we have
\[
K_{h_t}=e^{-2\tau\zeta}\bigl(K_{g^\lambda}-\tau\Delta_{g^\lambda}\zeta\bigr) .
\]
We fix a uniform $\rho_*$ with $|\tau\Delta_{g^\lambda}\zeta|\le\eps'/2$. If $\lambda\in\{0,1\}$, the bracket is at least $-1+\eps'/2$, and so is $K_{h_t}$. If $0<\lambda<1$, then $t\in[\frac54,\frac74]$ and $\tau=S_0$, and we distinguish three cases.

(i) At points of $Z^b$ the function $\zeta$ has its maximum $1$; hence $\Delta_{g^\lambda}\zeta\le0$, and $K_{h_t}\ge-e^{-2S_0}C_4=-\frac12$.

(ii) The points of $Y_1\setminus Z^b$ are in $\mathsf G$. By~\eqref{eq:g3good} $K_{g^\lambda}\ge K_{g_0}-C\eta\ge-1+\eps'-C\eta$, the bracket is at least $-1+\eps'/2-C\eta$, and this is at least $-1+\eps'/4$ if $\eta\le\eta_0$ with a uniform $\eta_0$.

(iii) Outside $Y_1$ we have $g^\lambda=g_0$ in a neighbourhood, and the bracket is at least $-1+\eps'/2$.

The other statements in~(a) follow as in the proof of Proposition~\ref{prop:path}. The strain is
\[
s_t=2\partial_t\tau\,\zeta\id+\vartheta'(t-1)\,e^{2\tau\zeta}h_t^{-1}(g_3-g_0) .
\]
The first term vanishes at distance at least $\rho_*+1$ from $Z^b$, and the second one outside $Y_1$. Let $C_2=C_1+\rho_*+2$. This proves~(b). A point outside $Y^b$ has a neighbourhood on which $\zeta=0$. If it is in $Y_1$, it is in $\mathsf G$, and~\eqref{eq:g3good} gives~(c); otherwise $s_t=0$ there.
\end{proof}

\subsection{The weighted sum and the end of the proof of uniqueness}\label{sec:paenergy}
We use from now on the path of Proposition~\ref{prop:papath} and the sets $Y$ and $Y^b$. The results of Sections~\ref{sec:realize} and~\ref{sec:geompath} and of Section~\ref{sec:identity} hold for this path with uniform constants, which do not depend on $\eta$. In fact, their proofs use of the path only the bounds in Proposition~\ref{prop:path}(a), for which a smaller positive number in the place of $\eps'/2$ is sufficient, the bound $|s_t|_{C^2}\le c_s$, and that $Y$ is a $\Gamma$-invariant closed set that contains the support of the strain and satisfies~\eqref{eq:Ypieces}. In particular $q_*$ and $\sigma$ are independent of $\eta$ and $\rho$.

For a set $I\subset\{1,\dots,m\}$ let $\mathcal D_n^I$ be the union of the discs $D_Q$ for all walls $Q$ of generation $n$ whose last letter is in $I$. The next lemma is a sharper form of Lemma~\ref{lem:gen}(b).

\begin{lemma}\label{lem:pasum}
There is a universal $\kappa_0>0$ such that for $\kappa\le\kappa_0$, all small $\rho$, all $I$ and all $n\ge0$
\[
\area(\mathcal D_n^I)\le2^{-n}\area(\mathcal D_0^I) .
\]
\end{lemma}
\begin{proof}
Let $\lambda=\tan(r/2)\le\kappa\rho$. In the coordinate $z_j$ we have $c_o=2\lambda|dz_j|/(1+\lambda^2|z_j|^2)$ and $j_j(z_j)=1/\bar z_j$. Let $|j_j'|$ denote the factor by which $j_j$ changes lengths for $c_o$. With $|z_j|=\lambda^{-1}\tan(\theta/2)$, where $\theta$ is the distance from $\xi_j$, we get
\[
|j_j'|=\frac{1+\lambda^2|z_j|^2}{|z_j|^2+\lambda^2}\le\frac{\lambda^2}{\sin^2(\theta/2)} .
\]
Let $\zeta\in D_k$, and let $\theta_j=\dist(\zeta,\xi_j)$ for $j\neq k$. Then $\theta_j\ge3\rho$. For the points $\zeta'$ of $D(\xi_j,\rho)$ the distance from $\zeta$ is between $\frac23\theta_j$ and $\frac43\theta_j$, and it is at least $2\rho$. The discs $D(\xi_j,\rho)$ are disjoint. Therefore
\begin{equation}\label{eq:jsum}
\sum_{j\ne k}|j_j'(\zeta)|^2\le C\lambda^4\sum_{j\neq k}\theta_j^{-4}\le C\lambda^4\rho^{-2}\int_{\{\dist(\zeta,\zeta')\ge2\rho\}}\dist(\zeta,\zeta')^{-4}\,d\sigma(\zeta')\le C\lambda^4\rho^{-4}\le C_0\kappa^4
\end{equation}
with a universal constant $C_0$, where $d\sigma$ is the area element of $c_o$.

Let $\gamma=j_{i_1}\cdots j_{i_n}$ be a reduced word with $i_n\ne k$, and let $\zeta\in D_k$. Let $\zeta_n=\zeta$ and $\zeta_a=j_{i_{a+1}}(\zeta_{a+1})$ for $a<n$. Then $\zeta_a\in D_{i_{a+1}}$ for $a<n$, and $|\gamma'(\zeta)|=\prod_{a=1}^n|j_{i_a}'(\zeta_a)|$. The point $\zeta_a$ depends only on $\zeta$ and $i_{a+1},\dots,i_n$, and $i_a\neq i_{a+1}$, with $i_{n+1}=k$. We sum $|\gamma'(\zeta)|^2$ first over $i_1$ for fixed $i_2,\dots,i_n$, then over $i_2$, and so on, and apply~\eqref{eq:jsum} in each step. The sum over all reduced words of length $n$ with $i_n\neq k$ is at most $(C_0\kappa^4)^n$. Hence
\[
\area(\mathcal D_n^I)\le\sum_{k\in I}\sum_\gamma\int_{D_k}|\gamma'|^2d\sigma\le(C_0\kappa^4)^n\sum_{k\in I}\area(D_k)=(C_0\kappa^4)^n\area(\mathcal D_0^I) ,
\]
and we choose $\kappa_0$ with $C_0\kappa_0^4\le\frac12$.
\end{proof}
We assume that $\kappa\le\kappa_0$.

\begin{proposition}\label{prop:paenergy}
There are uniform constants $C$ and $\eps_0>0$, and for each $R\ge2$ there are $C(R)$ and $\eps_0(R)>0$ that do not depend on $\rho,t,\eta$, such that the following holds for $0<\eta\le\eta_0$ and all $\rho$ that are small, depending on $\eta$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $X_t$ is centred and $\varphi$ is the function of Proposition~\textup{\ref{prop:weight}}, then
\[
\int_{X_t(Y)}\varphi^2da\le C,\qquad\int_{X_t(Y^b)}\varphi^2da\le C\,b(\rho,\eta)^{1/q_*} .
\]
\item If $X_t$ is centred, then
\[
\int_{N_t}(\varphi^2-|d\varphi|^2)|g'|^2dv+\int_{\partial N_t}\varphi^2f^2da\le C\,\eps(\rho,\eta) .
\]
\item If $\eps(\rho,\eta)\le\eps_0$, the solution $A_t$ of~\eqref{eq:ode} exists on $[0,3]$ and $X_t$ is centred for all $t\in[0,3]$. If moreover $\eps(\rho,\eta)\le\eps_0(R)$, then
\[
\sup\{d(X_t(x),x):x\in\partial N^\sharp\cap B(o,R)\}\le C(R)\,\eps(\rho,\eta)^{1/4} .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The first inequality is Proposition~\ref{prop:weight}(d), since $\area(L_\rho)\le4\pi$. Let $I$ be the set of the $A(\eta)$-bad indices. By Lemma~\ref{lem:pasum}
\[
\area(\mathcal D_n^I)\le2^{-n}\area(\mathcal D_0^I)\le2^{-n}b(\rho,\eta) .
\]
The discs $D_Q$ of generation $n$ are disjoint, and the area of $w_t(D_Q)$ is at least $C^{-1}e^{-2d_o(W_t(x_Q))}$, as in Step~3 of the proof of Proposition~\ref{prop:weight}. By Lemma~\ref{lem:centred}(a) and~\ref{Q4}
\[
\sum_{\substack{n(Q)=n\\Q\ \eta\text{-bad}}}e^{-2d_o(W_t(x_Q))}\le C\area(w_t(\mathcal D_n^I))\le C\area(\mathcal D_n^I)^{1/q_*}\le C\,2^{-n/q_*}b(\rho,\eta)^{1/q_*} .
\]
We multiply by $e^{C_*(1-\sigma)(n+1)}$ and sum over $n$. Since $C_*(1-\sigma)\le\frac{\log2}{2q_*}$ for the number $\sigma$ that has been fixed,~\eqref{eq:psilow2} gives
\[
\sum_{Q\ \eta\text{-bad}}\varphi(W_t(x_Q))^2\le C\,b(\rho,\eta)^{1/q_*} .
\]
By Lemma~\ref{lem:centred}(a) and Lemma~\ref{lem:frames}(c) $X_t(Y^b)$ is contained in the union of the balls $B(W_t(x_Q),C)$ with $\eta$-bad $Q$, and the second inequality follows as at the end of Step~3 there.

(b) The proof of Proposition~\ref{prop:energy} up to the last sentence uses only that $s$ vanishes outside $Y_t=X_t(Y)$ and that $|d\varphi|\le\sigma\varphi$ on the $4$-neighbourhood of $Y_t$. After the absorption of the two terms it gives that the left side in~(b) is at most $C\int_{Y_t}\varphi^2|s|_{C^2}^2da$. We divide $Y_t$ into $X_t(Y^b)$, where $|s|_{C^2}\le c_s$, and the complement, where $|s|_{C^2}\le C_3\eta$ by Proposition~\ref{prop:papath}(c). By~(a)
\[
\int_{Y_t}\varphi^2|s|^2_{C^2}da\le c_s^2\,C\,b(\rho,\eta)^{1/q_*}+C_3^2\eta^2\,C\le C\,\eps(\rho,\eta) .
\]

(c) The proof of Proposition~\ref{prop:displace} applies with~(b) in the place of Proposition~\ref{prop:energy} and $\eps(\rho,\eta)$ in the place of $\eps_\rho$. The smallness of $\eps_\rho$ is used there twice. For $e(x)^4\le C(R)\eps_\rho$ one needs that $C(R)\eps_\rho<1$, and for the continuation of the solution one needs that the estimate for $R=2$ gives $\sup_{V_0}d(X_t(x),x)\le\delta_1/2$. Both are conditions on $\eps(\rho,\eta)$ with uniform constants.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pauniq}]
Let $\eta_n\to0$. For each $n$ we choose $\rho_n\le1/n$ so small that the previous results hold for $\eta=\eta_n$ and $\rho=\rho_n$ and that $b(\rho_n,\eta_n)\le\eta_n$. This is possible by Lemma~\ref{lem:padens}. Then $\eps(\rho_n,\eta_n)\to0$. By Lemma~\ref{lem:ends} there are $A_n\in\Isom^+(\HH^3)$ with $X_3=A_n\circ\widetilde\Psi$. The first part of the proof of Theorem~\ref{thm:main}(b) applies without change, with $\eps(\rho_n,\eta_n)$ in the place of $\eps_{\rho_n}$. It gives an isometry $A$ with $A=I$ on $\partial N$ and $A(N)=N'$.

It remains to consider the ideal boundary, which may have interior points. On $\partial N$ we have $F\cG=\cG'I=\cG'A=A\cG$. Hence $F=A$ on $\cG(\partial N)=\Sph\setminus L$. This set is open and not empty, and $F$ preserves the orientation; therefore $A$ preserves the orientation as well. The map $A^{-1}F$ is a quasiconformal homeomorphism of $\Sph$. Its coefficient is zero almost everywhere on $L$ by~\eqref{eq:muF}, and it is the identity on $\Sph\setminus L$. Consequently it is $1$-quasiconformal, that is, a M\"obius transformation, and since it is the identity on a non-empty open set, $F=A$ on $\Sph$. From $F=\hG'\gamma'^{-1}\gamma\hG^{-1}$ and $\hG'A=A\hG$ we get $\gamma'^{-1}\gamma=A$ on $\partial_0N$, that is, $\gamma'A=\gamma$. Moreover $w'=Fw=Aw$. The uniqueness of $A$ follows as in the proof of Theorem~\ref{thm:main}(b).
\end{proof}

\subsection{Existence of a realization with coefficient zero}\label{sec:paexist}
In this section $L\subsetneq\Sph$ is again a given closed set with at least three points, $U=\Sph\setminus L$, and $h$ is a tame metric on $U$.

\begin{proposition}\label{prop:paexist}
There is a quasiconformal realization $(N,\gamma)$ of $(U,h)$ for which $w=\hG\gamma^{-1}$ preserves the orientation and $\mu_w=0$ almost everywhere on $L$.
\end{proposition}
The proof occupies this section. We use the construction and the notation of Section~\ref{sec:exist}. The universal constant $\kappa$ is chosen so small that the following holds for all small $\rho$ and every wall $Q$, with $n=n(Q)$:
\begin{equation}\label{eq:onestep}
\area(\mathcal D_{n+1}\cap D_Q)\le\tfrac12\area(D_Q) .
\end{equation}
This is shown in the proof of Lemma~\ref{lem:gen}(b). An index $i$ is called $A$-good if it has the property~\ref{G1} for the set $L$. This is Definition~\ref{def:good} for $N=N'=N_0$ and $F=\id$, since~\ref{G2} holds then with $S=\id$. Hence Lemmas~\ref{lem:padens} and~\ref{lem:paneigh} hold, and so do Lemma~\ref{lem:paframe}(c) for $\Gamma^*$ and the statements on $N$, $N^\sharp$ and $\Gamma^*$ in Lemma~\ref{lem:paframe}(a),(e), with $N_0$ and $N_0^\sharp$ in the place of $N$ and $N^\sharp$; their proofs use only~\ref{G1}.

\subsubsection*{The metrics}
Let $Y_2$, $\eta_1$, $S_0$ and $\widetilde h$ be as in Section~\ref{sec:approxmetric}. By Proposition~\ref{prop:approx}(c) there is a uniform $C_3$ such that $\{\dist(\cdot,Y_2)\le2\}$ is contained in the union of the balls $B(x_Q,C_3)$. By Lemma~\ref{lem:paframe}(e), applied to arbitrary sequences, there is a uniform $A_*$ such that for small $\rho$ and every $A_*$-good index $i$
\begin{equation}\label{eq:nopoint}
\gamma^{-1}p\in\operatorname{int}N_0\qquad\text{for all }\gamma\in\Gamma^*,\ p\in\gamma E\cap B(x_i,C_3) .
\end{equation}
Let $y\in\partial N_0^\sharp$ with $0<\eta_1(y)<1$. Then $y\in B(x_Q,C_3)$ for a wall $Q=\gamma_1P_i$, and $y\notin Y_2$; hence $\gamma^{-1}y\in\partial N_0$ if $y\in\gamma E$. If $i$ is $A_*$-good, this contradicts~\eqref{eq:nopoint} for $p=\gamma_1^{-1}y\in\gamma_1^{-1}\gamma E$. We conclude that $Q$ is $A_*$-bad.

Let $\zeta\colon\partial N_0^\sharp\to[0,1]$ be a smooth $\Gamma^*$-invariant function that is $1$ on the balls $B(x_Q,C_3+1)$ and $0$ outside the balls $B(x_Q,C_3+\rho_*+3)$ for all $A_*$-bad walls $Q$, with derivatives of each order $k\ge1$ bounded by $C_k/\rho_*$. Let
\[
h_\rho=e^{2S_0\zeta}\bigl(\eta_1g_{\partial N_0^\sharp}+(1-\eta_1)\widetilde h\bigr) .
\]
Since the walls are locally finite, every point of the closure of $\{0<\eta_1<1\}$ is in a closed ball $\overline{B(x_Q,C_3)}$ with an $A_*$-bad wall $Q$. Near such a point we have $\zeta=1$, and the curvature of $h_\rho$ is at least $-e^{-2S_0}C_1\ge-\frac12$, where $C_1$ is the constant in Section~\ref{sec:approxmetric}. Near all other points the metric in the bracket is $g_{\partial N_0^\sharp}$ or $\widetilde h$. Both have curvature at least $-1+\eps_1$ with a uniform $\eps_1\in(0,1)$, and for a large uniform $\rho_*$ the curvature of $h_\rho$ is at least $-1+\eps_1/2$. All bounds of Section~\ref{sec:approxmetric} hold for $h_\rho$, with uniform constants, and also~\eqref{eq:hrho}, because the distance of $o$ from all centres $x_Q$ tends to infinity for $\rho\to0$. The rest of Section~\ref{sec:exist} uses only these properties. We obtain the convex sets $N_\rho$, the maps $X_\rho$ and $w_\rho$ with~\eqref{eq:wrho}, a sequence $\rho_n\to0$ with $w_n=w_{\rho_n}\to w$ uniformly, and the quasiconformal realization $(N,\gamma)$ of $(U,h)$ with $\gamma=w^{-1}\hG$. The maps $w_\rho$ and $w$ preserve the orientation.

By Lemma~\ref{lem:padens} there are $A_n\to\infty$ such that $b_{A_n}(\rho_n)\to0$.

\begin{lemma}\label{lem:blowup}
For every $\eta\in(0,1)$ there is $n_1$ such that for all $n\ge n_1$ and every $A_n$-good index $i$ for the scale $\rho_n$
\[
\area\{z\in D(\xi_i,4\rho_n):|\mu_{w_n}(z)|>\eta\}\le\eta\rho_n^2 .
\]
\end{lemma}
\begin{proof}
Suppose that this is false for some $\eta$. Then there are infinitely many $n$ and $A_n$-good indices $i=i_n$ for which the inequality does not hold. We pass to this subsequence and later to further subsequences without changing the notation. We write $x=x_{i_n}$ and omit the index $n$ at $\Lambda$, $\Gamma^*$ and $N_0^\sharp$.

\emph{Step 1: the limit of the domains.} Let $T_n$ be an orientation-preserving isometry with $T_n(o)=x$, and let
\[
\widehat\Lambda_n=T_n^{-1}(\Lambda),\qquad\widehat N_n=T_n^{-1}(N_0^\sharp) .
\]
We may assume that $\widehat\Lambda_n$ converges in the Hausdorff sense to a closed set $\Lambda^o$. As in the proof of Lemma~\ref{lem:paframe}(e) the $c_x$-diameter of $\Lambda$ is bounded from below; hence $\Lambda^o$ has at least two points. By Lemma~\ref{lem:hullcont} $d(\cdot,\hull(\widehat\Lambda_n))$ converges to $d(\cdot,\hull(\Lambda^o))$ uniformly on compact sets, and so $F_{\widehat\Lambda_n}\to F_{\Lambda^o}$ smoothly on compact sets. By Lemma~\ref{lem:paframe}(e) for every $C$ and large $n$
\begin{equation}\label{eq:hatN}
\widehat N_n\cap B(o,C)=\{F_{\widehat\Lambda_n}\le0\}\cap B(o,C) .
\end{equation}

\emph{Step 2: $\Lambda^o$ has zero area and at least three points.} Areas are now those of $c_o$ again. Let $M'\ge1$, and let $Q=\gamma P_j$ be a wall of generation $k$, $D_Q=\gamma(D_j)$. The set $\Lambda\cap D_j$ is contained in the union of the discs $j_j(D_l)$, $l\ne j$. If $D_l\subset\{|z_j|>M'\}$, then $j_j(D_l)\subset\{|z_j|<1/M'\}$. The number of the other indices $l$ is at most $CM'^2$, because the discs $D(\xi_l,\rho_n)$ are disjoint. We apply $\gamma$ and see that $\Lambda\cap D_Q$ is covered by at most $CM'^2$ discs $D_{Q'}\subset D_Q$ of generation $k+1$, whose total area is at most $\frac12\area(D_Q)$ by~\eqref{eq:onestep}, and by the closed disc $\gamma(\{|z_j|\le1/M'\})$. The area of this disc is at most $CM'^{-2}\area(D_Q)$, because $\gamma$ changes ratios of areas in $D_j$ by at most a universal factor, as in the proof of Lemma~\ref{lem:gen}(b). We repeat this for the discs $D_{Q'}$. After $k$ steps we see that for each $j$ the set $\Lambda\cap D_j$ is covered by at most $C(k,M')$ closed discs of total area at most
\begin{equation}\label{eq:cover}
\bigl(2^{-k}+CM'^{-2}\bigr)\area(D_j) .
\end{equation}

Let $M\ge1$. At most $C(M)$ discs $D_j$ meet $\{|z_i|\le M\}$, and they are contained in $\{|z_i|\le M+3\}$. On this set $c_x$ is a multiple of $c_o$ up to a factor between $C(M)^{-1}$ and $C(M)$, and the area of $D_j$ for $c_x$ is at most $4\pi$. By~\eqref{eq:cover} the set $\Lambda\cap\{|z_i|\le M\}$ is covered by at most $C(M)C(k,M')$ closed discs whose total area for $c_x$ is at most $C(M)(2^{-k}+CM'^{-2})$. Their images under $T_n^{-1}$ converge for a subsequence to closed discs or points. Consequently the part of $\Lambda^o$ in the image of $\{|z_i|<M\}$, which is a fixed set up to rotations, is contained in finitely many discs with the same bound for the total area. Here $k$ and $M'$ are arbitrary, so this part has zero area. The complement of the image of $\{|z_i|<M\}$ is a disc whose radius tends to zero for $M\to\infty$. Hence $\Lambda^o$ has zero area.

By Lemma~\ref{lem:paframe}(a) and the maximality of $\{\xi_j\}$ every point of $\{|z_i|\le A_n/C\}$ has in the coordinate $z_i$ a bounded distance from one of the discs $D_j$, and each $D_j$ meets $\Lambda$. It follows that $\Lambda$ contains three points whose mutual $c_x$-distances are bounded from below, and $\Lambda^o$ has at least three points.

\emph{Step 3: the limit surface.} Let $N^o=\{F_{\Lambda^o}\le0\}$. As in Lemma~\ref{lem:N0} this is a convex set with $\partial_\infty N^o=\Lambda^o$ that has bounded geometry and is of hull type. Since $\Lambda^o\ne\Sph$, $\partial N^o\ne\emptyset$. Let $\cG^o$ be its normal map. By~\eqref{eq:hatN} and~\eqref{eq:FL} the surfaces $\partial\widehat N_n$ converge to $\partial N^o$ smoothly on compact sets, and their normal maps converge to $\cG^o$.

Let $\widehat h_n$ be the metric on $\partial\widehat N_n$ that is given by $h_{\rho_n}$. We claim that for each $C$ and large $n$ it is on $B(o,C)$ the induced metric. Suppose that $\zeta(y)\ne0$ for some $y\in\partial N_0^\sharp\cap B(x,C)$. Then there is an $A_*$-bad wall $Q$ with $d(x,x_Q)\le C+C_3+\rho_*+3$. Let $Q=\gamma P_j$ with a reduced word $\gamma j_j$. The chambers $\gamma E$ and $\gamma j_jE$ meet a ball $B(x,C')$, and Lemma~\ref{lem:paframe}(c) shows that $d(x,x_j)$ is bounded. By Lemma~\ref{lem:paneigh} $j$ is $A_n/C''$-good, and for large $n$ it is $A_*$-good, a contradiction. Suppose that $\eta_1(y)\neq1$ for such a point $y\in\gamma E$. Then $y\notin Y_2$ and $\gamma^{-1}y\in\partial N_0$, which contradicts Lemma~\ref{lem:paframe}(e) for large $n$. This proves the claim.

\emph{Step 4: the limit of the images.} The set $\Lambda$ does not meet $\{1/8<|z_i|<8\}$, and this annulus contains a $c_x$-disc of a universal radius. The half-space over this disc does not meet $\hull(\Lambda)$, and $N_0^\sharp$ has bounded distance from $\hull(\Lambda)$. Therefore a ray from $x$ to the centre of the disc leaves $N_0^\sharp$ at a bounded distance from $x$. Since $\hull(\Lambda)\subset N_0^\sharp$ has bounded distance from $x$, there is $p_n\in\partial N_0^\sharp$ with $d(p_n,x)\le C$. Let $T'_n$ be an orientation-preserving isometry with $T'_n(o)=X_n(p_n)$, where $X_n=X_{\rho_n}$, and let
\[
\widehat w_n=T_n'^{-1}w_nT_n,\qquad\widehat X_n=T_n'^{-1}X_nT_n\colon\partial\widehat N_n\to\partial\widehat N'_n,\qquad\widehat N'_n=T_n'^{-1}(N_{\rho_n}) .
\]
Since $w_n$ is $d$-normalized at $(p_n,X_n(p_n))$ with a uniform $d$, we may assume by~\ref{Q2} that $\widehat w_n$ converges uniformly to a quasiconformal homeomorphism $w^o$. As $w_n$ is $d$-normalized at $(y,X_n(y))$ for all $y\in\partial N_0^\sharp$, Lemma~\ref{lem:frames} gives
\[
C^{-1}d(y,p_n)-C\le d(X_n(y),X_n(p_n))\le C\,d(y,p_n)+C\qquad(y\in\partial N_0^\sharp) .
\]
This is~\eqref{eq:proper} with $p_n$ in the place of $o$. With Step~3 in the place of~\eqref{eq:hrho} the proof of Theorem~\ref{thm:exist} applies to $\partial\widehat N_n$, $\widehat h_n$, $\widehat X_n$ and $\widehat N'_n$. In Step~1 of that proof the convergence $\widehat w_n(\widehat\Lambda_n)\to w^o(\Lambda^o)$ is used. The surfaces $\partial\widehat N_n$, which now depend on $n$, are identified with $\partial N^o$ on compact sets by maps along the normals of $\partial N^o$ that tend to the identity smoothly. We obtain a convex set $N^1$ with $\partial_\infty N^1=w^o(\Lambda^o)$ and with normal map $\cG^1$, and an isometry $X^o\colon\partial N^o\to\partial N^1$ for the induced metrics such that $\widehat X_n\to X^o$ smoothly on compact sets and
\begin{equation}\label{eq:wo}
w^o\circ\cG^o=\cG^1\circ X^o\quad\text{on }\partial N^o .
\end{equation}

\emph{Step 5: $w^o$ is a M\"obius transformation.} The map $\cG^o$ is quasiconformal, since $N^o$ has bounded geometry. By~\ref{Q1} there is a quasiconformal homeomorphism $p$ of $\Sph$ for which $p\circ\cG^o$ is conformal on $\partial N^o$. Let $U^o=p(\Sph\setminus\Lambda^o)$ and $h^o=(p\circ\cG^o)_*g_{\partial N^o}$. By Theorem~\ref{thm:char} $h^o$ is a tame metric on $U^o$. The complement $p(\Lambda^o)$ of $U^o$ has zero area and at least three points. Let
\[
\gamma^o=p\circ\hG^o\colon\partial_0N^o\to\Sph,\qquad\gamma^1=p\circ(w^o)^{-1}\circ\hG^1\colon\partial_0N^1\to\Sph .
\]
The pair $(N^o,\gamma^o)$ is a quasiconformal realization of $(U^o,h^o)$. By~\eqref{eq:wo} $\gamma^1=p\circ\cG^o\circ(X^o)^{-1}$ on $\partial N^1$, and this is an isometry onto $(U^o,h^o)$. Hence $(N^1,\gamma^1)$ is a quasiconformal realization of $(U^o,h^o)$ as well. By Theorem~\ref{thm:main}(b) there is an isometry $A$ with $A(N^o)=N^1$ and $\gamma^1\circ A=\gamma^o$. Since $\hG^1A=A\hG^o$, this means $(w^o)^{-1}A=\id$ on $\Sph$. Thus $w^o=A$ is a M\"obius transformation.

\emph{Step 6: the contradiction.} On compact subsets of $\Sph\setminus\Lambda^o$ the maps
\[
\widehat w_n=(\text{normal map of }\widehat N'_n)\circ\widehat X_n\circ(\text{normal map of }\widehat N_n)^{-1}
\]
converge to $w^o$ smoothly. The smooth convergence of the surfaces $\partial\widehat N'_n$ near $X^o(y)$ follows from that of $\widehat X_n$. Consequently $\mu_{\widehat w_n}\to\mu_{w^o}=0$ uniformly on these compact subsets. Since $\Lambda^o$ has zero area, there is for each $\delta>0$ a compact set $K_\delta\subset\Sph\setminus\Lambda^o$ whose complement has area less than $\delta$, and the area of $\{|\mu_{\widehat w_n}|>\eta\}$ is less than $\delta$ for large $n$. We have $|\mu_{\widehat w_n}|=|\mu_{w_n}|\circ T_n$. On $D(\xi_i,4\rho_n)$ the area for $c_o$ is at most $C\rho_n^2$ times the area for $c_x$. For small $\delta$ this contradicts the choice of $i_n$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:paexist}]
The discs $D(\xi_i,4\rho_n)$ cover $L$, and their number is at most $C\rho_n^{-2}$. Let $\eta\in(0,1)$. By Lemma~\ref{lem:blowup} we have for large $n$
\[
\area\{z\in L:|\mu_{w_n}(z)|>\eta\}\le C\rho_n^{-2}\,\eta\rho_n^2+C\,b_{A_n}(\rho_n)\le C\eta+o(1) .
\]
This holds for every $\eta$. If $\eta'\le\eta$, the set for $\eta$ is contained in the set for $\eta'$; hence the area for $\eta$ tends to zero, and $\mu_{w_n}\to0$ in measure on $L$. On compact subsets of $U$ we have $w_n=\cG_{\rho_n}X_{\rho_n}\cG_0^{-1}$ for large $n$, and this converges to $w$ smoothly, by the proof of Theorem~\ref{thm:exist}. Therefore $\mu_{w_n}\to\mu_w$ uniformly on compact subsets of $U$. A subsequence of $\mu_{w_n}$ converges almost everywhere on $\Sph$ to the function that is $\mu_w$ on $U$ and $0$ on $L$. By~\ref{Q1} this function is the coefficient of $w$, and $\mu_w=0$ almost everywhere on $L$.
\end{proof}

\subsection{Proofs of the theorems and corollaries}\label{sec:paproofs}
\begin{proof}[Proof of Theorem~\ref{thm:pa}]
(a) The map is well defined by the remarks before the theorem, and it is injective by Proposition~\ref{prop:pauniq}. Let $\nu\in\mathcal M(L)$. By~\ref{Q1} there is a quasiconformal homeomorphism $p$ of $\Sph$ with $\mu_p=\nu$ on $L$ and $\mu_p=0$ on $U$. The restriction of $p$ to $U$ is conformal.

We show that $p_*h$ is a tame metric on $p(U)$. Let $(N_1,\gamma_1)$ be a quasiconformal realization of $(U,h)$ for which $w_1=\hG_1\gamma_1^{-1}$ preserves the orientation, where $\hG_1$ is the extended normal map of $N_1$. It exists by Theorem~\ref{thm:exist}. The isometry $\gamma_1=w_1^{-1}\circ\cG_1$ from $\partial N_1$ onto $(U,h)$ is conformal, since it preserves the orientation. By Theorem~\ref{thm:char}, applied to $N_1$ and $w_1^{-1}$, $N_1$ has bounded geometry and is of hull type. We apply Theorem~\ref{thm:char} again, to $N_1$ and the quasiconformal homeomorphism $p\circ w_1^{-1}$. The map $p\circ w_1^{-1}\circ\cG_1=p\circ\gamma_1$ is conformal on $\partial N_1$, its image is $p(U)$, and it maps the induced metric to $p_*h$. Hence $p_*h$ is tame.

The complement $p(L)$ of $p(U)$ is closed with at least three points. Let $(N,\gamma_2)$ be the realization of $(p(U),p_*h)$ of Proposition~\ref{prop:paexist}, $w_2=\hG\gamma_2^{-1}$, and $\gamma=p^{-1}\circ\gamma_2$. The restriction of $\gamma$ to $\partial N$ is an isometry onto $(U,h)$, and $w=\hG\gamma^{-1}=w_2\circ p$ is quasiconformal and preserves the orientation. Since $\mu_{w_2}=0$ almost everywhere on $p(L)$ and $p$ preserves sets of zero area, $\mu_w=\mu_p=\nu$ almost everywhere on $L$. The coefficient of the class of $(N,\gamma)$ is therefore $\nu$.

(b) The first statement is~(a) for $\nu=0$: the map $w^{-1}=\gamma\hG^{-1}$ is conformal almost everywhere on $w(L)=\partial_\infty N$ if and only if $\mu_w=0$ almost everywhere on $L$. The interior of $\partial_\infty N$ is the image under $w$ of the interior of $L$. There $w$ is $1$-quasiconformal, hence conformal, and so is $\gamma=w^{-1}$ on the interior of $\partial_\infty N$. The metric $h$ is complete by Lemma~\ref{lem:inj}. Thus $(U,h)$ is a boundary data for $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pac}]
A realization in the class with coefficient $\nu$ has the property in~(b) if and only if $\nu=0$ almost everywhere on the interior of $L$. This is seen as in the preceding proof. If $L$ has zero area, or if the frontier of $L$ has zero area in the case of~(b), only $\nu=0$ is possible, and the uniqueness is Theorem~\ref{thm:pa}(a). It remains to prove the statements on incongruent convex sets. They contain the non-uniqueness, because the convex sets of equivalent realizations are congruent. Let $L_1$ be $L$ in the case of~(a) and the frontier of $L$ in the case of~(b), and suppose that $\area(L_1)>0$. For $\nu\in L^\infty(L_1)$ with $\norm\nu_\infty<1$, extended by zero to $L$, let $(N_\nu,\gamma_\nu)$ be a realization with coefficient $\nu$ for which $w_\nu=\hG_\nu\gamma_\nu^{-1}$ preserves the orientation.

\emph{Step 1: congruent sets.} We choose the coordinate of $\Sph$ such that $\infty\in U$, and a point $z_0\in U$, $z_0\ne\infty$. Let $V$ be the component of $U$ that contains $z_0$. Let $p_\nu$ be the quasiconformal homeomorphism of $\Sph$ with coefficient $\nu$ on $L$ and $0$ on $U$ for which $p_\nu(z)-z\to0$ for $z\to\infty$. Suppose that $A(N_\nu)=N_{\nu'}$ for an isometry $A$. Let
\[
M=\gamma_{\nu'}\circ A\circ\gamma_\nu^{-1}=w_{\nu'}^{-1}\circ A\circ w_\nu .
\]
The two expressions agree, because $\hG_{\nu'}A=A\hG_\nu$. By the first one $M(U)=U$ and $M|_U$ is an isometry of $h$. By the second one $M$ is quasiconformal, up to the orientation. Let $c=\id$ if $A$ preserves the orientation and $c(z)=\bar z$ otherwise. The homeomorphism $c\circ p_{\nu'}\circ M$ preserves the orientation, and it is conformal on $U$, because $M$ is conformal or anticonformal there. Since $p_{\nu'}$ and $w_{\nu'}$ have the same coefficient on $L$, the map $p_{\nu'}w_{\nu'}^{-1}$ is conformal almost everywhere on $w_{\nu'}(L)$. From
\[
c\circ p_{\nu'}\circ M=\bigl(c\circ p_{\nu'}w_{\nu'}^{-1}\circ A\bigr)\circ w_\nu
\]
we see that the coefficient of $c\,p_{\nu'}M$ on $L$ is that of $w_\nu$, that is, $\nu$. Therefore $c\,p_{\nu'}M$ and $p_\nu$ differ by a M\"obius transformation from the left. Let $\mathrm{Sch}$ denote the Schwarzian derivative, which does not change under composition with M\"obius transformations from the left and is defined for all injective meromorphic functions. We obtain
\begin{equation}\label{eq:sch}
\mathrm{Sch}(p_\nu)=\mathrm{Sch}(c\,p_{\nu'}M)\quad\text{on }V\setminus\{\infty\} .
\end{equation}

\emph{Step 2: a family of coefficients.} By~\cite{AB60}, see also~\cite[Ch.~V]{Ahl06}, $p_\nu(z)$ depends for $z\in U\setminus\{\infty\}$ holomorphically on $\nu$ in finite-dimensional complex subspaces of $L^\infty(L_1)$, locally uniformly in $z$, and
\[
p_\nu(z)=z-\frac1\pi\int_{L_1}\frac{\nu(\zeta)}{\zeta-z}\,dA(\zeta)+O(\norm\nu_\infty^2) .
\]
Consequently $\mathrm{Sch}(p_\nu)(z)=-\frac6\pi(\mathcal Q\nu)(z)+O(\norm\nu_\infty^2)$ with
\[
(\mathcal Q\nu)(z)=\int_{L_1}\nu(\zeta)(\zeta-z)^{-4}\,dA(\zeta)\qquad(z\in V\setminus\{\infty\}) .
\]
The linear map $\mathcal Q$ from $L^\infty(L_1)$ to the holomorphic functions on $V\setminus\{\infty\}$ has infinite rank. Otherwise the functions $\zeta\mapsto(\zeta-z)^{-4}$, $z\in V\setminus\{\infty\}$, would span a finite-dimensional subspace of $L^1(L_1)$, and there would be distinct points $z_1,\dots,z_l$ and numbers $c_1,\dots,c_l$, not all zero, with $\sum_jc_j(\zeta-z_j)^{-4}=0$ for almost all $\zeta\in L_1$. This rational function has infinitely many zeros, because $L_1$ has positive area. It is therefore zero, which is impossible, because it has a pole at $z_j$ if $c_j\ne0$.

Hence there is a complex subspace $\mathcal E\subset L^\infty(L_1)$ of dimension $4$ on which $\mathcal Q$ is injective. The functions in $\mathcal Q(\mathcal E)$ are holomorphic on the connected set $V\setminus\{\infty\}$, so a function in this space is zero if all its derivatives at $z_0$ vanish. Since $\mathcal Q(\mathcal E)$ has finite dimension, there is a number $l$ such that the derivatives of order at most $l$ at $z_0$ are sufficient. For small $\nu\in\mathcal E$ let $\mathsf J(\nu)\in\C^{l+1}$ be the vector of the derivatives of $\mathrm{Sch}(p_\nu)$ of order at most $l$ at $z_0$. The map $\mathsf J$ is holomorphic, and its differential at $0$ is injective. There is a ball $\mathcal B\subset\mathcal E$ around $0$ such that $\mathsf J$ is bi-Lipschitz from $\mathcal B$ onto its image.

\emph{Step 3: counting.} Let $\nu'\in\mathcal B$. For a component $V'$ of $U$ the set of the isometries from $(V,h)$ to $(V',h)$ is empty or a manifold of dimension at most $3$ with countably many components, because the isometries of a connected surface form a Lie group of dimension at most $3$ by the theorem of Myers and Steenrod, which acts smoothly. The derivatives of an isometry $M$ at $z_0$ depend smoothly on $M$ in this manifold. Let $c$ be one of the two maps. The isometries $M$ for which $c\,p_{\nu'}M$ preserves the orientation form an open and closed subset. For these $M$ the map $c\,p_{\nu'}M$ is meromorphic and injective near $z_0$, and the derivatives of $\mathrm{Sch}(c\,p_{\nu'}M)$ of order at most $l$ at $z_0$ are a smooth function of $M$; near an $M$ with $c\,p_{\nu'}M(z_0)=\infty$ we compute them for $1/(c\,p_{\nu'}M)$, which has the same Schwarzian derivative. The image of this function is a countable union of sets of Hausdorff dimension at most $3$. The set $U$ has countably many components. If $\nu\in\mathcal B$ and $N_\nu$ is congruent to $N_{\nu'}$, then by~\eqref{eq:sch} $\mathsf J(\nu)$ is in the union of these images. It follows that the set of all such $\nu$ has Hausdorff dimension at most $3$. The ball $\mathcal B$ has the real dimension $8$, and it is not a countable union of such sets. Therefore the convex sets $N_\nu$, $\nu\in\mathcal B$, belong to uncountably many congruence classes.
\end{proof}

\begin{remark}\label{rem:paN}
If $L$ has interior points, the convex set $N$ alone does not determine the coefficient. Let $(N,\gamma)$ be a quasiconformal realization of $(U,h)$, and let $M\ne\id$ be a quasiconformal homeomorphism of $\Sph$ that is the identity outside a disc in the interior of $L$. Then $(N,M\circ\gamma)$ is a quasiconformal realization of $(U,h)$ with the same convex set. The two realizations are not equivalent. In fact, their maps are $w$ and $wM^{-1}$. They agree on $U$. If they had the same coefficient on $L$, they would have the same coefficient on $\Sph$, and $wM^{-1}=Bw$ with a M\"obius transformation $B$. On the open set $w(U)$ this gives $B=\id$, hence $M=\id$, a contradiction.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:pad}]
\emph{Existence.} Let $(N,\gamma)$ be a realization in the class with coefficient $\nu$ of Theorem~\ref{thm:pa}(a), for $L=\Lambda$ and $U=\Omega$, such that $w=\hG\gamma^{-1}$ preserves the orientation, and let $X=\gamma^{-1}|_\Omega$. Let $g\in G$. Since $g$ is an isometry of $h$ and $g(\Omega)=\Omega$, $(N,g\circ\gamma)$ is a quasiconformal realization of $(\Omega,h)$ with the map $\hG(g\gamma)^{-1}=wg^{-1}$. If $g$ preserves the orientation, the coefficient of $wg^{-1}$ on $\Lambda$ is $\nu$ by~\eqref{eq:nuinv} for $g^{-1}$. If $g$ reverses it, let $r$ be a reflection of $\HH^3$. The realization $(r(N),g\gamma r^{-1})$ is equivalent to $(N,g\gamma)$, its map is $rwg^{-1}$, and the coefficient of this map on $\Lambda$ is again $\nu$ by~\eqref{eq:nuinv}. In both cases $(N,g\gamma)$ and $(N,\gamma)$ are equivalent by Theorem~\ref{thm:pa}(a). Hence there is an isometry $\chi(g)$ with $\chi(g)N=N$ and $\gamma\circ\chi(g)=g\circ\gamma$. It is unique, because an isometry that is the identity on $\partial N$ is the identity, as in the proof of Theorem~\ref{thm:main}(b). The remaining properties follow word by word as in the proof of Corollary~\ref{cor:klein}.

\emph{Uniqueness.} As in the proof of Corollary~\ref{cor:klein} the pair $(N',\gamma')$ with $\gamma'=w'^{-1}\hG'$ is a quasiconformal realization of $(\Omega,h)$, and its coefficient is $\nu$. By Proposition~\ref{prop:pauniq} there is $A$ with $A(N)=N'$, $\gamma'A=\gamma$ and $w'=Aw$. Since $w$ and $w'$ preserve the orientation, so does $A$. The formulas for $X'$ and $\chi'$ follow as before.

\emph{Invariance.} Let $(w,\chi,N,X)$ be a quadruple as in Corollary~\ref{cor:klein} for which $w$ preserves the orientation. From $wg=\chi(g)w$ we see that $wg$ and $w$ have the same coefficient if $g$ preserves the orientation, and that $rwg$ and $w$ have the same coefficient for a reflection $r$ if $g$ reverses it. On $\Lambda$ this is~\eqref{eq:nuinv}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pafront}]
The existence is Theorem~\ref{thm:pa}(b). Let $N$ be a convex set with the boundary data $(U,h)$ and the homeomorphism $\gamma$, and let $w=\hG\gamma^{-1}$. By Lemmas~\ref{lem:inj} and~\ref{lem:bg} $N$ satisfies~\eqref{eq:bg}, and as in the proof of Corollary~\ref{cor:remov} $w$ is quasiconformal on $U$, up to the orientation. On the interior of $L$ we have $w=\gamma^{-1}$, which is conformal, up to the orientation. Since the frontier of $L$ is removable, $w$ is quasiconformal, and $(N,\gamma)$ is a quasiconformal realization. After a reflection of $N$ we may assume that $w$ preserves the orientation. Then its coefficient vanishes on the interior of $L$. The frontier of $L$ is not $\Sph$, and it has zero area, because it is removable, see~\cite[Prop.~5.7 and its proof]{You15}. Hence the coefficient of the class of $(N,\gamma)$ is zero, and the uniqueness follows from Theorem~\ref{thm:pa}(a).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pamixed}]
(a) Let $L=\Omega_0^+\cup C_0$. This is a closed set with the interior $\Omega_0^+$ and the frontier $C_0$, which is removable by Section~\ref{sec:qconv}. The interior of $\partial_\infty N$ is $\gamma^{-1}(\Omega_0^+)$ for every realization $(N,\gamma)$, and the claim is Corollary~\ref{cor:pafront}.

(b) Let $C_0$, $\Omega_0^\pm$ and $R^\pm$ be as in the proof of Lemma~\ref{lem:weld} for $\Phi$. Let $h_*$ be the image of $h$ under $R^-$, a metric on $\Omega_0^-$. It is tame, by the last part of that proof, applied to $\Omega_0^-$ and its complement $L=\Omega_0^+\cup C_0$.

\emph{Existence.} Let $(N,\gamma)$ be as in~(a) for $h_*$. Let $\iota=\gamma^{-1}\circ R^-$ and $a=\gamma^{-1}\circ R^+$ on $\overline\Delta$. Then $\iota$ is an isometry from $(\Delta,h)$ to $\partial N$, $a$ is conformal or anticonformal on $\Delta$, and both have the required extensions. On $\Sone$ we have $\iota^{-1}a=(R^-)^{-1}R^+=\Phi$. The ideal boundary of $N$ is the image of $L$ under the homeomorphism $\hG\gamma^{-1}$, which is quasiconformal up to the orientation. Therefore it is a closed disc bounded by a quasicircle.

\emph{Uniqueness.} Let $(N,\iota,a)$ be a triple as in~(b). Let $\gamma=R^-\circ\iota^{-1}$ on $\partial N\cup C$ and $\gamma=R^+\circ a^{-1}$ on $\partial_\infty N$. On $C$ the two definitions agree, because $R^+a^{-1}=R^-\Phi a^{-1}=R^-\iota^{-1}$ there. Hence $\gamma$ is a homeomorphism from $\partial_0N$ to $\Sph$ as in~(a) for $h_*$. If $(N',\iota',a')$ is another triple with the map $\gamma'$, there is by~(a) an isometry $A$ with $A(N)=N'$ and $\gamma'A=\gamma$. This means $A\iota=\iota'$ and $Aa=a'$.
\end{proof}

\section{Existence of induced metric conformal structures}\label{sec:imcs}

Let $N\subset\HH^3$ be a closed convex set with interior points and $L=\partial_\infty N$. In this section the boundary of $N$ need not be smooth unless we say so. A homeomorphism $\gamma\colon\partial_0N\to\Sph$ that is conformal on $\partial N$ and on the interior of $L$ is an \emph{induced metric conformal structure} on $\partial_0N$~\cite[Def.~1.8]{Sch20}. Remark~\ref{rem:imcs} shows that it need not be unique. Here we show that it always exists, and that there is a canonical one.

\emph{Convention.} For a convex surface the conformal class of the induced metric is the measurable conformal class $[g]$ of $g=\chi^*g_{\HH^3}$ in bi-Lipschitz graph charts $\chi$; convex surfaces are locally Lipschitz graphs. In the upper half-space model $g_{\HH^3}=g_{\rm eucl}/t^2$, so the Euclidean metric of a conformal model gives the same class. For $C^2$ surfaces this is the usual class.

\begin{theorem}\label{thm:imcs}
Let $N\subset\HH^3$ be a closed convex set with interior points. Then $\partial_0N$, oriented as the boundary of the closure of $N$ in the closed ball, admits an orientation-preserving induced metric conformal structure $\gamma_{\rm can}$. If $L\ne\emptyset$, normalize $\infty\in L$ in the upper half-space model, and let $X=\partial_0N\setminus\{\infty\}\subset\R^3$ carry the restricted Euclidean metric. Then $\gamma_{\rm can}$ can be chosen geometrically $1$-quasiconformal on $X$, that is, $\mathrm{mod}(\gamma_{\rm can}\Gamma)=\mathrm{mod}(\Gamma)$ for all path families $\Gamma$ in $X$. This property does not depend on the normalization, and it determines $\gamma_{\rm can}$ up to M\"obius transformations.
\end{theorem}

Together with Remark~\ref{rem:imcs} this answers~\cite[Question~1.9]{Sch20} for convex sets with interior points: induced metric conformal structures always exist, and they are unique up to M\"obius transformations exactly when the image of the frontier of $L$ is conformally rigid. For one direction see Remark~\ref{rem:imcs}. For the other one let $S$ be a homeomorphism of $\Sph$ that is conformal outside $\gamma_{\rm can}(\mathrm{Fr}\,L)$ and not a M\"obius transformation; then $S\circ\gamma_{\rm can}$ is another induced metric conformal structure.

\subsection{An area bound for the normal map}
If $L=\emptyset$, then $\partial_0N=\partial N$ is a topological sphere. The charts $\psi\circ\chi^{-1}$ in the paragraph on conformality below have conformal transition maps, and the uniformization theorem gives $\gamma_{\rm can}$, which is unique up to M\"obius transformations. If $L=\Sph$, then $N=\HH^3$ and $\gamma_{\rm can}=\id$. We now assume $\infty\in L\ne\Sph$. The closure of $N$ in the closed ball is a compact convex body with boundary $\partial_0N$, a $2$-sphere; so $X\cong\R^2$, and $X$ is closed and unbounded in $\R^3$. Since $N$ contains the upward vertical ray from each of its points, every support plane at $y\in\partial N$ is vertical or a hemisphere with $N$ outside.

\begin{lemma}\label{lem:imcsdisp}
Let $y=(z,s)\in\partial N$ and let $\nn$ be an exterior normal at $y$. The geodesic ray from $y$ in direction $\nn$ ends at $\xi\in\Sph\setminus L$ with $|\xi-z|\le s$.
\end{lemma}

\begin{proof}
A unit vector at $y$ with Euclidean direction $w=(w_h,w_t)$ generates the geodesic ending at $\xi=z+s\,w_h/(1-w_t)$, so $|\xi-z|=s\sqrt{(1+w_t)/(1-w_t)}$. Angles are Euclidean, and the upward vertical lies in the tangent cone of $N$ at $y$, so $w_t\le0$ for $\nn$. The point $\xi$ lies in the open ideal disc beyond the support plane, which misses $L$.
\end{proof}

For a $C^2$ convex surface with shape operator $B$ and hyperbolic normal map $\cG$, the identity $\cG^*(\mathrm{vis}_y)=\mathrm I((\id+B)\cdot,(\id+B)\cdot)$ holds, where $\mathrm{vis}_y$ is the visual metric from $y$ (see the proof of Lemma~\ref{lem:normal}); at $y=(z,s)$, $\mathrm{vis}_y=2s|d\xi|/(s^2+|\xi-z|^2)$.

Luo and Wu proved that the Euclidean area of $\partial N$ in the Poincar\'e ball is at most $16\pi$ for every convex set $N$~\cite[Thm.~4.1]{LW24}. Rajala's theorem needs the following local quadratic bound, at every point and every scale.

\begin{lemma}\label{lem:imcsmass}
$\mathcal H^2(X\cap B(x,r))\le65\pi r^2$ for all $x\in\R^3$ and $r>0$.
\end{lemma}

\begin{proof}
Let $N_\eps$ be the closed $\eps$-neighbourhood of $N$. Then $\partial_\infty N_\eps=L$, $\partial N_\eps$ is $C^{1,1}$ with $B\ge\tanh\eps$, and its normal map $\cG_\eps$ is injective and locally Lipschitz; injectivity holds because maximal horoballs touch a convex set in one point. By the identity above and the area formula, for Borel $E\subset\partial N_\eps$
\[
|\cG_\eps(E)|=\int_E\det(\id+B)\Bigl(\frac{s^2+|\xi-z|^2}{2s^2}\Bigr)^2da_{\rm eucl}\ge\tfrac14\,\mathcal H^2_{\rm eucl}(E),
\]
since $\det(\id+B)\ge1$ and $|\xi-z|\le s$ (Lemma~\ref{lem:imcsdisp}).
\begin{itemize}
\item \emph{$x_t\ge2r$.} Here $B(x,r)$ lies in the hyperbolic ball about $x$ of radius $s_0$ with $\sinh s_0\le1.5r/x_t$. The hyperbolic area of $\partial N$ in it is at most $4\pi\sinh^2s_0$: the nearest-point retraction onto $N\cap\overline B$ is $1$-Lipschitz, and every point of $\partial N\cap B$ is the image of the exit point of its normal ray. With $t\le1.5x_t$ this gives Euclidean area at most $20.25\pi r^2$.
\item \emph{$x_t<2r$.} Let $E=\partial N\cap B(x,r)$. The nearest-point retraction $\pi_\eps\colon\partial N_\eps\to\partial N$ is onto (normal rays), $1$-Lipschitz and moves points by $\eps$. So $\mathcal H^2_{\rm eucl}(E)\le e^{2\eps}\mathcal H^2_{\rm eucl}(\pi_\eps^{-1}E)$. Points of $\pi_\eps^{-1}E$ lie at height $<3re^\eps$, within horizontal distance $r+3r\sinh\eps$ of $x_h$. By Lemma~\ref{lem:imcsdisp} their normal images lie in $B(x_h,r+3r\sinh\eps+3re^\eps)$. Hence $\mathcal H^2(E)\le e^{2\eps}4\pi(r+3r\sinh\eps+3re^\eps)^2\to64\pi r^2$.
\item The plane part contributes $|L\cap B(x,r)|\le\pi r^2$. \qedhere
\end{itemize}
\end{proof}

\subsection{Proof of Theorem~\ref{thm:imcs}}
By Lemma~\ref{lem:imcsmass}, $X$ satisfies the mass upper bound of Rajala~\cite[(4)]{Raj17}. By~\cite[Thms.~1.4 and~1.6]{Raj17} $X$ is quasiconformally equivalent to a planar domain, and by~\cite[Thm.~1.5]{Raj17}, whose last statement concerns subsets $X$ of $\R^N$, there is a homeomorphism $F\colon X\to\Omega_X$ onto a simply connected planar domain with $\mathrm{mod}(F\Gamma)=\mathrm{mod}(\Gamma)$ for all path families. In the proof of~\cite[Thm.~1.5]{Raj17} the constant is $1$ for the following reason. At density points of the sets on which $F^{-1}$ is Lipschitz, the metric differential is $|Dk(x)v|$ for a Lipschitz extension $k$ into $\R^3$, so it is induced by an inner product.

The domain is not the disc. Curves from $B(x,r)$ to $X\setminus B(x,R)$ have modulus at most $8C_U/\log_2(R/r)$~\cite[Lemma~15.1]{Raj17}, which tends to $0$, while in the disc the corresponding modulus is bounded below. So $\Omega_X=\C$, and $F$ extends by $F(\infty)=\infty$ to a homeomorphism $\gamma_{\rm can}\colon\partial_0N\to\Sph$.

\emph{Conformality.} On $\operatorname{int}L$, $\gamma_{\rm can}$ is a planar homeomorphism preserving moduli, hence conformal or anticonformal; compose with a reflection if needed, as the orientation behaviour is global. On $\partial N$ take a bi-Lipschitz chart $\chi$ and a quasiconformal $\psi$ with $\psi^*g_{\rm eucl}\in[\chi^*g_{\HH^3}]$. Moduli for $\chi^*g_{\rm eucl}$ and $\chi^*g_{\HH^3}$ agree (conformal invariance; Fuglede's lemma for the null set where $\chi$ is not differentiable). Quasiconformal maps preserve moduli of the pulled-back structures (they are ACL with Lusin's conditions~\cite{LV73}). So $\gamma_{\rm can}\circ\chi\circ\psi^{-1}$ is a planar $1$-quasiconformal map, hence conformal.

\emph{Canonicity.} A M\"obius change of model is a conformal diffeomorphism of $\R^3$ minus a pole, so it preserves $2$-moduli of path families in $X$ away from the poles. Points carry zero modulus (by the same modulus estimate) both in $X$ and in $\C$. If $\gamma_1,\gamma_2$ both have the property, $\gamma_2\gamma_1^{-1}$ preserves moduli on $\Sph$ minus two points; it is conformal there and hence M\"obius. \qed

\subsection{Comparison with the normal map}
\begin{proposition}\label{prop:imcscomp}
Let $N$ have bounded geometry~\eqref{eq:bg}, and let $\emptyset\ne L\ne\Sph$. In the normalization of Theorem~\ref{thm:imcs}, $\hG$ restricts to a bi-Lipschitz homeomorphism from $X$ onto $\C$, with constants that depend only on the constants in~\eqref{eq:bg}. The homeomorphism $\Phi=\gamma_{\rm can}\circ\hG^{-1}$ of $\Sph$ is quasiconformal, $(1+b_1)$-quasiconformal on $\Sph\setminus L$, and conformal almost everywhere on $L$. In particular it is $(1+b_1)$-quasiconformal.
\end{proposition}

\begin{proof}
Let $\Psi=\hG^{-1}$, with $\Psi=\id$ on $L$.
\begin{itemize}
\item \emph{Near $L$.} Let $\xi\in\Sph\setminus L$, $d=\mathrm{dist}(\xi,L\setminus\{\infty\})$, and $y=\Psi(\xi)=(z,s)$. The vertical geodesic over a nearest point of $L$ lies in $\hull(L)$, and the horoball at $\xi$ through $y$ misses it, so its Euclidean diameter is at most $2d$. Hence $s\le2d$, and $|\Psi(\xi)-\xi|\le|z-\xi|+s\le4d$ by Lemma~\ref{lem:imcsdisp}. Moreover $|\hG(y)-y|\le\sqrt2\,s$ for $y=(z,s)\in\partial N$, by Lemma~\ref{lem:imcsdisp}; with $s=0$ on $L$ this holds on $X$.
\item \emph{Off $L$.} By the identity of Lemma~\ref{lem:imcsmass}, $\cG$ has dilatation at most $1+b_1$ for the Euclidean metrics, and $|d\cG(v)|_{\rm eucl}\le(1+b_1)|v|_{\rm eucl}$ and $\det D\cG\le(1+b_1)^2$, because $(s^2+|\xi-z|^2)/(2s^2)\le1$. The Jacobian of $\Psi$ is at most $4$, so $|D\Psi|_{\rm eucl}\le2\sqrt{1+b_1}$ (operator norm).
\item \emph{Lipschitz.} Let $\xi,\xi'\in\C$. If $|\xi-\xi'|<\frac12\max(d,d')$, the segment $[\xi,\xi']$ misses $L$, and the bound off $L$ applies. Otherwise $d,d'\le2|\xi-\xi'|$, and the bound near $L$ gives $|\Psi(\xi)-\Psi(\xi')|\le4d+|\xi-\xi'|+4d'\le17|\xi-\xi'|$. So $\Psi$ is $\Lambda_1$-Lipschitz on $\C$, with $\Lambda_1=\max(17,2\sqrt{1+b_1})$. Conversely, let $y=(z,s)$ and $y'=(z',s')$ be points of $X$, let $r_2,\mu_0$ be the constants of Lemma~\ref{lem:width}(c), whose proof does not use the number of points of $L$, and let $c=\min(\frac12,\frac{r_2}2)$. If $|y-y'|\ge c\max(s,s')$, then $|\hG(y)-\hG(y')|\le\sqrt2(s+s')+|y-y'|\le(1+2\sqrt2/c)|y-y'|$. Otherwise, say $s\ge s'$, we have $s'>s/2$; so $y,y'\in\partial N$ and $d(y,y')\le2|y-y'|/s<r_2$. By Lemma~\ref{lem:width}(c) they are joined by a curve in $\partial N$ of hyperbolic length at most $\mu_0d(y,y')$. On it the height is at most $e^{\mu_0r_2}s$, so its Euclidean length is at most $2\mu_0e^{\mu_0r_2}|y-y'|$, and $|\cG(y)-\cG(y')|\le2(1+b_1)\mu_0e^{\mu_0r_2}|y-y'|$ by the bound off $L$. So $\hG$ is bi-Lipschitz from $X$ onto $\C$.
\item \emph{Quasiconformality.} Let $\Lambda$ be a bi-Lipschitz constant of $\Psi\colon\C\to X$. For every path family $\Gamma$ in $\C$ we have $\Lambda^{-4}\mathrm{mod}(\Gamma)\le\mathrm{mod}(\Psi\Gamma)\le\Lambda^4\mathrm{mod}(\Gamma)$, and $\mathrm{mod}(\Phi\Gamma)=\mathrm{mod}(\Psi\Gamma)$ by Theorem~\ref{thm:imcs}. So $\Phi$ is $\Lambda^4$-quasiconformal on $\C$, and hence on $\Sph$. On $\Sph\setminus L$ it is $(1+b_1)$-quasiconformal, since $\gamma_{\rm can}$ is conformal on $\partial N$.
\item \emph{On $L$.} Let $x$ be a density point of $L$. Then $\mathrm{dist}(\xi,L)=o(|\xi-x|)$ as $\xi\to x$, and the bound near $L$ gives $\Psi(\xi)=\xi+o(|\xi-x|)$; so $\Psi$ is differentiable at $x$, and its differential is the inclusion $\R^2\to\R^3$. Since $\Phi$ is quasiconformal, for almost every $x\in L$ the map $\Phi^{-1}$ is differentiable at $\zeta=\Phi(x)$ with an invertible differential $A$ (Lusin's condition $N$ for $\Phi^{-1}$). Then $k=\gamma_{\rm can}^{-1}=\Psi\circ\Phi^{-1}$ is differentiable at $\zeta$ with $Dk(\zeta)=A$, so its metric differential at $\zeta$ is $v\mapsto|Av|$. By the construction in~\cite[(83)]{Raj17} for $X\subset\R^3$ and the uniqueness in Theorem~\ref{thm:imcs}, the metric differential of $k$ is almost everywhere a multiple of the Euclidean norm. Hence $A$ is conformal for almost every such $\zeta$, and the Beltrami coefficient of $\Phi$ vanishes almost everywhere on $L$. \qedhere
\end{itemize}
\end{proof}

From now on $L$ denotes the complement of the domain $U$ of the data, as in Definition~\ref{def:qc}. The ideal boundary of $N$ is $\partial_\infty N$, and Proposition~\ref{prop:imcscomp} is applied with $\partial_\infty N$ in the place of $L$.

\begin{corollary}\label{cor:imcscanon}
Let $L$ have zero area and at least three points, let $h$ be tame on $U=\Sph\setminus L$, and let $(N,\gamma)$ be a realization of $(U,h)$. Then $(N,\gamma)$ is quasiconformal in the sense of Definition~\ref{def:qc} if and only if $\gamma=M\circ\gamma_{\rm can}$ for a M\"obius or anti-M\"obius transformation $M$.
\end{corollary}

\begin{proof}
By Lemmas~\ref{lem:inj} and~\ref{lem:bg}, $N$ has bounded geometry, since $\partial N$ is isometric to $(U,h)$. If $\gamma=M\gamma_{\rm can}$, then $\gamma\hG^{-1}=M\circ\gamma_{\rm can}\hG^{-1}$ is quasiconformal by Proposition~\ref{prop:imcscomp}. Conversely, $\Theta=\gamma\circ\gamma_{\rm can}^{-1}=(\gamma\hG^{-1})(\gamma_{\rm can}\hG^{-1})^{-1}$ is quasiconformal. On $\gamma_{\rm can}(\partial N)$ it is conformal or anticonformal, since $\gamma_{\rm can}$ is conformal on $\partial N$ and $\gamma$ is an isometry onto the conformal metric $h$. The complement $\gamma_{\rm can}(\partial_\infty N)=\Theta^{-1}(L)$ has zero area. So $\Theta$ is $1$-quasiconformal, hence M\"obius or anti-M\"obius.
\end{proof}

We say that $(U,h)$ is the \emph{canonical boundary data} of a closed convex set $N$ with interior points if $M\circ\gamma_{\rm can}$ maps $\partial N$ isometrically onto $(U,h)$ for some M\"obius or anti-M\"obius $M$. For $L$, $U$, $h$ as in Corollary~\ref{cor:imcscanon}, Theorem~\ref{thm:main} and the corollary show that there is a convex set with the canonical boundary data $(U,h)$, and that it is unique up to isometries of $\HH^3$; its boundary is smooth by Remark~\ref{rem:pog}.

\begin{corollary}\label{cor:imcspa}
Let $L\subsetneq\Sph$ be closed with at least three points, let $U=\Sph\setminus L$, and let $h$ be a tame metric on $U$. Then, up to isometries, exactly one convex set has $(U,h)$ as its canonical boundary data. With $\gamma=M\circ\gamma_{\rm can}$, it is the realization of Theorem~\ref{thm:pa}\textup{(b)}, that is, the class with coefficient $0$.
\end{corollary}

\begin{proof}
Let $(N,\gamma)$ be a quasiconformal realization of $(U,h)$ whose class has coefficient $0$ (Theorem~\ref{thm:pa}(b)), with $w=\hG\circ\gamma^{-1}$ orientation-preserving. By Lemmas~\ref{lem:inj} and~\ref{lem:bg}, $N$ has bounded geometry. Consider the homeomorphisms $\gamma\circ\hG^{-1}$ and $\gamma_{\rm can}\circ\hG^{-1}$ of $\Sph$. Both are quasiconformal: the first by definition, the second by Proposition~\ref{prop:imcscomp}. On $\Sph\setminus\partial_\infty N$ they have the same Beltrami coefficient, namely that of $\cG_*[\mathrm I]$, since $\gamma$ and $\gamma_{\rm can}$ are both conformal on $\partial N$. On $\partial_\infty N$ both coefficients vanish almost everywhere: for the first because the coefficient of the class is $0$ (Lusin's condition~$N$ for $w$), and for the second by Proposition~\ref{prop:imcscomp}. By uniqueness in the measurable Riemann mapping theorem, $\gamma\circ\hG^{-1}=M\circ\gamma_{\rm can}\circ\hG^{-1}$ for a M\"obius transformation $M$ (both maps preserve the orientation: $w$ by choice, and $\gamma_{\rm can}\circ\hG^{-1}$ because $\gamma_{\rm can}$ does and $\hG$ does, since by Lemma~\ref{lem:normal} its differential on $\partial N$ is $\id+B$; here $\partial_0N$ is oriented as the boundary of the closure of $N$ in the closed ball, as in Theorem~\ref{thm:imcs}), so $\gamma=M\circ\gamma_{\rm can}$. Hence $N$ has $(U,h)$ as its canonical boundary data.

Conversely, let $N'$ have $(U,h)$ as its canonical boundary data. Its boundary is smooth by Remark~\ref{rem:pog}, and $N'$ has bounded geometry by Lemmas~\ref{lem:inj} and~\ref{lem:bg}. So $(N',M'\gamma'_{\rm can})$ is a realization of $(U,h)$. By Proposition~\ref{prop:imcscomp} it is quasiconformal, and $M'\gamma'_{\rm can}\hG'^{-1}$ is conformal up to orientation almost everywhere on $\partial_\infty N'$. By Theorem~\ref{thm:pa}(b) it is equivalent to $(N,\gamma)$.
\end{proof}

\begin{remark}\label{rem:imcsbeltrami}
By Theorem~\ref{thm:pa}(a), the classes of quasiconformal realizations of $(U,h)$ are parametrized by their coefficients in $\mathcal M(L)$, and by Theorem~\ref{thm:pac}(a) they are not unique when $L$ has positive area. Corollary~\ref{cor:imcspa} shows that the canonical structure of Theorem~\ref{thm:imcs} selects exactly one class, the one with coefficient $0$. So for every closed $L\subsetneq\Sph$ with at least three points and every tame $h$, exactly one convex set, up to isometries, has $(U,h)$ as its canonical boundary data. If $L$ has zero area, Corollary~\ref{cor:imcspa} reduces to the statement after Corollary~\ref{cor:imcscanon}.
\end{remark}

\begin{remark}\label{rem:imcsgluing}
Here $L=\partial_\infty N$. Let $S$ be a component of $\partial N$ such that $\mathrm{Fr}\,S=\overline S\cap L$ is a non-degenerate continuum. By boundary bumping $\partial_0N\setminus S$ is connected, so $\gamma_{\rm can}(S)$ is a simply connected hyperbolic domain. If $L$ is a closed Jordan domain, or a Jordan curve, then $\gamma_{\rm can}(S)$ is a Jordan domain (Jordan curve theorem in the sphere $\partial_0N$; if $L$ is a closed Jordan domain, its interior is open in $\partial_0N$, and $\partial N$ is the other complementary component of $\partial L$). So the uniformizing maps of $\partial^\pm N$ extend to homeomorphisms from $\overline\Delta$ onto $\partial^\pm N\cup\mathrm{Fr}\,L$ (Carath\'eodory, applied to $\gamma_{\rm can}\circ\iota^\pm$), without curvature hypothesis: the gluing maps of Section~\ref{sec:quasicircles} are defined for every convex set that spans a Jordan curve. The hypothesis cannot be weakened to "contains a non-degenerate continuum": for $L$ two disjoint closed round discs, $\partial\hull(L)$ is an annulus.
\end{remark}

\part*{Part II. Third fundamental forms and mixed data}

\section{Remarks on the statements}\label{sec:dual}

In this part we prove Theorem~\ref{thm:dual}, Corollaries~\ref{cor:dualexist} and~\ref{cor:dualconst} and Theorem~\ref{thm:dualmixed}. The strategy is that of the first part, with surface groups in the place of reflection groups and with an energy identity for third fundamental forms. The notation of Section~\ref{sec:quasicircles} and Section~\ref{sec:v3intro} is used throughout. The third fundamental form is also the metric that is induced on the dual surface $\partial N^*$ in de Sitter space $\mathrm{dS}^3$.

\begin{remark}\label{rem:dualscope}
Theorem~\ref{thm:dual} and Corollary~\ref{cor:dualexist} answer~\cite[Question~4.5]{Sch20} (existence and uniqueness) for metrics with bounded derivatives and curvature in $[-1/\eps,-\eps]$. Here uniqueness is of the triple $(N,\iota^{*+},\iota^{*-})$. The gluing map $\sigma$ of~\cite{Sch20} goes from $\partial^-$ to $\partial^+$ and reverses the orientation; it corresponds to $(\Phi^*)^{-1}$ composed with a reflection. The cases of the question that remain are listed in Section~\ref{sec:limits}.
\end{remark}

\subsection{Constant curvature}\label{sec:dualconst}
For $K\in(-1,0)$ the surfaces $S^\pm_K(C)$ have extrinsic curvature $1+K$. So their third fundamental forms have constant curvature $K^*=K/(1+K)\in(-\infty,0)$, and are isometric to $\Delta_{K^*}=(\Delta,|K^*|^{-1}h_\Delta)$, which is dual-admissible. Conversely, if the third fundamental forms of $\partial^\pm N$ have constant curvatures $K^*_\pm$, then $\partial^\pm N$ have curvatures $K_\pm=K^*_\pm/(1-K^*_\pm)$, and $N=N(C)$ by Lemma~\ref{lem:convex}.

\begin{proof}[Proof of Corollary~\ref{cor:dualconst}]
(a) is Theorem~\ref{thm:dual} for $h^\pm=|K^*_\pm|^{-1}h_\Delta$, since $N(C)$ and $N(C')$ are the only convex sets with these third fundamental forms. (b) Injectivity is (a). Surjectivity follows from Corollary~\ref{cor:dualexist}, since the set it produces is $N(C)$ by the remark above.
\end{proof}

\section{A priori bounds for third fundamental forms}\label{sec:dualbounds}

\begin{lemma}\label{lem:dualchar}
Let $C$ be an oriented Jordan curve, not necessarily a quasicircle, and $\Omega$ a convex domain spanning $C$ whose third fundamental forms on $\partial^\pm\Omega$ are isometric to $(\Delta,h^\pm)$, with $h^\pm$ dual-admissible with data $(\eps,(c_k))$. Then:
\begin{enumerate}[label=(\arabic*)]
\setcounter{enumi}{-1}
\item $B>0$ on $\partial\Omega$, and $a_0\le\det B\le a_1$ with $a_0=\eps/(1+\eps)$, $a_1=1/(1+\eps)$;
\item[(a)] $\Omega$ lies in the $R_1$-neighbourhood of $\hull C$, with $R_1=\operatorname{artanh}((1+\eps)^{-1/2})$;
\item[(b)] $\Omega$ has bounded geometry~\eqref{eq:bg}, with constants $b_0,b_1,\beta_k$ depending only on $(\eps,(c_k))$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(0).} $\III=I(B\cdot,B\cdot)$ is isometric to a Riemannian metric, so $B$ is nondegenerate, and $B\ge0$ by convexity; hence $B>0$. The Gauss equation of the dual surface in $\mathrm{dS}^3$ gives $K_\III=1-1/\det B$. So $K_h\in[-1/\eps,-\eps]$ is equivalent to $a_0\le\det B\le a_1$.

\emph{(a).} Let $x\in\Omega\setminus\hull C$, let $m$ be its nearest point in $\hull C$, $\delta=d(x,m)$, $0<\tau<\delta$, and let $Q_\tau$ be the plane orthogonal to $[m,x]$ at distance $\tau$ from $m$. The closed half-space $H_\tau\ni x$ bounded by $Q_\tau$ has an ideal boundary disjoint from $C$, so $\Omega\cap H_\tau$ is compact. Let $y_0$ be a point of it farthest from $Q_\tau$, at distance $\varphi\ge\delta-\tau$. Then $y_0\in\partial\Omega$, and the equidistant surface of $Q_\tau$ through $y_0$ touches $\partial\Omega$ from outside, so $B(y_0)\ge\tanh\varphi\cdot\id$. Hence $\tanh^2(\delta-\tau)\le\det B(y_0)\le a_1$. Letting $\tau\to0$ gives $\delta\le R_1$.

\emph{(b).} Suppose (b) fails. Then there are $\Omega_j$ as in the lemma, spanning Jordan curves $C_j$, with the same data, and points $y_j\in\partial^+\Omega_j$ (the other sign is identical) at which the largest eigenvalue of $B$ tends to infinity, or the smallest tends to $0$, or $|\nabla^kB|$ tends to infinity for some $k$.

\emph{Step 1: normalization.} By isometries we move $y_j$ to a fixed point $o$ and the exterior normal at $y_j$ to a fixed vector $n_0$. By (a), $d(o,\hull C_j)\le R_1$, so the visual diameter of $C_j$ from $o$ is bounded below by a constant $c(R_1)>0$. After passing to a subsequence, $C_j\to C_\infty$ in the Hausdorff sense, where $C_\infty$ is a continuum with more than one point, hence infinite. Also $\Omega_j\to\Omega_\infty$ locally in the Hausdorff sense, where $\Omega_\infty$ is closed and convex, $\hull C_\infty\subset\Omega_\infty$, and $o\in\partial\Omega_\infty$.

\emph{Density identity.} In the Klein model, centred at a point $p$ and with coordinates in which a convex surface is the graph $y=(x,f(x))$ of a convex function over a disc in a plane through $p$,
\begin{equation}\label{eq:dualdensity}
\det B=\det D^2f\cdot\frac{(1-|y|^2)^2}{\bigl(1+|\nabla f|^2-(x\cdot\nabla f-f)^2\bigr)^2}.
\end{equation}
On compact ranges of $(x,f,\nabla f)$ the last factor is bounded above and below. So $a_0\le\det B\le a_1$ gives $\lambda\le\det D^2f\le\Lambda$, and $|\partial f(E)|\ge\lambda|E|$ for Borel sets $E$, with $\lambda,\Lambda$ depending on the range only.

\emph{Step 2: $\Omega_\infty$ has interior points.} Suppose not. Then $\Omega_\infty$ lies in a plane $P$ (not necessarily the limit of the tangent planes at $o$) and contains $\hull C_\infty$. This set has non-empty relative interior, since $C_\infty$ is an infinite subset of the circle $\partial_\infty P$. Let $p$ be a relative interior point and $D(p,2\rho)$ a disc in the relative interior. Near $p$, $\partial\Omega_j$ consists of two convex graphs over $D(p,2\rho)$ of height $\eta_j\to0$. They may belong to $\partial^+\Omega_j$ or to $\partial^-\Omega_j$; both satisfy $\det B\ge a_0$. Their gradients on $D(p,\rho)$ are $O(\eta_j/\rho)$, so $|\partial f_j(D(p,\rho))|=O(\eta_j^2)$. This contradicts $|\partial f_j(D(p,\rho))|\ge\lambda\pi\rho^2$.

\emph{Step 3: strict convexity at $o$.} Choose $q\in\operatorname{int}\Omega_\infty$ and a ball $B(q,\eps_0)\subset\Omega_\infty$, so that $B(q,\eps_0/2)\subset\Omega_j$ for large $j$. In the Klein model centred at $o$, near $o$ the surfaces $\partial\Omega_j$ and $\partial\Omega_\infty$ are graphs of convex functions $f_j\to f_\infty$ over a fixed disc $D_r$ in the plane through $o$ orthogonal to the direction of $q$, uniformly Lipschitz. By \eqref{eq:dualdensity}, $\lambda\le\det D^2f_j\le\Lambda$. Monge--Amp\`ere measures converge weakly under local uniform convergence, so the Monge--Amp\`ere measure of $f_\infty$ is $\ge\lambda\,dx$ on $D_r$. By Alexandrov's theorem in dimension two, $f_\infty$ is strictly convex on $D_r$.

\emph{Step 4: bound of $B$ near $o$.}
\begin{itemize}
\item By strict convexity, the sections of $f_j$ at points near $0$ of a fixed small height are compactly contained in $D_r$ and contain balls of a fixed radius, for large $j$. Caffarelli's interior $C^{1,\alpha}$ estimate for strictly convex solutions \cite{Caf1,Caf2} gives $|f_j|_{C^{1,\alpha}(D_s)}\le c$.
\item \emph{$\det B$ is H\"older.} Let $p_0=\nabla f_j(0)$. Strict convexity gives $\omega>0$ with $f_j(x)-f_j(0)-p_0\cdot x\ge\omega$ on $\partial D_r$. For $|p-p_0|<\omega/(2r)$ the function $f_j-p\cdot x$ attains its minimum inside $D_r$, so $\nabla f_j(D_r)\supset B(p_0,c)$. For $x,x'\in D_s$, with $s$ small, the segment from $p=\nabla f_j(x)$ to $p'=\nabla f_j(x')$ lies in this ball. Consider the curve in $\partial\Omega_j$ over it. Its unit normal is $n=\pm(f^*,p,-1)/(1+|p|^2-(f^*)^2)^{1/2}$ with $f^*=f_j^*(p)$ the Legendre transform, and $|\nabla f^*|\le r$. Hence $|dn|\le c|dp|$, and the $\III$-length of the curve is at most $c|p-p'|\le c|x-x'|^\alpha$. We take the segment in the $p$-variable rather than in $x$, because at this stage $\nabla f_j$ is only known to be H\"older continuous, which gives no bound for the length of the image of a segment in $x$. Since $|\nabla K_h|_h\le c$ by the data, $\det B=1/(1-K_\III)$ is bounded in $C^\alpha(D_s)$ as a function of $x$.
\item So $\det D^2f_j=g_j$ with $g_j$ bounded in $C^{\alpha'}$ and $g_j\ge\lambda$. Caffarelli's interior $C^{2,\alpha}$ estimate on a section~\cite{Caf} gives $|D^2f_j|\le c$ near $0$, and with $\det D^2f_j\ge\lambda$ also $D^2f_j\ge c^{-1}$. Hence $c^{-1}\le B_j\le c$ on a fixed neighbourhood $U$ of $o$.
\end{itemize}

\emph{Step 5: derivatives.} Since $\III\ge c^{-2}I$ on $U$, the set $U$ contains the $h_j$-disc of a fixed radius around $\iota_j^{*-1}(o)$. On that disc we use $h_\Delta$-normal coordinates, in which $h_j=e^{2u_j}h_\Delta$ is smooth with uniform bounds. Let $n\colon\partial\Omega_j\to\mathrm{dS}^3\subset\R^{3,1}$ be the dual immersion, with induced metric $h_j$ and timelike unit normal $x$ (the point of $\HH^3$). For a timelike unit vector $e$, put $z=\langle n,e\rangle$. Then
\[
\Hess_hz+z\,h=\pm\langle x,e\rangle\,h(B^{-1}\cdot,\cdot),\qquad
\det\nolimits_h(\Hess_hz+zh)=(1-K_h)(1+z^2+|\nabla z|^2).
\]
The second identity uses $\det B^{-1}=1-K_h$ and $\langle x,e\rangle^2=1+z^2+|\nabla z|^2$. By Step 4 the tensor $\Hess_hz+zh$ has eigenvalues in $[c^{-1},c]$. So the equation is uniformly elliptic, and $\log\det$ is concave. The Evans--Krylov theorem~\cite[Sec.~17.4]{GT01} and Schauder estimates give uniform $C^k$ bounds of $z$ for each $k$. Applying this to four timelike unit vectors that span $\R^{3,1}$ bounds $n$, then $B^{-1}$, $B$ and $I=\III(B^{-1}\cdot,B^{-1}\cdot)$, with all derivatives, near $o$. This contradicts the choice of $y_j$.
\end{proof}

\begin{remark}
The bound is not local in $\III$: a strip of constant curvature $-\mu^2$ is the third fundamental form of surfaces with a sharpening geodesic ridge, along which $B$ is unbounded. This is excluded here by two global facts: $\Omega$ is of hull type, and $\det B\ge a_0$ on the whole graph. A ridge through $o$ would give a segment in the limit graph, against Step~3. A curved ridge or a vertex would force $\det B\to\infty$, against $\det B\le a_1$.
\end{remark}

\subsection{Boundary maps and the gluing map}
\begin{lemma}\label{lem:dualglue}
Let $C$ be an oriented Jordan curve and $N$ a convex set that spans $C$, with $\III$-isometries $\iota^{*\pm}\colon(\Delta,h^\pm)\to\partial^\pm N$, where $h^\pm$ are dual-admissible with data $(\eps,(c_k))$. All constants below depend only on these data.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are isometries $\iota^\pm\colon(\Delta,e^{2v^\pm}h_\Delta)\to\partial^\pm N$ for the induced metrics, with admissible metrics $e^{2v^\pm}h_\Delta$, chosen such that the maps $j^\pm=(\iota^\pm)^{-1}\circ\iota^{*\pm}$ preserve the orientation; and $K_{\rm I}=\det B-1\in[a_0-1,a_1-1]$.
\item $j^\pm$ is a $(b_1/b_0)$-quasiconformal homeomorphism of $\Delta$.
\item $\iota^{*\pm}$ extends to a homeomorphism $\overline\Delta\to\partial^\pm N\cup C$ with boundary map $\theta^{*\pm}=\theta^\pm\circ j^\pm$, where $\theta^\pm$ is the boundary map of $\iota^\pm$ (Lemma~\ref{lem:sidesq}(b)). If $\theta^{*\pm}$ preserve the orientations, then $(\theta^{*\pm})^{-1}R^\pm$ are $\alpha^*$-quasisymmetric, with $R^\pm$ as in Lemma~\ref{lem:sidesq}(b).
\item $\Phi^*=(j^-)^{-1}\circ\Phi\circ j^+$ on $\Sone$, where $\Phi=(\theta^-)^{-1}\theta^+$. If $C$ is a $q$-quasicircle, then $\Phi^*$ is quasisymmetric with a constant depending on $q$ and the data. Conversely, if $\Phi^*$ is $q$-quasisymmetric, then $C$ is a $q'$-quasicircle with $q'$ depending on $q$ and the data.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:sidesq}(a) the surfaces $\partial^\pm N$ are complete discs. By the Gauss equation and Lemma~\ref{lem:dualchar}, their curvature $\det B-1$ lies in $[a_0-1,a_1-1]\subset[-1+\eps',-\eps']$ and has bounded derivatives. So they are conformally discs, and Lemma~\ref{lem:regq} gives isometries from admissible metrics. Composing with a reflection of $\Delta$ if necessary, $j^\pm$ preserves the orientation.
(b) For a tangent vector, $|v|_{\rm I}/|v|_\III=|v|_{\rm I}/|Bv|_{\rm I}\in[1/b_1,1/b_0]$. So the identity map from $(\partial N,\III)$ to $(\partial N,{\rm I})$ has distortion at most $b_1/b_0$.
(c) A quasiconformal homeomorphism of $\Delta$ extends to a quasisymmetric homeomorphism of $\Sone$. Lemma~\ref{lem:sidesq}(b) gives the extension of $\iota^\pm$ and the quasisymmetry of $(\theta^\pm)^{-1}R^\pm$. So $(\theta^{*\pm})^{-1}R^\pm=(j^\pm|_{\Sone})^{-1}(\theta^\pm)^{-1}R^\pm$ is quasisymmetric.
(d) The formula follows from (c). The rest is the proof of Lemma~\ref{lem:glue}, with (c) in place of Lemma~\ref{lem:sidesq}(b).
\end{proof}

\begin{proof}[Proof of the first claim of Theorem~\ref{thm:dual}]
Since $C$ is a quasicircle, the common gluing map $\Phi^*$ is quasisymmetric by Lemma~\ref{lem:dualglue}(d) for $N$. Lemma~\ref{lem:dualglue}(d) for $N'$, which uses only that $C'$ is a Jordan curve, shows that $C'$ is a quasicircle.
\end{proof}

\subsection{Normalization}\label{sec:dualnorm}
Fix three points $a_1,a_2,a_3\in\Sone$ in positive order. Let $o\in\HH^3$ be the centre of the ideal triangle with vertices $a_1,a_2,a_3$; then $o\in\hull(C)$ for every Jordan curve $C$ through the $a_i$. Let $M\in\PSU$ with $M(a_i)=\Phi^*(a_i)$. Replace $h^-$ by $M^*h^-$, and $\iota^{*-}$, $\iota'^{*-}$ by $\iota^{*-}\circ M$, $\iota'^{*-}\circ M$, with the same $M$ for $N$ and $N'$. The new metric is dual-admissible with the same data. The common gluing map becomes $M^{-1}\Phi^*$, which fixes the $a_i$. By Lemma~\ref{lem:dualglue}, $C$ and $C'$ are $q$-quasicircles with $q$ depending only on the data and on $\Phi^*$. We move them by isometries of $\HH^3$ so that $\theta^{*\pm}(a_i)=\theta'^{*\pm}(a_i)=a_i$, with the $a_i$ regarded as points of $\Sone\subset\Sph$.

\section{Approximation by surface groups}\label{sec:dualapprox}

\subsection{The groups}\label{sec:dualgroups}
Let $\Gamma\subset\PSU$ be a torsion-free cocompact Fuchsian group. It is residually finite, and only finitely many $\gamma\in\Gamma$ satisfy $d(0,\gamma0)\le2n$. So there is a normal subgroup $\Gamma_n$ of finite index with $d(0,\gamma0)>2n$ for $\gamma\in\Gamma_n\setminus\{1\}$. Let $D_n\subset\Delta$ be the open Dirichlet domain of $\Gamma_n$ with centre $0$; it contains the hyperbolic disc of radius $n$ about $0$. Let $j(z)=1/\bar z$ and $D_n^*=j(D_n)$. The translates of $D_n\cup D_n^*$ under $\Gamma_n$ are disjoint and cover $\Sph$ up to a null set.

Let $f$ be a $q$-quasiconformal homeomorphism of $\Sph$ with $f(a_i)=a_i$, let $C=f(\Sone)$, oriented by $f$, and let $\mu$ be the Beltrami coefficient of $f$. Let $\mu_n=\mu$ on $D_n\cup D_n^*$, extended by $\mu_n(\gamma z)\overline{\gamma'(z)}/\gamma'(z)=\mu_n(z)$ for $\gamma\in\Gamma_n$. Then $\|\mu_n\|_\infty\le\|\mu\|_\infty$ and $\mu_n\to\mu$ almost everywhere. Let $f_n$ be the quasiconformal homeomorphism with coefficient $\mu_n$ that fixes the $a_i$. By~\ref{Q2} every subsequence of $(f_n)$ has a uniformly convergent subsequence, whose limit has coefficient $\mu$ by~\ref{Q1} and fixes the $a_i$, hence equals $f$; so $f_n\to f$ uniformly. The group $G_n=f_n\Gamma_nf_n^{-1}$ consists of M\"obius transformations. It is a quasi-Fuchsian surface group with limit curve $C_n=f_n(\Sone)$, a $q$-quasicircle that contains $a_1,a_2,a_3$ in this order, and $C_n\to C$ in the Hausdorff sense. In particular $o\in\hull(C_n)$. Let $\Omega^\pm_n$ be the components of $\Sph\setminus C_n$.

\begin{lemma}\label{lem:dualmn}
$m_n=\min\{d(o,\gamma o):\gamma\in G_n\setminus\{1\}\}\to\infty$.
\end{lemma}

\begin{proof}
Otherwise there are a subsequence and $g_n\in\Gamma_n\setminus\{1\}$ such that $\gamma_n=f_ng_nf_n^{-1}$ converges in $\PSL$ to some $\gamma$. Then $g_n=f_n^{-1}\gamma_nf_n$ converges uniformly on $\Sone$ to the homeomorphism $f^{-1}\gamma f$. So $g_n$ stays in a compact subset of $\PSU$, which contradicts $d(0,g_n0)>2n$.
\end{proof}

\subsection{Two facts for quasicircles}
\begin{lemma}\label{lem:dualproper}
Let $C$ be an oriented $q$-quasicircle that contains $a_1,a_2,a_3$ in this order, let $N$ span $C$ with bounded geometry~\eqref{eq:bg} and hull type $R_1$, and let $\iota^\pm\colon(\Delta,h^\pm)\to\partial^\pm N$ be isometries from admissible metrics with $\theta^\pm(a_i)=a_i$. There is a function $\mathcal R\colon[0,\infty)\to[0,\infty)$, depending only on $q$, $R_1$ and the data, such that for $x\in\Delta$
\[
d(0,x)\le r\Rightarrow d_o(\iota^\pm(x))\le\mathcal R(r),\qquad d_o(\iota^\pm(x))\le r\Rightarrow d(0,x)\le\mathcal R(r).
\]
The same holds for $\III$-isometries $\iota^{*\pm}$ from dual-admissible metrics with $\theta^{*\pm}(a_i)=a_i$.
\end{lemma}

\begin{proof}
Let $R^\pm$ fix the $a_i$. They lie in a compact set of homeomorphisms from $\overline\Delta$ into $\Sph$ that depends on $q$ (Section~\ref{sec:qconv} and~\ref{Q2}). Let $J=(\cG\iota^\pm)^{-1}R^\pm$; by Lemma~\ref{lem:normal} and the proof of Lemma~\ref{lem:sidesq}(b) it is an $\alpha$-quasiconformal homeomorphism of $\overline\Delta$ with boundary values $(\theta^\pm)^{-1}R^\pm$, and by~\ref{Q2} these maps and their inverses lie in a compact set of homeomorphisms of $\overline\Delta$. Let $p=\iota^\pm(x)$ and $\zeta=\cG(p)$.

If $d(0,x)\le r$, then $\zeta=R^\pm J^{-1}(x)$ lies in a compact subset of $\Omega^\pm$ depending on $r$, so its spherical distance from $C$ is at least $c(r)>0$, and $t_U(\zeta)\le c(r)c_o(\zeta)$. By hull type and Lemma~\ref{lem:tU}(d),(a), $c_p(\zeta)\le c\,t_U(\zeta)$. Since $o\in N$ lies on the inner side of the support plane at $p$, also $c_o(\zeta)\le c_p(\zeta)$. As $c_p(\zeta)/c_o(\zeta)$ is the exponential of a difference of Busemann functions at $\zeta$, the point $p$ lies between two horospheres with centre $\zeta$ whose distances from $o$ are bounded in terms of $r$. If $d_o(p)$ were large, $p$ would lie close to $\zeta$ in the closed ball, hence deep in the half-space over the spherical disc of radius $c(r)$ about $\zeta$, which misses $\hull(C)$; this contradicts hull type.

If $d_o(p)\le r$, the support plane at $p$ bounds a half-space whose ideal disc lies in $\Omega^\pm$ and contains the disc of spherical radius $e^{-r}$ about $\zeta$. So $\zeta$ has spherical distance $\ge e^{-r}$ from $C$, and $x=J(R^\pm)^{-1}(\zeta)$ lies in a compact subset of $\Delta$ depending on $q$, $r$ and the data.

For $\iota^{*\pm}=\iota^\pm\circ j^\pm$ use that the maps $j^\pm$ of Lemma~\ref{lem:dualglue} are uniformly quasiconformal and fix the $a_i$.
\end{proof}

\begin{lemma}\label{lem:dualgrowth}
Let $N$ span a $q$-quasicircle $C$ with $o\in\hull(C)$ and hull type $R_1$, and let $\delta=2-q^{-2}$. There is $a_*=a_*(q,R_1)$ with
\[
\area(\partial N\cap B(o,r))+\vol(N\cap B(o,r))\le a_*e^{\delta r}\qquad(r\ge0).
\]
In particular, for $2\sigma>\delta$, the integrals of $e^{-2\sigma d_o}$ over $N$ and over $\partial N$ are bounded by $c(q,R_1,\sigma)$, and the integral over $\partial N\setminus B(o,r)$ by $c\,e^{-(2\sigma-\delta)r}$.
\end{lemma}

\begin{proof}
\emph{Separated sets.} Write $C=F(\Sone)$ with $F$ $q$-quasiconformal, normalized so that the $F(a_i)$ have mutual spherical distances at least a universal $\ell_0$. These maps and their inverses form compact families by~\ref{Q2}. By the area distortion~\ref{Q4} and Mori's theorem~\cite[Thm.~II.4.3]{LV73}, for Borel $E$ and points $x,y$:
\[
\area(F(E))\le c\,\area(E)^{1/q},\qquad\mathrm{dist}(F(x),F(y))\le c\,\mathrm{dist}(x,y)^{1/q},
\]
and likewise for $F^{-1}$. So the $\eta$-neighbourhood $C_\eta$ of $C$ has area at most $c\eta^{1/q^2}$, and an $\eta$-separated subset of $C$ has at most $c\eta^{-\delta}$ points, for $0<\eta\le1$.

\emph{Points of $N$ are close to rays.} Let $x\in N$ with $\rho=d_o(x)\ge R_1+1$, and let $u\in\Sph$ be the end of the ray from $o$ through $x$. If $C$ missed the spherical disc of radius $\omega$ about $u$, then $\hull(C)$ would miss the half-space over it. Then $d(x,\hull C)\ge\rho+\log\tan(\omega/2)$, so $\tan(\omega/2)\le e^{R_1-\rho}$. Hence some $\xi\in C$ has spherical distance $\omega$ from $u$ with $\tan(\omega/2)\le e^{R_1-\rho}$. The point $x'$ of $[o,\xi)$ with $d_o(x')=\rho$ satisfies $\sinh(d(x,x')/2)=\sinh\rho\sin(\omega/2)$, so $d(x,x')\le c$.

\emph{Counting.} For an integer $i\ge1$ let $\Xi_i$ be a maximal $e^{-i}$-separated subset of $C$; it has at most $ce^{\delta i}$ points. Every $x\in N$ with $i-1\le d_o(x)\le i$ lies within $c$ of a point at distance $i$ from $o$ on a ray $[o,\xi)$, $\xi\in\Xi_i$. A ball of radius $c$ has bounded volume, and it meets $\partial N$ in a set of area at most $4\pi\sinh^2c$, by the argument of Lemma~\ref{lem:width}(e), which uses only convexity. Summing over $i\le r+1$ gives the bound, since $\delta\ge1$; for the integrals, sum $e^{-2\sigma(i-1)}e^{\delta i}$.
\end{proof}
\subsection{Approximants with negative dual curvature}\label{sec:dualapproxN}
Let $N$ be as in Theorem~\ref{thm:dual}, normalized as in Section~\ref{sec:dualnorm}, so that $C=f(\Sone)$ for a $q$-quasiconformal $f$ fixing $a_1,a_2,a_3$, and let $\Gamma_n$, $G_n$, $C_n$, $\Omega_n^\pm$ and $m_n$ be as in Section~\ref{sec:dualgroups}. Write $d_n=d(\cdot,\hull C_n)$, $d_o=d(o,\cdot)$ and $\cG_N\colon\partial N\to\Sph\setminus C$ for the hyperbolic Gauss map. By Lemma~\ref{lem:dualchar}, $N$ has bounded geometry; let $r_0\le1$ be the constant of Lemma~\ref{lem:width}, so that $B(y,r_0)\subset N$ for $y\in\hull C$. All constants $c,C$ below depend only on the data of $h^\pm$ and on $q$, unless a dependence on $R$ is indicated; none depends on $n$.

\begin{proposition}\label{prop:dualapprox}
There is $R_0$ such that for every $R\ge R_0$ there are numbers $L_n\to\infty$ and, for large $n$, $G_n$-invariant convex domains $N_n$ spanning $C_n$ with compact quotient $N_n/G_n$, such that:
\begin{enumerate}[label=(\roman*)]
\item $N_n\cap B(o,L_n)=N\cap B(o,L_n)$ and $\partial^\pm N_n\cap B(o,L_n)=\partial^\pm N\cap B(o,L_n)$;
\item $\det B\le1-c\,e^{-2R}$ on $\partial N_n$, so that $K_\III\le-a$ with $a=a(R)>0$;
\item $b_0'\le B\le b_1'$ and $|\nabla^kB|\le\beta_k'$ on $\partial N_n$, with constants depending on $R$ but not on $n$.
\end{enumerate}
\end{proposition}

The numbers $L_n$ may be replaced by any smaller numbers tending to infinity. By (ii), the length condition recalled in Section~\ref{sec:dualpath} holds automatically.

\subsection{Epstein surfaces}\label{sec:dualepstein}
We use the upper half-space model. For a $C^2$ metric $\sigma=e^{2\phi}|dz|^2$ on a domain $\Omega\subset\C$, let $H_\sigma(z)$ be the horoball at $z$ of Euclidean diameter $\sqrt2\,e^{-\phi(z)}$, and let $\mathrm{Ep}(\sigma)$ be the envelope of the horospheres $\partial H_\sigma(z)$. For the following facts see Epstein~\cite{Eps84} and Krasnov and Schlenker~\cite{KS08}; (E5) is proved below.
\begin{enumerate}[label=(E\arabic*)]
\item The point $\mathrm{Ep}(\sigma)(z)\in\partial H_\sigma(z)$ is determined by $(\phi(z),d\phi(z))$. Where $\mathrm{Ep}(\sigma)$ is an immersion, its hyperbolic Gauss map is $z\mapsto z$ for the normal pointing towards $z$, and
\[
B=(\id-B^\infty_\sigma)(\id+B^\infty_\sigma)^{-1},\qquad B^\infty_\sigma=e^{-2\phi}\Bigl(\nabla^2\phi-d\phi\otimes d\phi+\tfrac12|d\phi|^2\delta\Bigr),\qquad\tr B^\infty_\sigma=-K_\sigma.
\]
\item If the eigenvalues $k_i$ of $B^\infty_\sigma$ satisfy $|k_i|\le1-c$, then $\mathrm{Ep}(\sigma)$ is an immersion with $B>0$ and principal curvatures $(1-k_i)/(1+k_i)$. Moreover $\det B<1$ if and only if $\tr B^\infty_\sigma>0$, that is, $K_\sigma<0$.
\item If $S$ is a $C^2$ convex surface whose Gauss map is a diffeomorphism onto $\Omega$, then $S=\mathrm{Ep}(\sigma_S)$, where $H_{\sigma_S}(z)$ is the horoball at $z$ tangent to $S$ at $\cG^{-1}(z)$.
\item $\mathrm{Ep}(e^{2s}\sigma_S)$ is the parallel surface of $S$ at distance $s$, on the side of the exterior normal.
\item For a function $w$, let $P_w(z)$ be the point at distance $w(z)$ from $\mathrm{Ep}(\sigma)(z)$ along the normal geodesic towards $z$. Then
\[
d\bigl(\mathrm{Ep}(e^{2w}\sigma)(z),P_w(z)\bigr)=2\operatorname{asinh}\bigl(|dw|_{e^{2w}\sigma}/(2\sqrt2)\bigr).
\]
Both points lie on $\partial H_{e^{2w}\sigma}(z)$. After a M\"obius map with $z=\infty$ both points lie at height $1/t'$, $t'=\sqrt2e^{-\phi-w}$, at horizontal distance $|\nabla w|/2$; this gives the formula.
\end{enumerate}
The superscript in $B^\infty_\sigma$ distinguishes this tensor from the shape operator $B^{-1}$ of the dual surface in $\mathrm{dS}^3$.

\subsection{A comparison lemma}\label{sec:dualcap}
For $z\in\Omega_n^\pm$ let $H_n(z)$ be the largest open horoball at $z$ disjoint from $\hull C_n$, and $r_n(z)\in\partial H_n(z)\cap\hull C_n$ its point of contact. For $x\in\partial N$ with $z=\cG_N(x)$ let $H_N(z)$ be the horoball at $z$ tangent to $\partial N$ at $x$; it is disjoint from $\operatorname{int}N$. For $t\ge0$ let $H^t(z)\supset H_N(z)$ be the horoball at $z$ whose boundary lies at distance $t$ beyond $\partial H_N(z)$.

\begin{lemma}[Cap lemma]\label{lem:dualcap}
\begin{enumerate}[label=(\alph*)]
\item There is a universal $c(t)$ such that the closed half-space bounded by $T_x\partial N$ that contains $N$ meets the closure of $H^t(z)$ inside $B(x,c(t))$.
\item \emph{(Height crossing.)} In the upper half-space, every geodesic segment from $(0,1)$ that reaches the height $Y>1$ does so first within hyperbolic length $\log Y+\log2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In the upper half-space with $z=\infty$ and $x=(0,1)$, the intersection is $\{|\xi|^2+y^2\le1,\ y\ge e^{-t}\}$.
(b) For vertical segments the claim is clear. On a semicircle of Euclidean radius $\rho_E\ge Y$ the length from the angle $\theta_0$ to $\theta_1$ is $\log(\tan(\theta_1/2)/\tan(\theta_0/2))$, with $\tan(\theta_1/2)\le Y/\rho_E$ and $\tan(\theta_0/2)\ge1/(2\rho_E)$. Semicircles of radius $<Y$ do not reach the height $Y$.
\end{proof}

\subsection{Choice of the constants}\label{sec:dualchoice}
First fix $R\ge R_0$; $R_0$ is determined in Section~\ref{sec:dualglobal}. Then choose $L_n\to\infty$ such that for large $n$:
\begin{enumerate}[label=(L\arabic*)]
\item $|d_n-d(\cdot,\hull C)|\le r_0/8$ on $B(o,2L_n+2R+4)$; this is possible because $\hull(C_n)\to\hull(C)$, so $d_n\to d(\cdot,\hull C)$ uniformly on compact sets;
\item $4L_n<m_n$ and $m_n>3L_n+2c(R_1+1)$, with $c(\cdot)$ from Lemma~\ref{lem:dualcap}(a);
\item $L_n\ge C_*R^2$, with $C_*$ from Section~\ref{sec:dualglued};
\item $\cG_N(\partial^\pm N\cap\overline B(o,1.5L_n))\subset\Omega_n^\pm$; this is possible because $\cG_N(\partial^\pm N\cap\overline B(o,r))$ is compact in $\Omega^\pm$ and $\Omega_n^\pm=f_nf^{-1}(\Omega^\pm)$ with $f_nf^{-1}\to\id$ uniformly.
\end{enumerate}
Here $R$ is fixed before $n$. By (L1), Lemma~\ref{lem:dualchar}(a) and Lemma~\ref{lem:width}(a) we have on $B(o,2L_n+2R+4)$
\begin{equation}\label{eq:dualincl}
N\subset\{d_n\le R_1+r_0/8\},\qquad B(m,r_0/2)\subset N\quad\text{for }m\in\hull C_n,\ d_o(m)\le2L_n+2R+2.
\end{equation}
The balls $\gamma B(o,2L_n)$, $\gamma\in G_n$, are disjoint.

\begin{lemma}\label{lem:dualcompare}
Let $\rho=2L_n+R+2$ and $t=R_1+1$.
\begin{enumerate}[label=(\roman*)]
\item If $x\in\partial^\pm N$ with $d_o(x)\le1.5L_n$ and $z=\cG_N(x)$, then $z\in\Omega_n^\pm$, $H_N(z)\subset H_n(z)\subset H^t(z)$, and $d(x,r_n(z))\le c(t)$.
\item If $z\in\Omega_n^\pm$ and $d_o(r_n(z))\le1.25L_n$, then $z\notin C$, the point $x=\cG_N^{-1}(z)$ satisfies $d(x,r_n(z))\le c'$ with $c'=c'(R_1,r_0)$, and $d_o(x)\le1.25L_n+c'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $Q=\hull C_n$. By \eqref{eq:dualincl}, $Q\cap B(o,\rho)\subset\operatorname{int}N$, and $z\in\Omega_n^\pm$ by (L4). Busemann functions are $1$-Lipschitz, so $B(x,t)\subset H^t(z)$. The nearest point $m$ of $Q$ to $x$ satisfies $d(x,m)\le R_1+r_0/8<t$, so $m\in\operatorname{int}H^t(z)$, and $m\in N$. The set $N$ lies in the closed half-space bounded by $T_x\partial N$ that does not contain $z$, so Lemma~\ref{lem:dualcap}(a) gives $N\cap\overline{H^t(z)}\subset B(x,c(t))$; in particular $m\in B(x,c(t))$. For $y\in Q\cap H^t(z)$ the segment $[m,y]$ lies in $Q\cap H^t(z)$, both sets being convex. As long as it stays in $B(x,c(t))\subset B(o,\rho)$ it lies in $Q\cap B(o,\rho)\subset N$, hence in $N\cap\overline{H^t(z)}$, which is contained in the open ball $B(x,c(t))$. So the segment never reaches $\partial B(x,c(t))$, and $Q\cap H^t(z)\subset B(x,c(t))$. Since $\overline{H_N(z)}$ meets $N$ only at $x\in\partial N$, and $Q\cap B(x,c(t))\subset\operatorname{int}N$, we get $Q\cap\overline{H_N(z)}=\emptyset$; so $H_N(z)\subset H_n(z)$. Since the point $m\in Q$ lies in the open horoball $\operatorname{int}H^t(z)$, $H_n(z)\subset H^t(z)$. Finally $r_n(z)\in Q\cap\overline{H^t(z)}\subset\overline{B(x,c(t))}$.

(ii) Use the upper half-space with $z=\infty$, $H_n(z)=\{y>1\}$ and $r_n(z)=(0,1)$; then $\hull C_n\subset\{y\le1\}$. Take $Y=e^{R_1+r_0/4}$. If $N$ met $\{y\ge Y\}$, a geodesic segment from $r_n(z)\in\operatorname{int}N$ to such a point would lie in $N$, and by Lemma~\ref{lem:dualcap}(b) it would first reach the height $Y$ at a point $p$ with $d(p,r_n(z))\le R_1+1$, so $p\in B(o,\rho)$. Since $\hull C_n\subset\{y\le1\}$, $d_n(p)\ge\log Y=R_1+r_0/4$, contradicting \eqref{eq:dualincl}. So $N\cap\{y\ge Y\}=\emptyset$. If a point $y'\in N$ has the height $h'<Y$ and the horizontal distance $D>2Y+1$ from $0$, the semicircle through $r_n(z)$ and $y'$ has its top, at height at least $(D-1)/2>Y$, between these two points. So the segment $[r_n(z),y']\subset N$ meets $\{y>Y\}$, which is impossible. Hence all points of $N$ have horizontal distance at most $2Y+1$ from $0$ and height less than $Y$. In particular $z=\infty\notin\partial_\infty N=C$, and $N\cap\{y\ge1\}$ is compact. Let $x=\cG_N^{-1}(z)$, the point of $\partial N$ of greatest height. Since $B(r_n(z),r_0/2)\subset N$ by \eqref{eq:dualincl}, its height lies in $[e^{r_0/2},Y]$. So $d(x,r_n(z))\le c'(R_1,r_0)$.
\end{proof}

\subsection{Metrics at infinity}\label{sec:dualmetrics}
For a $C^2$ conformal metric $\sigma$ and a function $w$, the definition in (E1) gives
\begin{equation}\label{eq:dualconf}
B^\infty_{e^{2w}\sigma}=e^{-2w}\Bigl(B^\infty_\sigma+\sigma^{-1}\Hess_\sigma w-\sigma^{-1}(dw\otimes dw)+\tfrac12|dw|^2_\sigma\,\id\Bigr).
\end{equation}
Let $\sigma_N=e^{2\phi_N}|dz|^2$ be the metric at infinity of $\partial^\pm N$ on $\Omega^\pm$ (E3). The eigenvalues of $B^\infty_{\sigma_N}$ are $k=(1-b)/(1+b)$ with $b\in[b_0,b_1]$ the principal curvatures, so $|k_i|\le1-c_N$. Moreover $\det B\le a_1<1$ gives $\tr B^\infty_{\sigma_N}\ge c_1>0$, since $(1-k_1)(1-k_2)\le a_1(1+k_1)(1+k_2)$ implies $k_1+k_2\ge(1-a_1)(1-(1-c_N)^2)/(1+a_1)$. Let $h_n$ be the complete hyperbolic metric of $\Omega_n^\pm$ and $\sigma_{\rm far}=e^{2R}h_n$. It is $G_n$-invariant, and $\tr B^\infty_{\sigma_{\rm far}}=e^{-2R}$. By the Kraus--Nehari bound for the Schwarzian derivative~\cite{Neh49}, the eigenvalues of $B^\infty_{h_n}$ are bounded by a universal $C_0$, so those of $B^\infty_{\sigma_{\rm far}}$ are bounded by $C_0e^{-2R}$. By compactness of the class of normalized univalent functions, the derivatives of $B^\infty_{h_n}$ of every order are bounded universally in $h_n$-units.

Let $V_n=\cG_N(\partial^\pm N\cap B(o,1.5L_n))\subset\Omega^\pm\cap\Omega_n^\pm$ (by (L4)), and on $V_n$ let $\psi_0=\phi_{h_n}-\phi_N$, so that $\sigma_{\rm far}=e^{2(R+\psi_0)}\sigma_N$.

\begin{lemma}\label{lem:dualpsi}
On $V_n$ we have $|\psi_0|\le C$, and on $V_n':=\cG_N(\partial^\pm N\cap B(o,1.45L_n))$ we have $|\nabla^k\psi_0|_{\sigma_N}\le C_k$ for $k\ge1$.
\end{lemma}

\begin{proof}
\emph{Size.} By Lemma~\ref{lem:dualcompare}(i), $H_N(z)\subset H_n(z)\subset H^t(z)$, so the Euclidean diameters of $H_N(z)$ and $H_n(z)$ differ by a factor in $[e^{-t},1]$. Normalize by a M\"obius map so that $z=0$, $\infty\notin\Omega_n^\pm$, and the Riemann map $F\colon\Delta\to\Omega_n^\pm$ satisfies $F(0)=0$, $F'(0)=1$. By the Koebe $1/4$ theorem $\Omega_n^\pm\supset D(0,1/4)$, so the horoball at $0$ of diameter $1/4$ misses $\hull(\Sph\setminus\Omega_n^\pm)$. By Schwarz's lemma there is $w\notin\Omega_n^\pm$ with $|w|\le1$; the vertical geodesic over $w$ lies in $\hull(\Sph\setminus\Omega_n^\pm)$, so $H_n(0)$ has diameter at most $2$. The facing boundary component of $\hull(\Sph\setminus\Omega_n^\pm)$ is that of $\hull C_n$. Since the density of $h_n$ at $0$ is $2$, the diameter of $H_{h_n}(0)$ is $\sqrt2/2$. Hence $|\psi_0(z)|\le C$.

\emph{Derivatives.} By \eqref{eq:dualconf} applied to $\sigma_N$ and $w=\psi_0$,
\[
\Hess_{\sigma_N}\psi_0-d\psi_0\otimes d\psi_0+\tfrac12|d\psi_0|^2\sigma_N=\sigma_N\bigl(e^{2\psi_0}B^\infty_{h_n}-B^\infty_{\sigma_N}\bigr)=:A,
\]
and $|A|_{\sigma_N}\le C$. Let $v=e^{-\psi_0}$; then $\Hess_{\sigma_N}v=-vA+\frac{|dv|^2}{2v}\sigma_N$. Suppose $|dv|_{\sigma_N}=p$ at some point of $V_n'$, and let $f(s)=v(\gamma(s))$ along the unit-speed $\sigma_N$-geodesic $\gamma$ in the direction of $\nabla v$. Then $f'(0)=p$ and $f''\ge-Cv+(f')^2/(2v)$. Since $e^{-C}\le v\le e^C$, as long as $f'\ge p/2$ we have $f''\ge-C'$. So $f'\ge p/2$ on $[0,\min(p/(2C'),4e^C/p)]$, and $f$ increases by more than $2e^C$ if $p\ge p_0(C)$, a contradiction. Here we used that $V_n$ contains the $\sigma_N$-ball of radius $4e^C/p_0$ about every point of $V_n'$, which holds for large $n$ by the bounded geometry of $\partial N$. Hence $|d\psi_0|_{\sigma_N}\le C$, and then $|\Hess\psi_0|\le C$. Higher derivatives follow by differentiating the equation, since the derivatives of $B^\infty_{\sigma_N}$ (by Lemma~\ref{lem:dualchar}) and of $B^\infty_{h_n}$ are bounded.
\end{proof}

\subsection{The glued metric and its curvature}\label{sec:dualglued}
Let $\chi_1\colon\R\to[0,1]$ be smooth, $0$ on $(-\infty,0]$ and $1$ on $[0.9,\infty)$. On $V_n$ put
\[
\mu(z)=\chi_1\bigl((d_o(\cG_N^{-1}(z))-L_n)/(L_n/2)\bigr),\qquad\psi=R+\psi_0,\qquad\sigma=e^{2(\phi_N+\mu\psi)}.
\]
Then $\sigma=\sigma_{\rm far}$ near the outer edge of $V_n$, and $|\nabla^k\mu|_{\sigma_N}\le C_k/L_n$. By Lemma~\ref{lem:dualcompare}(i) and (L2), $V_n\cap\gamma V_n=\emptyset$ for $\gamma\in G_n\setminus\{1\}$: points of both sets would give $d(o,\gamma o)\le3L_n+2c(t)<m_n$. Extend $\sigma$ to $\gamma V_n$ by invariance and by $\sigma_{\rm far}$ elsewhere. This is a smooth $G_n$-invariant metric on $\Omega_n^\pm$.

With $\mu$ frozen at its value at a point, \eqref{eq:dualconf} and the equation for $\psi_0$ give
\[
B^\infty_\sigma=e^{-2\mu\psi}\Bigl((1-\mu)B^\infty_{\sigma_N}+\mu e^{2\psi}B^\infty_{\sigma_{\rm far}}+\mu(1-\mu)\sigma_N^{-1}\bigl(d\psi\otimes d\psi-\tfrac12|d\psi|^2\sigma_N\bigr)\Bigr).
\]
The last term is traceless. The terms containing derivatives of $\mu$ are $O(R/L_n+R^2/L_n^2)$. Hence
\[
\tr B^\infty_\sigma\ge e^{-2\mu\psi}\Bigl((1-\mu)c_1+\mu e^{2\psi_0}-C\bigl(R/L_n+R^2/L_n^2\bigr)\Bigr)\ge c\,e^{-2\mu\psi}\ge c\,e^{-2R-2C},
\]
since the cut-off terms also carry the factor $e^{-2\mu\psi}$ from \eqref{eq:dualconf}; this needs only $L_n\ge C_*R^2$, which we assume in (L3). For the eigenvalues, $(1-\mu)e^{-2\mu\psi}|k_i(B^\infty_{\sigma_N})|\le1-c_N$, and $\mu e^{2(1-\mu)\psi}C_0e^{-2R}\le C\mu e^{-2\mu R}\le C/R$. The traceless term is at most $C\mu e^{-2\mu(R-C)}\le C/R$. So
\begin{equation}\label{eq:dualeig}
|k_i(B^\infty_\sigma)|\le1-c_N+C/R\le1-c_N/2\qquad(R\ge R_0).
\end{equation}
By (E2), $\mathrm{Ep}(\sigma)$ is an immersion with $B>0$ and principal curvatures $(1-k_i)/(1+k_i)$, which lie between constants $b_0',b_1'$. Since $1-\det B=2\tr B^\infty_\sigma/((1+k_1)(1+k_2))\ge\tfrac12\tr B^\infty_\sigma$, we get $\det B\le1-c\,e^{-2R}$. The derivatives of $B$ are bounded by the $C^k$ bounds of $\phi_N$, $\psi_0$ and $\mu$.

\subsection{Global convexity}\label{sec:dualglobal}
Let $c_6'=\sinh(r_0/2)/\sinh(R_1+r_0/8)$, and let $n$ denote the normal of $\mathrm{Ep}(\sigma)$ pointing towards $z$. We distinguish the \emph{inner region} $\mu=0$, the \emph{gluing region} $z\in V_n$ with $\mu>0$, and the \emph{far region} $z\notin\bigcup_\gamma\gamma V_n$. By invariance it suffices to treat $V_n$ and the far region.

\begin{lemma}\label{lem:dualtransv}
For $R\ge R_0$ and large $n$: $\mathrm{Ep}(\sigma)(z)\notin\hull C_n$, and $\langle n,\nabla d_n\rangle\ge c_6'/2$ at $\mathrm{Ep}(\sigma)(z)$, for all $z\in\Omega_n^\pm$.
\end{lemma}

\begin{proof}
\emph{Inner region.} Here $\mathrm{Ep}(\sigma)(z)=x\in\partial N$. Let $m$ be the nearest point of $\hull C_n$ to $x$. By \eqref{eq:dualincl}, $B(m,r_0/2)\subset N$, so $d_n(x)\ge r_0/2$, and $B(m,r_0/2)$ lies on the inner side of the support plane at $x$. Hence $\sinh(r_0/2)\le\sinh d_n(x)\,\langle n,\nabla d_n(x)\rangle$ with $d_n(x)\le R_1+r_0/8$, which gives $\langle n,\nabla d_n\rangle\ge c_6'$.

\emph{Gluing region.} Let $x=\cG_N^{-1}(z)$, $s=\mu(z)\psi(z)$ and $P_s(z)$ the point at distance $s$ from $x$ along the exterior normal. By (E5) with $w=\mu\psi$,
\[
d\bigl(\mathrm{Ep}(\sigma)(z),P_s(z)\bigr)=2\operatorname{asinh}\bigl(|d(\mu\psi)|_\sigma/(2\sqrt2)\bigr)=:\delta,
\]
and $|d(\mu\psi)|_\sigma\le e^{-\mu(R-C)}(C\mu+CR/L_n)\le C(1/R+R/L_n)$. The level set $\{d_N=s\}$ bounds the convex set $N^s\supset B(m,r_0/2+s)$, has the normal $n$ at $P_s(z)$, and $d_n(P_s(z))\le R_1+r_0/8+s$. So
\[
\langle n,\nabla d_n\rangle(P_s(z))\ge\frac{\sinh(r_0/2+s)}{\sinh(R_1+r_0/8+s)}\ge c_6',
\]
because $s\mapsto\sinh(a+s)/\sinh(b+s)$ is increasing for $a<b$. Both normals point to $z$, so they differ by $O(\delta)$ after transport. On $\{d_n\ge r_0/4\}$ we have $\Hess d_n\le\coth(r_0/4)$, so $\nabla d_n$ moves by at most $\coth(r_0/4)\delta$. Hence $\langle n,\nabla d_n\rangle\ge c_6'/2$ for $R\ge R_0$ and large $n$. Moreover $\sigma\ge\sigma_N$ (since $\psi>0$), so $H_\sigma(z)\subset H_N(z)$ and $\mathrm{Ep}(\sigma)(z)\in\overline{H_N(z)}$, which meets $N$ only at $x$. Also $d_o(\mathrm{Ep}(\sigma)(z))\le1.5L_n+R+C<2L_n+R+2$, and on this ball $\hull C_n\subset\operatorname{int}N$ by \eqref{eq:dualincl}. So $\mathrm{Ep}(\sigma)(z)\notin\hull C_n$.

\emph{Far region.} Here $\sigma=\sigma_{\rm far}$ near $z$, and $p:=\mathrm{Ep}(\sigma_{\rm far})(z)$ is the point at distance $R$ from $\mathrm{Ep}(h_n)(z)$ towards $z$ (E5 with constant $w=R$). In the normalization of the proof of Lemma~\ref{lem:dualpsi}, $\mathrm{Ep}(h_n)(0)$ is determined by the $1$-jet of the density at $0$, which is bounded since $|F''(0)|\le4$. The contact point $r_n(0)$ lies on a horosphere at $0$ of diameter between $1/4$ and $2$, outside the half-ball over $D(0,1/4)$, hence at height at least $1/32$. So $d(\mathrm{Ep}(h_n)(z),r_n(z))\le C$, with $C$ universal. Let $q$ be the point at distance $d(p,r_n(z))$ from $r_n(z)$ on the ray towards $z$. Since this ray is orthogonal at $r_n(z)$ to a support plane of $\hull C_n$, the nearest point of $\hull C_n$ to $q$ is $r_n(z)$, and $d(p,q)\le C$. The nearest-point retraction is $1$-Lipschitz, so the nearest point $m_p$ of $\hull C_n$ to $p$ satisfies $d(m_p,r_n(z))\le C$. Busemann functions at $z$ give $d_n(p)\ge R-C$, and clearly $d_n(p)\le R+C$; so $p\notin\hull C_n$. The points $\mathrm{Ep}(h_n)(z)$ and $m_p$ lie within $C$ of each other and at distance $\ge R-C$ from $p$. So the angle at $p$ between $-n(p)$ and the direction to $m_p$ is $O(e^{-R})$, and $\langle n,\nabla d_n\rangle\ge1-O(e^{-2R})$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dualapprox}]
Let $P\colon\HH^3\setminus\hull C_n\to\Sph\setminus C_n$ send a point to the endpoint of the ray from its nearest point in $\hull C_n$ through it. The rays foliate $\HH^3\setminus\hull C_n$, and $\nabla d_n$ is locally Lipschitz and tangent to them.
\begin{itemize}
\item \emph{$P\circ\mathrm{Ep}(\sigma)$ is a homeomorphism of $\Omega_n^\pm$.} In bi-Lipschitz flow boxes in which the rays are vertical, Lemma~\ref{lem:dualtransv} makes $\mathrm{Ep}(\sigma)$ a Lipschitz graph. So $P\circ\mathrm{Ep}(\sigma)$ is a local homeomorphism. Its image lies in $\Omega_n^\pm$: the domain is connected, and in the far region $P(\mathrm{Ep}(\sigma)(z))$ is close to $z$. The map is $G_n$-equivariant and $\Omega_n^\pm/G_n$ is a closed surface. So it descends to a covering of closed surfaces, and is itself a covering of the disc $\Omega_n^\pm$, hence a homeomorphism. Each outward ray over $\Omega_n^\pm$ therefore meets $\mathrm{Ep}(\sigma)$ exactly once, transversally.
\item \emph{Convexity.} Let $N_n$ be the union of $\hull C_n$ and of the initial segments of all outward rays up to their intersection with $\mathrm{Ep}(\sigma)$, for both signs. It is a closed, connected, $G_n$-invariant set with interior points. Its boundary is the smooth surface $\mathrm{Ep}(\sigma)$, and $N_n$ lies on the side opposite to $n$, where $B>0$. So $N_n$ is locally convex, and by \cite[Cor.~I.1.3.7, Prop.~I.1.4.2]{CEG06} it is convex. Since $N_n\subset\{d_n\le R+C\}$, it spans $C_n$, and $N_n/G_n$ is compact.
\item \emph{$N_n=N$ near $o$.} In the inner region $\mathrm{Ep}(\sigma)(z)=\cG_N^{-1}(z)\in\partial N$. In the gluing region $d_o(x)>L_n$. Since $o\in N$, the exterior normal at $x$ makes an angle $\le\pi/2$ with $\nabla d_o$, so $d_o$ does not decrease along it; hence $d_o(P_s(z))\ge L_n$ and $d_o(\mathrm{Ep}(\sigma)(z))\ge L_n-\delta\ge L_n-1$. On $\gamma V_n$ with $\gamma\ne1$, $d_o\ge m_n-1.5L_n-R-C\ge L_n$. In the far region, if $d_o(r_n(z))\le1.25L_n$, Lemma~\ref{lem:dualcompare}(ii) gives $x=\cG_N^{-1}(z)$ with $d_o(x)\le1.25L_n+c'$, and by (L4) $x\in\partial^\pm N$; so $z\in V_n$, which is a contradiction. So $d_o(r_n(z))>1.25L_n$. Since $o\in\hull C_n$ lies on the inner side of the support plane at $r_n(z)$, $d_o$ does not decrease along the ray from $r_n(z)$ towards $z$, and $d_o(\mathrm{Ep}(\sigma)(z))\ge1.25L_n-C\ge L_n$. Hence $\partial N_n\cap B(o,L_n-1)=\partial N\cap B(o,L_n-1)$, with the same signs by (L4). The interiors of $N$ and $N_n$ in this ball are the components of the complement of the common boundary that contain $o$, so $N_n\cap B(o,L_n-1)=N\cap B(o,L_n-1)$. Replacing $L_n$ by $L_n-1$ gives (i).
\item (ii) and (iii) hold on $\partial N$ with the constants of Lemma~\ref{lem:dualchar}, and elsewhere by Section~\ref{sec:dualglued}. \qedhere
\end{itemize}
\end{proof}

\begin{remark}\label{rem:dualhull}
By (ii) and Lemma~\ref{lem:dualchar}(a), whose proof uses only $\det B\le a_1'<1$, $N_n$ lies in the $R_1'$-neighbourhood of $\hull C_n$, with $R_1'=\operatorname{artanh}((1-ce^{-2R})^{1/2})$.
\end{remark}

\section{The path of third fundamental forms and its realization}\label{sec:dualpath}

\subsection{The approximants of $N$ and $N'$}\label{sec:dualNn}
By Lemma~\ref{lem:dualglue} the map $\psi^*=\theta'^{*+}\circ(\theta^{*+})^{-1}=\theta'^{*-}\circ(\theta^{*-})^{-1}\colon C\to C'$ is well defined. Write $C'=F'(\Sone)$ with $F'$ quasiconformal fixing the $a_i$. The map $F'^{-1}\psi^*f$ is quasisymmetric on $\Sone$ by Lemma~\ref{lem:dualglue}(c), and we extend it to a quasiconformal $Q$ of $\Sph$ that commutes with $j$. Then $f'=F'Q$ is quasiconformal, $f'=\psi^*f$ on $\Sone$, $f'(\Sone)=C'$ and $f'(a_i)=a_i$.

Apply Section~\ref{sec:dualgroups} and Proposition~\ref{prop:dualapprox}, with the same $R$, to $(N,f)$ and to $(N',f')$, with the same groups $\Gamma_n$ and the same numbers $L_n$. This gives $f_n\to f$, $f'_n\to f'$, $G_n=f_n\Gamma_nf_n^{-1}$, $G'_n=f'_n\Gamma_n(f'_n)^{-1}$, and convex sets $N_n$ and $N'_n$ that span $C_n$ and $C'_n$.

\begin{lemma}\label{lem:dualdata}
There are $\III$-isometries $\iota^{*\pm}_n\colon(\Delta,e^{2v^\pm_n}h_\Delta)\to\partial^\pm N_n$ and $\iota'^{*\pm}_n\colon(\Delta,e^{2v'^\pm_n}h_\Delta)\to\partial^\pm N'_n$ whose boundary maps fix $a_1,a_2,a_3$. Here $|\nabla^kv^\pm_n|,|\nabla^kv'^\pm_n|\le c_k(R)$, and the curvatures lie in $[-C(R),-a]$.
\end{lemma}

\begin{proof}
$\III\ge b_0'^2\,\mathrm I$ and $\mathrm I$ is complete, so $\III$ is complete. Its curvature $1-1/\det B$ lies in $[-C(R),-a]$ by Proposition~\ref{prop:dualapprox}. The induced metric has curvature $\le-ce^{-2R}<0$, so $\partial^\pm N_n$ is conformally a disc, and so is $(\partial^\pm N_n,\III)$. A conformal $\III$-isometry from some $(\Delta,e^{2v}h_\Delta)$, normalized by $\PSU$, has boundary maps fixing the $a_i$ by Lemma~\ref{lem:dualglue}(c), whose proof uses only the bounds of $B$ (here Proposition~\ref{prop:dualapprox}(iii)) and not the derivative bounds of the metric. The lemma of Schwarz and Ahlfors and Yau's extension give $|v|\le c$~\cite[Lemma~3.2]{Sch21}. Lemma~\ref{lem:conf} bounds the derivatives, since $K_\III$ has bounded derivatives (Proposition~\ref{prop:dualapprox}(iii)), as in the proof of Lemma~\ref{lem:regq}.
\end{proof}

\begin{lemma}\label{lem:dualconv}
As $n\to\infty$: $\iota^{*\pm}_n\to\iota^{*\pm}$, $\iota'^{*\pm}_n\to\iota'^{*\pm}$ and $v^\pm_n,v'^\pm_n\to u^\pm$ (where $h^\pm=e^{2u^\pm}h_\Delta$), smoothly on compact subsets of $\Delta$; and $\theta^{*\pm}_n\to\theta^{*\pm}$, $\theta'^{*\pm}_n\to\theta'^{*\pm}$ uniformly.
\end{lemma}

\begin{proof}
It suffices to show that every subsequence has a subsequence with these properties; we treat $N_n$ and one sign.
\begin{itemize}
\item \emph{Induced metrics.} Let $\iota_n\colon(\Delta,e^{2u_n}h_\Delta)\to\partial^\pm N_n$ be the isometries of Lemma~\ref{lem:dualglue}(a), whose proof uses only the bounds of $B$ (here Proposition~\ref{prop:dualapprox}(iii)) and not the derivative bounds of the metric, with normalized boundary maps. Their data are uniform, so a subsequence has $u_n\to u_\infty$ smoothly on compact sets, and $e^{2u_\infty}h_\Delta$ is complete. By Lemma~\ref{lem:dualproper} the maps $\iota_n$ are bounded on compact sets. Since the shape operators of $\partial N_n$ are bounded with all derivatives, a subsequence converges smoothly on compact sets to an isometric immersion $\iota_\infty$ of $(\Delta,e^{2u_\infty}h_\Delta)$. It takes values in $\partial^\pm N$, because $N_n=N$ on $B(o,L_n)$. A local isometry from a complete surface to the simply connected surface $\partial^\pm N$ is an isometry. So $\iota^{-1}\iota_\infty=M\in\PSU$.
\item \emph{Boundary values.} Let $J_n=(\cG_n\iota_n)^{-1}R^\pm_n$; by Lemma~\ref{lem:normal} and the proof of Lemma~\ref{lem:sidesq}(b) it is a uniformly quasiconformal homeomorphism of $\overline\Delta$ with boundary values $(\theta_n)^{-1}R^\pm_n$. The maps $\cG_n\iota_n=R^\pm_nJ_n^{-1}$ converge uniformly on $\overline\Delta$ along a subsequence. Here $R^\pm_n\to R^\pm$ uniformly~\cite[Lemma~2.8]{BDMS}, and the $J_n$ subconverge by~\ref{Q2}. Inside $\Delta$ the limit is $\cG\iota_\infty=\cG\iota M$, whose boundary map is $\theta M$ by Lemma~\ref{lem:sidesq}(b). The boundary maps fix the $a_i$, so $M=\id$, and $\theta_n\to\theta$ uniformly.
\item \emph{Third fundamental forms.} The maps $j_n=\iota_n^{-1}\iota^{*\pm}_n$ are uniformly quasiconformal and fix the $a_i$ on $\Sone$. A subsequence converges uniformly on $\overline\Delta$ to a homeomorphism $j_\infty$, and $v_n\to v_\infty$ smoothly on compact sets by Lemma~\ref{lem:dualdata}. The metrics $\iota_n^*\III$ converge smoothly to $\iota^*\III$, so $j_\infty$ is an isometry from $(\Delta,e^{2v_\infty}h_\Delta)$ onto $(\Delta,\iota^*\III)$. Then $(\iota^{*\pm})^{-1}\iota j_\infty$ is an isometry between conformal metrics on $\Delta$ fixing the $a_i$, hence the identity. So $\iota j_\infty=\iota^{*\pm}$ and $e^{2v_\infty}h_\Delta=h^\pm$. Smooth convergence of $\iota^{*\pm}_n$ and uniform convergence of the boundary maps follow. \qedhere
\end{itemize}
\end{proof}

Let $\tau^\pm_n=(\theta'^{*\pm}_n)^{-1}\circ f'_nf_n^{-1}\circ\theta^{*\pm}_n\colon\Sone\to\Sone$. For $\gamma\in\Gamma_n$ let $\rho^\pm_n(\gamma)=(\iota^{*\pm}_n)^{-1}f_n\gamma f_n^{-1}\iota^{*\pm}_n$, and define $\rho'^\pm_n(\gamma)$ likewise. These are isometries of conformal metrics, hence elements of $\PSU$, and $v^\pm_n\circ\rho^\pm_n(\gamma)=v^\pm_n$.

\begin{lemma}\label{lem:dualtau}
\textup{(a)} $\tau^\pm_n(a_i)=a_i$ and $\tau^\pm_n\rho^\pm_n(\gamma)=\rho'^\pm_n(\gamma)\tau^\pm_n$.
\textup{(b)} $\tau^\pm_n$ is $q_3$-quasisymmetric with a uniform $q_3$.
\textup{(c)} $\tau^\pm_n\to\id$ uniformly.
\textup{(d)} $\min\{d(0,\rho^\pm_n(\gamma)0):\gamma\ne1\}\to\infty$.
\end{lemma}

\begin{proof}
(a) follows from the definitions. (b) $(\theta^{*\pm}_n)^{-1}f_n$ and $(\theta'^{*\pm}_n)^{-1}f'_n$ are uniformly quasisymmetric by Lemma~\ref{lem:dualglue}(c) and Section~\ref{sec:qconv}. (c) $\theta'^{*\pm}_n\circ\tau^\pm_n=f'_nf_n^{-1}\theta^{*\pm}_n\to\psi^*\theta^{*\pm}=\theta'^{*\pm}$ uniformly, by Lemma~\ref{lem:dualconv}; here both equalities defining $\psi^*$ are used. If $\tau^\pm_n$ did not converge to $\id$, there would be $x_n\to x$ with $\tau^\pm_n(x_n)\to y\ne x$, and $\theta'^{*\pm}(y)=\theta'^{*\pm}(x)$, which is impossible. (d) On $\Sone$, $\rho^\pm_n(\gamma)=\vartheta_n\gamma\vartheta_n^{-1}$ with $\vartheta_n=(\theta^{*\pm}_n)^{-1}f_n$, which converges uniformly to a homeomorphism; the proof of Lemma~\ref{lem:dualmn} applies.
\end{proof}

\subsection{The path of conformal structures}\label{sec:dualconfpath}
Fix $n$ and a sign, and omit them. Let $\tau=\tau^\pm_n$, $\rho=\rho^\pm_n$, $\rho'=\rho'^\pm_n$, and let $E$ be the conformally natural extension~\ref{Q3}. By Lemma~\ref{lem:dualtau}(b) the Beltrami coefficient $\mu_\tau$ of $E(\tau)$ satisfies $\|\mu_\tau\|_\infty\le m=m(q_3)<1$; extend it to $\Sph\setminus\Delta$ by reflection. For $\lambda\in[0,1]$ let $w_\lambda$ be the quasiconformal homeomorphism of $\Sph$ with coefficient $\lambda\mu_\tau$ that fixes the $a_i$. It commutes with $j$, so it preserves $\Sone$ and $\Delta$. Let
\[
\tau_\lambda=w_\lambda|_{\Sone},\qquad F_\lambda=E(\tau_\lambda)\colon\Delta\to\Delta,\qquad g_\lambda=F_\lambda^*h_\Delta,
\]
and let $\hat s_\lambda$ be the strain of $\lambda\mapsto g_\lambda$.

\begin{lemma}\label{lem:dualconf}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\tau_\lambda$ is $q_4$-quasisymmetric with $q_4=(1+m)/(1-m)$, and $\tau_\lambda(a_i)=a_i$. Moreover $\tau_0=\id$, $F_0=\id$, $\tau_1=\tau$ and $F_1=E(\tau)$.
\item There are Fuchsian representations $\rho_\lambda$ with $\rho_0=\rho$, $\rho_1=\rho'$, $\tau_\lambda\rho(\gamma)=\rho_\lambda(\gamma)\tau_\lambda$ and $F_\lambda\rho(\gamma)=\rho_\lambda(\gamma)F_\lambda$. The metrics $g_\lambda$ are $\rho(\Gamma_n)$-invariant.
\item $\lambda\mapsto\tau_\lambda$, $(\lambda,z)\mapsto F_\lambda(z)$ and $\lambda\mapsto\rho_\lambda(\gamma)$ are real-analytic.
\item The tensors $g_\lambda$ and their covariant derivatives with respect to $h_\Delta$ are bounded, and $g_\lambda\ge A_0^{-1}h_\Delta$, uniformly. As $n\to\infty$, $g_\lambda\to h_\Delta$ smoothly on compact sets, uniformly in $\lambda$.
\item $|\hat s_\lambda|_{C^2}\le c$ on $\Delta$, and $|\hat s_\lambda|_{C^2}\le\eps_n(r)$ on $D(0,r)$, where $\eps_n(r)\to0$ as $n\to\infty$ for each $r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $w_0=\id$. The maps $w_1$ and $E(\tau)$ have the same coefficient on $\Delta$ and fix the $a_i$, so they agree on $\Delta$.
(b) By conformal naturality $E(\tau)\rho(\gamma)=\rho'(\gamma)E(\tau)$. So $\mu_\tau$ and $\lambda\mu_\tau$ are $\rho(\Gamma_n)$-invariant, and $\rho_\lambda(\gamma)=w_\lambda\rho(\gamma)w_\lambda^{-1}$ is M\"obius and preserves $\Delta$.
(c) For complex $\lambda$ with $|\lambda|<1/m$, $\lambda\mapsto w_\lambda(z)$ is holomorphic~\cite{AB60}; Cauchy's formula gives the claim for $\tau_\lambda$, and the real-analyticity of $E(\tau)(z)$ in $(z,\tau)\in\Delta\times C(\Sone)$~\cite[part~(b) of the proof of Prop.~2]{DE86} gives the claims for $F_\lambda$ and $\rho_\lambda$.
(d) The maps $\tau_\lambda$ lie in the compact set of Lemma~\ref{lem:circle} after normalization by $\PSU$. By~\ref{Q3} the maps $E(\tau_\lambda)$, normalized at a point, have uniformly bounded derivatives on a disc of fixed radius, and so have their inverses. This gives the bounds by $\PSU$-invariance of $h_\Delta$. As $n\to\infty$, $\tau_n\to\id$ (Lemma~\ref{lem:dualtau}(c)), so $\lambda\mu_{\tau_n}\to0$ uniformly on compact subsets of $\Delta$; by~\ref{Q2} every subsequence of $w_\lambda$ has a uniformly convergent subsequence whose limit has coefficient $0$ by~\ref{Q1} and fixes the $a_i$, so $w_\lambda\to\id$, and $F_\lambda\to\id$ smoothly on compact sets by~\ref{Q3}.
(e) Let $V_\lambda=\partial_\lambda w_\lambda\circ w_\lambda^{-1}$. It is a continuous vector field on $\Sph$ with $V_\lambda(a_i)=0$, $V_\lambda=\partial_\lambda\tau_\lambda\circ\tau_\lambda^{-1}$ on $\Sone$, and $\bar\partial V_\lambda=\nu_\lambda$ with $|\nu_\lambda|\le m/(1-m^2)$. For $y\in\Delta$ let $M_y\in\PSU$ with $M_y(y)=0$. Let $\kappa$ be the M\"obius field tangent to $\Sone$ that agrees with $(M_y)_*V_\lambda$ at the $a_i$. Then
\[
\bigl((M_y)_*V_\lambda-\kappa\bigr)(z)=-\frac1\pi\int_\C(M_y)_*\nu_\lambda(\zeta)\,\frac{\prod_i(z-a_i)}{(\zeta-z)\prod_i(\zeta-a_i)}\,dA(\zeta).
\]
For $z\in\Sone$ the kernel is integrable, uniformly in $z$. Its integral over the annulus $\{\tanh(r/2)\le|\zeta|\le\coth(r/2)\}$, which has width $O(e^{-r})$, is $O((1+r)e^{-r})$. By conformal naturality, the compactness in (d), and the real-analyticity of $E$ in $\tau$~\cite[part~(b) of the proof of Prop.~2]{DE86}, the $C^2$ norm of $\Lie_{U_\lambda}h_\Delta$ at $y$, where $U_\lambda=\partial_\lambda F_\lambda\circ F_\lambda^{-1}$, is at most $c\sup_{\Sone}|(M_y)_*V_\lambda-\kappa|$. Hence
\[
|\Lie_{U_\lambda}h_\Delta|_{C^2}(y)\le c\Bigl(\sup_{D(y,r)}|\nu_\lambda|+(1+r)e^{-r}\Bigr)\qquad(r\ge1).
\]
Since $|\hat s_\lambda|_{C^2}(x)=|\Lie_{U_\lambda}h_\Delta|_{C^2}(F_\lambda(x))$, the first bound follows. For $d(0,x)\le r$ the point $F_\lambda(x)$ lies in a compact set depending on $r$ and $m$. The coefficients $\nu_\lambda$ tend to $0$ uniformly on compact sets as $n\to\infty$, because $\mu_{\tau_n}\to0$ there. Choosing first the radius of the disc and then $n$ gives the second bound.
\end{proof}

\subsection{The path}
Keep $n$ and the sign fixed, with the notation of Section~\ref{sec:dualconfpath}. Let $v_0=v_n^\pm$, $v_1=v_n'^\pm\circ F_1$ and $v^\lambda=(1-\lambda)v_0+\lambda v_1$. Then $e^{2v_0}g_0$ is the $\III$ of $\partial^\pm N_n$, and $e^{2v_1}g_1=F_1^*(e^{2v_n'}h_\Delta)$ is the pull-back of the $\III$ of $\partial^\pm N_n'$. By Lemmas~\ref{lem:dualdata}, \ref{lem:dualconv} and~\ref{lem:dualconf}(d): (i) $v_0$, $v_1$, $g_\lambda$ and their covariant derivatives with respect to $h_\Delta$ are bounded, and $g_\lambda\ge A_0^{-1}h_\Delta$, uniformly; (ii) as $n\to\infty$, $g_\lambda\to h_\Delta$ uniformly in $\lambda$ and $v_1-v_0\to0$, smoothly on compact subsets of $\Delta$. Moreover $K(e^{2v_0}g_0),K(e^{2v_1}g_1)\le-a$.

Let $\chi_1\colon\R\to[0,1]$ be smooth, $0$ on $(-\infty,0]$ and $1$ on $[1,\infty)$. For $\rho^*,\varrho\ge1$ let $\eta=\chi_1((d(0,\cdot)-\varrho)/\rho^*)$; its derivatives of order $k\ge1$ are $O(1/\rho^*)$. With $\rho^*$ fixed below, choose $\varrho_n\to\infty$ such that $2(\varrho_n+\rho^*)$ is less than the minimum in Lemma~\ref{lem:dualtau}(d) for both signs, and such that the convergence in (ii) is uniform in $C^3$ on $D(0,\varrho_n+\rho^*)$. Let $\eta_n$ be $\eta$ with $\varrho=\varrho_n$ on $D(0,\varrho_n+\rho^*)$, extended to its disjoint $\rho(\Gamma_n)$-translates by invariance and by $1$ elsewhere. Let $\vartheta\colon\R\to[0,1]$ be smooth and non-decreasing, $0$ on $(-\infty,\frac14]$ and $1$ on $[\frac34,\infty)$, and $\lambda(t)=\vartheta(t-1)$. For $t\in[0,3]$ put
\begin{equation}\label{eq:dualpath}
h^*_t=e^{2\omega_t}g_{\lambda(t)},\qquad\omega_t=\bigl(1-\eta_n(\vartheta(t)-\vartheta(t-2))\bigr)\,v^{\lambda(t)}.
\end{equation}
This is a path of $\rho(\Gamma_n)$-invariant metrics, smooth in all variables. In $[0,1]$ the conformal factor $e^{2v_0}$ is deformed to $e^{2(1-\eta_n)v_0}$, which equals $1$ where $\eta_n=1$. In $[1,2]$ the class changes from $g_0$ to $g_1$. In $[2,3]$ the factor $e^{2v_1}$ is restored.

\begin{proposition}\label{prop:dualpath}
Fix $\rho^*\ge C/a$, where $C$ depends on the $C^2$ bounds of $v_0,v_1$, hence on $R$. Then for large $n$, all $t\in[0,3]$ and both signs:
\begin{enumerate}[label=(\alph*)]
\item $h^*_0=e^{2v_n}h_\Delta$ and $h^*_3=(F_{n,3})^*(e^{2v_n'}h_\Delta)$ with $F_{n,3}=E(\tau_n)$;
\item $h^*_t=F_{\lambda(t)}^*(e^{2\hat u}h_\Delta)$, where $e^{2\hat u}h_\Delta$ is dual-admissible with data depending on $R$, and $K(h^*_t)\le-\min(a,1)/2$;
\item the strain $s_t$ of $h^*_t$ satisfies $|s_t|_{C^2}\le c_s$ on $\Delta$ and $|s_t|_{C^2}\le\eps_n(r)$ on $D(0,r)$, with $\eps_n(r)\to0$ for each $r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is the definition. For (b), let $s=\eta_n(\vartheta(t)-\vartheta(t-2))\in[0,1]$ and $\lambda=\lambda(t)$. The derivatives of $\hat u=\omega_t\circ F_\lambda^{-1}$ are bounded by (i) and Lemma~\ref{lem:dualconf}(d). By~\eqref{eq:confcurv}, $K(e^{2\omega}g_\lambda)=e^{-2\omega}(-1-\Delta_{g_\lambda}\omega)$, and
\[
-1-\Delta_{g_\lambda}\bigl((1-s)v\bigr)=(1-s)K_ve^{2v}-s+O(1/\rho^*),\qquad K_v=K(e^{2v}g_\lambda),
\]
where the error term comes from the derivatives of $\eta_n$.
\begin{itemize}
\item \emph{Phases $[0,1]$ and $[2,3]$.} Here $\lambda=0$, $v=v_0$, or $\lambda=1$, $v=v_1$, so $K_v\le-a$. Convexity of $\exp$ gives $e^{2(1-s)v}\le(1-s)e^{2v}+s$. Hence $(1-s)K_ve^{2v}-s\le-\min(a,1)\,e^{2(1-s)v}$, and $K(h^*_t)\le-\min(a,1)+C/\rho^*\le-\min(a,1)/2$.
\item \emph{Phase $[1,2]$.} Here $s=\eta_n$. Where $\eta_n=1$ the metric is $g_\lambda$, of curvature $-1$. Where $\eta_n<1$ we are, up to $\rho(\Gamma_n)$, in $D(0,\varrho_n+\rho^*)$. There $g_\lambda\to h_\Delta$ and $v^\lambda-v_0\to0$ in $C^3$, uniformly in $\lambda$, so $K_{v^\lambda}\le-3a/4$ for large $n$, and the same estimate gives $K(h^*_t)\le-\min(a,1)/2$.
\end{itemize}
(c) The strain is $s_t=2(\partial_t\omega_t)\id+\lambda'(t)\hat s_{\lambda(t)}$, where $\partial_t\omega_t$ is built from $\lambda'(v_1-v_0)$ and $\vartheta'\eta_nv^\lambda$. The metrics $h^*_t$, $g_{\lambda(t)}$ and $h_\Delta$ define uniformly equivalent $C^2$ norms by (i). So Lemma~\ref{lem:dualconf}(e) and (i) give the first bound. For fixed $r$ and large $n$, $\eta_n=0$ on $D(0,r+1)$, and the second bound follows from (ii) and Lemma~\ref{lem:dualconf}(e).
\end{proof}

\subsection{Realization}\label{sec:dualrealize}
Let $M$ be a compact orientable $3$-manifold whose interior admits a convex co-compact hyperbolic metric and whose boundary is incompressible. Let $h^*$ be a smooth metric on $\partial M$ of curvature $K<1$ whose closed geodesics that are contractible in $M$ have length $>2\pi$; since $\partial M$ is incompressible, these are the closed geodesics contractible in $\partial M$. Then there is a hyperbolic metric on $M$ with smooth strictly convex boundary whose third fundamental form is $h^*$; it is unique up to isotopy~\cite[Thm.~0.2]{Sch06}, and along paths of such data that are smooth in all variables it can be chosen smooth in the parameter~\cite[Thm.~1.2]{TomX}. We refer to this as $(\mathrm P^*)$. The two boundary components may carry different metrics.

\begin{lemma}\label{lem:dualnogeod}
A smooth metric of negative curvature on a closed surface has no contractible closed geodesic.
\end{lemma}

\begin{proof}
A contractible closed geodesic lifts to a closed geodesic in the universal cover, a Hadamard surface, in which geodesics are minimizing and unique; this is impossible.
\end{proof}

Fix $n$ so large that Proposition~\ref{prop:dualpath} holds, and let $M=N_n/G_n$. Its interior is homeomorphic to $\HH^3/G_n$, and $\partial^\pm M=\partial^\pm N_n/G_n$ is identified with $\Delta/\rho^\pm_n(\Gamma_n)$ by $\iota^{*\pm}_n$. The metrics $h^{*\pm}_{n,t}$ form a smooth path on $\partial M$ with curvature $\le-\min(a,1)/2$. By Lemma~\ref{lem:dualnogeod}, $(\mathrm P^*)$ applies.

\begin{lemma}\label{lem:dualreal}
There are representations $\chi_{n,t}$ of $\Gamma_n$ and maps $X^{*\pm}_{n,t}\colon\Delta\to\HH^3$ with $X^{*\pm}_{n,t}\circ\rho^\pm_{n,t}(\gamma)=\chi_{n,t}(\gamma)\circ X^{*\pm}_{n,t}$, where $\rho^\pm_{n,t}=\rho_{\lambda(t)}$ for $\tau^\pm_n$, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the pull-back of the third fundamental form by $X^{*\pm}_{n,t}$ is $h^{*\pm}_{n,t}$, and $X^{*+}_{n,t}(\Delta)\cup X^{*-}_{n,t}(\Delta)$ is the boundary of a $\chi_{n,t}(\Gamma_n)$-invariant convex set $N_{n,t}$ that spans the limit curve $C_{n,t}$ of the quasi-Fuchsian group $\chi_{n,t}(\Gamma_n)$;
\item the equivariant homeomorphism $w_{n,t}\colon C_n\to C_{n,t}$ with $w_{n,t}f_n\gamma f_n^{-1}=\chi_{n,t}(\gamma)w_{n,t}$ fixes $a_1,a_2,a_3$;
\item $X^{*\pm}_{n,0}=\iota^{*\pm}_n$ and $X^{*\pm}_{n,3}=\iota'^{*\pm}_n\circ E(\tau^\pm_n)$;
\item $\chi_{n,t}(\gamma)$ is $C^1$ in $t$, and $X^{*\pm}_{n,t}$ is $C^1$ in $t$ for smooth convergence on compact sets. There are continuous vector fields $v_{n,t}$ on $\Sph$ with $v_{n,t}(a_i)=0$ and $v_{n,t}-\chi_{n,t}(\gamma)_*v_{n,t}=\partial_t\chi_{n,t}(\gamma)\,\chi_{n,t}(\gamma)^{-1}$, a M\"obius field, for $\gamma\in\Gamma_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
$(\mathrm P^*)$ gives a path of marked convex domains realizing $h^{*\pm}_{n,t}$, smooth in all variables, with holonomies $\chi_t$ and equivariant lifts $X^\pm_t$; the universal cover of the domain is a $\chi_t(\Gamma_n)$-invariant convex set with compact quotient, spanning the limit curve. This is (a), as in Section~\ref{sec:realize}.

At $t=0$ the inclusion of $N_n/G_n$ realizes $h^{*\pm}_{n,0}$. At $t=3$ the maps $\iota'^{*\pm}_n\circ E(\tau^\pm_n)$ are equivariant for $f'_n\gamma(f'_n)^{-1}$, by Lemma~\ref{lem:dualtau}(a) and conformal naturality, and they realize $h^{*\pm}_{n,3}$ by Proposition~\ref{prop:dualpath}(a). There is an orientation-preserving homeomorphism $N_n/G_n\to N'_n/G'_n$ inducing $f_n\gamma f_n^{-1}\mapsto f'_n\gamma(f'_n)^{-1}$. In fact, $M_n=N_n/G_n$ is compact, and it is irreducible, since its universal cover $N_n$ is a convex subset of $\HH^3$. The inclusion of $\partial^-N_n/G_n$ induces an isomorphism of fundamental groups, because $\partial^-N_n$ is a $G_n$-invariant disc and $N_n$ is contractible. So $M_n$ is homeomorphic to $(\partial^-N_n/G_n)\times[0,1]$, where $\partial^-N_n/G_n$ and $\partial^+N_n/G_n$ correspond to the ends $0$ and $1$, by the product theorem for $3$-manifolds~\cite[Ch.~10]{Hem76}. The same holds for $N'_n/G'_n$. The quasiconformal map $f'_nf_n^{-1}$ maps $\Omega_n^-$ onto $\Omega_n'^-$ and conjugates $G_n$ to $G'_n$. Composed with the normal maps of $\partial^-N_n$ and $\partial^-N'_n$ (Lemma~\ref{lem:normal}), it gives an orientation-preserving homeomorphism $\phi\colon\partial^-N_n/G_n\to\partial^-N'_n/G'_n$ that induces $f_n\gamma f_n^{-1}\mapsto f'_n\gamma(f'_n)^{-1}$. In the product structures $\phi\times\id$ is the required homeomorphism. On each boundary component it induces the same isomorphism of fundamental groups as the embedding just described. So it is homotopic, hence isotopic, to this embedding. By uniqueness in $(\mathrm P^*)$, the realizations at $t=0,3$ are conjugate to the given ones.

An equivariant homeomorphism between limit curves is unique, since it maps attracting fixed points to attracting fixed points. So exactly one conjugate of $\chi_t$ satisfies (b), and (c) follows from the uniqueness of the lifts for a given representation. For (d), use the Ahlfors--Bers coordinates on $\mathrm{QF}(\Sigma_n)$ near $[\chi_{n,t_0}]$: harmonic Beltrami differentials $\mu$ invariant under $\chi_{n,t_0}(\Gamma_n)$ and $w^\mu$ fixing the $a_i$. Then $\chi_{n,t}(\gamma)=w^{\mu(t)}\chi_{n,t_0}(\gamma)(w^{\mu(t)})^{-1}$ with $\mu(t)$ smooth, $w^{\mu(t)}$ is $C^1$ in $t$ by the analytic dependence on the coefficient~\cite{AB60}, and $v_{n,t_0}=\partial_tw^{\mu(t)}|_{t_0}$ satisfies the cocycle identity. The conjugating elements between this family and that of $(\mathrm P^*)$ are $C^1$ in $t$, being determined by finitely many attracting fixed points.
\end{proof}

We orient $C_{n,t}$ by $w_{n,t}$. Then $\partial^\pm N_{n,t}=X^{*\pm}_{n,t}(\Delta)$, as this holds at $t=0$ and is preserved under continuous deformation. The boundary consists of two discs (Lemma~\ref{lem:sidesq}(a)), and $B>0$ since $\III$ is Riemannian. By Proposition~\ref{prop:dualpath}(b), the maps
\begin{equation}\label{eq:dualiotant}
\iota^{*\pm}_{n,t}=X^{*\pm}_{n,t}\circ(F^\pm_{n,t})^{-1}\colon(\Delta,e^{2\hat u^\pm_{n,t}}h_\Delta)\to\partial^\pm N_{n,t},\qquad F^\pm_{n,t}=F_{\lambda(t)},
\end{equation}
are $\III$-isometries from dual-admissible metrics with data depending on $R$, of curvature $\le-\min(a,1)/2$.

\subsection{Existence}\label{sec:dualexistsec}
\begin{proposition}\label{prop:dualexist}
For dual-admissible $h^\pm$ and an orientation-preserving quasisymmetric $\Phi$ there is a convex set $N$ that spans a quasicircle, with $\III$-isometries $\iota^{*\pm}\colon(\Delta,h^\pm)\to\partial^\pm N$ whose boundary maps preserve the orientations, with gluing map $\Phi$.
\end{proposition}

\begin{proof}
We may assume $\Phi(a_i)=a_i$. Uniform constants depend on the data of $h^\pm$ and on the dilatation of $E(\Phi)$.
\begin{itemize}
\item \emph{Groups.} Let $f=E(\Phi)$ on $\Delta$ and $f=jE(\Phi)j$ outside. Let $\Gamma_n$ and $f_n$ be as in Section~\ref{sec:dualgroups}; then $f_n$ commutes with $j$. The curve $f_n(\Sone)$ of that section is now $\Sone$, and $C_n$ and $N_n$ denote new objects below. Moreover $\Phi_n=f_n|_{\Sone}\to\Phi$ uniformly. Put $\rho^+_n(\gamma)=\gamma$ and $\rho^-_n(\gamma)=f_n\gamma f_n^{-1}$. The minimal displacements of both at $0$ tend to infinity, as in Lemma~\ref{lem:dualmn}.
\item \emph{Metrics.} Let $h^\pm=e^{2u^\pm}h_\Delta$. Put $\hat u=(1-\eta)u$ on $D(0,\varrho_n+\rho^*)$, with the cut-off $\eta$ of Section~\ref{sec:dualconfpath}, extended by invariance and by $0$ outside the disjoint translates. The computation in the proof of Proposition~\ref{prop:dualpath}(b), phases $[0,1]$, with $K(h^\pm)\le-\eps$, gives curvature $\le-\min(\eps,1)/2$ for $\rho^*\ge C/\eps$, with uniform data.
\item \emph{Closed surfaces.} The metrics $e^{2u^+_n}h_\Delta$ and $E(\Phi_n)^*(e^{2u^-_n}h_\Delta)$ descend to $\Sigma_n\times\{1\}$ and $\Sigma_n\times\{0\}$, $\Sigma_n=\Delta/\Gamma_n$. By $(\mathrm P^*)$ and Lemma~\ref{lem:dualnogeod} they are realized; as in Section~\ref{sec:dualrealize} this gives a quasi-Fuchsian $\chi_n$ with limit curve $C_n$, an invariant convex set $N_n$ spanning $C_n$, and $\III$-isometries $\iota^{*+}_n=X^+_n$, $\iota^{*-}_n=X^-_n\circ E(\Phi_n)^{-1}$ from $(\Delta,e^{2u^\pm_n}h_\Delta)$. Their boundary maps intertwine $\Gamma_n$ with $\chi_n(\Gamma_n)$, so $\theta^{*+}_n=\theta^{*-}_n\Phi_n$; after a M\"obius map they fix the $a_i$, and the gluing map is $\Phi_n$.
\item \emph{Limit.} By Lemmas~\ref{lem:dualchar} and~\ref{lem:dualglue}, the $N_n$ have uniform bounded geometry and hull type, and the $C_n$ are uniform quasicircles containing the $a_i$ in order. So Lemmas~\ref{lem:width} and~\ref{lem:dualproper} apply uniformly. Pass to a subsequence with $C_n\to C$ and $N_n\to N$, a closed convex set containing $B(o,r_0)$ and $\hull(C)$, with $\partial_\infty N=C$. Since $u^\pm_n=u^\pm$ on $D(0,\varrho_n)$, a further subsequence of $\iota^{*\pm}_n$ converges smoothly on compact sets to $\III$-isometric immersions $\iota^{*\pm}$ of $(\Delta,h^\pm)$.
\item \emph{The boundary.} Every point of $\partial N$ is a limit of points of $\partial N_n$, which by Lemma~\ref{lem:dualproper} are images of points in a compact set. So $\partial N=\iota^{*+}(\Delta)\cup\iota^{*-}(\Delta)$. By Lemma~\ref{lem:width}(c) and $\III\le b_1^2\,\mathrm I$, the two images are disjoint and $\iota^{*\pm}$ are injective; by Lemma~\ref{lem:dualproper} they are proper. So they are embeddings onto the two components of $\partial N$, $N$ spans $C$, and $\iota^{*\pm}(\Delta)=\partial^\pm N$.
\item \emph{Gluing map.} The boundary maps converge as in Lemma~\ref{lem:dualconv}, so the gluing map of $N$ is $\lim\Phi_n=\Phi$. \qedhere
\end{itemize}
\end{proof}

\subsection{Uniform geometry along the path}\label{sec:dualunif}
Let $\theta^{*\pm}_{n,t}$ be the boundary maps of~\eqref{eq:dualiotant}, and $\Phi^*_n=(\theta^{*-}_n)^{-1}\theta^{*+}_n$.

\begin{lemma}\label{lem:dualunif}
For large $n$ and all $t\in[0,3]$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\theta^{*\pm}_{n,t}\circ\tau^\pm_{n,t}=w_{n,t}\circ\theta^{*\pm}_n$ on $\Sone$, with $\tau^\pm_{n,t}=\tau_{\lambda(t)}$, and $\theta^{*\pm}_{n,t}(a_i)=a_i$;
\item Lemma~\ref{lem:dualchar} holds for $N_{n,t}$ with constants $b_0^*,b_1^*,\beta_k^*,R_1^*$ independent of $n,t$;
\item $C_{n,t}$ is a $q_*$-quasicircle with a uniform $q_*$, containing $a_1,a_2,a_3$ in this order, and $o\in\hull C_{n,t}$;
\item Lemmas~\ref{lem:width}, \ref{lem:dualproper} and~\ref{lem:dualgrowth} hold for $N_{n,t}$, the last with $q_*$, with uniform constants; we write $r_0^*$ for the constant $r_0$ of Lemma~\ref{lem:width}(a) for $N_{n,t}$, and $\mathcal R$ for the function of Lemma~\ref{lem:dualproper} applied to $X^{*\pm}_{n,t}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides are homeomorphisms $\Sone\to C_{n,t}$ that intertwine $\rho^\pm_n$ and $\chi_{n,t}$, by Lemma~\ref{lem:dualreal} and Lemma~\ref{lem:dualconf}(b); such homeomorphisms are unique.
(b) The metrics of~\eqref{eq:dualiotant} are dual-admissible with data depending on $R$; Lemma~\ref{lem:dualchar} needs only that $C_{n,t}$ is a Jordan curve.
(c) By (a), the gluing map of $N_{n,t}$ is $\tau^-_{n,t}\Phi^*_n(\tau^+_{n,t})^{-1}$, which is uniformly quasisymmetric by Lemma~\ref{lem:dualglue}(d) for $N_n$ and Lemma~\ref{lem:dualconf}(a). Lemma~\ref{lem:dualglue}(d), in the converse direction with the constants of (b), gives $q_*$. The hull contains the ideal triangle $a_1a_2a_3$ and its centre $o$.
(d) The hypotheses (bounded geometry, hull type, quasicircle constant, normalization) are now uniform. For $X^{*\pm}_{n,t}=\iota^{*\pm}_{n,t}F^\pm_{n,t}$ use Lemma~\ref{lem:dualconf}(d).
\end{proof}

\emph{Order of the constants.} The data and the gluing map determine $b_0,b_1,\beta_k,R_1$ (Lemma~\ref{lem:dualchar}), $q$ (Lemma~\ref{lem:dualglue}) and $r_0$ (Lemma~\ref{lem:width}). Then $R\ge R_0$ (Section~\ref{sec:dualglobal}) and $a=a(R)$; then $\rho^*\ge C(R)/a$; then the data of the path metrics, then $b_0^*,\dots,R_1^*$, $q_*$, $r_0^*$ (Lemma~\ref{lem:dualunif}), $\delta=2-q_*^{-2}$, $\sigma=\frac12(1+\frac\delta2)$ and $\mathcal R$; finally $n$, with $L_n$ and $\varrho_n$. No constant depends on a later one.

Let $s=s_{n,t}$ be the endomorphism field on $\partial N_{n,t}$ corresponding to the strains under $X^{*\pm}_{n,t}$. By Proposition~\ref{prop:dualpath}(c) and Lemma~\ref{lem:dualunif}(d),
\begin{equation}\label{eq:dualstrain}
|s|_{C^2}\le c_s\ \text{on }\partial N_{n,t},\qquad|s|_{C^2}\le\eps_n(\mathcal R(r))\ \text{on }\partial N_{n,t}\cap B(o,r).
\end{equation}
From now on $b_0,b_1,\beta_k,R_1,r_0$ denote the constants $b_0^*,b_1^*,\beta_k^*,R_1^*,r_0^*$ of Lemma~\ref{lem:dualunif}.

\section{The energy argument for the third fundamental form}\label{sec:dualenergy}

\subsection{Setting}\label{sec:dualsetting}
In Sections~\ref{sec:dualsetting}--\ref{sec:dualstab} we fix $n$ and a time $t$ and omit them: $N=N_{n,t}$, $C=C_{n,t}$ and $G=\chi_{n,t}(\Gamma_n)$, so that $N/G$ is compact. Automorphic fields are defined as in Section~\ref{sec:gauge}, with the Killing fields $\kappa_\gamma=\partial_t\chi_{n,t}(\gamma)\chi_{n,t}(\gamma)^{-1}$. The deformation along the path (Lemma~\ref{lem:dualreal}) gives the $G$-invariant fields $s,A,a,\dot C$ and $(\cT,\cT')$ on $\partial N$, defined as in~\cite[Sec.~3.2]{TomX}. Let $u$ be the variation of the equivariant maps~\eqref{eq:Dchi} for $\chi_{n,t}$; it is an automorphic field on a neighbourhood of $N$. Let $w=\frac12\curl u$, and let $(\dot\xx,w_b)$ be the section of germs of Killing fields along $\partial N$ defined by the deformation of the boundary, as in~\cite[Sec.~3.2]{TomX}. Let $p^\pm_0=X^{*\pm}_{n,t}(0)$; then $d_o(p^\pm_0)\le\mathcal R(0)$.

\subsection{The weighted identity}\label{sec:dualidentity}
We use the notation of~\cite[Sec.~3]{TomX}. In particular $\cD$ is the flat connection on $T\HH^3\oplus T\HH^3$ whose parallel sections are the germs of Killing fields, $\mathrm i(u,w)=(w,-u)$, and for $TM$-valued $1$-forms $\langle P\wedge Q\rangle(X,Y)=\langle PX,QY\rangle-\langle PY,QX\rangle$. Let $N\subset\HH^3$ be a closed convex domain with smooth strictly convex boundary, let $\nn$ be the exterior unit normal, $B$ the shape operator, $C=B^{-1}$, $H=\tr B$, $da$ the area element of the induced metric and $da^*=\det B\,da$ that of $\III$. On $\partial N$ we use frames $(e_1,e_2)$ with $Je_1=e_2$, where $JX=\nn\times X$, and we write $\langle P\wedge Q\rangle$ for $\langle P\wedge Q\rangle(e_1,e_2)$.

A deformation of $N$ gives, as in~\cite[Sec.~3.2]{TomX}, the endomorphism fields $a$, $A=\frac12Bs$, $e$ and the strain $s$ of $\III$, the variation $\dot C$ of $C$, and the boundary form $(\cT,\cT')=(JA+\lambda\nn,-a)$, which is closed for $\cD$. Let $S_*\subset\partial N$ be a union of components. We say that a closed form $(T,T')$ on $N$ and a section $(Z,W)$ of $T\HH^3\oplus T\HH^3$ along $S_*$ form a \emph{split with $\chi=0$ on $S_*$} if $T$ is symmetric, traceless and divergence-free, if
\begin{equation}\label{eq:dualsplit}
(\cT,\cT')=(T,T')+\cD(Z,W)\qquad\text{on }S_*,
\end{equation}
and if $Z=\xi+\varphi\nn$ and $W=\eta$ with tangential fields $\xi,\eta$ and a function $\varphi$. By~\cite[Lemma~3.1]{TomX} the form $T'$ is then $\curl T$, and it is symmetric, traceless and divergence-free as well. As in the last part of the proof of~\cite[Lemma~3.3]{TomX}, the normal component of $W$ is $\frac12(\curl\xi-\tr A)$, so a split with $\chi=0$ requires
\begin{equation}\label{eq:dualcurlxi}
\curl\xi=\tr A=\tfrac12\tr(Bs).
\end{equation}

Let $\psi\ge0$ be a smooth function on $\HH^3$. On $\partial N$ we write $\nabla\psi$ for the gradient of $\psi|_{\partial N}$ and put $X_\psi=J\nabla\psi$.

\begin{proposition}\label{prop:dualwid}
Let $(T,T')$ and $(Z,W)$ be a split with $\chi=0$ on $S_*=\partial N$. (If the split holds only on a union $S_*$ of components, then the formula holds with all boundary integrals taken over $S_*$ and with the two integrals over $N$ replaced by $\int_{S_*}\psi\langle T\wedge T'\rangle\,da$. By Stokes' theorem the sum of these two integrals over $N$ is $\int_{\partial N}\psi\langle T\wedge T'\rangle\,da$.) Suppose that $\psi$ has compact support, or that $\psi>0$, $|d\psi|\le c\,\psi$ for a constant $c$, $\psi$ is integrable on $N$ and on $\partial N$, and $T,T',Z,W$ and their first derivatives are bounded. Then
\begin{multline*}
\int_{\partial N}\psi\bigl(\tr(Aa)-\tr A\tr a\bigr)da=\int_N\psi\bigl(|T|^2+|T'|^2\bigr)dv+\int_Nd\psi\wedge\langle T\wedge T'\rangle\\
+\int_{\partial N}\psi\bigl(\langle B\eta,\eta\rangle+H\varphi^2\bigr)da-\int_{\partial N}\varphi\langle BX_\psi,\eta\rangle\,da\\
-\int_{\partial N}\psi\langle B\xi,\xi\rangle\,da+2\int_{\partial N}\psi\bigl(\langle\xi,T(\nn)\rangle-\varphi\tr(JA)\bigr)da\\
+\int_{\partial N}\bigl(\langle\xi,a(X_\psi)\rangle+\langle JAX_\psi,\eta\rangle-\langle\nabla_{X_\psi}\xi,\eta\rangle-\varphi\langle\xi,\nabla\psi\rangle\bigr)da .
\end{multline*}
Moreover, pointwise,
\begin{equation}\label{eq:duallhs}
\bigl(\tr(Aa)-\tr A\tr a\bigr)da=\tfrac12\bigl(\tr(s\dot C)-\tr s\tr\dot C\bigr)da^*-\tfrac14H\det(s)\,da .
\end{equation}
\end{proposition}

\begin{proof}
Formula~\eqref{eq:duallhs} is the pointwise computation in the proof of~\cite[Lemma~3.2]{TomX}. Let first $\psi$ have compact support. We follow the proof of~\cite[Prop.~3.4]{TomX}, keeping track of the derivatives of $\psi$. As there, $\langle\cT\wedge\cT'\rangle=\tr(Aa)-\tr A\tr a$, and we insert $\cT=T+DZ-W\times\cdot$ and $\cT'=T'+DW+Z\times\cdot$ and compute the nine products.

\emph{Interior.} By~\cite[Lemma~3.1]{TomX}, $d(\psi\langle T\wedge T'\rangle)=d\psi\wedge\langle T\wedge T'\rangle+\psi(|T|^2+|T'|^2)dv$, and Stokes' theorem gives the first two terms on the right.

\emph{Integrations by parts on $\partial N$.} For a $1$-form $\alpha$ on $\partial N$ we have $(d\psi\wedge\alpha)(e_1,e_2)=\alpha(X_\psi)$, so
\begin{equation}\label{eq:dualibp}
\int_{\partial N}\psi\,d\alpha=-\int_{\partial N}\alpha(X_\psi)\,da .
\end{equation}
With $\alpha_1(X)=\langle TX,W\rangle$, $\alpha_2(X)=\langle Z,T'X\rangle$ and $\alpha_3(X)=\langle Z,D_XW\rangle$, and with $(d^DT)(e_1,e_2)=T'(\nn)$, $(d^DT')(e_1,e_2)=-T(\nn)$ and $R(e_1,e_2)W=-W\times\nn$, one finds
\[
\begin{gathered}
\langle T\wedge DW\rangle=\langle T'(\nn),W\rangle-d\alpha_1,\qquad\langle DZ\wedge T'\rangle=\langle Z,T(\nn)\rangle+d\alpha_2,\\
\langle DZ\wedge DW\rangle=d\alpha_3-\langle Z,R(e_1,e_2)W\rangle .
\end{gathered}
\]
Moreover $\int\psi\langle\xi,\nabla\varphi\rangle\,da=-\int\psi\varphi\dvg\xi\,da-\int\varphi\langle\xi,\nabla\psi\rangle\,da$. The other five products are pointwise identities, and since $\chi=0$ the product $-\langle(W\times\cdot)\wedge DW\rangle$ equals $-\langle B\eta,\eta\rangle$. Compared with the computation in~\cite{TomX} we therefore obtain the additional terms
\[
\int\langle T(X_\psi),W\rangle\,da-\int\langle Z,T'(X_\psi)\rangle\,da-\int\langle Z,D_{X_\psi}W\rangle\,da-\int\varphi\langle\xi,\nabla\psi\rangle\,da .
\]
The relations (rel1) and (rel2) of~\cite[proof of Prop.~3.4]{TomX} are pointwise and hold as stated; (rel2) uses $d\chi=0$. As in~\cite{TomX}, they produce the terms of the second line of the proposition that do not contain $X_\psi$.

\emph{The additional terms.} By~\eqref{eq:dualsplit}, for tangential $X$ we have $T'(X)+D_XW=\cT'(X)-Z\times X$, and $\cT'(X)=-aX$ is tangential. Since $\langle Z,Z\times X\rangle=0$, the second and third additional terms add up to $\int\langle\xi,a(X_\psi)\rangle\,da$. Also by~\eqref{eq:dualsplit}, $T(X)=\cT(X)-D_XZ+W\times X$, with $\langle W\times X,W\rangle=0$, $\langle\cT X,W\rangle=\langle JAX,\eta\rangle$ because $\chi=0$, and
\[
D_XZ=\nabla_X\xi+\varphi BX+\bigl(d\varphi(X)-\langle B\xi,X\rangle\bigr)\nn .
\]
So the first additional term is $\int(\langle JAX_\psi,\eta\rangle-\langle\nabla_{X_\psi}\xi,\eta\rangle-\varphi\langle BX_\psi,\eta\rangle)\,da$. This proves the proposition for $\psi$ with compact support.

\emph{General weights.} Let $\varsigma_r=\varsigma_0(d_o-r)$, where $\varsigma_0$ is smooth, equal to $1$ on $(-\infty,0]$ and to $0$ on $[1,\infty)$. The functions $\psi\varsigma_r$ have compact support and $|d(\psi\varsigma_r)|\le c\,\psi$. All integrands in the identity for $\psi\varsigma_r$ are bounded by a constant times $\psi$, which is integrable, and they converge pointwise as $r\to\infty$. The identity for $\psi$ follows by dominated convergence.
\end{proof}

\begin{lemma}\label{lem:dualcoercive}
Let $|d\psi|\le2\sigma\psi$. Then pointwise
\[
|d\psi\wedge\langle T\wedge T'\rangle|\le\sigma\psi\bigl(|T|^2+|T'|^2\bigr)dv,\qquad|\varphi\langle BX_\psi,\eta\rangle|\le\sigma\psi\bigl(H\varphi^2+\langle B\eta,\eta\rangle\bigr).
\]
\end{lemma}
\begin{proof}
In a positively oriented orthonormal frame $(\varepsilon_a)$ of $\HH^3$ we have $d\psi\wedge\langle T\wedge T'\rangle=\sum_a\langle\nabla\psi,T\varepsilon_a\times T'\varepsilon_a\rangle\,dv$, since $T$ and $T'$ are symmetric. So the first quantity is at most $|\nabla\psi|\,|T|\,|T'|$. For the second, let $k_2$ be the largest principal curvature. Then $|\langle BX_\psi,\eta\rangle|\le\sqrt{k_2}\,|X_\psi|\,|B^{1/2}\eta|$, and $2|\varphi|\sqrt{k_2}\,|B^{1/2}\eta|\le k_2\varphi^2+\langle B\eta,\eta\rangle$, where $k_2<H$.
\end{proof}

\subsection{The gauge}\label{sec:dualgauge}
By Lemma~\ref{lem:dualunif}(b), the curvature $K_{\rm I}=\det B-1$ of $S^\pm=\partial^\pm N$ satisfies $K_{\rm I}\in[-\bar b^2,-a_{\rm I}^2]$ with $0<a_{\rm I}\le\bar b<1$ and $|\nabla^kK_{\rm I}|\le\kappa_k$, all uniform. Geodesic polar coordinates about $p_0^\pm$ are global (Cartan--Hadamard), $I=dr^2+J(r,\vartheta)^2d\vartheta^2$ with $J''=-K_IJ$, $J(0,\vartheta)=0$, $J'(0,\vartheta)=1$ (where ${}'=\partial_r$). Let $e_\vartheta=J^{-1}\partial_\vartheta$, oriented such that $\nn\times e_r=e_\vartheta$, let $f=\frac12\tr(Bs)$, and
\begin{equation}\label{eq:dualxi}
\xi=b\,e_\vartheta,\qquad b(r,\vartheta)=\frac1{J(r,\vartheta)}\int_0^rf(\rho,\vartheta)J(\rho,\vartheta)\,d\rho.
\end{equation}

\begin{lemma}\label{lem:dualxi}
The field $\xi$ is smooth, $\operatorname{curl}\xi=f$, and with constants $c_k$ depending only on $(a_I,\bar b,\kappa_1,\dots,\kappa_k)$:
\begin{enumerate}[label=(\alph*)]
\item at the point $(r,\vartheta)$,
\[
|\xi|+|\nabla\xi|\le c_1\Bigl(\sup_{\max(0,r-1)\le\rho\le r}|f(\rho,\vartheta)|+\int_0^r\bigl(|f|+|\nabla f|\bigr)(\rho,\vartheta)\,e^{-a_I(r-\rho)}\,d\rho\Bigr),
\]
where the supremum and the integral are taken along the ray $\vartheta=$ const up to $r$;
\item $|\xi|_{C^k}\le c_k|f|_{C^k}$ on $S^\pm$.
\end{enumerate}

\end{lemma}

\begin{proof}
\emph{Curl.} The dual $1$-form of $b\,e_\vartheta$ is $bJ\,d\vartheta$, and $d(bJ\,d\vartheta)=J^{-1}\partial_r(Jb)\,da$, so $\operatorname{curl}\xi=J^{-1}\partial_r(Jb)=f$.

\emph{Radial growth.} The function $u=J'/J$ satisfies $u'=-K_I-u^2\ge a_I^2-u^2$ with $u(0+)=+\infty$. So $u\ge a_I$, and $J(\rho)/J(r)\le e^{-a_I(r-\rho)}$ for $\rho\le r$. Comparison with $K_I\ge-\bar b^2$ gives $u\le\bar b\coth(\bar br)$. Hence $|b|\le\int_0^r|f|e^{-a_I(r-\rho)}\,d\rho$, and $\nabla_{e_r}\xi=(f-ub)e_\vartheta$.

\emph{Angular derivative.} Using $\partial_\vartheta f=J\,e_\vartheta f$,
\[
e_\vartheta b=J(r)^{-2}\int_0^r\bigl(J(\rho)^2e_\vartheta f+f\,\partial_\vartheta J(\rho)\bigr)d\rho-\frac{\partial_\vartheta J(r)}{J(r)^2}\,b .
\]
The function $y=\partial_\vartheta J$ solves $y''+K_Iy=-J^2e_\vartheta K_I$ with $y(0)=y'(0)=0$. The Green function of $y''+K_Iy$ with these initial conditions is $G(r,\rho)=J(r)J(\rho)\int_\rho^rJ^{-2}$. Since $J(s)\ge J(\rho)e^{a_I(s-\rho)}$ for $s\ge\rho$, we get $G(r,\rho)\le J(r)/(2a_IJ(\rho))$. So
\[
|\partial_\vartheta J(r)|\le\int_0^r\frac{J(r)}{2a_IJ(\rho)}\,\kappa_1J(\rho)^2\,d\rho\le\frac{\kappa_1J(r)^2}{2a_I^2},
\]
using $\int_0^rJ\le J(r)/a_I$. Hence $|e_\vartheta b|\le C\bigl(\int_0^r(|f|+|\nabla f|)e^{-2a_I(r-\rho)}d\rho+|b|\bigr)$. Finally $\nabla_{e_\vartheta}\xi=(e_\vartheta b)e_\vartheta-ub\,e_r$, and $u$ is bounded for $r\ge1$. This proves (a) for $r\ge1$.

\emph{Near $p_0$.} In normal coordinates $x=r\vartheta$ we have $J/r=s(x)=\sqrt{\det g(x)}$, which is smooth with $s(0)=1$. Substituting $\rho=\tau r$,
\[
\frac bJ(x)=s(x)^{-2}\int_0^1f(\tau x)\,\tau\,s(\tau x)\,d\tau,\qquad\xi=\frac bJ\,x^\perp .
\]
This is smooth, and gives (a) for $r\le1$ and (b) near $p_0$.

\emph{Higher derivatives.} For $k=2$: $\partial_\vartheta^2J$ solves $y''+K_Iy=-2\partial_\vartheta K_I\,\partial_\vartheta J-\partial_\vartheta^2K_I\,J$ with zero initial data. Here $|\partial_\vartheta^2K_I|\le CJ^2$, using $|u|\le C$ for $r\ge1$. So the forcing is $O(J^3)$, and the Green function bound gives $|\partial_\vartheta^2J|\le CJ^3$. Also $|\partial_r\partial_\vartheta J|\le CJ^2$, from $|\partial_rG|\le uJ(r)/(2a_IJ(\rho))+1$. The same induction gives $|\partial_\vartheta^kJ|\le C_kJ^{k+1}$. The constants depend only on $(a_{\rm I},\bar b,\kappa_1,\dots,\kappa_k)$; only $k\le1$ enters the estimates of Section~\ref{sec:dualstab}. Each $\partial_\vartheta$ brings a factor $J$ that is cancelled by the unit vector $e_\vartheta$, which gives (b).
\end{proof}

\subsection{The split}\label{sec:dualsplitsec}
\begin{lemma}\label{lem:dualsplit}
There are a closed form $(T,T')$ on $N$ and a section $(Z,W)$ along $\partial N$ that form a split with $\chi=0$ in the sense of Section~\ref{sec:dualidentity}, with $Z^\top=\xi$ for the field $\xi$ of Lemma~\ref{lem:dualxi}, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(T,T')$ represents the image under $\mathrm i$ of the class of the deformation, and $T,T',Z,W$ are bounded together with all their derivatives;
\item there are vector fields $Y,Y'$ on $N$ with $(T,T')=\cD(Y,Y')$, so that $T=\frac12\Lie_Yg$, $Y'=\frac12\curl Y$ and $T'=\frac12\Lie_{Y'}g$, and on $\partial N$
\[
Y=w_b-Z,\qquad Y'=-\dot\xx-W ;
\]
\item $u+Y'$ is bounded in the hyperbolic norm on $N$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{An extension.} The section $(\dot\xx-u,w_b-w)$ along $\partial N$ is $G$-invariant, because $(\dot\xx,w_b)$ and $(u,w)$ are automorphic with the same Killing fields $\kappa_\gamma$. Let $E$ be a smooth $G$-invariant extension of $\mathrm i(\dot\xx-u,w_b-w)=(w_b-w,u-\dot\xx)$ to $N$, and $\widehat T=\mathrm i\cD(u,w)+\cD E$. This closed form is $G$-invariant, hence bounded with all derivatives, and on $\partial N$ it equals $\mathrm i\cD(\dot\xx,w_b)=(\cT,\cT')$.

\emph{The equation.} As in the proof of~\cite[Lemma~3.3]{TomX} we look for $T=\widehat T-DZ+W\times\cdot$, where for a given field $Z$ on $N$ the field $W$ is determined by the condition that $T$ be symmetric, and $Z$ solves
\begin{equation}\label{eq:dualZeq}
-\Delta Z+2Z=-\mathrm{Bi}(2\operatorname{sym}\widehat T)\ \text{ in }N,\qquad Z^\top=\xi,\quad\langle D_\nn Z,\nn\rangle+H\langle Z,\nn\rangle=\tr\widehat T-\dvg_{\partial N}\xi\ \text{ on }\partial N .
\end{equation}
Let $\beta$ satisfy $\delta<\beta<2\sqrt2$, where $\delta<2$ is the exponent of Lemma~\ref{lem:dualgrowth}, and for $x_0\in N$ let $w_{x_0}=\cosh(d(\cdot,x_0))^{-\beta}$. Then $|dw_{x_0}|\le\beta w_{x_0}$, and $w_{x_0}$ is integrable on $N$ and on $\partial N$, uniformly in $x_0$: by hull type there is $y\in\hull(C)$ with $d(x_0,y)\le R_1$, so $B(x_0,r)\subset B(y,r+R_1)$, and Lemma~\ref{lem:dualgrowth} applies after an isometry that moves $y$ to $o$. The local trace inequality on unit balls~(Lemma~\ref{lem:korn}(a)) and $w_{x_0}(x)/w_{x_0}(y)\le e^{\beta d(x,y)}$ give the weighted trace inequality $\int_{\partial N}w_{x_0}|Y_1|^2da\le c\int_Nw_{x_0}(|DY_1|^2+|Y_1|^2)dv$. We extend $\xi$ to a bounded field $\tilde\xi$ in a collar of $\partial N$ (Lemma~\ref{lem:width}(d)) and write $Z=\tilde\xi+Z_1$. We solve for $Z_1$, with $Z_1^\top=0$ on $\partial N$, by the theorem of Lax and Milgram in the space $H^1_{w_{x_0}}$ of fields with finite norm $\int_Nw_{x_0}(|DZ_1|^2+|Z_1|^2)dv$; smooth fields with bounded support that satisfy the boundary condition are dense in it, by truncation with cut-off functions of bounded gradient and local mollification. The form
\[
\int_N\bigl(\langle DZ_1,D(w_{x_0}Y_1)\rangle+2w_{x_0}\langle Z_1,Y_1\rangle\bigr)dv+\int_{\partial N}w_{x_0}H\langle Z_1,\nn\rangle\langle Y_1,\nn\rangle\,da
\]
is coercive on this space, since $H>0$ and $|\langle DZ_1,dw_{x_0}\otimes Z_1\rangle|\le\frac\beta{2\sqrt2}w_{x_0}(|DZ_1|^2+2|Z_1|^2)$. The data are bounded, so there is a unique solution, and its norm is bounded uniformly in $x_0$. For two points the weights satisfy $w_{x_0}/w_{x_1}\in[e^{-\beta d(x_0,x_1)},e^{\beta d(x_0,x_1)}]$, so the spaces coincide with equivalent norms. Testing with compactly supported fields, in which the factor $w_{x_0}/w_{x_1}$ can be absorbed, and using their density, both solutions are weak solutions of the same problem in this space, so they agree. Hence there is one solution $Z$ whose $H^1$-norm on every ball $B(x_0,1)\cap N$ is bounded independently of $x_0$. The boundary conditions are a Dirichlet condition for the tangential part and a Robin condition for the normal part; they satisfy the complementing condition of~\cite{ADN64}, and local regularity gives bounds for all derivatives of $Z$, and then of $W$ and $T$. These bounds may depend on $(n,t)$.

\emph{The trace.} As in~\cite{TomX}, the trace $\theta$ of $2T$ satisfies $\Delta\theta=4\theta$ in $N$ and $\theta=0$ on $\partial N$, and it is bounded. For $F=\cosh d_o$ we have $(\Delta-4)F=-F$. For $\varepsilon>0$ the function $\theta-\varepsilon F$ satisfies $(\Delta-4)(\theta-\varepsilon F)>0$, it is negative on $\partial N$ and outside a compact set, and by the maximum principle it is negative everywhere. So $\theta\le0$, and in the same way $\theta\ge0$. Thus $T$ is traceless, and by the Bianchi identity it is divergence-free. The normal component of $W$ is $\frac12(\curl\xi-\tr A)=0$ by Lemma~\ref{lem:dualxi}, as in the last part of the proof of~\cite[Lemma~3.3]{TomX}. This gives the split and~(a).

\emph{The primitive.} We have $(T,T')=\widehat T-\cD(Z,W)=\cD\bigl(\mathrm i(u,w)+E-(Z,W)\bigr)$, where $(Z,W)$ now also denotes the fields on $N$. So $(Y,Y')=(w+E_1-Z,\,-u+E_2-W)$ with $E=(E_1,E_2)$. On $\partial N$ this gives $Y=w_b-Z$ and $Y'=-\dot\xx-W$. Since $T$ is symmetric and $T=DY-Y'\times\cdot$, we get $Y'=\frac12\curl Y$, $T=\frac12\Lie_Yg$, and from $T'=DY'+Y\times\cdot$ symmetric also $T'=\frac12\Lie_{Y'}g$. Finally $u+Y'=E_2-W$ is bounded, since $E_2$ is $G$-invariant and $W$ is bounded.
\end{proof}

\subsection{A local bound}\label{sec:duallocal}
For $x\in\partial N$ let $\Omega_x$ be the interior of $N\cap B(x,3)$. Let $C=B^{-1}$ and $P=\adj B$, and let $\dot B$, $\dot C$ and $\partial_t$ be taken in the parametrization $X^{*\pm}_{n,t}$, in which $s=\partial_t\III$ is computed.

\begin{lemma}\label{lem:dualgauss}
Let $Z'=\xi_v+\nu\nn$ be a vector field along $\partial N$ with tangential part $\xi_v$ such that $\dot\xx-Z'$ is the restriction of a Killing field. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\dot B=\Lie_{\xi_v}B-\Hess\nu+\nu(\id-B^2)$ and $\dot C=-C\dot BC$;
\item $\dvg(P\nabla\nu)-H(1-\det B)\,\nu=\langle\nabla\det B,\xi_v\rangle-\partial_t\det B$, where $\partial_t\det B=\dot K^*/(1-K^*)^2$ with $K^*=K_\III$;
\item $s=\Lie_{\xi'}\III+2\nu C$, as endomorphisms that are self-adjoint for $\III$, where $\xi'=\xi_v-C\nabla\nu$.
\end{enumerate}
Moreover $\dot K^*=-\frac12\Delta\tr s+\frac12\dvg\dvg s-\frac12K^*\tr s$ with respect to $\III$, so $\|\dot K^*\|_{L^2}\le c\|s\|_{H^2}$ on every disc.
\end{lemma}

\begin{proof}
(a) is the variation of the shape operator under the displacements $\xi_v$ and $\nu\nn$; a Killing field changes neither $B$ nor the metric.
(b) Take the trace of (a) against $P$. Since $P$ is divergence-free by the Codazzi equation, $\tr(P\Hess\nu)=\dvg(P\nabla\nu)$. Also $\tr(P\Lie_{\xi_v}B)=\xi_v(\det B)$, $\tr(P(\id-B^2))=H(1-\det B)$ and $\tr(P\dot B)=\partial_t\det B$, and $\det B=1/(1-K^*)$ by the Gauss equation of the dual surface.
(c) In the hyperboloid model, the displacement changes the normal by $\dot\nn=d\xx(B\xi_v-\nabla\nu)+\nu\,\xx$; the last term follows from $\langle\dot\nn,\xx\rangle=-\langle\nn,\dot\xx\rangle$. The map $\nn$ is an immersion into $\mathrm{dS}^3$ with induced metric $\III$, unit normal $\xx$ and $d\xx=d\nn\circ C$. Since $d\xx(B\xi_v-\nabla\nu)=d\nn(\xi_v-C\nabla\nu)$,
\[
\dot\III(X,Y)=(\Lie_{\xi'}\III)(X,Y)+2\nu\langle d\xx(X),d\nn(Y)\rangle,\qquad\langle d\xx(X),d\nn(Y)\rangle=\III(CX,Y).
\]
The formula for $\dot K^*$ is the first variation of the curvature of a surface metric.
\end{proof}

\begin{lemma}\label{lem:duallocal}
There is a uniform constant $c_L$ such that for all $x\in\partial N$
\[
\|\dot C\|_{L^2(\partial N\cap B(x,1))}\le c_L\bigl(\|T\|_{L^2(\Omega_x)}+\|T'\|_{L^2(\Omega_x)}+\|\eta\|_{L^2(\partial N\cap B(x,3))}+\|s\|_{H^2(\partial N\cap B(x,3))}\bigr).
\]
\end{lemma}

\begin{proof}
\emph{Step 1.} By Lemmas~\ref{lem:dualunif} and~\ref{lem:width}, $\Omega_x$ satisfies the hypotheses of Lemma~\ref{lem:korn}. Since $\Lie_Yg=2T$, there is a Killing field $\mathfrak k_1$ with $\|Y-\mathfrak k_1\|_{H^1(\Omega_x)}\le c\|T\|_{L^2(\Omega_x)}$. The field $\mathfrak k_1'=\frac12\curl\mathfrak k_1$ is Killing, and from $D(Y'-\mathfrak k_1')=T'-(Y-\mathfrak k_1)\times\cdot$ we get $\|Y'-\mathfrak k_1'\|_{H^1(\Omega_x)}\le c(\|T\|+\|T'\|)_{L^2(\Omega_x)}$. By Lemma~\ref{lem:dualsplit}(b), on $\partial N$ we have $\dot\xx+\mathfrak k_1'=-(Y'-\mathfrak k_1')-\eta$. By the trace inequality, $Z'=\dot\xx+\mathfrak k_1'$ satisfies $\|Z'\|_{L^2(\partial N\cap B(x,3))}\le c(\|T\|+\|T'\|)_{L^2(\Omega_x)}+\|\eta\|_{L^2(\partial N\cap B(x,3))}$. Write $Z'=\xi_v+\nu\nn$; Lemma~\ref{lem:dualgauss} applies.

\emph{Step 2.} In coordinate discs as in the proof of Lemma~\ref{lem:local}, the metrics $\mathrm I$ and $\III$, $B$ and $P$ are uniformly comparable to the Euclidean metric, with bounded derivatives. Equation~(b) of Lemma~\ref{lem:dualgauss} is uniformly elliptic. Its zeroth-order coefficient is bounded (interior estimates need no sign), and its right side is bounded by $c(|Z'|+|\dot K^*|)$, since $|\nabla\det B|$ is bounded. So $\|\nu\|_{H^2}\le c(\|\nu\|_{L^2}+\|Z'\|_{L^2}+\|s\|_{H^2})$ from a disc to a smaller one.

\emph{Step 3.} By Lemma~\ref{lem:dualgauss}(c), $\zeta=\Lie_{\xi'}\III$ is $\III((s-2\nu C)\cdot,\cdot)$. In dimension two the Bochner identity $\Delta_\III\xi'+K^*\xi'=\dvg_\III\zeta-\frac12\nabla_\III\tr\zeta$ holds pointwise for variable $K^*$, which is bounded. Multiplying by $\eta_0^2\xi'$ for a cut-off $\eta_0$ and integrating by parts gives $\|\nabla\xi'\|_{L^2}\le c(\|\xi'\|_{L^2}+\|s\|_{L^2}+\|\nu\|_{L^2})$ from a disc to a smaller one. Since $\xi_v=\xi'+C\nabla\nu$, also $\|\xi_v\|_{H^1}\le c(\|Z'\|_{L^2}+\|s\|_{H^2})$ on the smaller disc.

\emph{Step 4.} By Lemma~\ref{lem:dualgauss}(a), $|\dot C|\le c(|\xi_v|+|\nabla\xi_v|+|\Hess\nu|+|\nu|)$. A covering of $\partial N\cap B(x,1)$ by a bounded number of coordinate discs completes the proof.
\end{proof}

\subsection{The weighted stability estimate}\label{sec:dualstab}

Let $q_*$, $\delta=2-q_*^{-2}$ and $\sigma=\frac12(1+\frac\delta2)\in(\frac\delta2,1)$ be as in Section~\ref{sec:dualunif}, and
\[
\psi=\cosh(d_o)^{-2\sigma} .
\]
Then $|d\psi|\le2\sigma\psi$, and by Lemma~\ref{lem:dualgrowth} $\psi$ is integrable on $N$ and on $\partial N$, since $2\sigma>\delta$. By Lemmas~\ref{lem:dualxi} and~\ref{lem:dualsplit} the split of Section~\ref{sec:dualsplitsec} satisfies the assumptions of Proposition~\ref{prop:dualwid}. Let
\[
\begin{gathered}
J=\int_N\psi\bigl(|T|^2+|T'|^2\bigr)dv,\qquad I=\int_{\partial N}\psi\bigl(\langle B\eta,\eta\rangle+H\varphi^2\bigr)da,\\
\mathcal S'=\int_{\partial N}\psi\bigl(|s|^2+|\nabla s|^2+|\nabla^2s|^2\bigr)da,\qquad\mathcal X=\int_{\partial N}\psi\bigl(|\xi|^2+|\nabla\xi|^2\bigr)da .
\end{gathered}
\]

\begin{proposition}\label{prop:dualstab}
There is a uniform constant $c_2$ with $J+I\le c_2(\mathcal S'+\mathcal X)$.
\end{proposition}

\begin{proof}
In this proof $c$ denotes uniform constants; $\epsilon\in(0,1]$ is to be chosen. By Lemma~\ref{lem:dualunif} we have $b_0\le B\le b_1$, so $|\eta|^2\le b_0^{-1}\langle B\eta,\eta\rangle$, $\varphi^2\le(2b_0)^{-1}H\varphi^2$, $|A|+|e|\le c|s|$ and $|f|+|\nabla f|\le c(|s|+|\nabla s|)$ for $f=\frac12\tr(Bs)$. By Proposition~\ref{prop:dualwid} and Lemma~\ref{lem:dualcoercive} the left side $L$ of the identity satisfies
\[
(1-\sigma)(J+I)\le L+R,
\]
where $R$ is the sum of the absolute values of the remaining terms on the right side. We estimate them.
\begin{enumerate}[label=(\arabic*)]
\item $\int\psi\langle B\xi,\xi\rangle\le b_1\mathcal X$.
\item Let $\tilde\xi(\exp_p(-r\nn))=\varsigma_1(r)P_r\xi(p)$ on the inner collar of width $t_0$ (Lemma~\ref{lem:width}(d)), where $P_r$ is parallel transport along the normal geodesic and $\varsigma_1$ is a cut-off with $\varsigma_1(0)=1$, $\varsigma_1(r)=0$ for $r\ge t_0$; then $\int_N\psi(|\tilde\xi|^2+|D\tilde\xi|^2)\le c\,\mathcal X$, and the divergence theorem on $N$ is justified by the cut-off argument of Proposition~\ref{prop:dualwid}. Since $T$ is symmetric and divergence-free, $2\int_{\partial N}\psi\langle\xi,T(\nn)\rangle=2\int_N\langle T,D(\psi\tilde\xi)\rangle\le\epsilon J+c\epsilon^{-1}\mathcal X$.
\item $2\int\psi|\varphi\tr(JA)|\le\epsilon I+c\epsilon^{-1}\mathcal S'$.
\item With $a=e+B\dot C$ and $|X_\psi|\le2\sigma\psi$: $\int|\langle\xi,a(X_\psi)\rangle|\le\epsilon\int\psi|\dot C|^2+c\epsilon^{-1}\mathcal X+c\mathcal S'$.
\item $\int|\langle JAX_\psi,\eta\rangle|\le\epsilon I+c\epsilon^{-1}\mathcal S'$.
\item $\int|\langle\nabla_{X_\psi}\xi,\eta\rangle|+\int|\varphi\langle\xi,\nabla\psi\rangle|\le\epsilon I+c\epsilon^{-1}\mathcal X$.
\end{enumerate}
By~\eqref{eq:duallhs}, $|L|\le\epsilon\int\psi|\dot C|^2+c\epsilon^{-1}\mathcal S'$.

\emph{Absorption.} Let $(x_j)$ be a maximal set of points of $\partial N$ with mutual distances at least $1$. Every point of $\HH^3$ lies in at most $l_0$ of the balls $B(x_j,3)$, with a universal $l_0$. Since $|d\log\psi|\le2\sigma$, $\sup_{B(x_j,1)}\psi\le e^{8\sigma}\inf_{B(x_j,3)}\psi$. By Lemma~\ref{lem:duallocal}
\[
\int_{\partial N}\psi|\dot C|^2da\le c_3\bigl(J+b_0^{-1}I+\mathcal S'\bigr).
\]
Choosing $\epsilon$ with $\epsilon(4+2c_3(1+b_0^{-1}))\le\frac12(1-\sigma)$ we obtain $\frac12(1-\sigma)(J+I)\le c(\mathcal S'+\mathcal X)$.
\end{proof}

\begin{lemma}\label{lem:dualenergy}
Let $J_n(t),I_n(t),\mathcal S'_n(t),\mathcal X_n(t)$ be these quantities for $N_{n,t}$. Then $\sup_{t\in[0,3]}(J_n(t)+I_n(t))\to0$ as $n\to\infty$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:dualstab} it suffices that $\mathcal S'_n(t)$ and $\mathcal X_n(t)$ tend to zero uniformly in $t$. By \eqref{eq:dualstrain} and Lemma~\ref{lem:dualgrowth} (with $2\sigma>\delta$),
\[
\mathcal S'_n(t)\le c\bigl(\eps_n(\mathcal R(r))^2+e^{-(2\sigma-\delta)r}\bigr)
\]
for every $r>0$. For $\mathcal X_n(t)$, argue as follows. Let $p\in S^\pm$ with $d_o(p)\le r$. By Lemma~\ref{lem:dualunif}(d), the radial geodesic from $p_0^\pm$ to $p$ lies in $X^{*\pm}_{n,t}(D(0,r''))$ for a uniform $r''=r''(r)$, using $I\le b_0^{-2}\III$ and the compactness of $\{F^\pm_{n,t}\}$. On this set $|f|+|\nabla f|\le c\,\eps_n(r'')$. By Lemma~\ref{lem:dualxi}(a), whose supremum and integral run along the ray, $|\xi|+|\nabla\xi|\le c\,\eps_n(r'')$ at $p$, while $|\xi|+|\nabla\xi|$ is bounded on $S^\pm$ by Lemma~\ref{lem:dualxi}(b). Hence $\mathcal X_n(t)\le c(\eps_n(r'')^2+e^{-(2\sigma-\delta)r})$. Let first $n\to\infty$, then $r\to\infty$.
\end{proof}

\subsection{The energy controls the curve}\label{sec:dualcurve}

Let $v=v_{n,t}$ be the velocity of the curves $C_{n,t}$, a continuous vector field on $\Sph$ with $v(a_i)=0$ (Lemma~\ref{lem:dualreal}(d)). For a Killing field $\mathfrak k$ and $x\in\HH^3$ let $|\mathfrak k|_x=|\mathfrak k(x)|+|D\mathfrak k(x)|$, and let $|\cdot|_e$ denote Euclidean norms in the ball model.

\begin{lemma}\label{lem:dualext}
For $x\in\HH^3$ let $\Pi_x$ be the orthogonal projection, in $L^2(\Sph,c_x)$, of continuous vector fields on $\Sph$ onto the space of M\"obius fields. For a continuous field $v$ put $\mathcal E(v)(x)=(\Pi_xv)(x)$, where the Killing field $\Pi_xv$ is evaluated at $x$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathcal E(v)$ is continuous on $\HH^3$;
\item $\mathcal E(A_*v)=A_*\mathcal E(v)$ for every M\"obius transformation $A$, and $\mathcal E(\mathfrak k)=\mathfrak k$ for every Killing field $\mathfrak k$; hence $\mathcal E(v)$ is automorphic whenever $v-\chi(\gamma)_*v=\mathfrak k_\gamma$ for all $\gamma$;
\item $|\mathcal E(v)(x)-v(\zeta)|_e\to0$ as $x\to\zeta\in\Sph$, with Euclidean norms in the ball model.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The inner product of $L^2(\Sph,c_x)$ depends continuously on $x$, so does $\Pi_x$.
(b) $A$ is an isometry from $(\Sph,c_x)$ onto $(\Sph,c_{Ax})$, so $\Pi_{Ax}A_*=A_*\Pi_x$; and $\Pi_x\mathfrak k=\mathfrak k$. Automorphy follows by linearity.
(c) Let $\mathfrak k_0$ be a M\"obius field with $\mathfrak k_0(\zeta)=v(\zeta)$, and $w=v-\mathfrak k_0$. Given $\eps>0$, let $U$ be a spherical $\delta$-neighbourhood of $\zeta$ with $|w|\le\eps$ on $U$. For a Killing field, $|\mathfrak k(x)|_{\rm hyp}\le c\|\mathfrak k\|_{L^2(c_x)}$ with $c$ independent of $x$ (by (b) and finite dimension), so $|(\Pi_xw)(x)|_{\rm hyp}\le c\|w\|_{L^2(c_x)}$. Now $\|w\|^2_{L^2(c_x)}=\int|w|^2_{c_o}(c_x/c_o)^2\,dA_x$. On $U$ we use $c_x/c_o\le e^{d_o(x)}$ and $A_x(\Sph)=4\pi$, and off $U$ we use $c_x/c_o\le C(\delta)e^{-d_o(x)}$ for $x$ close to $\zeta$. This gives $\|w\|_{L^2(c_x)}\le c(\eps e^{d_o(x)}+C(\delta)\|w\|_\infty e^{-d_o(x)})$. Since $|\cdot|_e\le2e^{-d_o(x)}|\cdot|_{\rm hyp}$ at $x$, we get $|\mathcal E(w)(x)|_e\le c(\eps+C(\delta)\|w\|_\infty e^{-2d_o(x)})$. Finally $\mathcal E(\mathfrak k_0)(x)=\mathfrak k_0(x)\to\mathfrak k_0(\zeta)=v(\zeta)$. Let first $x\to\zeta$ and then $\eps\to0$.
\end{proof}

\begin{proposition}\label{prop:dualcurve}
There is a uniform constant $c_4$ with $\sup_{\zeta\in C}|v(\zeta)|_e\le c_4\sqrt J$. Moreover there is a Killing field $\mathfrak k_*$ with $\|Y'-\mathfrak k_*\|_{L^2(B(o,r_0))}\le c_4\sqrt J$ and $\sup_{\Sph}|\mathfrak k_*|_e\le c_4\sqrt J$.
\end{proposition}

\begin{proof}
In this proof $c$ denotes uniform constants. A Killing field is a Jacobi field along every geodesic, so $|\mathfrak k(y)|\le c\,e^{d(x,y)}|\mathfrak k|_x$, and a vector at distance $j$ from $o$ of hyperbolic length $\ell$ has Euclidean length at most $2e^{-j}\ell$.

\emph{Step 1: boundary values.} By Lemma~\ref{lem:dualext}(b) and the cocycle identity of Lemma~\ref{lem:dualreal}(d), the extension $\mathcal E(v)$ of $v$ is automorphic with the Killing fields $\kappa_\gamma$ of the path, and so is $u$. Hence $u-\mathcal E(v)$ is $G$-invariant, so bounded, and with $u+Y'=E_2-W$ bounded (Lemma~\ref{lem:dualsplit}(c)) the field $-Y'-\mathcal E(v)$ is bounded in the hyperbolic norm. Its Euclidean norm tends to zero at $C$, and $\mathcal E(v)(x)\to v(\zeta)$ for $x\to\zeta\in C$, by Lemma~\ref{lem:dualext}. So $-Y'(x)\to v(\zeta)$.

\emph{Step 2: equation.} Since $T'=\frac12\Lie_{Y'}g$ is symmetric, traceless and divergence-free, $\Delta Y'-2Y'=\mathrm{Bi}(\Lie_{Y'}g)=0$; Killing fields satisfy the same equation, and the interior estimate gives $|(Y'-\mathfrak k)(x)|\le c\|Y'-\mathfrak k\|_{L^2(B(x,r_0))}$ for every Killing field $\mathfrak k$ and $B(x,r_0)\subset N$.

\emph{Step 3: one Killing field.} By Lemma~\ref{lem:width}(a), $B(o,r_0)\subset N$, since $o\in\hull(C)$. By the Korn inequality~Lemma~\ref{lem:korn} applied to $Y'$, with $\Lie_{Y'}g=2T'$ and $\psi\ge c^{-1}$ on $B(o,r_0)$, there is a Killing field $\mathfrak k_*$ with $\|Y'-\mathfrak k_*\|_{L^2(B(o,r_0))}\le c\sqrt J$.

\emph{Step 4: chains along every ray.} Let $\zeta\in C$, and let $x_i$ be the point at distance $i$ from $o$ on the ray $[o,\zeta)$, which lies in $\hull(C)$. Let $T_i$ be the convex hull of $B(x_i,r_0)\cup B(x_{i+1},r_0)$; it lies in $N$ by Lemma~\ref{lem:width}(a), and all $T_i$ are isometric to a fixed convex set. Since $\psi\ge c^{-1}e^{-2\sigma(i+2)}$ on $T_i$, we have $\|T'\|_{L^2(T_i)}\le c\,e^{\sigma i}\sqrt J$, and Korn gives Killing fields $\mathfrak k_i$ with $\|Y'-\mathfrak k_i\|_{H^1(T_i)}\le c\,e^{\sigma i}\sqrt J$. Comparing on overlaps, $|\mathfrak k_0-\mathfrak k_*|_o\le c\sqrt J$ and $|\mathfrak k_{i+1}-\mathfrak k_i|_{x_{i+1}}\le c\,e^{\sigma i}\sqrt J$, hence
\[
|(\mathfrak k_{i+1}-\mathfrak k_i)(x_j)|_e\le c\,e^{-j}e^{j-i-1}e^{\sigma i}\sqrt J\le c\,e^{(\sigma-1)i}\sqrt J\qquad(i+1\le j),
\]
and since $\sigma<1$, $|(\mathfrak k_j-\mathfrak k_*)(x_j)|_e\le c\sqrt J$ for all $j$. By Step~2, $|(Y'-\mathfrak k_j)(x_j)|_e\le c\,e^{-j}e^{\sigma j}\sqrt J\to0$. With Step~1 and $\mathfrak k_*(x_j)\to\mathfrak k_*(\zeta)$ we get
\[
|v(\zeta)+\mathfrak k_*(\zeta)|_e\le c\sqrt J\qquad\text{for all }\zeta\in C .
\]

\emph{Step 5: three points.} Since $v(a_i)=0$, $|\mathfrak k_*(a_i)|_e\le c\sqrt J$ for $i=1,2,3$. A M\"obius field on $\Sph$ is determined by its values at three points, so $\sup_{\Sph}|\mathfrak k_*|_e\le c\max_i|\mathfrak k_*(a_i)|_e\le c\sqrt J$. With Step~4 the proposition follows.
\end{proof}

\subsection{The boundary and the end of the proof}\label{sec:dualend}
\emph{The curves.} By Lemma~\ref{lem:dualenergy} and Proposition~\ref{prop:dualcurve}, $\sup_{C_{n,t}}|v_{n,t}|_e\to0$ uniformly in $t$. Since $\partial_tw_{n,t}=v_{n,t}\circ w_{n,t}$ and $w_{n,t}(z)\in C_{n,t}$, the maps $w_{n,3}\colon C_n\to C_n'$ converge uniformly to the identity. By Lemma~\ref{lem:dualreal}, $w_{n,3}=f_n'f_n^{-1}$ on $C_n$, and $f_n'f_n^{-1}\to f'f^{-1}=\psi^*$ on $C$. So $\psi^*=\id$, $C=C'$, and $\theta^{*\pm}=\theta'^{*\pm}$. Below, this is used only through $\mathfrak k_*$.

\emph{The boundary.} Let $\dot x_{n,t}$ be defined by $\partial_tX^{*\pm}_{n,t}=\dot x_{n,t}\circ X^{*\pm}_{n,t}$; this is the parametrization in which $s$ and $\partial_t\det B$ were computed.

\begin{lemma}\label{lem:dualZ}
For $r\ge1$ there is $c(r)$, independent of $n$ and $t$, with
\[
\|\dot x_{n,t}\|_{L^2(\partial N_{n,t}\cap B(o,r))}\le c(r)\sqrt{J_n(t)+I_n(t)}.
\]
\end{lemma}

\begin{proof}
We omit $n,t$.
\begin{enumerate}[label=(\arabic*)]
\item On $\partial N$ we have $\dot x=-Y'-\eta$, by Lemma~\ref{lem:dualsplit}(b), for the split with $\chi=0$ and $W=\eta$.
\item $\Omega_r=\operatorname{int}(N\cap B(o,r))$ is convex, contains $B(o,r_0)$ by Lemma~\ref{lem:dualunif}(c), (d), and has diameter at most $2r$. On $\Omega_r$ we have $\psi\ge\cosh(r)^{-2\sigma}$. The Korn inequality, Lemma~\ref{lem:korn}, with $\Lie_{Y'}g=2T'$, and the trace inequality give a Killing field $\mathfrak k$ with
\[
\|Y'-\mathfrak k\|_{H^1(\Omega_r)}+\|Y'-\mathfrak k\|_{L^2(\partial N\cap B(o,r))}\le c(r)\sqrt J.
\]
\item On $B(o,r_0)$, Proposition~\ref{prop:dualcurve} gives $\|\mathfrak k-\mathfrak k_*\|_{L^2(B(o,r_0))}\le c(r)\sqrt J$. Killing fields form a finite-dimensional space, so $|\mathfrak k-\mathfrak k_*|_o\le c(r)\sqrt J$. Also $|\mathfrak k_*|_o\le c\sup_{\Sph}|\mathfrak k_*|_e\le c\sqrt J$. A Killing field is a Jacobi field along geodesics, so $|\mathfrak k(y)|\le ce^{d(o,y)}|\mathfrak k|_o$. With $\area(\partial N\cap B(o,r))\le4\pi\sinh^2r$ this gives $\|\mathfrak k\|_{L^2(\partial N\cap B(o,r))}\le c(r)\sqrt J$.
\item $\|\eta\|^2_{L^2(\partial N\cap B(o,r))}\le b_0^{-1}\cosh(r)^{2\sigma}I$, since $\langle B\eta,\eta\rangle\ge b_0|\eta|^2$.
\end{enumerate}
Adding (2)--(4) proves the lemma.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:dual}]
Fix $\varrho>0$. By Lemma~\ref{lem:dualunif}(d), $X^{*\pm}_{n,t}(D(0,\varrho))\subset B(o,\mathcal R(\varrho))$. The pull-back of the area element of $\partial N_{n,t}$ is $(\det B)^{-1}dA_{h^*_{n,t}}\ge dA_{h^*_{n,t}}\ge c\,dA_{h_\Delta}$ on $D(0,\varrho)$. This uses $\det B<1$ and the uniform comparability of $h^*_{n,t}$ with $h_\Delta$ there, which follows from Proposition~\ref{prop:dualpath}(b) and the compactness of $\{F_{n,t}\}$. Regard $X^{*\pm}_{n,t}$ as maps into the ball model in $\R^3$, whose Euclidean norms are at most the hyperbolic ones. By Lemma~\ref{lem:dualZ},
\[
\|X^{*\pm}_{n,3}-X^{*\pm}_{n,0}\|_{L^2(D(0,\varrho),h_\Delta)}\le\int_0^3\|\partial_tX^{*\pm}_{n,t}\|_{L^2(D(0,\varrho),h_\Delta)}dt\le c(\varrho)\sup_t\sqrt{J_n(t)+I_n(t)}\to0 .
\]
By Lemma~\ref{lem:dualreal}(c), $X^{*\pm}_{n,0}=\iota^{*\pm}_n\to\iota^{*\pm}$, by Lemma~\ref{lem:dualconv}. Likewise $X^{*\pm}_{n,3}=\iota'^{*\pm}_n\circ E(\tau_n^\pm)\to\iota'^{*\pm}$ smoothly on compact sets, by Lemma~\ref{lem:dualconv} and since $E(\tau_n^\pm)\to\id$ smoothly on compact sets (Lemma~\ref{lem:dualtau}(c) and conformal naturality). Hence $\iota^{*\pm}=\iota'^{*\pm}$ on $\Delta$. So $\partial^\pm N=\partial^\pm N'$. Since $N$ and $N'$ are the closures of the components of the complement of the common boundary that contain $\hull C=\hull C'$, we get $N=N'$, and $\theta^{*\pm}=\theta'^{*\pm}$. Undoing the normalizations of Section~\ref{sec:dualnorm} gives an orientation-preserving isometry $A$ with $A(N)=N'$ and $A\circ\iota^{*\pm}=\iota'^{*\pm}$.
\end{proof}

\section{Mixed boundary data}\label{sec:dualmixed}

In this section we prove Theorem~\ref{thm:dualmixed}. We keep $K_\pm\in(-1,0)$, $K^*_+=K_+/(1+K_+)$ and $S^\pm(C)=S^\pm_{K_\pm}(C)$.

\subsection{Boundary maps, approximation, path and realization}
By Lemma~\ref{lem:sidesq}(b) on $S^-$ and Lemma~\ref{lem:dualglue}(c) on $S^+$, the maps $(\theta^-)^{-1}R^-$ and $(\theta^{*+})^{-1}R^+$ are quasisymmetric with constants depending only on $K_\pm$. As in the proof of Lemma~\ref{lem:glue}, $\Phi^{\rm mix}_C$ is quasisymmetric if and only if $C$ is a quasicircle, with constants depending only on each other and on $K_\pm$. We normalize as in Section~\ref{sec:dualnorm}.

Let $C_n$, $C_n'$ be the approximating curves of Section~\ref{sec:dualgroups} for $C$ and $C'$, as in Section~\ref{sec:dualNn}; the approximants are now $N(C_n)$ and $N(C'_n)$, which are invariant by uniqueness (Lemma~\ref{lem:convex}) and have uniformly bounded geometry~\cite[Prop.~3.8]{BDMS}. The surfaces $S^\pm(C_n)$ converge smoothly on compact sets to $S^\pm(C)$~\cite[Lemma~4.6]{BDMS}. The normalized isometries converge: on $S^-$ by~\cite[proof of Prop.~4.2]{BDMS}, and on $S^+$ by the argument of Lemma~\ref{lem:dualconv} (third item). With $\tau^\pm_n$ defined from the boundary maps of the induced metric on $S^-$ and of $\III$ on $S^+$, Lemma~\ref{lem:dualtau} holds, and Section~\ref{sec:dualconfpath} gives the Fuchsian representations $\rho^\pm_{n,t}=\rho_{\lambda(t)}$ and the metrics $g^\pm_{\lambda(t)}$. The path of data is $|K_-|^{-1}g^-_{\lambda(t)}$ (induced metrics) on the side $-$ and $|K^*_+|^{-1}g^+_{\lambda(t)}$ (third fundamental forms) on the side $+$; it has constant curvatures, so no conformal factor is needed.

For the realization we use the theorem of Chen and Schlenker~\cite[Thm.~1.6]{CS22}, in the constant-curvature form~\cite[Lemma~4.1]{CS22}, together with the infinitesimal rigidity for mixed data~\cite[Prop.~3.1]{CS22}. The map $\Psi^{\rm mix}\colon\mathrm{QF}(\Sigma)\to\T(\Sigma)\times\T(\Sigma)$ sends $\chi$ to the Fuchsian actions of $\chi$ in an isometry for the third fundamental form of $S^+(C_\chi)$ and in an isometry for the induced metric of $S^-(C_\chi)$. It is a diffeomorphism. The surfaces depend smoothly on $\chi$, by the implicit function theorem for the curvature equation and the infinitesimal rigidity.

\begin{lemma}\label{lem:dualmixsmooth}
The lifted path $[\chi_{n,t}]=(\Psi^{\rm mix})^{-1}(\rho^+_{n,t},\rho^-_{n,t})$ is smooth. The equivariant parametrizations of $S^\pm(C_{n,t})$ by isometries for $\III$ on the side $+$ and for ${\rm I}$ on the side $-$, normalized as in Lemma~\ref{lem:dualreal}(b), can be chosen smooth in $x$ and $C^1$ in $t$, for smooth convergence on compact sets.
\end{lemma}

\begin{proof}
Since $\Psi^{\rm mix}$ is a diffeomorphism, $[\chi_{n,t}]$ is smooth in $t$. As in the proof of Lemma~\ref{lem:dualreal}(d), the normalized representatives $\chi_{n,t}$ are $C^1$ in $t$, and locally in $t$ they are conjugate, by a $C^1$ family in $\PSL$, to representations that are smooth in $t$. For the latter the surfaces are smooth in $t$. Pulling back by the equivariant maps~\eqref{eq:Dchi} and a fixed parametrization gives on $\Delta$ a family $g_t$ of invariant complete metrics of constant curvature $k$ ($k=K^*_+$ or $K_-$), smooth in $(t,x)$. Let $D_t$ be the isometry from $(\Delta,g_t)$ onto $(\Delta,|k|^{-1}h_\Delta)$ that maps the Gram--Schmidt frame of $g_t$ at $0$ to a fixed frame; $D_t=\exp_0\circ L_t\circ(\exp_0^{g_t})^{-1}$ is smooth in $(t,x)$. It conjugates $\rho^\pm_n$ to a Fuchsian representation that is smooth in $t$ and conjugate to $\rho^\pm_{n,t}$ by a unique element of $\PSU$. That element is smooth in $t$, being determined by the fixed points of two hyperbolic elements. After composition with it, $D_t^{-1}\circ F^\pm_{n,t}$ gives the parametrization.
\end{proof}
With Lemma~\ref{lem:dualmixsmooth}, Lemma~\ref{lem:dualreal} and the uniform geometry of Lemma~\ref{lem:dualunif} carry over, with $C^1$ dependence on $t$.

\subsection{The mixed gauge}
We now fix $n,t$ and use the notation of Section~\ref{sec:dualsetting}. Let $\dot\xx$ be the velocity of the parametrization by the induced metric on $S^-$ and by the third fundamental form on $S^+$; both are automorphic with the Killing fields $\kappa_\gamma$ of $u$. Let $E_2$ be a $G$-invariant extension of $u-\dot\xx$ to $N$, and $V_{\mathrm{aut}}=u-E_2$, so that $V_{\mathrm{aut}}=\dot\xx$ on $\partial N$. Let $\xi$ be the field of Lemma~\ref{lem:dualxi} on $S^+$, and $L=\curl\curl-\nabla\dvg+4=-\Delta+2$.

\begin{lemma}\label{lem:dualmixedgauge}
There is a smooth field $V$ on $N$ with $LV=0$ and
\[
V^\top=\dot\xx^\top,\ \ \dvg V=0\ \text{ on }S^-,\qquad V\cdot\nn=\dot\xx\cdot\nn,\ \ \tfrac12(\curl V)^\top=(w_b-\xi)^\top\ \text{ on }S^+ ,
\]
such that $V-V_{\mathrm{aut}}$ is bounded with all derivatives. For $Y'=-V$ and $Y=-\frac12\curl Y'$, the tensors $T=\frac12\Lie_Yg$ and $T'=\frac12\Lie_{Y'}g$ are symmetric, traceless and divergence-free, $(T,T')=\cD(Y,Y')$ is closed, and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item on $S^+$, $Z=w_b-Y$ and $W=V-\dot\xx$ form a split with $\chi=0$ and $Z^\top=\xi$ in the sense of Section~\ref{sec:dualidentity};
\item on $S^-$, $g'=\Lie_Vg=-2T'$ is the gauge of~Lemma~\ref{lem:gauge} without the automorphy: $V^\top=\dot\xx^\top$, with normal component $f_-=(V-\dot\xx)\cdot\nn$ of $V-\dot\xx$;
\item $u+Y'=E_2-(V-V_{\mathrm{aut}})$ is bounded in the hyperbolic norm.
\end{enumerate}
\end{lemma}
\begin{proof}
We write $V=V_{\mathrm{aut}}+V_1$ and solve $LV_1=-LV_{\mathrm{aut}}$, which is $G$-invariant because Killing fields satisfy $L\kappa=0$. The conditions for $V_1$ are the essential ones $V_1^\top=0$ on $S^-$ and $V_1\cdot\nn=0$ on $S^+$, and the natural ones $\dvg V_1=-\dvg V_{\mathrm{aut}}$ on $S^-$ and $(\curl V_1)^\top=2(w_b-\xi)^\top-(\curl V_{\mathrm{aut}})^\top$ on $S^+$; all data are bounded. With $w=w_{x_0}$ as in the proof of Lemma~\ref{lem:dualsplit} consider
\[
b(V_1,\Phi)=\int_N\bigl(\langle\curl V_1,\curl(w\Phi)\rangle+\dvg V_1\dvg(w\Phi)+4w\langle V_1,\Phi\rangle\bigr)dv .
\]
By the Bochner identity, with $\mathrm{Ric}=-2g$ and the boundary conditions,
\[
\begin{aligned}
b(V_1,V_1)={}&\int_Nw\bigl(|DV_1|^2+2|V_1|^2\bigr)dv+\int_N\langle D_{\nabla w}V_1,V_1\rangle\,dv\\
&+\int_{S^-}wH(V_1\cdot\nn)^2da+\int_{S^+}w\,\II(V_1^\top,V_1^\top)\,da ,
\end{aligned}
\]
and the boundary terms are nonnegative since $N$ is convex. Smooth fields with bounded support satisfying the essential conditions are dense in the weighted space, so the identity extends to it, and as in Lemma~\ref{lem:dualsplit} the form is coercive for $\beta<2\sqrt2$; the solution exists, is unique, does not depend on $x_0$, and is bounded with all derivatives; the boundary conditions are the relative conditions on $S^-$ and the absolute conditions on $S^+$ of Hodge theory, which satisfy the complementing condition.

\emph{The divergence.} Let $\theta=\dvg V$. From $\dvg LV=0$ we get $\Delta\theta=4\theta$, and $\theta=0$ on $S^-$. On $S^+$ the normal component of $LV=0$ and $\nn\cdot\curl F=\curl_{\partial N}(F^\top)$ give
\[
\partial_\nn\theta=\curl_{\partial N}\bigl((\curl V)^\top\bigr)+4V\cdot\nn=2\curl_{\partial N}(w_b^\top)-2\curl\xi+4\dot\xx\cdot\nn .
\]
The tangential part of $\cT=Dw_b+\dot\xx\times\cdot$ is $JA$, and this gives $\curl_{\partial N}(w_b^\top)=\tr A-2\dot\xx\cdot\nn$. Hence $\partial_\nn\theta=2(\tr A-\curl\xi)=0$ by Lemma~\ref{lem:dualxi}. The function $\theta$ is bounded. For $x_1\in N$ and $\varepsilon>0$ the function $v=\theta-\varepsilon\cosh d(x_1,\cdot)$ satisfies $(\Delta-4)v>0$, so a positive maximum of $v$ lies neither in the interior nor on $S^-$. On $S^+$ the Hopf lemma would give $\partial_\nn v>0$, but $\partial_\nn\cosh d(x_1,\cdot)\ge0$ since $N$ is convex. Since $v<0$ on $S^-$ and $v\to-\infty$ at infinity, a positive supremum of $v$ would be attained, and by the strong maximum principle it would be a strict maximum at a point of $S^+$, which is excluded. So $v\le0$, hence $\theta\le0$; in the same way $\theta\ge0$.

So $\dvg V=0$ and $\curl\curl V=-4V$. Then $Y=\frac12\curl V$ and $Y'=-V$ satisfy $Y'=\frac12\curl Y$, $T$ and $T'$ are symmetric and traceless, and they are divergence-free by the Bianchi identity, as in~the proof of Lemma~\ref{lem:gauge}. The boundary values in (a) and (b) follow from the boundary conditions and from $\cT=\mathrm i\cD(\dot\xx,w_b)$, and (c) holds since $V-V_{\mathrm{aut}}=V_1$ is bounded.
\end{proof}

\subsection{The mixed identity and the proof}
On $S^-$ we write $f_-=(V-\dot\xx)\cdot\nn$, $W_-$ for the tangential part of $g'(\nn)$ and $w_-=W_--2\nabla f_-$, $\beta_-=\dvg s-\nabla\tr s$, and $P=\adj B$, as in~Section~\ref{sec:W}; on $S^+$ we keep the notation $\xi,\varphi,\eta$ of Section~\ref{sec:dualidentity}. Let $\varpi=\psi^{1/2}=\cosh(d_o)^{-\sigma}$, the weight of~Section~\ref{sec:energy}. Let $g'=-2T'$ and $\Xi=d^Dg'$. Since $(T,T')$ is closed, $\Xi(X,Y)=-2(T(X)\times Y-T(Y)\times X)$, and a direct computation in an orthonormal frame gives, pointwise,
\begin{equation}\label{eq:dualthree}
\begin{gathered}
|\Xi|^2+|g'|^2=4\bigl(|T|^2+|T'|^2\bigr),\qquad2\varpi\langle\Xi,d\varpi\wedge g'\rangle=4\,d\psi\wedge\langle T\wedge T'\rangle,\\
\textstyle\sum_{i=1,2}\langle\Xi(\nn,e_i),g'(e_i)\rangle=4\langle T\wedge T'\rangle(e_1,e_2),
\end{gathered}
\end{equation}
with the norm $\sum_{i<k}|\Xi(\varepsilon_i,\varepsilon_k)|^2$ of~Proposition~\ref{prop:W} for $\Xi$. So the interior identity of~the proof of Proposition~\ref{prop:W} for $g'$ is four times the identity $d(\psi\langle T\wedge T'\rangle)=d\psi\wedge\langle T\wedge T'\rangle+\psi(|T|^2+|T'|^2)dv$. Splitting the boundary integral into its parts on $S^+$ and $S^-$, expanding the part on $S^+$ by Proposition~\ref{prop:dualwid} with~(a) of Lemma~\ref{lem:dualmixedgauge}, and the part on $S^-$ (which is $\frac14$ of the boundary term of~Proposition~\ref{prop:W} on $S^-$) by Steps~2--4 of the proof of~Proposition~\ref{prop:W} with~(b), we obtain the \emph{mixed identity}
\begin{multline*}
\int_N\psi\bigl(|T|^2+|T'|^2\bigr)dv+\int_Nd\psi\wedge\langle T\wedge T'\rangle\\
+\int_{S^+}\psi\bigl(\langle B\eta,\eta\rangle+H\varphi^2\bigr)da+\frac14\int_{S^-}\psi\bigl(4Hf_-^2+\langle Pw_-,w_-\rangle\bigr)da\\
=\int_{S^+}\psi\bigl(\tr(Aa)-\tr A\tr a\bigr)da+R^++\frac14\int_{S^-}4\varpi f_-\langle\nabla\varpi,Pw_-\rangle\,da\\
+\frac14\int_{S^-}\Bigl(\psi\bigl(2\tr(s\dot B)+\tr(s^2B)-2\langle\dvg s_0,w_-\rangle\bigr)+\varpi\bigl(4f_-\langle\nabla\varpi,\beta_-\rangle-2\langle s\nabla\varpi,w_-\rangle\bigr)\Bigr)da ,
\end{multline*}
where $R^+$ collects the remaining terms of Proposition~\ref{prop:dualwid} on $S^+$ (with the opposite sign), and $s$ denotes the strain of the induced metric on $S^-$ and of $\III$ on $S^+$. Each expansion involves only the gauge on its own component, the TT property, and integration by parts along that component. The good terms on the left are coercive up to the factor $1-\sigma$: the interior and the $S^+$ cross terms by Lemma~\ref{lem:dualcoercive}, and the $S^-$ cross term $\varpi f_-\langle\nabla\varpi,Pw_-\rangle$ as in~the proof of Proposition~\ref{prop:energy}.

In detail, let $I=\int_{S^+}\psi(\langle B\eta,\eta\rangle+H\varphi^2)da+\int_{S^-}\psi(Hf_-^2+\frac14\langle Pw_-,w_-\rangle)da$, let $\mathcal X$ be the integral of Section~\ref{sec:dualstab} over $S^+$ only, and let $\mathcal S$ contain $|s|_{C^2}^2$ on $S^-$. On $S^-$ the cross term satisfies $\varpi|f_-\langle\nabla\varpi,Pw_-\rangle|\le\sigma\psi(k_2f_-^2+\frac14\langle Pw_-,w_-\rangle)\le\sigma\psi(Hf_-^2+\frac14\langle Pw_-,w_-\rangle)$, since $|\nabla\varpi|\le\sigma\varpi$ and $k_2$ is the largest eigenvalue of $P$. The collar that carries the extension of $\xi$ is a collar of $S^+$ and is disjoint from $S^-$. The remaining terms on $S^-$ are bounded by $\epsilon\int_{S^-}\psi|\dot B|^2+\epsilon I+c\epsilon^{-1}\mathcal S$, and~Lemma~\ref{lem:local} with $|g'|=2|T'|$ bounds the first integral by $c(J+I+\mathcal S)$.

The local bound for $\dot C$ on $S^+$ is Lemma~\ref{lem:duallocal}, used for points of $S^+$ only. The local bound for $\dot B$ on $S^-$ is~Lemma~\ref{lem:local}, used for points of $S^-$ and restricted to $\partial N\cap S^-$, with constant curvature, so that $\tr(P\dot B)=0$; its Korn step uses $\Lie_Vg=g'$. The weighted stability estimate (Proposition~\ref{prop:dualstab} on $S^+$, with the terms of~Proposition~\ref{prop:energy} on $S^-$), the control of the curve (Proposition~\ref{prop:dualcurve}, whose proof involves only $Y'$ and the interior) and the first part of Section~\ref{sec:dualend} then go through. They give $C=C'$ and $\theta^\pm=\theta'^\pm$, $\theta^{*+}=\theta'^{*+}$, since $N(C)$ is determined by $C$. This proves the first claim of Theorem~\ref{thm:dualmixed}.

\subsection{Surjectivity}
\begin{proof}[Proof of the second claim of Theorem~\ref{thm:dualmixed}]
Surjectivity also follows from the existence theorem of Chen and Schlenker~\cite[Thm.~1.2(iv),(v)]{CS22} for bounded metrics, as in the proofs of Corollaries~\ref{cor:exist} and~\ref{cor:const}(c) for induced metrics; we give a proof that uses only the realization for quasi-Fuchsian groups. All maps are transported to the half-plane model of~\cite{BDMS} by a M\"obius transformation; conditions (i)--(iii) below, $k$-quasisymmetry and the notion of a quasi-Fuchsian element are invariant under this conjugation. Injectivity is the first claim. For surjectivity we use the criterion~\cite[Prop.~4.1]{BDMS}: a map $F\colon\mathcal{QC}\to\T$ is surjective if (i) it is continuous for normalized $k$-quasicircles converging in the Hausdorff sense, (ii) $F(C)$ quasisymmetric implies that $C$ is a quasicircle with controlled constant, and (iii) its image contains the quasi-Fuchsian elements of $\T$. For both maps, (i) is the normalized convergence above, together with~\cite[Prop.~4.2]{BDMS} for the side with the induced metric, and (ii) is the mixed version of Lemma~\ref{lem:dualglue}(d) above. For (iii) let $t\in\T$ be quasi-Fuchsian, that is, $t\rho_1(\gamma)=\rho_2(\gamma)t$ for two Fuchsian representations $\rho_1,\rho_2$ of a cocompact lattice. By Selberg's lemma we may pass to a torsion-free subgroup of finite index, the fundamental group of a closed surface $\Sigma$. By the surjectivity of $\Psi^{\rm mix}$, there is a quasi-Fuchsian $\chi$ whose actions on $S^+(C_\chi)$ and $S^-(C_\chi)$, in isometries of the relevant type, are $\rho_1$ and $\rho_2$, with $C_\chi$ oriented by the marking. Choosing the isometries so that these actions are exactly $\rho_1$ and $\rho_2$, the gluing map of $C_\chi$ conjugates $\rho_1$ to $\rho_2$. Two homeomorphisms of $\Sone$ that conjugate $\rho_1$ to $\rho_2$ agree on the attracting fixed points of $\rho_1(\Gamma)$, which are dense, so the gluing map is $t$. Finally let $A$ be the M\"obius transformation with $A\theta^{+}(a_i)=a_i$, where $\theta^+$ is the boundary map on the side $+$; since the gluing map $t$ fixes the $a_i$, also $A\theta^-(a_i)=a_i$, so $A(C_\chi)$ is normalized, with normalized gluing map $t$. In both cases the surfaces have constant curvature, so they are $S^\pm(C_\chi)$ by Lemma~\ref{lem:convex}.
\end{proof}

\section*{Acknowledgement}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\end{document}